\documentclass[11pt,a4paper]{article}
\usepackage[margin=1.15in]{geometry}
\usepackage{amsmath,amssymb,amsthm,mathtools}
\usepackage{enumitem}
\usepackage[hidelinks]{hyperref}

\newtheorem{theorem}{Theorem}[section]
\newtheorem{lemma}[theorem]{Lemma}
\newtheorem{proposition}[theorem]{Proposition}
\newtheorem{corollary}[theorem]{Corollary}

\theoremstyle{definition}
\newtheorem{definition}[theorem]{Definition}
\newtheorem{remark}[theorem]{Remark}
\newtheorem{example}[theorem]{Example}
\newtheorem{question}[theorem]{Question}

\newcommand{\R}{\mathbb{R}}
\newcommand{\N}{\mathbb{N}}
\newcommand{\E}{\mathbb{E}}
\renewcommand{\P}{\mathbb{P}}
\newcommand{\dd}{\mathrm{d}}
\newcommand{\inter}{\operatorname{int}}
\newcommand{\supp}{\operatorname{supp}}
\newcommand{\esssup}{\operatorname*{ess\,sup}}
\newcommand{\dist}{\operatorname{dist}}
\newcommand{\Leb}{\operatorname{Leb}}
\newcommand{\Aut}{\operatorname{Aut}}
\newcommand{\cO}{\mathcal{O}}        
\newcommand{\Lw}{\mathrm{L}}         
\newcommand{\one}{\mathbf{1}}

\newcommand{\AxP}{\textup{(P)}}
\newcommand{\MM}{\mathbb{M}}            
\newcommand{\MMp}{\mathbb{M}_+}         
\newcommand{\GG}{\mathbb{G}}            
\newcommand{\hz}{\hat 0}                
\newcommand{\ho}{\hat 1}                
\newcommand{\hJ}{\hat J}                
\newcommand{\hX}{\hat X}                
\newcommand{\hc}{\hat c}                
\newcommand{\hV}{\hat V}
\newcommand{\hmu}{\hat\mu}
\newcommand{\htau}{\hat\tau}
\newcommand{\hG}{\hat G}
\newcommand{\hK}{\hat K}
\newcommand{\Aff}{\operatorname{Aff}^+}
\newcommand{\Lc}{\mathcal{L}}           
\newcommand{\Fix}{\operatorname{Fix}}

\newcommand{\GL}{\operatorname{GL}}
\newcommand{\Hom}{\operatorname{Hom}}
\newcommand{\id}{\mathrm{id}}
\newcommand{\pr}{\operatorname{pr}}
\newcommand{\wind}{\operatorname{wind}}
\newcommand{\dgeo}{\partial_{\mathrm{geo}}}   
\newcommand{\sd}{\mathbin{\triangle}}        
\newcommand{\hT}{\textup{(T)}}          
\newcommand{\hUC}{\textup{(UC)}}
\newcommand{\hUCz}{\textup{(UC$_0$)}}
\newcommand{\hUCo}{\textup{(UC$_1$)}}
\newcommand{\hPI}{\textup{(PI)}}
\newcommand{\hPIs}{\textup{(PI$^*$)}}
\newcommand{\hPIz}{\textup{(PI$_0$)}}
\newcommand{\hPIo}{\textup{(PI$_1$)}}
\newcommand{\hNBp}{\textup{(NB$+$)}}
\newcommand{\hNBm}{\textup{(NB$-$)}}
\newcommand{\hExt}{\textup{(Ext)}}
\newcommand{\hIso}{\textup{(Iso)}}
\newcommand{\past}{\operatorname{past}}
\newcommand{\fut}{\operatorname{fut}}
\newcommand{\essinf}{\operatorname*{ess\,inf}}
\newcommand{\FF}{\mathcal{F}}          

\newcommand{\hS}{\textup{(S)}}                 
\newcommand{\Sim}{\operatorname{Sim}}          
\newcommand{\jn}[3]{[#1,#2]_{#3}}              
\newcommand{\ch}{\mathbf{f}}                   
\newcommand{\Dp}{\Delta_+}                     
\newcommand{\cA}{\mathcal{A}}                  
\hypersetup{pdfauthor={Sai Vemprala},pdftitle={A self-similar order with no preferred direction is flat spacetime}}

\title{A self-similar order with no preferred direction\\ is flat spacetime}
\author{Sai Vemprala}
\date{January 2027}

\begin{document}
\maketitle

\begin{abstract}
A random order whose intervals all look alike, whose events are points, and which has no preferred direction is the
causal order of flat spacetime. Let a partially ordered probability space be self-similar: for every $m$, the order of
$m$ random points of an interval has the same law for almost every interval. Assume that events are points: two
unrelated points are told apart by their pasts and by their futures. Assume isotropy: in the completed model
of an interval, two points of the open interval with the same volume of past and the same volume of future are carried
one to the other by an automorphism of the interval. No manifold, metric, coordinates, group or dimension is assumed. We prove that the
dimension $d$ of the order is a whole number and that its law is the law of random points of a causal diamond of
$d$-dimensional Minkowski space with the relation ``is in the past of''. For $d>1$ the open interval of the completed model is
identified with the open diamond by a homeomorphism that carries the order, the clock and the measure to the order of
the diamond, the proper time and normalised Lebesgue measure. On the way we prove that the similarities between intervals act transitively, that the
automorphism group of an interval is a compact Lie group and the interval a manifold, that the curves that maximise
the clock are unique, do not branch and can be prolonged, that a similarity is determined by its restriction to any
non-empty open set, and that the maximising curves through a point of the axis are straight in null (radar) coordinates. Two examples show what the assumptions do.
The minimal spaces of Bollob\'as and Brightwell are isotropic, their events are not points, and their completed
model is a surface with boundary. An order over the $2$-adic numbers with dilations by the factors $2^{-k}$ is not self-similar, and
it has automorphisms that are the identity on an interval without being the identity. Without isotropy the question
is open; the answer would have to include every homogeneous convex cone. AI systems found, wrote and refereed the
proofs; no human expert has read them.
\end{abstract}

\section{Introduction}\label{sec:intro}

\subsection*{The question}

Scatter points at random in a causal diamond of Minkowski space and keep only the relation ``is in the past of''.
Every smaller diamond gives a random order with the same law. Bollob\'as and Brightwell \cite{BB} turned this into a
definition, the \emph{box-space}, proved that every box-space has a dimension and a clock, and asked for a
classification. The companion paper \cite{P} works with the weaker notion of a \emph{self-similar} ordered probability
space, in which almost every interval has the same sample laws, and adds one axiom, \emph{events are points}
(Axiom~\AxP), which excludes the minimal spaces of \cite{BB}, whose elements are intervals of a line. It proves the
classification for orders drawn in the plane and for orders that come from a continuous field of cones with a
continuous positive density and a locality condition, and it states
the general case as a conjecture: a self-similar space whose events are points has the law of a homogeneous convex
cone. That conjecture is open. Its difficulty is that nothing in the hypotheses is a space: there is a measure and an
order, and one has to produce a topology, a manifold, a group and a linear structure from them.

This paper does that under one further assumption, which is an assumption about order and volume alone, and it
proves the conjecture under that assumption. The answer is then a single space in each dimension: flat spacetime.

\subsection*{The assumption}

Let $D$ be the law of a self-similar space that satisfies Axiom~\AxP. Every typical interval of such a space is mapped to
one canonical model, by a measure-preserving map that preserves and reflects the order almost everywhere
\cite[Theorem~3.12]{P}. In Section~\ref{sec:completion} we complete the model
to a compact metric space $\MM$ with two distinguished points, the bottom $\hz$ and the top $\ho$ of the interval; its points carry a continuous volume
function $V$, and $a(\xi)=V(\hz,\xi)$ and $b(\xi)=V(\xi,\ho)$ are the volumes of the past and of the future of $\xi$
inside the interval. The part $\MMp=\{a>0,\ b>0\}$ is the open interval, and $K=\Aut(\MM)$ is the compact group of
automorphisms of the interval.

\begin{quote}
\hIso\ If $p,q\in\MMp$ have $a(p)=a(q)$ and $b(p)=b(q)$, then $q=\kappa p$ for some $\kappa\in K$.
\end{quote}

In a causal diamond of Minkowski space $\R^n$ with axis along the time direction, the two numbers $a$ and $b$ determine
the time $t$ and the distance $|x|$ from the axis, and for any two points with the same $t$ and $|x|$ an orthogonal map of the
space coordinates carries one to the other. So \hIso\ holds there, and it says that no direction transverse to the axis is preferred. In the
orthant $\R^3_+$, whose intervals are boxes, it fails: the automorphisms are the permutations of the coordinates, and
two numbers cannot determine three coordinates up to a permutation. The assumption is a property of the law $D$
(Proposition~\ref{I:I0.3}).

\subsection*{The results}

Write $d$ for the dimension of $D$ and $\tau=V^{1/d}$ for its clock \cite[Theorem~3.2]{P}; $\tau$ satisfies the reverse
triangle inequality of proper time. A \emph{similarity} between intervals is a homeomorphism that multiplies $V$ and
the measure by one constant, and $\Gamma$ is the pseudogroup that the similarities between intervals generate. A
\emph{geodesic} is a curve along which $\tau$ is additive.

\begin{theorem}\label{thm:main}
Let $D$ be the law of a self-similar space that satisfies Axiom~\AxP\ and \hIso, and let $d$ be its dimension. Then
$d$ is a whole number, and $D$ is the law of the Lorentz cone $\Lc_d$: for every $m\ge1$, the order of $m$ random
points of a typical interval has the law of the order of $m$ independent uniform random points of the causal diamond
\[
\mathcal D_d=\{x\in\R^d:\ 0<x<e_d\},\qquad e_d=(1,0,\dots,0),
\]
of Minkowski space, where $x<y$ means that $y-x=(t,w)$ has $t>|w|$.

If $d>1$, there is moreover a homeomorphism $\Xi$ of the open interval $\MMp$ of the completed model onto
$\mathcal D_d$ such that, with $Q(t,w)=t^2-|w|^2$, with $\xi\ll\zeta$ standing for $V(\xi,\zeta)>0$, and for all
$\xi,\zeta\in\MMp$,
\[
\xi\ll\zeta\iff\Xi(\xi)<\Xi(\zeta),\qquad V(\xi,\zeta)=Q\bigl(\Xi(\zeta)-\Xi(\xi)\bigr)^{d/2}\ \text{ for }\xi\ll\zeta,
\]
and $\Xi$ carries the measure of $\MMp$ to the normalised Lebesgue measure of $\mathcal D_d$
\textup{(Corollaries~\ref{F:main} and~\ref{F:Xi})}. If $d=1$, then $D$ is the chain law, which is the law of
$\Lc_1$ \textup{(\cite[Theorem~3.2]{P} and Section~\ref{sec:setting-cones})}.

Conversely, for every $n\ge1$ the law of $\Lc_n$ is the law of a self-similar space that satisfies Axiom~\AxP, and it
satisfies \hIso
\textup{(Lemma~\ref{I:conelaw}(ii) and Theorem~\ref{I:M0})}.
\end{theorem}

The relation $x<y$ of the theorem is the chronological order of Minkowski space. In the first sentence of the abstract
we call it the causal order; for random points the two agree, because two independent uniform points of a diamond
almost surely do not lie on a common light ray.

So the clock $\tau=V^{1/d}$ is the proper time of special relativity, and the curves that maximise it are the
straight timelike lines. Neither a vector space nor a quadratic form is assumed. The hypotheses speak of a measure
space with a partial order, and the three assumptions are statements about the laws of finite random orders
(Proposition~\ref{I:I0.3} for \hIso).

The proof passes through the following statements, which hold before any linear structure is available.

\begin{theorem}\label{thm:steps}
Let $D$ be the law of a self-similar space that satisfies Axiom~\AxP, of dimension $d>1$, and assume \hIso. Then:
\begin{enumerate}[label=\textup{(\arabic*)},leftmargin=2.6em]
\item\label{main:T} \textup{(Transitivity.)} $\Gamma$ acts transitively on $\MMp$
\textup{(Theorem~\ref{I:I2})}.
\item\label{main:M} \textup{(Manifold.)} $K$ is a compact Lie group. The map $\pi=(a,b)$ induces a homeomorphism of
$\MMp/K$ onto $\{(\alpha,\beta)\in(0,1)^2:\alpha^{1/d}+\beta^{1/d}\le1\}$, every fibre of $\pi$ is a closed manifold,
and $\MMp$ is a connected topological manifold \textup{(Propositions~\ref{I:I1.1} and~\ref{I:I1.3},
Theorem~\ref{I:I3})}.
\item\label{main:G} \textup{(Geodesics.)} For $\xi\ll\zeta$ in $\MM$ and $0<t<1$ there is exactly one point $z$ between
them with $\tau(\xi,z)=t\,\tau(\xi,\zeta)$ and $\tau(z,\zeta)=(1-t)\,\tau(\xi,\zeta)$. Every element of $K$ fixes the
geodesic from $\hz$ to $\ho$ pointwise. Two geodesics in $\MMp$ of the same length that agree on an initial piece, or on a final piece, are
equal, and every geodesic between two points of $\MMp$ is part of a longer one
\textup{(Theorem~\ref{I:I4.1}, Corollary~\ref{I:I4.3}, Proposition~\ref{I:I6.2})}.
\item\label{main:R} \textup{(Rigidity.)} Two similarities of $\MMp$ onto intervals that agree on a non-empty open set
are equal. Every similarity between intervals with end points in $\MMp$ extends to a similarity between larger
intervals. For an interval $J$ with end points on the geodesic from $\hz$ to $\ho$, restriction is an isomorphism of
$K$ onto the automorphism group of $J$
\textup{(Theorem~\ref{I:I5}, Proposition~\ref{I:I6.2}, Theorem~\ref{I:R})}.
\item\label{main:N} \textup{(Null coordinates.)} Let $\hX$ be the unbounded space obtained from $\MMp$ by zooming out
along the geodesic from $\hz$ to $\ho$, with axis $\hc:\R\to\hX$ \textup{(Definition~\ref{I:hX})}. The group $\hG$ of
Lemma~\ref{I:I3.3}\textup{(ii)}, whose elements restrict to similarities between the intervals along the axis, is a
Lie group; it acts on the axis through the group of all increasing affine maps $s\mapsto\alpha s+\beta$, $\alpha>0$,
with a compact kernel $\hK\cong K$; and it is transitive on the complement of the axis. A point $z$ off the axis
is determined, up to $\hK$, by the two numbers
\[
u(z)=\sup\{s:\hc(s)\ll z\},\qquad v(z)=\inf\{s:z\ll\hc(s)\}
\]
\textup{(Lemmas~\ref{I:I3.3} and~\ref{I:I3.4}, Proposition~\ref{I:rem:hGLie}, Lemma~\ref{I:I6.3})}.
\item\label{main:S} \textup{(Straightness.)} For $u(z)>0$ the volume between $\hc(0)$ and $z$ is
$(u(z)v(z))^{d/2}$, and along the geodesic from $\hc(0)$ to $z$ the pair $(u,v)$ is proportional to the parameter
\textup{(Proposition~\ref{S:S9}, Theorem~\ref{S:thm})}.
\end{enumerate}
\end{theorem}

In the Lorentz cone $\Lc_n$ the fibres of $\pi$ off the axis are spheres of dimension $n-2$, and the coordinates of
\ref{main:N} are $u=t-|x|$ and $v=t+|x|$: the time at which a light signal must leave the axis to reach the event, and
the time at which its echo returns. Statement \ref{main:S} is the radar formula of special relativity, proper
time$^2=uv$.

\begin{corollary}\label{cor:cones}
If $D$ is the law of a homogeneous convex cone $C\subset\R^n$ and satisfies \hIso, then $C$ is a linear image of the
Lorentz cone $\Lc_n=\{(t,x):t\ge|x|\}$ \textup{(Theorem~\ref{I:M0}, which is proved directly, without
Theorem~\ref{thm:main})}.
\end{corollary}

Theorem~\ref{thm:main} is the case \hIso\ of the conjecture of \cite{P}. Without \hIso\ the conjecture is open, and the
orthant $\R^3_+$ shows that the answer is then not always a Lorentz cone. In the minimal spaces, which satisfy \hIso\
and not Axiom~\AxP, the volume between $\hc(0)$ and $z$ is $u(z)^d$ and Theorem~\ref{thm:main} fails.

\subsection*{How the proofs go}

Five ideas carry the paper.

The first is that \hIso\ makes the quotient $\MMp/K$ a subset of the plane, so that plane topology applies to a space
about which nothing else is known. Transitivity is proved by a winding number: a loop in one orbit of $\Gamma$ is
shrunk to a point by the similarities onto a nested family of intervals, its image in the plane sweeps out an open
set, and by \hIso\ the orbit then contains an open subset of $\MMp$. Since every orbit is dense
(Theorem~\ref{T:thm11}, which is where Axiom~\AxP\ enters), there is only one orbit. The same plane is used to show
that the positions of a point in the intervals along the axis fill an open set, and that geodesics cannot branch.

The second is that self-similarity provides similarities at a continuum of scales, and that a continuous family of
compact-group homomorphisms cannot change its character. This gives the rigidity statement
Theorem~\ref{I:R}: an automorphism of a sub-interval along the axis comes from exactly one automorphism of the whole.
For the order over the $2$-adic numbers of Example~\ref{ex:padic}, which has dilations by the factors $2^{-k}$ and
is not self-similar, the statement is false.

The third is the solution of Hilbert's fifth problem. Rigidity makes the similarities between intervals along the
axis into a group $\hG$ of homeomorphisms of an unbounded space $\hX$. It is locally compact, it acts faithfully, and
by \hIso\ its orbits off the axis are open. A theorem in the line of Gleason, Montgomery, Yamabe and Zippin, in the
form proved by Le~Donne \cite{LD}, then makes $\hG$ a Lie group and its orbits manifolds, and transitivity carries the
manifold structure to the points of the axis.

The fourth is a first-variation argument for the clock, carried out in the two null coordinates $u$ and $v$ of
Theorem~\ref{thm:steps}\ref{main:N}, which physicists call radar coordinates. A similarity that
carries the axis to another geodesic through the same point gives an exact identity between the volume of the
future and the volume of the past of an axis point (the two-point identity \eqref{S:2P}). The reverse triangle
inequality makes the difference quotients of these volumes at the axis monotone. Together they show that the
derivative of the clock along the axis depends only on the direction in which a geodesic starts, and the strict
inequality of Theorem~\ref{I:I4.2} then forces geodesics that are straight in null coordinates arbitrarily close to
the axis. This gives the radar formula, and the formula gives straightness of every geodesic from a point of the axis
(Section~\ref{sec:straight}).

The fifth is that the radar formula makes the squared clock between two geodesic lines a polynomial of degree two in
the two parameters. So the radar time of one line is an affine function along every other line. The functions that
are affine along all lines form a vector space of dimension at most one more than the dimension of the manifold, by
invariance of domain, and they give a chart in which lines are straight, the order is given by one convex cone, the
measure is Lebesgue measure and the squared clock is a quadratic form. A convex cone that contains no line, on whose
boundary a quadratic form vanishes and inside which the form is positive, is a Lorentz cone
(Section~\ref{sec:flat}).

Axiom~\AxP\ is used directly at one point only, in Proposition~\ref{T:prop8}: a point is a limit of points of its
past. Through it come the density of orbits, the density of regular points (Lemma~\ref{H:lem3}), the fact that a point
is determined by its past (Proposition~\ref{E:prop5}), and the fact that a geodesic converges to its end point. Each of
these fails in the minimal spaces, and Section~\ref{sec:cones} shows which conclusions fail with them. The axiom also
enters through the results quoted from \cite{P}: the canonical model, and the absence of atoms and of twins
(Remark~\ref{T:rem-hyp}).

\subsection*{Relation to other work}

Kaneko \cite{Kaneko} and Vignali \cite{Vignali} study box-spaces that come from a convex cone in a vector space;
Vignali proves that such a cone is homogeneous. Both start from a cone. The results of \cite{P} for general
self-similar spaces (dimension, clock, the canonical model) are the starting point here and are quoted in
Section~\ref{sec:setting}. The classification in the plane \cite[Theorem~4.1]{P} assumes that the order is drawn in the
plane and does not assume \hIso; the present paper assumes \hIso\ and no drawing.

The order of Minkowski space is known to determine its geometry. Robb \cite{Robb} built Minkowski geometry on the
relation ``after'', and Zeeman \cite{Zeeman} showed that the bijections of four-dimensional Minkowski space that
preserve its causal order are generated by orthochronous Lorentz transformations, translations and dilations; in the
Minkowski plane this is false. These results start from Minkowski space. Busemann's timelike spaces \cite{Busemann} and the Lorentzian length spaces of Kunzinger and S\"amann \cite{KS}
are axiomatic settings with an order and a time separation that obeys the reverse triangle inequality; the clock
$\tau$ on the completion $\MM$ is a structure of this kind, obtained here from a measure. Spaces that carry an order and a
measure, and notions of dimension for them, are studied by McCann and S\"amann \cite{MS} and by M\"uller
\cite{Mueller}. Gershuni \cite{Gershuni} shows that the finite orders of events of the product spacetime $\R\times X$ over a
connected closed Riemannian manifold $X$ determine $X$ up to scale. Derivations of the Lorentz
transformations from ordered sets of events with distinguished chains of observers, or from homogeneous causal
networks, are in \cite{KB,DT}.

The classical derivations of the Lorentz group from the relativity principle, homogeneity and isotropy, which go back
to von Ignatowsky \cite{Ign}, assume coordinates and transformations between them. Theorem~\ref{thm:main} is a
statement of that kind in which the coordinates, the manifold, the group and the dimension are conclusions, and in
which homogeneity and isotropy are properties of the laws of finite random orders.

\subsection*{Organisation}

Section~\ref{sec:setting} recalls the setting and the results of \cite{P}. Sections~\ref{sec:completion}
to~\ref{sec:trans} do not assume \hIso: they construct the compact completion, the similarities and the pseudogroup,
prove that orbits are dense, and derive what transitivity implies. Sections~\ref{sec:isobase} to~\ref{sec:isogeod}
assume \hIso\ and prove Theorem~\ref{thm:steps}\ref{main:T}--\ref{main:N}. Section~\ref{sec:straight} proves
straightness, and Section~\ref{sec:flat} proves Theorem~\ref{thm:main} for $d>1$. Section~\ref{sec:cones} treats
cones, where the converse is proved, and the examples. Section~\ref{sec:open} states what is open, and Section~\ref{sec:status} says how the proofs were produced
and checked.

\section{Setting and results used from the companion paper}\label{sec:setting}

We recall the definitions and the results of \cite{P} that are used. Numbers of statements of \cite{P} refer to its
first version (January 2027, 43 pages).

\subsection{Self-similar spaces}

An \emph{ordered probability space} is a probability space $(X,\mathcal F,\mu)$ with a strict partial order $<$ on $X$
whose graph is measurable for the product $\sigma$-field. The \emph{interval} between $x$ and $y$ is
$(x,y)=\{z:x<z<y\}$ and its \emph{volume} is $V(x,y)=\mu((x,y))$. Let $\cO_m$ be the set of strict partial orders on
$\{1,\dots,m\}$. Points $z_1,\dots,z_m$ \emph{induce} the order in which $i$ is below $j$ if and only if $z_i<z_j$. For
a pair $x<y$ with $V(x,y)>0$ the \emph{sample laws} of the interval are the laws $\Lw_m(x,y)$, $m\ge1$, of the order
induced by $m$ independent points with law $\mu(\,\cdot\mid(x,y))$. The sample laws of the whole space are defined in
the same way with $\mu$ itself.

\begin{definition}[{\cite[Definition~2.2]{P}}]\label{def:selfsim}
An ordered probability space $(X,<,\mu)$ is \emph{self-similar} if
\begin{enumerate}[label=\textup{(S\arabic*)},leftmargin=3.2em]
\item the set of pairs $x<y$ with $V(x,y)>0$ has positive $\mu\times\mu$-measure;
\item there are probability vectors $D_m$ on $\cO_m$, $m\ge1$, such that $\Lw_m(x,y)=D_m$ for every $m$, for
$\mu\times\mu$-almost every pair $x<y$ with $V(x,y)>0$;
\item $D_2$ gives positive probability to the two orders in which the two labels are comparable.
\end{enumerate}
The sequence $D=(D_m)_{m\ge1}$ is the \emph{law} of the space.
\end{definition}

\begin{definition}[{\cite[Definition~2.3]{P}}]\label{def:axiomP}
A self-similar space with law $D$ satisfies \emph{Axiom~\AxP} (``events are points'') if, as $m\to\infty$, the
$D_m$-probability that the labels $1$ and $2$ are incomparable while every other label below $1$ is also below $2$
tends to $0$, and the same holds with ``above'' in place of ``below''.
\end{definition}

Both definitions concern the law $D$ only. Axiom~\AxP\ says that two incomparable points are almost surely told apart
by their pasts and by their futures \cite[Lemma~3.6]{P}.

There is a $\mu\times\mu$-null set outside which every pair $x<y$ with $V(x,y)>0$ is \emph{typical}: its interval has
the sample laws $D_m$, and almost all of its sub-intervals of positive volume are typical again
\cite[Lemma~2.5]{P}. A typical interval $I$ carries the normalised measure $\nu=\mu(\,\cdot\mid I)$, and for $z\in I$
we write $a(z)$ and $b(z)$ for the $\nu$-measures of the past and of the future of $z$ in $I$. The following results
of \cite{P} are used.

\begin{enumerate}[label=\textup{(P\arabic*)},leftmargin=3.2em]
\item\label{P:orderstat} \textup{(Order statistics, \cite[Lemma~2.6]{P}.)} For independent points $z_1,\dots,z_k$ of a
typical interval, the joint law of the induced order and of the numbers $a(z_i)$, $b(z_i)$, $\nu((z_i,z_j))$ depends
only on $D$.
\item\label{P:transfer} \textup{(Transfer, \cite[Lemma~2.8]{P}.)} An ordered probability space whose whole-space sample
laws are $D_m$, $m\ge1$, is self-similar with law $D$. In particular a typical interval with its normalised measure
is a self-similar space with law $D$ \cite[Lemma~2.7]{P}.
\item\label{P:factor} \textup{(Factorisation, \cite[Lemma~3.1]{P}.)} With $\kappa_s=D_s(1<2<\dots<s)$ and $\kappa_0=1$,
all $\kappa_s$ are positive, $a$ and $b$ have the same distribution under $\nu$, and
$\E[a^ib^j]=\kappa_{i+j+1}/(\kappa_i\kappa_j)$ for all $i,j\ge0$. So the joint law of $(a,b)$ is determined by the numbers
$\kappa_s$.
\item\label{P:clock} \textup{(Dimension and clock, \cite[Theorem~3.2]{P}; Axiom~\AxP\ is not needed.)} There is a number
$d\in[1,\infty)$, the \emph{dimension} of $D$, such that the largest value of $\min_i\nu((x_{i-1},x_i))$ over chains
$x=x_0<x_1<\dots<x_k=y$ in a typical interval $(x,y)$ is, in the essential sense, $k^{-d}$. For almost every $z$,
\[
a(z)^{1/d}+b(z)^{1/d}\le1 ,
\]
and for every $t\in(0,1)$ and $\varepsilon>0$ the set $\{a^{1/d}>t-\varepsilon,\ b^{1/d}>1-t-\varepsilon\}$ has positive
measure. Moreover $d=1$ if and only if $D$ is the chain law, the law of random points of $[0,1]$.
\item\label{P:pasts} \textup{(\cite[Lemmas~3.7, 3.8, 3.9]{P}.)} For almost every $z$ we have $a(z)>0$ and $b(z)>0$, and
$V(p,q)>0$ for almost every pair $p<q$. These two statements do not need Axiom~\AxP: the proof of
\cite[Lemma~3.8]{P} does not use it, as is noted there after Theorem~3.11, and the first claim of
\cite[Lemma~3.9]{P} is derived from Lemma~3.8 alone. Under Axiom~\AxP, moreover, the measure $\nu$ has no atoms, and
the set of pairs of twins, that is of points with the same past and the same future up to null sets, is null.
\item\label{P:directed} \textup{(\cite[Theorems~3.10, 3.11]{P}.)} Under Axiom~\AxP, if some typical interval is up to
null sets an ordinal sum of two parts of positive measure, then $D$ is the chain law. Without Axiom~\AxP: no typical
interval splits into two parts of positive measure with almost every pair across them incomparable, and for almost
every pair $(p,q)$ the common past and the common future of $p$ and $q$ have positive measure.
\item\label{P:model} \textup{(Canonical model, \cite[Theorem~3.12]{P}; Axiom~\AxP\ is assumed.)} There is an almost
twin-free ordered probability space $M=M_D=([0,1],\lambda,\prec)$ with whole-space sample laws $D_m$, unique up to
measure-preserving bijections off null sets that preserve the order almost everywhere. Every typical interval $I$ of
every self-similar space with law $D$ has a measure-preserving map $\sigma_I:I\to M$ that preserves and reflects the
order almost everywhere, and $\sigma_I$ is unique up to the group $\Aut(M)$ of automorphisms of $M$ modulo null sets.
The space $M$ is self-similar with law $D$ and satisfies Axiom~\AxP.
\end{enumerate}

The items $(1)$ to $(7)$ of \cite[Theorem~3.2]{P} are cited below as (C1) to (C7), and the items $(1)$ to $(5)$ of
\cite[Theorem~3.12]{P} as (M1) to (M5).

\subsection{Standing assumption}

From Section~\ref{sec:completion} on, $D$ is the law of a self-similar space that satisfies Axiom~\AxP, $d$ is its
dimension, and $\tau=V^{1/d}$. Every statement says on its face which further hypothesis it uses: transitivity \hT\ of
the pseudogroup of similarities (defined in Section~\ref{sec:similar}), or the isotropy assumption \hIso\
(Definition~\ref{I:iso}). Sections~\ref{sec:completion} to~\ref{sec:trans} do not use \hIso. Since everything is built
from the canonical model $M$, and $M$ is determined by $D$, all objects and hypotheses of this paper are attached to the
law $D$ and not to a particular space.

\subsection{Cones}\label{sec:setting-cones}

A \emph{cone} is a closed convex cone $C\subset\R^n$ with non-empty interior that contains no line. It orders $\R^n$ by
$x<_Cy$ if and only if $y-x\in\inter C$. The cone is \emph{homogeneous} if the group of linear maps that preserve $C$
acts transitively on $\inter C$. Then any two intervals of $<_C$ are related by an affine map that preserves the order
and multiplies Lebesgue measure by a constant, so every interval with normalised Lebesgue measure is a self-similar
space and all of them have one law, the \emph{law of $C$}; it satisfies Axiom~\AxP\ (Lemma~\ref{I:conelaw}). We write
\[
\Lc_n=\{(t,x)\in\R\times\R^{n-1}:t\ge|x|\}
\]
for the Lorentz cone, with $\Lc_1=[0,\infty)$. Its order is the chronological order of Minkowski space, its intervals
are the causal diamonds, its dimension in the sense of \ref{P:clock} is $n$, and its clock $\tau$ is a constant
multiple of proper time. The law of $\Lc_1$ is the chain law and the law of $\Lc_2$ is that of the random
two-dimensional orders \cite{Winkler}. The orthant $\R^n_+$ is homogeneous as well, and for $n\ge3$ it is not a linear
image of $\Lc_n$.

The \emph{minimal spaces} of Bollob\'as and Brightwell \cite[p.~63]{BB} are not cone spaces. Their points are the
pairs $(s,t)$ with $0<s<t<1$, that is the intervals of a line; $(s,t)$ is below $(s',t')$ if $t\le s'$; and the
measure has density proportional to $(t-s)^\alpha$ for some $\alpha>-1$. They are self-similar, their dimension is
$\alpha+2$, and they do not satisfy Axiom~\AxP: the past of $(s,t)$ depends on $s$ alone and grows with $s$, so any two overlapping
intervals are incomparable points with nested pasts, and such pairs have positive measure.
They are the reason for Axiom~\AxP, and in Section~\ref{sec:cones} they serve as the test for where it is used.

\section{The compact completion}\label{sec:completion}

In this section we complete the canonical model of a self-similar order to a compact metric space on which the volume
function is continuous, and we show that the similarities between typical intervals become homeomorphisms.

Throughout, $D$ is the law of a self-similar space that satisfies Axiom~\AxP, and $d\in[1,\infty)$ is its dimension
\cite[Theorem~3.2]{P}. We use the notation of \cite{P}. In an ordered probability space $(Y,<,\rho)$ the interval
between $x$ and $y$ is $(x,y)=\{z:x<z<y\}$, its volume is $V(x,y)=\rho((x,y))$, and for $z\in Y$ we write
\begin{align*}
\past(z)&=\{w\in Y:w<z\},&\fut(z)&=\{w\in Y:w>z\},\\
a(z)&=\rho(\past(z)),&b(z)&=\rho(\fut(z)).
\end{align*}
By transitivity $\fut(x)\cap\past(y)=(x,y)$, and both sides are empty unless $x<y$; so
\begin{equation}\label{T:eq-V}
V(x,y)=\rho(\fut(x)\cap\past(y))\qquad\text{for all }x,y\in Y.
\end{equation}
Two points $p,r$ are twins if $\rho(\past(p)\sd\past(r))=0=\rho(\fut(p)\sd\fut(r))$, and the space is almost twin-free if
there is a null set outside which there are no two distinct twins.

We recall the canonical model \cite[Theorem~3.12]{P}, whose items (1) to (5) we cite as (M1) to (M5).
There is an ordered probability space $M=M_D=([0,1],\lambda,\prec)$, with $\lambda$ Lebesgue measure and $\prec$ a Borel
subset of $[0,1]^2$, that is almost twin-free and whose whole-space sample laws are $D_m$, $m\ge1$. It is unique up to a
measure-preserving bijection off null sets that preserves the order almost everywhere (M1). For every typical interval
$I$, with its normalised measure $\nu$, of every self-similar space with law $D$ there is a measure-preserving map
$\sigma_I:(I,\nu)\to(M,\lambda)$ with $p<q$ if and only if $\sigma_I(p)\prec\sigma_I(q)$, for $\nu\times\nu$-almost every
$(p,q)$ (M2). The map $\sigma_I$ is unique up to composition with an element of the group $\Aut(M)$ of measure-preserving
almost-everywhere bijections of $M$ that preserve $\prec$ almost everywhere (M3). The space $M$ is itself self-similar
with law $D$ and satisfies Axiom~\AxP\ (M4). If $(I,\nu)$ is a Borel space and almost twin-free, then $\sigma_I$ is a
bijection off null sets (M5).

By (M4) the typical intervals of $M$ are defined \cite[Lemma~2.5]{P}, and for each of them, $J$, there is a map
$\sigma_J:J\to M$ as in (M2). The maps $\sigma_J$ are the similarities that we study.

\subsection{D-spaces}

\begin{definition}\label{T:dspace}
A \emph{D-space} is an ordered probability space $(Y,<,\rho)$ whose whole-space sample laws are $D_m$, $m\ge1$.
\end{definition}

By \cite[Lemma~2.8]{P} a D-space is self-similar with law $D$. Every typical interval of a self-similar space with law
$D$, with its normalised measure, is a D-space, and so is $M$.

We call a statement about a D-space a property of the law if it says that an event defined by the order induced by an
infinite sequence of independent points with law $\rho$, and by limits of frequencies along that sequence, has
probability $0$ or $1$. Such a statement holds in every D-space as soon as it holds in one, because the law of the
induced order on $\N$ is determined by $D$. This is the argument of \cite[Lemma~2.6]{P}, and it is used in this way in the
proof of \cite[Theorem~3.12]{P}. By the strong law of large numbers the measures $a(z_i)$, $b(z_i)$,
$\rho(\fut(z_i)\cap\fut(z_j))$, $\rho(\past(z_i)\cap\past(z_j))$ and $V(z_i,z_j)$ of sample points are almost surely such
limits of frequencies.

\begin{lemma}\label{T:D123}
Let $(Y,<,\rho)$ be a D-space.
\begin{enumerate}[label=\textup{(D\arabic*)},leftmargin=3.2em]
\item\label{T:D1} For $\rho\times\rho$-almost every $(w,f)$ we have $\rho(\fut(w)\cap\fut(f))>0$ and
$\rho(\past(w)\cap\past(f))>0$.
\item\label{T:D2} For $\rho$-almost every $y$ we have $a(y)>0$ and $b(y)>0$, and the past of $y$ with the measure
$\rho/a(y)$ and the future of $y$ with the measure $\rho/b(y)$ are D-spaces.
\item\label{T:D3} The laws of $a$ and of $b$ under $\rho$ are determined by $D$, and
\[
e(\varepsilon):=\rho\{a>1-\varepsilon\}=\rho\{b>1-\varepsilon\}>0\qquad\text{for every }\varepsilon>0.
\]
\end{enumerate}
\end{lemma}

\begin{proof}
\ref{T:D1} This holds in a typical interval by \cite[Theorem~3.11(c)]{P}, and it is a property of the law.

\ref{T:D2} In a typical interval $I=(x_0,y_0)$ the intervals $(x_0,z)$ and $(z,y_0)$ are typical for almost every $z$
\cite[Lemma~3.8]{P}, so their sample laws are those of $D$, and $(x_0,z)$ is the past of $z$ in $I$, while $(z,y_0)$ is
its future. So \ref{T:D2} holds in $I$. We show that it is a property of the law. Write $\cO_m$ for the set of strict
partial orders on $\{1,\dots,m\}$. For $R\in\cO_m$ let $\zeta_R(y)$ be the conditional probability, given $y$, that $m$
further independent points all lie below $y$ and induce $R$. Then $\zeta_R(y)=a(y)^mL_m(R)$, where $L_m$ is the $m$th
sample law of the normalised past of $y$ (and $\zeta_R(y)=0$ if $a(y)=0$). For $R_1\in\cO_{m_1},\dots,R_r\in\cO_{m_r}$
the expectation of $\zeta_{R_1}\cdots\zeta_{R_r}$ is the probability of a set of orders on $1+m_1+\dots+m_r$ labels, so it
is determined by $D$. The variables are bounded, so their mixed moments determine the joint law of every finite subfamily
of $(\zeta_R)_R$, exactly as in the proof of \cite[Lemma~2.8]{P}. Since $\sum_{R'\in\cO_m}\zeta_{R'}=a^m$, the part of
\ref{T:D2} that concerns pasts is the statement that almost surely
\[
\zeta_R=D_m(R)\sum_{R'\in\cO_m}\zeta_{R'}\quad\text{for all }m\text{ and all }R\in\cO_m,
\qquad\text{and}\qquad\sum_{R'\in\cO_1}\zeta_{R'}>0 ,
\]
and this concerns only the joint laws of finite subfamilies. So it holds in every D-space. Futures are treated in the
same way.

\ref{T:D3} The law of $a$ and the law of $b$ are determined by $D$, because $a(z_1)$ and $b(z_1)$ are limits of
frequencies. They are equal by \cite[Lemma~3.1]{P}, and $e(\varepsilon)>0$ by \cite[Theorem~3.11(a)]{P}.
\end{proof}

\begin{definition}\label{T:good}
A point $y$ of a D-space is \emph{good} if it has the properties in \ref{T:D2}. So almost every point is good.
\end{definition}

If $y$ is good and $P=\past(y)$ with the measure $\rho_P=\rho/a(y)$, then for $z\in P$ the past of $z$ in $P$ is the past
of $z$ in $Y$, by transitivity, so the past volume of $z$ in $P$ is $a_P(z)=a(z)/a(y)$. For $w\in P$ the future of $w$ in
$P$ is $\fut_P(w)=\fut(w)\cap\past(y)$.

For $s\ge0$ put
\begin{equation}\label{T:eq-F}
\begin{aligned}
F(s)&=\rho\times\rho\{(w,f):\rho(\fut(w)\cap\fut(f))\le s\},\\
F'(s)&=\rho\times\rho\{(w,f):\rho(\past(w)\cap\past(f))\le s\}.
\end{aligned}
\end{equation}
These functions are the same in every D-space, because the laws of the two random variables are determined by $D$. They
are non-decreasing and right-continuous, and $F(0)=F'(0)=0$ by \ref{T:D1}. So $F(s)\to0$ and $F'(s)\to0$ as $s\to0$.

There is an explicit bound. Let $\varepsilon\in(0,1)$ and $E=\{a>1-\varepsilon\}$. By Fubini's theorem
\[
\iint\rho(\fut(w)\cap\fut(f)\cap E)\,\dd\rho(w)\,\dd\rho(f)=\int_Ea(z)^2\,\dd\rho(z)\ge(1-\varepsilon)^2e(\varepsilon),
\]
and the integrand on the left is at most $e(\varepsilon)$. So
$\iint\bigl(e(\varepsilon)-\rho(\fut(w)\cap\fut(f)\cap E)\bigr)\,\dd\rho\,\dd\rho\le2\varepsilon e(\varepsilon)$, with a
non-negative integrand. Where $\rho(\fut(w)\cap\fut(f))\le s<e(\varepsilon)/2$ this integrand is larger than
$e(\varepsilon)/2$, so by Markov's inequality
\begin{equation}\label{T:eq-boundF}
F(s)\le4\varepsilon\qquad\text{whenever }s<e(\varepsilon)/2 .
\end{equation}
The same holds for $F'$, with $b$ in place of $a$.

\subsection{Common futures at every point}

\begin{lemma}[common futures]\label{T:lem1}
Let $(Y,<,\rho)$ be a D-space, let $x\in Y$ be any point with $b(x)>0$, and let $s\ge0$. Then
\[
\rho\{w:\rho(\fut(w)\cap\fut(x))\le s\}\le\frac{F(s)}{b(x)} .
\]
Dually, if $a(x)>0$ then $\rho\{w:\rho(\past(w)\cap\past(x))\le s\}\le F'(s)/a(x)$.
\end{lemma}

\begin{proof}
For $f\in Y$ put $\Psi_f(s)=\rho\{w:\rho(\fut(w)\cap\fut(f))\le s\}$. It is measurable in $f$, and
$\int\Psi_f(s)\,\dd\rho(f)=F(s)$. Let $\omega>F(s)/b(x)$. By Markov's inequality
\[
\rho\{f:\Psi_f(s)>\omega\}\le F(s)/\omega<b(x)=\rho(\fut(x)).
\]
So there is a point $f\in\fut(x)$ with $\Psi_f(s)\le\omega$. Since $x<f$, transitivity gives $\fut(f)\subset\fut(x)$, so
$\rho(\fut(w)\cap\fut(f))\le\rho(\fut(w)\cap\fut(x))$ for every $w$, and therefore
\[
\{w:\rho(\fut(w)\cap\fut(x))\le s\}\subset\{w:\rho(\fut(w)\cap\fut(f))\le s\}.
\]
Hence $\Psi_x(s)\le\Psi_f(s)\le\omega$. Let $\omega\downarrow F(s)/b(x)$. The dual statement is proved in the same way.
\end{proof}

The point $x$ in Lemma~\ref{T:lem1} is arbitrary: no null set of exceptional points $x$ has to be removed.

\begin{lemma}[interpolation]\label{T:lem2}
Let $(Y,<,\rho)$ be a D-space, let $p$ be a good point and let $x$ be any point with $V(x,p)>0$. Then for every
$\eta\ge0$
\[
\rho\{w<p:\rho(\fut(w)\cap\fut(x)\cap\past(p))\le\eta\}\le\frac{a(p)^2\,F(\eta/a(p))}{V(x,p)} .
\]
In particular, for almost every $w<p$ the set of common upper bounds of $w$ and $x$ that lie below $p$ has positive
measure. The dual statement holds, with pasts and futures exchanged and with $F'$, $b$ in place of $F$, $a$.
\end{lemma}

\begin{proof}
Since $V(x,p)>0$ there is a point $u$ with $x<u<p$, so $x<p$. Apply Lemma~\ref{T:lem1} in the D-space $P=\past(p)$ with
$\rho_P=\rho/a(p)$, at the point $x\in P$, where $b_P(x)=V(x,p)/a(p)$, and with $s=\eta/a(p)$. This gives
\[
\rho_P\{w\in P:\rho_P(\fut_P(w)\cap\fut_P(x))\le\eta/a(p)\}\le F(\eta/a(p))\,\frac{a(p)}{V(x,p)} .
\]
Here $\fut_P(w)\cap\fut_P(x)=\fut(w)\cap\fut(x)\cap\past(p)$. Multiply by $a(p)$. The second claim is the case $\eta=0$,
because $F(0)=0$.
\end{proof}

\subsection{Pasts are determined locally}

\begin{theorem}\label{T:thm3}
Let $(Y,<,\rho)$ be a D-space, let $p,r$ be good points, and let $x$ be any point with $V(x,p)>0$ and $V(x,r)>0$. Put
\[
\eta=\rho\bigl((\past(p)\sd\past(r))\cap\fut(x)\bigr).
\]
Then
\begin{align*}
\rho(\past(p)\sd\past(r))
&\le\frac{a(p)^2F(\eta/a(p))}{V(x,p)}+\frac{a(r)^2F(\eta/a(r))}{V(x,r)}\\
&\le\frac{F(\eta/V(x,p))}{V(x,p)}+\frac{F(\eta/V(x,r))}{V(x,r)} .
\end{align*}
Dually, if $y$ is a point with $V(p,y)>0$ and $V(r,y)>0$, and $\eta'=\rho((\fut(p)\sd\fut(r))\cap\past(y))$, then
\[
\rho(\fut(p)\sd\fut(r))\le\frac{F'(\eta'/V(p,y))}{V(p,y)}+\frac{F'(\eta'/V(r,y))}{V(r,y)} .
\]
\end{theorem}

\begin{proof}
Let $w\in\past(p)\setminus\past(r)$ and $A_w=\fut(w)\cap\fut(x)\cap\past(p)$. If some $u\in A_w$ were below $r$, then
$w<u<r$ and so $w<r$, which is false. So $A_w\subset(\past(p)\setminus\past(r))\cap\fut(x)$, and $\rho(A_w)\le\eta$. Hence
\[
\past(p)\setminus\past(r)\subset\{w<p:\rho(\fut(w)\cap\fut(x)\cap\past(p))\le\eta\},
\]
and Lemma~\ref{T:lem2} bounds the measure of the right side by $a(p)^2F(\eta/a(p))/V(x,p)$. Exchange $p$ and $r$ and add.
This is the first line. The second line uses $V(x,p)\le a(p)\le1$, the same for $r$, and that $F$ is non-decreasing. The
dual statement follows in the same way from the dual of Lemma~\ref{T:lem2}.
\end{proof}

The next corollary answers \cite[Question~3.14]{P}.

\begin{corollary}[hereditary twin-freeness]\label{T:cor4}
Let $N_0\subset M$ be a null set such that $M\setminus N_0$ contains no two distinct twins and all its points are good.
Let $x\prec y$ be any two points of $M$ and $J=(x,y)$. If $p,r\in J\setminus N_0$ satisfy
$V(x,p),V(x,r),V(p,y),V(r,y)>0$ and are twins in $J$, that is,
\[
\lambda((\past(p)\sd\past(r))\cap J)=0=\lambda((\fut(p)\sd\fut(r))\cap J),
\]
then $p=r$. Consequently every typical interval $J$ of $M$, with its normalised measure, is almost twin-free, and
$\sigma_J:J\to M$ is a bijection off null sets.
\end{corollary}

\begin{proof}
For $u\in\past(p)\cap\fut(x)$ we have $x\prec u\prec p\prec y$, so $\past(p)\cap\fut(x)\subset J$, and the same holds for
$r$. So $\eta=\lambda((\past(p)\sd\past(r))\cap\fut(x))=0$, and Theorem~\ref{T:thm3} with $F(0)=0$ gives
$\lambda(\past(p)\sd\past(r))=0$. In the same way $\lambda(\fut(p)\sd\fut(r))=0$. So $p,r$ are twins in $M$, and $p=r$.

If $J$ is typical, then $V(x,p)>0$ and $V(p,y)>0$ for almost every $p\in J$ \cite[Lemma~3.8]{P}, so the points of $J$
that are excluded in the first part form a null set, and $J$ is almost twin-free. The last claim is (M5), because $J$ is
a Borel subset of $[0,1]$.
\end{proof}

So for every typical interval $J$ of $M$ there is the inverse map $\iota_J=\sigma_J^{-1}:M\to J$, defined off null sets. It
preserves the order almost everywhere and multiplies the measure by $\lambda(J)$, and by (M3) it is unique up to
$\Aut(M)$. In particular \cite[Remark~3.15]{P} holds without its hypothesis.

\begin{remark}[where the hypotheses enter]\label{T:rem-hyp}
Lemmas~\ref{T:lem1} and~\ref{T:lem2} and Theorem~\ref{T:thm3} use \ref{T:D1} to \ref{T:D3} only, and \ref{T:D1} to
\ref{T:D3} hold for the law of every self-similar space, without Axiom~\AxP: it is noted in \cite{P}, after Theorem~3.11,
that \cite[Lemma~3.8]{P}, which is behind \ref{T:D2}, does not need that axiom. So these statements, the bound
\eqref{T:eq-boundF} and Lemma~\ref{T:nets} below hold in every self-similar space, the minimal spaces of Bollob\'as and
Brightwell \cite{BB} included. Axiom~\AxP\ enters in Corollary~\ref{T:cor4}, and in the rest of this section, through the
existence and uniqueness of $M$ \cite[Theorem~3.12]{P}.
\end{remark}

\subsection{Compactness}

For $p\in M$ put
\begin{equation}\label{T:eq-Phi}
\Phi(p)=\bigl(\one_{\past(p)},\one_{\fut(p)}\bigr)\in L^1(\lambda)\times L^1(\lambda).
\end{equation}
On $L^1(\lambda)\times L^1(\lambda)$ we use the norm $\|(f,g)\|=\|f\|_1+\|g\|_1$, and for $p,r\in M$ we put
\begin{equation}\label{T:eq-delta}
\delta(p,r)=\lambda(\past(p)\sd\past(r))+\lambda(\fut(p)\sd\fut(r))=\|\Phi(p)-\Phi(r)\|.
\end{equation}
By Fubini's theorem the distance from $\Phi(p)$ to a fixed element of $L^1(\lambda)\times L^1(\lambda)$ is a measurable
function of $p$. Since $L^1(\lambda)$ is separable, $\Phi$ is measurable, and the image measure $\Phi_*\lambda$ is a
Borel probability measure on a Polish space.

\begin{lemma}[nets]\label{T:nets}
Let $(Y,<,\rho)$ be a D-space, $t\in(0,1]$ and $\varepsilon\in(0,1)$. There is a finite set $S\subset Y$ such that for
every good $y$ with $a(y)\ge t$ there is $f\in S$ with
\[
f<y\quad\text{and}\quad a(f)>(1-\varepsilon)a(y),\qquad\text{hence}\quad
\rho(\past(y)\sd\past(f))=a(y)-a(f)<\varepsilon .
\]
The number of points of $S$ can be taken to be any $N$ with $(1-\theta)^N<\theta$, where
$\theta=\tfrac t2\,e(\varepsilon/2)$. The dual statement holds with futures, with $b$ in place of $a$ and with $f>y$.
\end{lemma}

\begin{proof}
For a good point $y$ and $\varepsilon'\in(0,1)$ put $T_y(\varepsilon')=\{z<y:a(z)>(1-\varepsilon')a(y)\}$. In the
D-space $\past(y)$ this is the set where the normalised past volume exceeds $1-\varepsilon'$, so by \ref{T:D3}
\[
\rho(T_y(\varepsilon'))=a(y)\,e(\varepsilon').
\]
Let $f_1,\dots,f_N$ be independent with law $\rho$ and $S=\{f_1,\dots,f_N\}$. Let
\[
B=\{y\text{ good}:a(y)\ge t/2,\ S\cap T_y(\varepsilon/2)=\emptyset\}.
\]
For a fixed good $y$ with $a(y)\ge t/2$ the probability that $S\cap T_y(\varepsilon/2)=\emptyset$ is
$(1-a(y)e(\varepsilon/2))^N\le(1-\theta)^N$. By Fubini's theorem the expectation of $\rho(B)$ is at most
$(1-\theta)^N<\theta$. Fix a realisation with $\rho(B)<\theta$.

Suppose that some good $y$ with $a(y)\ge t$ has $S\cap T_y(\varepsilon)=\emptyset$. Let $y'\in T_y(\varepsilon/2)$ be
good. Then $a(y')>(1-\varepsilon/2)a(y)\ge t/2$. If $z\in T_{y'}(\varepsilon/2)$, then $z<y'<y$ and
\[
a(z)>(1-\varepsilon/2)a(y')>(1-\varepsilon/2)^2a(y)\ge(1-\varepsilon)a(y),
\]
so $z\in T_y(\varepsilon)$. So $T_{y'}(\varepsilon/2)\subset T_y(\varepsilon)$, which does not meet $S$, and $y'\in B$.
Almost every point is good, so
\[
\rho(B)\ge\rho(T_y(\varepsilon/2))=a(y)\,e(\varepsilon/2)\ge2\theta .
\]
This contradicts $\rho(B)<\theta$. So every good $y$ with $a(y)\ge t$ has a point $f\in S\cap T_y(\varepsilon)$. Since
$f<y$, transitivity gives $\past(f)\subset\past(y)$, so
$\rho(\past(y)\sd\past(f))=a(y)-a(f)<\varepsilon a(y)\le\varepsilon$. The dual statement is proved in the same way.
\end{proof}

\begin{theorem}[compactness]\label{T:thm5}
Let $G$ be the set of good points of $M$. The sets $\{\one_{\past(y)}:y\in G\}$ and $\{\one_{\fut(y)}:y\in G\}$ are
totally bounded in $L^1(\lambda)$. Consequently $\Phi(G)$ is totally bounded, and the closed support $\MM$ of the measure
$\Phi_*\lambda$ on $L^1(\lambda)\times L^1(\lambda)$ is compact. For $\varepsilon<1$ each of the two sets is covered by
$1+N$ balls of radius $\varepsilon$, where $N$ is any integer with $(1-\theta)^N<\theta$ and
$\theta=\tfrac\varepsilon2\,e(\varepsilon/2)$.
\end{theorem}

\begin{proof}
Apply Lemma~\ref{T:nets} with $t=\varepsilon$. For every good $y$ with $a(y)\ge\varepsilon$ the function
$\one_{\past(y)}$ is at distance less than $\varepsilon$ from $\one_{\past(f)}$ for some $f\in S$, and if
$a(y)<\varepsilon$ then $\|\one_{\past(y)}-0\|_1<\varepsilon$. The same holds for futures. So both sets are totally
bounded, with the stated number of balls. A subset of a product of two totally bounded sets is totally bounded. The set
$\Phi(G)$ is contained in its closure, which is compact because $L^1(\lambda)\times L^1(\lambda)$ is complete, and which
has full measure for $\Phi_*\lambda$ because $G$ has full measure. So the support lies in this compact set.
\end{proof}

\begin{proposition}[dimension bound]\label{T:dim}
There are constants $c,C>0$, depending on $D$ only, such that for all sufficiently small $\varepsilon,s>0$
\[
e(\varepsilon)\ge\frac{c\,\varepsilon^d}{\log^d(1/\varepsilon)},\qquad
F(s)\le C s^{1/d}\log(1/s),\qquad F'(s)\le C s^{1/d}\log(1/s).
\]
The covering numbers of $\{\one_{\past(y)}:y\in G\}$ and of $\{\one_{\fut(y)}:y\in G\}$ at scale $\varepsilon$ are at most
of order $\varepsilon^{-(d+1)}\log^{d+1}(1/\varepsilon)$, and the upper box dimension of $(\Phi(G),\delta)$ and of
$(\MM,\delta)$, with $\delta$ the distance of the norm, is at most $2d+2$.
\end{proposition}

\begin{proof}
Let $\kappa_s=D_s(1<2<\dots<s)$ be the chain probabilities and $\mu_s=\E[a^s]$, $s\ge1$. By \cite[Lemma~3.1]{P},
$\mu_s=\kappa_{s+1}/\kappa_s$, and $\mu_s$ is non-increasing in $s$ because $a\le1$. So
\[
\frac{\kappa_{2s}}{\kappa_s}=\prod_{j=s}^{2s-1}\mu_j\le\mu_s^s .
\]
By \cite[Theorem~3.2(C6)]{P} there is $c_D\in[1,4]$ with $\kappa_s\le(c_D/s)^{ds}$ for all $s$, and for every
$\eta\in(0,c_D)$ with $\kappa_{2s}\ge((c_D-\eta)/(2s))^{2ds}$ for all large $s$. Hence, for large $s$,
\[
\mu_s\ge\Bigl(\frac{\kappa_{2s}}{\kappa_s}\Bigr)^{1/s}
\ge\Bigl(\frac{c_D-\eta}{2s}\Bigr)^{2d}\Bigl(\frac s{c_D}\Bigr)^{d}=\frac{(c_D-\eta)^{2d}}{(4c_Ds)^{d}} .
\]
On the other hand $\mu_s\le(1-\varepsilon)^s+e(\varepsilon)$, because $a\le1-\varepsilon$ outside a set of measure
$e(\varepsilon)$. Let $s$ be the smallest integer that is at least $(d+1)\varepsilon^{-1}\log(1/\varepsilon)$. Then
$(1-\varepsilon)^s\le\varepsilon^{d+1}$, while the lower bound for $\mu_s$ is at least a constant times
$\varepsilon^d/\log^d(1/\varepsilon)$. This gives the bound for $e(\varepsilon)$.

For $F$ take $\varepsilon=C_1s^{1/d}\log(1/s)$. For small $s$ we have $\log(1/\varepsilon)\le\frac2d\log(1/s)$, so
$e(\varepsilon)\ge c\,C_1^d(d/2)^d s$, which is larger than $2s$ if $C_1$ is large enough. By \eqref{T:eq-boundF},
$F(s)\le4C_1s^{1/d}\log(1/s)$. The same holds for $F'$.

In Theorem~\ref{T:thm5} we have $\theta=\frac\varepsilon2e(\varepsilon/2)\ge c'\varepsilon^{d+1}/\log^d(1/\varepsilon)$,
and $(1-\theta)^N\le\mathrm e^{-\theta N}<\theta$ as soon as $N>\theta^{-1}\log(1/\theta)$. So $N$ can be taken of order
$\varepsilon^{-(d+1)}\log^{d+1}(1/\varepsilon)$. Products of the balls for pasts and for futures give a cover of
$\Phi(G)$ by $(1+N)^2$ sets, each contained in a $\delta$-ball of radius $2\varepsilon$, and the closed balls with the
same centres and radii cover the closure of $\Phi(G)$, which contains $\MM$. So the upper box dimension is at most
$2(d+1)$.
\end{proof}

With these bounds the estimates of Theorem~\ref{T:thm3} and of Theorem~\ref{T:thm6} below are of H\"older type with
every exponent below $1/d$. Lemma~\ref{E:lem3}(c) gives the better bound
$e(\varepsilon)\ge(\varepsilon/d)^d$ by a different argument, and with it the same bound $2d+2$.

\begin{definition}[the compact completion]\label{T:completion}
Let $\mathcal I\subset L^1(\lambda)\times L^1(\lambda)$ be the set of pairs of indicator functions of measurable subsets
of $[0,1]$. It is closed, because an $L^1$-limit of indicator functions is an indicator function. We write an element
of $\mathcal I$ as $\xi=(P_\xi,Q_\xi)$, where $P_\xi$ and $Q_\xi$ are subsets of $[0,1]$ up to null sets, and we use
the same letters for their indicator functions. For $\xi,\zeta\in\mathcal I$ we put
\begin{gather*}
\delta(\xi,\zeta)=\|\xi-\zeta\|=\lambda(P_\xi\sd P_\zeta)+\lambda(Q_\xi\sd Q_\zeta),\\
a(\xi)=\lambda(P_\xi),\qquad b(\xi)=\lambda(Q_\xi),\qquad V(\xi,\zeta)=\lambda(Q_\xi\cap P_\zeta).
\end{gather*}
The \emph{compact completion} of $M$ is the compact metric space $(\MM,\delta)$ of Theorem~\ref{T:thm5}, with the
probability measure $\mu=\Phi_*\lambda$, whose support is $\MM$. We have $\MM\subset\mathcal I$, because
$\Phi(M)\subset\mathcal I$ and $\mathcal I$ is closed. We put
\[
\MMp=\{\xi\in\MM:a(\xi)>0,\ b(\xi)>0\},
\]
and for $\xi,\zeta\in\MM$ we write
\[
\xi\ll\zeta\iff V(\xi,\zeta)>0 .
\]
For $\xi,\zeta\in\mathcal I$ the \emph{open interval} between $\xi$ and $\zeta$ is
\[
\hJ(\xi,\zeta)=\{p\in\MM:V(\xi,p)>0,\ V(p,\zeta)>0\}.
\]
For $x\in M$ we write $x$ in place of $\Phi(x)$ in these expressions, so $P_x=\past(x)$, $Q_x=\fut(x)$, and $a(x)$,
$b(x)$, $\delta(x,y)$ and, by \eqref{T:eq-V}, $V(x,y)$ have their earlier meaning for $x,y\in M$.
\end{definition}

The pairs $\hz=(0,1)$ and $\ho=(1,0)$ of constant functions belong to $\MM$, and they are the bottom and the top of the
interval: $\hz\ll\xi\ll\ho$ for every $\xi\in\MMp$. This is proved in Lemma~\ref{E:lem1}(c). A point of $\MM$ with $a=0$ is
not above $\hz$.

Let $G'$ be the set of good points $p\in M$ with $\Phi(p)\in\MM$. It has full measure, but a good point need not lie in
it. For example, take for $M$ (carried over to $[0,1]$) the square $[0,1]^2$ with the product order, and change the relations of the one point $q_0=(\frac58,\frac58)$ so
that $\past(q_0)=[0,\frac12)^2$ and $\fut(q_0)=(\frac34,1]^2$. This is still a strict partial order, and it differs from
the product order on a null set. The point $q_0$ is good, but $\Phi(q_0)$ has positive distance from the set
of all other $\Phi(p)$, so $\Phi(q_0)\notin\MM$.

We use two facts throughout.
\begin{enumerate}[label=\textup{(G\arabic*)},leftmargin=3.2em]
\item\label{T:dense} A subset of $\MM$ of full $\mu$-measure is dense in every open subset of $\MM$, because $\MM$ is the
support of $\mu$. This can fail for closed sets such as $\{a\ge t,\ b\ge t\}$: in the square, where
$\sqrt a+\sqrt b\le1$ with equality only on the diagonal, $\{a\ge\frac14,\ b\ge\frac14\}$ is a single point. In
particular $\Phi(G')$ is dense in $\MM$, and $\MMp$, which has full measure because almost every point is good, is
dense in $\MM$.
\item\label{T:borel} The map $\Phi$ is injective on a set of full measure, because $M$ is almost twin-free. Since $[0,1]$
is a standard Borel space, $\Phi$ is a Borel isomorphism from a Borel set of full measure onto its image, by the
Lusin--Souslin theorem \cite{Kechris}, and $(M,\lambda)$ and $(\MM,\mu)$ are isomorphic as measure spaces. We use this to
pass between statements for almost every $p\in M$ and statements for $\mu$-almost every point of $\MM$, and we identify
$p\in G'$ with $\Phi(p)\in\MM$ where no confusion can arise.
\end{enumerate}

\subsection{Similarities are homeomorphisms}

\begin{theorem}\label{T:thm6}
Let $J=(x,y)$ be a typical interval of $M$ and $\sigma=\sigma_J$. There is a null set $N_J\subset J$ such that for all
$p,r\in J\setminus N_J$:
\begin{enumerate}[label=\textup{(\arabic*)},leftmargin=2.6em]
\item $\lambda(J)\,\delta(\sigma p,\sigma r)\le\delta(p,r)$;
\item if $V(x,p),V(x,r),V(p,y),V(r,y)\ge t\lambda(J)$ for some $t>0$, then
\[
\delta(p,r)\le\frac2{t\lambda(J)}\Bigl[F\bigl(\delta(\sigma p,\sigma r)/t\bigr)
+F'\bigl(\delta(\sigma p,\sigma r)/t\bigr)\Bigr].
\]
\end{enumerate}
So, off null sets, $\sigma_J$ is Lipschitz, and $\iota_J=\sigma_J^{-1}$ is uniformly continuous on
$\{a\ge t,\ b\ge t\}\subset M$ for every $t>0$, with a modulus that depends on $t$, $\lambda(J)$ and $D$ only.
\end{theorem}

\begin{proof}
Let $\nu=\lambda(\,\cdot\mid J)$. Since $\sigma$ preserves the order almost everywhere and is measure-preserving from
$(J,\nu)$ to $(M,\lambda)$, Fubini's theorem gives a null set $N_J$, which we take to contain the points that are not
good, such that for $p\in J\setminus N_J$ the set $\sigma^{-1}(\past(\sigma p))$ equals $\past(p)\cap J$ up to a null
set, and likewise for futures. So for $p,r\in J\setminus N_J$
\[
\delta(\sigma p,\sigma r)=\nu((\past(p)\sd\past(r))\cap J)+\nu((\fut(p)\sd\fut(r))\cap J)=\frac{\eta+\eta'}{\lambda(J)},
\]
with $\eta=\lambda((\past(p)\sd\past(r))\cap J)$ and $\eta'=\lambda((\fut(p)\sd\fut(r))\cap J)$. This is at most
$\delta(p,r)/\lambda(J)$, which is (1).

As in the proof of Corollary~\ref{T:cor4}, $(\past(p)\sd\past(r))\cap\fut(x)=(\past(p)\sd\past(r))\cap J$. Under the
hypothesis of (2), Theorem~\ref{T:thm3} gives
\[
\lambda(\past(p)\sd\past(r))\le\frac{2}{t\lambda(J)}\,F\Bigl(\frac{\eta}{t\lambda(J)}\Bigr),
\qquad\text{and}\qquad\frac{\eta}{t\lambda(J)}\le\frac{\delta(\sigma p,\sigma r)}t .
\]
The bound for futures is the same with $F'$ and $\eta'$. Adding the two gives (2).

For the last sentence, $a(\sigma p)=V(x,p)/\lambda(J)$ and $b(\sigma p)=V(p,y)/\lambda(J)$ for $p\in J\setminus N_J$, so
the hypothesis of (2) says that $a,b\ge t$ at $\sigma p$ and at $\sigma r$, and $F(s)+F'(s)\to0$ as $s\to0$.
\end{proof}

\begin{corollary}[the canonical topology]\label{T:cor7}
Let $\MM$, $\mu$, $a$, $b$, $V$, $\ll$, $\MMp$ and $\hJ$ be as in Definition~\ref{T:completion}.
\begin{enumerate}[label=\textup{(\arabic*)},leftmargin=2.6em]
\item The functions $a$, $b$ on $\MM$ and $V$ on $\MM\times\MM$ are continuous extensions of $a$, $b$ and $V$ on good
points $p\in G'$, and for all $\xi,\xi',\zeta,\zeta'\in\mathcal I$
\[
|V(\xi,\zeta)-V(\xi',\zeta')|\le\delta(\xi,\xi')+\delta(\zeta,\zeta').
\]
\item The relation $\ll$ is open in $\MM\times\MM$. For $p,q\in G'$, $p\ll q$ implies $p\prec q$, and for almost every
pair $p\prec q$ we have $p\ll q$.
\item For $x,y\in M$ the set $\hJ(x,y)=\{\xi\in\MM:V(x,\xi)>0,\ V(\xi,y)>0\}$ is open in $\MM$, and the points
$p\in G'$ with $\Phi(p)\in\hJ(x,y)$ are the points $p\in G'$ of $(x,y)$ with $V(x,p)>0$ and $V(p,y)>0$. If $J=(x,y)$ is
typical, then $\Phi^{-1}(\hJ(x,y))=J$ up to a null set.
\item Let $J=(x,y)$ be a typical interval of $M$ and $\hJ=\hJ(x,y)$. Then $\sigma_J$ agrees almost everywhere on $J$ with
a homeomorphism $\hat\sigma$ from $\hJ$ onto $\MMp$, which is an open, hence locally compact, subset of $\MM$; that is,
$\hat\sigma(\Phi(p))=\Phi(\sigma_J(p))$ for almost every $p\in J$. For all $p,q\in\hJ$
\begin{equation}\label{A:B1}
a(\hat\sigma p)=\frac{V(x,p)}{\lambda(J)},\qquad b(\hat\sigma p)=\frac{V(p,y)}{\lambda(J)},\qquad
V(\hat\sigma p,\hat\sigma q)=\frac{V(p,q)}{\lambda(J)} .
\end{equation}
The map $\hat\sigma$ carries $\mu|_{\hJ}/\lambda(J)$ to $\mu$ and is Lipschitz with constant $1/\lambda(J)$. Its inverse
$\hat\iota$ satisfies, for every $t>0$ and all $m,m'\in\MM$ with $a,b>t$ at both,
\begin{equation}\label{A:B2}
\delta(\hat\iota m,\hat\iota m')\le\omega_t(\delta(m,m')),\qquad
\omega_t(s)=\frac2{t\lambda(J)}\bigl[F(2s/t)+F'(2s/t)\bigr].
\end{equation}
\end{enumerate}
\end{corollary}

\begin{proof}
(1) We have $V(\xi,\zeta)=\int Q_\xi P_\zeta\,\dd\lambda$, and for functions with values in $[0,1]$
\[
\Bigl|\int fg\,\dd\lambda-\int f'g'\,\dd\lambda\Bigr|\le\|f-f'\|_1+\|g-g'\|_1 .
\]
This is the inequality, and $a(\xi)=\|P_\xi\|_1$ and $b(\xi)=\|Q_\xi\|_1$ are continuous. On points of $M$ the functions
have their earlier meaning by Definition~\ref{T:completion}.

(2) The relation is open because $V$ is continuous. If $V(p,q)>0$ for points $p,q$ of $M$, there is $u$ with
$p\prec u\prec q$, so $p\prec q$. In a typical interval almost every comparable pair has positive volume
\cite[Lemma~3.9]{P}. This is a property of the law, so it holds in $M$.

(3) The set is open because $V(x,\cdot)$ and $V(\cdot,y)$ are continuous on $\MM$ by (1). If $p\in G'$ and $V(x,p)>0$,
$V(p,y)>0$, then $x\prec p\prec y$ as in (2), so $p\in(x,y)$. If $J$ is typical, then $V(x,p)>0$ and $V(p,y)>0$ for
almost every $p\in J$ \cite[Lemma~3.8]{P}, and $G'$ has full measure.

(4) Step 1: a good null set. Write $\sigma=\sigma_J$. By Theorem~\ref{T:thm6}, Corollary~\ref{T:cor4} and
\ref{T:borel}, there is a null set $N\supset N_J$ in $J$ such that $J\setminus N$ is a Borel set, $\sigma$ is injective
on $J\setminus N$ with $\lambda(\sigma(J\setminus N))=1$, the sets $J\setminus N$ and $\sigma(J\setminus N)$ lie in
$G'$, and $\Phi$ is injective on both. We show that
\begin{equation}\label{T:eq-sigmaM}
a(\sigma p)=\frac{V(x,p)}{\lambda(J)},\qquad b(\sigma p)=\frac{V(p,y)}{\lambda(J)},\qquad
V(\sigma p,\sigma q)=\frac{V(p,q)}{\lambda(J)}\qquad(p,q\in J\setminus N).
\end{equation}
By the choice of $N_J$, $\sigma^{-1}(\past(\sigma p))=\past(p)\cap J$ and $\sigma^{-1}(\fut(\sigma p))=\fut(p)\cap J$ up
to null sets, and $\sigma$ carries $\lambda(\,\cdot\mid J)$ to $\lambda$. For $p,q\in J$ we have
$\past(p)\cap J=\fut(x)\cap\past(p)$, $\fut(p)\cap J=\fut(p)\cap\past(y)$ and $\fut(p)\cap\past(q)\subset J$. With
\eqref{T:eq-V} this gives \eqref{T:eq-sigmaM}.

Step 2: dense sets. By (3) the set $\Phi^{-1}(\hJ)$ equals $J$ up to a null set. So
$\mu(\hJ)=\lambda(J)$, and $D_J=\Phi(J\setminus N)\cap\hJ$ has full measure in the open set $\hJ$. By \ref{T:dense} it is
dense in $\hJ$. Put $E=\Phi(\sigma(J\setminus N))$, a set of full measure in $\MM$. It is dense in every open subset of
$\MM$.

Step 3: the map $\hat\sigma$. By Theorem~\ref{T:thm6}(1) the map $\Phi(p)\mapsto\Phi(\sigma p)$ is Lipschitz with constant
$1/\lambda(J)$ on $D_J$, with values in the complete space $\MM$. So it extends uniquely to a map
$\hat\sigma:\hJ\to\MM$ that is Lipschitz with the same constant. Both sides of each identity in \eqref{A:B1} are
continuous on $\hJ$, or on $\hJ\times\hJ$, and they agree on the dense set $D_J$, or $D_J\times D_J$, by
\eqref{T:eq-sigmaM}. So \eqref{A:B1} holds everywhere. In particular $\hat\sigma(\hJ)\subset\MMp$. Since
$\hat\sigma(\Phi(p))=\Phi(\sigma p)$ for almost every $p\in J$, and $\sigma$ carries $\lambda(\,\cdot\mid J)$ to
$\lambda$, the map $\hat\sigma$ carries $\mu|_{\hJ}/\lambda(J)$ to $\mu$.

Step 4: the map $\hat\iota$. Let $\iota:E\to\MM$ be the map $\Phi(\sigma p)\mapsto\Phi(p)$, $p\in J\setminus N$. For
$t>0$ let $U_t=\{\xi\in\MM:a(\xi)>t,\ b(\xi)>t\}$, an open subset of $\MM$; so $E\cap U_t$ is dense in $U_t$. By
Theorem~\ref{T:thm6}(2) and \eqref{T:eq-sigmaM}
\[
\delta(\iota m,\iota m')\le\frac2{t\lambda(J)}\Bigl[F\bigl(\delta(m,m')/t\bigr)+F'\bigl(\delta(m,m')/t\bigr)\Bigr]
\qquad(m,m'\in E\cap U_t).
\]
The right side tends to $0$ with $\delta(m,m')$, because $F(s)\to0$ and $F'(s)\to0$ as $s\to0$. So $\iota$ is uniformly
continuous on $E\cap U_t$ and extends to a continuous map $U_t\to\MM$. The extensions for different $t$ agree, because
the sets $U_t$ are nested, and $\MMp=\bigcup_{t>0}U_t$. They give a continuous map $\hat\iota:\MMp\to\MM$. It satisfies
\eqref{A:B2}: if $m=m'$ there is nothing to prove, and otherwise we approximate $m,m'\in U_t$ by points of $E\cap U_t$ at
distance less than $2\delta(m,m')$ from each other and use that $F$ and $F'$ are non-decreasing. From
$V(x,\iota m)=\lambda(J)a(m)$ and $V(\iota m,y)=\lambda(J)b(m)$ on $E$, and continuity, we get $\hat\iota(\MMp)\subset\hJ$.

Step 5: the two maps are inverse to each other. The map $\hat\sigma\circ\hat\iota$ is continuous on $\MMp$ and is the
identity on the dense set $E\cap\MMp$. Indeed, if $m=\Phi(\sigma p)\in\MMp$ with $p\in J\setminus N$, then
$\hat\iota m=\Phi(p)\in\hJ$, so $\Phi(p)\in D_J$ and $\hat\sigma(\Phi(p))=m$. The map $\hat\iota\circ\hat\sigma$ is
continuous on $\hJ$ and is the identity on the dense set $D_J$. So $\hat\sigma$ and $\hat\iota$ are inverse
homeomorphisms.
\end{proof}

\subsection{The past and the future of a point are read off from the volume}

\begin{lemma}\label{A:lemA}
Let $\xi\in\MM$ with $b(\xi)>0$. Then $Q_\xi=\{p\in M:V(\xi,p)>0\}$ up to a null set. Dually, if $a(\xi)>0$ then
$P_\xi=\{p\in M:V(p,\xi)>0\}$ up to a null set. Consequently:
\begin{enumerate}[label=\textup{(\arabic*)},leftmargin=2.6em]
\item $\mu(\hJ(\xi,\zeta))=V(\xi,\zeta)$ for all $\xi,\zeta\in\MM$;
\item for $\xi,\xi'\in\MMp$ the distance $\delta(\xi,\xi')$ is determined by $\mu$ and the function $V$:
\[
\delta(\xi,\xi')=\mu\bigl(\{V(\cdot,\xi)>0\}\sd\{V(\cdot,\xi')>0\}\bigr)
+\mu\bigl(\{V(\xi,\cdot)>0\}\sd\{V(\xi',\cdot)>0\}\bigr).
\]
\end{enumerate}
\end{lemma}

\begin{proof}
Take $x_k\in G'$ with $\Phi(x_k)\to\xi$; such a sequence exists by \ref{T:dense}. Write $Q_k=\fut(x_k)$. Then
$\one_{Q_k}\to\one_{Q_\xi}$ in $L^1(\lambda)$, $b(x_k)\to b(\xi)$, and
$\sup_{p\in M}|V(x_k,p)-V(\xi,p)|\le\delta(x_k,\xi)\to0$ by Corollary~\ref{T:cor7}(1).

Step 1: $\{V(\xi,\cdot)>0\}\subset Q_\xi$ up to a null set. Pass to a subsequence with $\one_{Q_k}\to\one_{Q_\xi}$ almost
everywhere. If $V(\xi,p)>0$ then $V(x_k,p)>0$ for large $k$, so there is $u$ with $x_k\prec u\prec p$, and $p\in Q_k$ for
large $k$. For almost every such $p$ this gives $p\in Q_\xi$.

Step 2: $Q_\xi\subset\{V(\xi,\cdot)>0\}$ up to a null set. By \ref{T:D2}, $Q_k$ with the measure $\lambda/b(x_k)$ is a
D-space. For $p\in Q_k$ its past volume in that space is $V(x_k,p)/b(x_k)$. By \ref{T:D3} the law of the past volume in a
D-space depends on $D$ only; let $H$ be its distribution function. Almost every point of a D-space has positive past
volume, so $H(s)\to0$ as $s\to0$. Hence
\[
\lambda\{p\in Q_k:V(x_k,p)\le s\,b(x_k)\}=b(x_k)H(s)\qquad(s>0).
\]
Fix $s\in(0,1]$ and put $A_s=\{p\in Q_\xi:V(\xi,p)\le s\,b(\xi)/2\}$. For large $k$ we have
$\delta(x_k,\xi)\le s\,b(\xi)/4$ and $b(x_k)\ge3b(\xi)/4$, so every $p\in A_s\cap Q_k$ has
$V(x_k,p)\le3s\,b(\xi)/4\le s\,b(x_k)$. So $\lambda(A_s)\le b(x_k)H(s)+\lambda(Q_\xi\setminus Q_k)$, and letting
$k\to\infty$ we get $\lambda(A_s)\le b(\xi)H(s)$. The set $\{p\in Q_\xi:V(\xi,p)=0\}$ lies in every $A_s$, so it is null.

This proves the first claim, and the dual claim is proved in the same way.

(1) Suppose first that $V(\xi,\zeta)=0$. Then $\hJ(\xi,\zeta)$ is empty. Indeed, let $p$ be a point of it. Take
$p_k,z_k\in G'$ with $\Phi(p_k)\to p$ and $\Phi(z_k)\to\zeta$. Since $V(p,\zeta)>0$, we have $V(p_k,z_k)>0$ for large $k$,
so $p_k\prec z_k$ and $\past(p_k)\subset\past(z_k)$. This inclusion passes to the $L^1$-limits, so $P_p\subset P_\zeta$ up
to a null set, and $V(\xi,\zeta)=\lambda(Q_\xi\cap P_\zeta)\ge\lambda(Q_\xi\cap P_p)=V(\xi,p)>0$, a contradiction. Now
suppose that $V(\xi,\zeta)>0$. Then $b(\xi)>0$ and $a(\zeta)>0$, and by the first part
$\Phi^{-1}(\hJ(\xi,\zeta))=Q_\xi\cap P_\zeta$ up to a null set. So
$\mu(\hJ(\xi,\zeta))=\lambda(Q_\xi\cap P_\zeta)=V(\xi,\zeta)$.

(2) This is the first part applied to $\xi$ and to $\xi'$.
\end{proof}

\section{Similarities, orbits and the clock on the completion}\label{sec:similar}

Throughout this section $D$ is the law of a self-similar space that satisfies Axiom~\AxP, $d\in[1,\infty)$ is its
dimension, $M=([0,1],\lambda,\prec)$ is the canonical model and $\MM$ is its compact completion, with the metric $\delta$
and the measure $\mu=\Phi_*\lambda$, where $\Phi(p)=(\one_{\past(p)},\one_{\fut(p)})$. No other hypothesis is used in this
section. We recall the notation and the facts that we use from Section~\ref{sec:completion}.

A point $\xi\in\MM$ is a pair $(P_\xi,Q_\xi)$ of indicator functions in $L^1(\lambda)$, its past and its future. We do not
distinguish between an indicator function and its set, and $P_\xi\le P_\zeta$ means that the inequality holds almost
everywhere. The functions
\[
a(\xi)=\lambda(P_\xi),\qquad b(\xi)=\lambda(Q_\xi),\qquad V(\xi,\zeta)=\lambda(Q_\xi\cap P_\zeta)
\]
are continuous, with $|V(\xi,\zeta)-V(\xi',\zeta')|\le\delta(\xi,\xi')+\delta(\zeta,\zeta')$
(Corollary~\ref{T:cor7}(1)). We write $\xi\ll\zeta$ if $V(\xi,\zeta)>0$, and
\[
\hJ(\xi,\zeta)=\{p\in\MM:V(\xi,p)>0,\ V(p,\zeta)>0\},\qquad \MMp=\{p\in\MM:a(p)>0,\ b(p)>0\}.
\]
These sets are open in $\MM$. As in Section~\ref{sec:completion}, $G'$ is the set of good points $p$ of $M$ with
$\Phi(p)\in\MM$. It has full measure, and we identify $p\in G'$ with $\Phi(p)$. A subset of $\MM$ of full $\mu$-measure is
dense in every open subset of $\MM$, because $\MM$ is the support of $\mu$. For $p,q\in G'$, $p\ll q$ implies $p\prec q$,
and $p\prec q$ implies $p\ll q$ for almost every pair (Corollary~\ref{T:cor7}(2)). Since almost every point of $M$ is good,
$\mu(\MMp)=1$. Because $M$ is almost twin-free, $\Phi$ is injective on a set of full measure, and since $[0,1]$ is a
standard Borel space, $\Phi$ is a Borel isomorphism from a Borel set of full measure onto its image, by the theorem of
Lusin and Souslin \cite{Kechris}. We use this to pass between statements for almost every $p\in M$ and statements for
$\mu$-almost every point of $\MM$.

\subsection{A point is a limit of its past}

Section~\ref{sec:completion} uses Axiom~\AxP\ only through facts quoted from \cite{P}. The next proposition uses it
directly, in the integral form of \cite[Lemma~3.6]{P}: in a D-space $(Y,<,\rho)$ the set of incomparable pairs $(p,q)$
with $\rho(\past(p)\setminus\past(q))=0$ is null, and dually for futures. This is a property of the law.

\begin{proposition}\label{T:prop8}
For almost every $z\in M$:
\begin{enumerate}[label=\textup{(\arabic*)},leftmargin=2.6em]
\item $\esssup_{x\prec z}a(x)=a(z)$;
\item $\essinf_{w\prec z}b(w)=b(z)$;
\item for every $\varepsilon>0$ the set $\{x\prec z:\delta(x,z)<\varepsilon\}$ has positive measure.
\end{enumerate}
The dual statements hold for the points above $z$.
\end{proposition}

\begin{proof}
Let $z$ be good and $P=\past(z)$, a D-space with the measure $\lambda/a(z)$.

(1) By \ref{T:D3} in $P$, the set $\{x\prec z:a(x)>(1-\varepsilon)a(z)\}$ has measure $a(z)e(\varepsilon)>0$ for every
$\varepsilon>0$, and $a(x)\le a(z)$ for $x\prec z$.

(2) For $z'\in M$ put $h(z')=\lambda(\past(z)\cap\past(z'))/a(z)\in[0,1]$. Fix $k\ge1$ and let $u_1,\dots,u_k$ be
independent points of $P$ with law $\lambda/a(z)$. We claim that almost surely the set
\[
C=\fut(u_1)\cap\dots\cap\fut(u_k)\cap P
\]
has positive measure. For $k=1$ this is \ref{T:D2} in $P$. Suppose that $C'=\fut(u_1)\cap\dots\cap\fut(u_{k-1})\cap P$ has
positive measure, and choose a point $x\in C'$ whose future in $P$ has positive measure; almost every point of $C'$ has
this property. By Lemma~\ref{T:lem1} in $P$ with $s=0$, for almost every $u_k$ the set $\fut(u_k)\cap\fut(x)\cap P$ has
positive measure, and it lies in $C$, because $\fut(x)\subset\fut(u_i)$ for $i<k$. This proves the claim by induction.

Now let $w$ be a point of $C$ with law $\lambda(\,\cdot\mid C)$. The law of $w$ is absolutely continuous with respect to
$\lambda$ on $P$, so $\essinf_{w'\prec z}b(w')\le\E[b(w)]$. If $w\prec z'$ then $u_i\prec z'$ for every $i$. So
$b(w)\le\lambda\{z':u_1,\dots,u_k\prec z'\}$, and
\[
\essinf_{w'\prec z}b(w')\le\int h(z')^k\,\dd\lambda(z')\longrightarrow\lambda(E_z)\qquad(k\to\infty),
\]
where $E_z=\{z':\lambda(\past(z)\setminus\past(z'))=0\}$.
The set $E_z$ contains $\fut(z)$. We show that the set of pairs $(z,z')$ with $z'\in E_z\setminus\fut(z)$ is null. The
incomparable pairs of this kind form a null set by Axiom~\AxP\ in the integral form above. For almost every pair with
$z'\prec z$ we have $V(z',z)>0$ \cite[Lemma~3.9]{P}, and the interval $(z',z)$ lies in $\past(z)\setminus\past(z')$; so
$z'\notin E_z$ for almost every such pair. Hence $\lambda(E_z)=b(z)$ for almost every $z$. Since $b(w')\ge b(z)$ for
$w'\prec z$, equality follows.

(3) Let $W=\{w\prec z:b(w)<b(z)+\varepsilon/2\}$ and $X_1=\{x\prec z:a(x)>a(z)-\varepsilon/2\}$. Both have positive
measure by (1) and (2). By \ref{T:D1} in $P$, for almost every $(w,x_1)\in W\times X_1$ the set
$C=\fut(w)\cap\fut(x_1)\cap P$ has positive measure. Let $x\in C$. Then $x\prec z$. Since $\past(x_1)\subset\past(x)$, we
have $a(x)>a(z)-\varepsilon/2$, and since $\fut(x)\subset\fut(w)$, we have $b(x)<b(z)+\varepsilon/2$. As
$\past(x)\subset\past(z)$ and $\fut(z)\subset\fut(x)$,
\[
\delta(x,z)=(a(z)-a(x))+(b(x)-b(z))<\varepsilon .
\]

The dual statements follow by reversing the order, because Axiom~\AxP\ and self-similarity are symmetric under reversal.
\end{proof}

\begin{remark}[where the hypotheses enter]\label{T:rem8}
In every D-space and for every good $z$, with no axiom, $\essinf_{w\prec z}b(w)=\lambda(E_z)$. The inequality ``$\le$'' is
the argument above. For ``$\ge$'', for each $z'\in E_z$ almost every $w\prec z$ is below $z'$, so by Fubini's theorem almost
every $w\prec z$ has $E_z\subset\fut(w)$ up to a null set. Here we use that $V(z',z)>0$ for almost every comparable pair
$z'\prec z$, which holds without Axiom~\AxP\ (see \ref{P:pasts} in Section~\ref{sec:setting}). So part (2) holds for almost every $z$ if and only if the
past half of Axiom~\AxP\ holds. In particular it fails in the minimal spaces of Bollob\'as and Brightwell \cite{BB}. There
a point is an interval $[s,t]$, and $[s',t']\prec[s,t]$ means $t'\le s$. As $t'\uparrow s$ the future of $[s',t']$ decreases
to the set of intervals that start at or after $s$, which is strictly larger than the future of $[s,t]$.
\end{remark}

\begin{corollary}[small intervals]\label{T:cor9}
For almost every $z\in M$ and every $\varepsilon>0$ there is a set of pairs $(x,y)$ of positive measure, with
$x\prec z\prec y$, $V(x,z)>0$ and $V(z,y)>0$, such that the open set $\hJ(x,y)$ contains $z$ and has $\delta$-diameter
less than $\varepsilon$. So the open intervals form a neighbourhood basis at almost every point of $\MM$.
\end{corollary}

\begin{proof}
Let $z\in G'$ be a point for which Proposition~\ref{T:prop8} and its dual hold. Take $x\prec z$ with
$\delta(x,z)<\varepsilon/8$ and $y\succ z$ with $\delta(y,z)<\varepsilon/8$. The set of such pairs $(x,y)$ has positive
measure, and for almost every $z$ almost every such pair has $V(x,z)>0$ and $V(z,y)>0$ \cite[Lemma~3.9]{P}. Then
$z\in\hJ(x,y)$. Put $s=\delta(x,z)+\delta(y,z)<\varepsilon/4$. If $x\prec u\prec y$ then
$\past(x)\subset\past(u)\subset\past(y)$, and the same inclusions hold for $z$ in place of $u$, so
\[
\lambda(\past(u)\sd\past(z))\le a(y)-a(x)\le\delta(y,z)+\delta(x,z)=s ,
\]
and in the same way $\lambda(\fut(u)\sd\fut(z))\le s$. So $\delta(u,z)\le2s$. A point $\xi\in\hJ(x,y)$ is a limit of points
$u\in G'$ with $V(x,u)>0$ and $V(u,y)>0$, hence with $x\prec u\prec y$. So $\delta(\xi,z)\le2s$ for every
$\xi\in\hJ(x,y)$, and the diameter of $\hJ(x,y)$ is at most $4s<\varepsilon$.
\end{proof}

Proposition~\ref{T:prop8} and Corollary~\ref{T:cor9} are statements about almost every point. They are not claimed for
every point of $\MMp$.

\subsection{Every interval is similar to the whole}

\begin{definition}[similarities]\label{T:similarity}
An \emph{interval} of $\MM$ is a set $\hJ(\xi,\zeta)$ with $\xi,\zeta\in\MM$ and $V(\xi,\zeta)>0$. Let each of $J$ and
$J'$ be an interval of $\MM$ or the set $\MMp$. A \emph{similarity} $g:J\to J'$ is a homeomorphism of $J$ onto $J'$ for
which there is a constant $c>0$ with
\[
V(gp,gq)=c\,V(p,q)\quad(p,q\in J)\qquad\text{and}\qquad g_*(\mu|_J)=c^{-1}\,\mu|_{J'} .
\]
The second condition says that $\mu(g(A))=c\,\mu(A)$ for Borel sets $A\subset J$. So $c=\mu(J')/\mu(J)$ is determined by
$g$. We write $c=c(g)$ and call it the \emph{scale} of $g$.
\end{definition}

Compositions and inverses of similarities are similarities, and $c(g'g)=c(g')c(g)$. We shall see in Lemma~\ref{E:lem1}(c)
that $\MMp$ is itself an interval.

The following fact is used throughout.

\begin{lemma}[superadditivity]\label{sim:super}
Let $\xi,\omega,\zeta\in\MM$ with $V(\xi,\omega)>0$ and $V(\omega,\zeta)>0$. Then
\begin{equation}\label{sim:eq-super}
V(\xi,\zeta)\ge V(\xi,\omega)+V(\omega,\zeta).
\end{equation}
Consequently $\ll$ is transitive on $\MM$; if $\hJ(\xi,\zeta)$ is not empty then $V(\xi,\zeta)>0$; and
$\hJ(\xi,\zeta)\subset\MMp$ for all $\xi,\zeta\in\MM$.
\end{lemma}

\begin{proof}
Choose $x_k,w_k,z_k\in G'$ with $x_k\to\xi$, $w_k\to\omega$, $z_k\to\zeta$. For large $k$ we have $V(x_k,w_k)>0$ and
$V(w_k,z_k)>0$, so $x_k\prec w_k\prec z_k$. Then $(x_k,w_k)$ and $(w_k,z_k)$ are disjoint subsets of $(x_k,z_k)$, so
$V(x_k,z_k)\ge V(x_k,w_k)+V(w_k,z_k)$. Let $k\to\infty$. The first two consequences are immediate. For the third, let
$p\in\hJ(\xi,\zeta)$. Then $a(p)=\lambda(P_p)\ge\lambda(Q_\xi\cap P_p)=V(\xi,p)>0$ and $b(p)\ge V(p,\zeta)>0$.
\end{proof}

We also use Lemma~\ref{A:lemA}: if $b(\xi)>0$ then $Q_\xi=\{p:V(\xi,p)>0\}$ up to a null set; if $a(\xi)>0$ then
$P_\xi=\{p:V(p,\xi)>0\}$ up to a null set; $\mu(\hJ(\xi,\zeta))=V(\xi,\zeta)$ for all $\xi,\zeta\in\MM$; and for
$\xi,\xi'\in\MMp$ the distance $\delta(\xi,\xi')$ is determined by $\mu$ and $V$.

For $t,v\in(0,1]$ and $s\ge0$ put
\begin{equation}\label{sim:eq-omega}
\omega_{t,v}(s)=\frac{2}{tv}\Bigl[F\Bigl(\frac{2s}{t}\Bigr)+F'\Bigl(\frac{2s}{t}\Bigr)\Bigr],
\end{equation}
with the functions $F,F'$ of \eqref{T:eq-F}. Then $\omega_{t,v}(s)\to0$ as $s\to0$, uniformly for $v$ in a compact subset of
$(0,1]$.

\begin{definition}\label{sim:normalised}
Let $V(\xi,\zeta)>0$. A homeomorphism $\sigma$ of $\hJ(\xi,\zeta)$ onto $\MMp$ is a \emph{normalised similarity} if it has
the following properties, with $v=V(\xi,\zeta)$:
\begin{enumerate}[label=\textup{(N\arabic*)},leftmargin=3.2em]
\item\label{sim:N1} for all $p,q\in\hJ(\xi,\zeta)$
\begin{equation}\label{sim:eq-C1}
a(\sigma p)=\frac{V(\xi,p)}{v},\quad b(\sigma p)=\frac{V(p,\zeta)}{v},\quad V(\sigma p,\sigma q)=\frac{V(p,q)}{v};
\end{equation}
\item\label{sim:N2} $\sigma$ carries $\mu|_{\hJ(\xi,\zeta)}/v$ to $\mu$;
\item\label{sim:N3} $\sigma$ is Lipschitz with constant $1/v$ for the metric $\delta$;
\item\label{sim:N4} for every $t\in(0,1)$ and all $m,m'\in\MMp$ with $a(m),b(m),a(m'),b(m')>t$,
\begin{equation}\label{sim:eq-modulus}
\delta(\sigma^{-1}m,\sigma^{-1}m')\le\omega_{t,v}(\delta(m,m')).
\end{equation}
\end{enumerate}
\end{definition}

A normalised similarity is a similarity of scale $1/V(\xi,\zeta)$. By Corollary~\ref{T:cor7}(4), for a typical interval
$J=(x,y)$ of $M$ with $x,y\in G'$ the extension of $\sigma_J$ to $\hJ(x,y)$ is a normalised similarity. We shall see in
Lemma~\ref{sim:between} that every similarity of an interval onto $\MMp$ is normalised.

Let $K$ be the group of isometries of $(\MM,\delta)$ onto itself that preserve $\mu$ and $V$.

\begin{lemma}[the automorphism group]\label{T:prop10-K}
\begin{enumerate}[label=\textup{(\alph*)},leftmargin=2.6em]
\item Every $\tau\in\Aut(M)$ extends, through $\Phi$, to a unique $\kappa\in K$. Every $\kappa\in K$ is induced in this way
by exactly one $\tau\in\Aut(M)$, up to null sets. So $\Aut(M)=K$.
\item If $\kappa\in K$ is induced by $\tau$, then $P_{\kappa\xi}=P_\xi\circ\tau^{-1}$ and
$Q_{\kappa\xi}=Q_\xi\circ\tau^{-1}$ for all $\xi\in\MM$. In particular $a\circ\kappa=a$ and $b\circ\kappa=b$ on $\MM$, and
$\kappa(\MMp)=\MMp$.
\item $K$ is compact in the topology of uniform convergence, and $\MMp/K$ is a locally compact metrisable space.
\end{enumerate}
\end{lemma}

\begin{proof}
(a) and (b). Let $\tau\in\Aut(M)$, a bijection of sets of full measure that preserves $\lambda$ and, for almost every pair, the order.
For almost every $p$ we have, for almost every $q$, that $q\prec p$ if and only if $\tau q\prec\tau p$. So there is a set
$P_0\subset G'$ of full measure with $\tau(P_0)\subset G'$ such that for all $p\in P_0$
\[
\past(\tau p)=\tau(\past(p))\quad\text{and}\quad\fut(\tau p)=\tau(\fut(p))\qquad\text{up to null sets.}
\]
For $p,r\in P_0$ this gives $\delta(\tau p,\tau r)=\delta(p,r)$ and $V(\tau p,\tau r)=V(p,r)$. So $\Phi\tau\Phi^{-1}$ is an
isometry on the dense set $\Phi(P_0)$ and extends to an isometry $\kappa$ of $\MM$ into itself. It is onto, because
$\tau^{-1}$ extends too. The isometry $\kappa$ preserves $\mu$ because $\tau$ preserves $\lambda$, and it preserves $V$ by
continuity. So $\kappa\in K$. The maps $\xi\mapsto P_{\kappa\xi}$ and $\xi\mapsto P_\xi\circ\tau^{-1}$ are continuous from
$\MM$ to $L^1(\lambda)$ and agree on $\Phi(P_0)$, so they agree on $\MM$; the same holds for $Q$. Since $\tau$ preserves
$\lambda$, it follows that $a\circ\kappa=a$ and $b\circ\kappa=b$ on $\MM$, and hence $\kappa(\MMp)=\MMp$.

Conversely let $\theta\in K$. Put $\tau=\Phi^{-1}\theta\Phi$. This is defined almost everywhere, it is a bijection of sets
of full measure, and it preserves $\lambda$. For almost every pair $(p,q)$ we have $p\prec q$ if and only if $V(p,q)>0$.
Since $\tau\times\tau$ preserves $\lambda\times\lambda$, it is also true for almost every pair $(p,q)$ that
$\tau p\prec\tau q$ if and only if $V(\tau p,\tau q)>0$. And $V(\tau p,\tau q)=V(p,q)$. So $\tau$ preserves the order for
almost every pair, and $\tau\in\Aut(M)$. The two constructions are inverse to each other.

(c) The isometry group of a compact metric space is compact in the topology of uniform convergence, by the theorem of Arzel\`a
and Ascoli. The condition that $V$ is preserved is closed. So is the condition that $\mu$ is preserved: if $g_n\to g$
uniformly, then $\int f\circ g_n\,\dd\mu\to\int f\circ g\,\dd\mu$ for every continuous $f$. So $K$ is a closed subgroup of
a compact group, and it is compact.

By (b) the group $K$ acts on $\MMp$. The quotient of a locally compact metric space by a compact group of
isometries is locally compact and metrisable, with the metric $(K\xi,K\xi')\mapsto\min_{\theta\in K}\delta(\xi,\theta\xi')$.
\end{proof}

From now on we write $K=\Aut(\MM)=\Aut(M)$.

\begin{proposition}\label{T:prop10}
\begin{enumerate}[label=\textup{(\arabic*)},leftmargin=2.6em]
\item $\Aut(M)$ is the group $K$ of isometries of $(\MM,\delta)$ that preserve $\mu$ and $V$. It is compact, it preserves
$a$, $b$ and $\MMp$, and $\MMp/K$ is a locally compact metrisable space.
\item For all $\xi,\zeta\in\MM$ with $V(\xi,\zeta)>0$ there is a normalised similarity
$\sigma_{\xi\zeta}:\hJ(\xi,\zeta)\to\MMp$. It is unique up to composition with elements of $K$.
\item The set $T=\{(\xi,p,\zeta)\in\MM^3:V(\xi,p)>0,\ V(p,\zeta)>0\}$ is open, $V(\xi,\zeta)>0$ on $T$, and the map
\[
\Sigma:T\to\MMp/K,\qquad\Sigma(\xi,p,\zeta)=K\cdot\sigma_{\xi\zeta}(p),
\]
is well defined and continuous.
\end{enumerate}
\end{proposition}

We write $\iota_{\xi\zeta}=\sigma_{\xi\zeta}^{-1}:\MMp\to\hJ(\xi,\zeta)$. For an interval $J=\hJ(\xi,\zeta)$ we also write
$\sigma_J$ and $\iota_J$. The maps $\sigma_{\xi\zeta}$ are fixed up to $K$ only; where a choice matters we say so. Part (1)
is Lemma~\ref{T:prop10-K}. For parts (2) and (3) we need two lemmas.

\begin{lemma}[limits of similarities]\label{T:prop10-lim}
Let $(\xi_k,\zeta_k)\to(\xi,\zeta)$ in $\MM\times\MM$ with $V(\xi_k,\zeta_k)>0$ for all $k$ and $V(\xi,\zeta)>0$, and for
every $k$ let $\sigma_k$ be any normalised similarity of $\hJ(\xi_k,\zeta_k)$, with inverse $\iota_k$. For $j\ge1$ put
\[
C_j=\{p\in\MM:V(\xi,p)\ge1/j,\ V(p,\zeta)\ge1/j\},\quad K_j=\{m\in\MM:a(m)\ge1/j,\ b(m)\ge1/j\}.
\]
These sets are compact, $\bigcup_jC_j=\hJ(\xi,\zeta)$, $\bigcup_jK_j=\MMp$, and for every $j$ we have
$C_j\subset\hJ(\xi_k,\zeta_k)$ for all large $k$. There are a normalised similarity
$\sigma_\infty:\hJ(\xi,\zeta)\to\MMp$, with inverse $\iota_\infty$, and a subsequence along which
$\sigma_k\to\sigma_\infty$ uniformly on every $C_j$ and $\iota_k\to\iota_\infty$ uniformly on every $K_j$.
\end{lemma}

\begin{proof}
Put $\hJ_k=\hJ(\xi_k,\zeta_k)$, $v_k=V(\xi_k,\zeta_k)$ and $v=V(\xi,\zeta)$, so $v_k\to v$.

Step 1 (convergence). The sets $C_j$ and $K_j$ are closed in the compact space $\MM$, because $a$, $b$, $V$ are
continuous, and their unions are as stated. Since $|V(\xi_k,p)-V(\xi,p)|\le\delta(\xi_k,\xi)$ for all $p$, and likewise for
$\zeta$, we have $C_j\subset\hJ_k$ for all large $k$. On $C_j$ the maps $\sigma_k$ are Lipschitz with constants $1/v_k$,
which are bounded, and take values in the compact space $\MM$. On $K_j$ the maps $\iota_k$ are equicontinuous by
\eqref{sim:eq-modulus} with $t=1/(2j)$, because $v_k$ is bounded below, and they take values in $\MM$. By the theorem of
Arzel\`a and Ascoli and a diagonal choice there is a subsequence along which $\sigma_k$ converges uniformly on every $C_j$
and $\iota_k$ converges uniformly on every $K_j$. Let $\sigma_\infty:\hJ(\xi,\zeta)\to\MM$ and $\iota_\infty:\MMp\to\MM$ be
the limits. In the rest of the proof $k$ runs through this subsequence.

Step 2 (the formulas). Any two points of $\hJ(\xi,\zeta)$ lie in a common $C_j$, so $\sigma_\infty$ is Lipschitz with
constant $1/v$. Passing to the limit in \eqref{sim:eq-C1} for $\sigma_k$, by the continuity of $a$, $b$, $V$, we get
\eqref{sim:eq-C1} for $\sigma_\infty$. So $\sigma_\infty(\hJ(\xi,\zeta))\subset\MMp$. Likewise
$V(\xi,\iota_\infty m)=v\,a(m)>0$ and $V(\iota_\infty m,\zeta)=v\,b(m)>0$ for $m\in\MMp$, so
$\iota_\infty(\MMp)\subset\hJ(\xi,\zeta)$. For fixed $m,m'$ with $a,b>t$ at both, \eqref{sim:eq-modulus} for $\iota_k$
reads $\delta(\iota_km,\iota_km')\le\omega_{t,v_k}(\delta(m,m'))$, and the right side tends to
$\omega_{t,v}(\delta(m,m'))$, because $v_k$ enters \eqref{sim:eq-omega} only through the factor $2/(tv_k)$. So
\eqref{sim:eq-modulus} holds for $\iota_\infty$.

Step 3 (the limits are inverse to each other). Let $m\in\MMp$. The points $\iota_km$ converge to $\iota_\infty m$, which
lies in $C_j$ for some $j$, so $\iota_km\in C_{2j}$ for large $k$. Since $\sigma_k\to\sigma_\infty$ uniformly on $C_{2j}$
and the maps $\sigma_k$ are equi-Lipschitz there,
\[
m=\sigma_k(\iota_km)\longrightarrow\sigma_\infty(\iota_\infty m).
\]
In the same way let $p\in\hJ(\xi,\zeta)$. Then $\sigma_kp\to\sigma_\infty p$, these points lie in one $K_j$ for large $k$
by \eqref{sim:eq-C1}, and, since the maps $\iota_k$ are equicontinuous on $K_j$ and converge uniformly there,
$p=\iota_k(\sigma_kp)\to\iota_\infty(\sigma_\infty p)$. So $\sigma_\infty$ and $\iota_\infty$ are inverse homeomorphisms
between $\hJ(\xi,\zeta)$ and $\MMp$.

Step 4 (the measure). By Lemma~\ref{A:lemA}, $\mu(\hJ_k)=v_k\to v=\mu(\hJ(\xi,\zeta))$. Every point of $\hJ(\xi,\zeta)$
lies in $\hJ_k$ for large $k$, so $\liminf_k\one_{\hJ_k}\ge\one_{\hJ(\xi,\zeta)}$. By dominated convergence the negative
part of $\one_{\hJ_k}-\one_{\hJ(\xi,\zeta)}$ tends to $0$ in $L^1(\mu)$, and the integral of this difference tends to $0$.
So $\one_{\hJ_k}\to\one_{\hJ(\xi,\zeta)}$ in $L^1(\mu)$. For a continuous function $f$ on $\MM$,
\[
\int f\,\dd\mu=\frac1{v_k}\int\one_{\hJ_k}\cdot(f\circ\sigma_k)\,\dd\mu\longrightarrow
\frac1v\int\one_{\hJ(\xi,\zeta)}\cdot(f\circ\sigma_\infty)\,\dd\mu ,
\]
because $f\circ\sigma_k\to f\circ\sigma_\infty$ pointwise on $\hJ(\xi,\zeta)$ and $|f\circ\sigma_k|\le\sup|f|$. So
$\sigma_\infty$ carries $\mu|_{\hJ(\xi,\zeta)}/v$ to $\mu$. Thus $\sigma_\infty$ is a normalised similarity.
\end{proof}

\begin{lemma}[uniqueness]\label{T:prop10-uniq}
\begin{enumerate}[label=\textup{(\alph*)},leftmargin=2.6em]
\item Every similarity $\theta:\MMp\to\MMp$ has scale $1$ and is the restriction of exactly one element of $K$.
Conversely every element of $K$ restricts to a similarity $\MMp\to\MMp$.
\item If $\sigma,\sigma'$ are normalised similarities of the same interval $\hJ(\xi,\zeta)$, then
$\sigma'=\kappa\circ\sigma$ for exactly one $\kappa\in K$. Conversely $\kappa\circ\sigma$ is a normalised similarity for
every $\kappa\in K$.
\end{enumerate}
\end{lemma}

\begin{proof}
(a) Since $\mu(\MMp)=1$, the scale of $\theta$ is $1$, so $\theta$ preserves $\mu$ and $V$. By Lemma~\ref{A:lemA} the
distance $\delta$ on $\MMp$ is determined by $\mu$ and $V$, so $\theta$ preserves $\delta$. The set $\MMp$ is open and has
full measure, so it is dense in $\MM$. So $\theta$ extends to an isometry of $\MM$ onto itself (its inverse extends too),
which preserves $\mu$ and, by continuity, $V$. So the extension is in $K$, and it is unique because $\MMp$ is dense. The
converse is clear, because $K$ preserves $\MMp$, $\mu$ and $V$.

(b) The map $\theta=\sigma'\sigma^{-1}$ is a homeomorphism of $\MMp$ onto itself, and it preserves $\mu$ and $V$ by
\ref{sim:N1} and \ref{sim:N2}. So (a) applies to it. For the converse, $\kappa$ is an isometry that preserves $a$, $b$, $V$
and $\mu$, so \ref{sim:N1} to \ref{sim:N4} pass from $\sigma$ to $\kappa\circ\sigma$.
\end{proof}

\begin{proof}[Proof of Proposition~\ref{T:prop10}]
(1) This is Lemma~\ref{T:prop10-K}.

(2) Uniqueness is Lemma~\ref{T:prop10-uniq}(b). For the existence, recall that almost every pair $x\prec y$ with
$V(x,y)>0$ is typical \cite[Lemma~2.5]{P} and that $\{V>0\}$ is open in $\MM\times\MM$, which is the support of
$\mu\times\mu$. So every $(\xi,\zeta)$ with $V(\xi,\zeta)>0$ is a limit of typical pairs $(x_k,y_k)$ with $x_k,y_k\in G'$.
By Corollary~\ref{T:cor7}(4) the intervals $\hJ(x_k,y_k)$ have normalised similarities, and Lemma~\ref{T:prop10-lim} gives
one for $\hJ(\xi,\zeta)$.

(3) The set $T$ is open because $V$ is continuous, and $V(\xi,\zeta)>0$ on $T$ by Lemma~\ref{sim:super}. The map $\Sigma$
is well defined by the uniqueness in (2). Let $(\xi_k,p_k,\zeta_k)\to(\xi,p,\zeta)$ in $T$. Given a subsequence,
Lemma~\ref{T:prop10-lim} gives a further subsequence along which $\sigma_{\xi_k\zeta_k}\to\sigma_\infty$ uniformly on each
$C_j$, where $\sigma_\infty$ is a normalised similarity of $\hJ(\xi,\zeta)$. So $\sigma_\infty=\theta\sigma_{\xi\zeta}$ with
$\theta\in K$. The points $p_k$ lie in one $C_j$ for large $k$, so by equi-Lipschitz continuity
$\sigma_{\xi_k\zeta_k}(p_k)\to\sigma_\infty(p)=\theta\sigma_{\xi\zeta}(p)$, and
$\Sigma(\xi_k,p_k,\zeta_k)\to\Sigma(\xi,p,\zeta)$ in $\MMp/K$ along this subsequence. Every subsequence has a further
subsequence with this limit, so the whole sequence converges.
\end{proof}

\begin{lemma}[similarities between intervals]\label{sim:between}
\begin{enumerate}[label=\textup{(\alph*)},leftmargin=2.6em]
\item Every similarity of an interval $\hJ(\xi,\zeta)$ onto $\MMp$ is a normalised similarity, that is, it is
$\kappa\circ\sigma_{\xi\zeta}$ with $\kappa\in K$.
\item Let $J,J'$ be intervals. The similarities $J\to J'$ are exactly the maps $\iota_{J'}\circ\kappa\circ\sigma_J$ with
$\kappa\in K$. The similarities $\MMp\to J'$ are exactly the maps $\iota_{J'}\circ\kappa$ with $\kappa\in K$.
\end{enumerate}
\end{lemma}

\begin{proof}
(a) Let $g:\hJ(\xi,\zeta)\to\MMp$ be a similarity. Then $g\circ\iota_{\xi\zeta}$ is a similarity $\MMp\to\MMp$, so it is
the restriction of some $\kappa\in K$ by Lemma~\ref{T:prop10-uniq}(a), and $g=\kappa\circ\sigma_{\xi\zeta}$. This is
normalised by Lemma~\ref{T:prop10-uniq}(b).

(b) If $g:J\to J'$ is a similarity, then $\sigma_{J'}\circ g\circ\iota_J$ is a similarity $\MMp\to\MMp$, so it is the
restriction of some $\kappa\in K$, and $g=\iota_{J'}\circ\kappa\circ\sigma_J$. Conversely these maps are similarities, as
compositions of similarities. The second statement is proved in the same way, without $\sigma_J$.
\end{proof}

So Lemma~\ref{T:prop10-lim} applies to every sequence of similarities $\hJ(\xi_k,\zeta_k)\to\MMp$, and to every sequence of
similarities $\iota_k:\MMp\to\hJ(\xi_k,\zeta_k)$, whose end points converge to a pair $(\xi,\zeta)$ with
$V(\xi,\zeta)>0$: a subsequence converges, in the sense stated there, to a similarity of or onto $\hJ(\xi,\zeta)$.

After completion every open interval of positive volume is thus similar to $\MMp$, by a homeomorphism that scales the
measure and the volume, and the similarity depends continuously on the interval.

\begin{remark}\label{sim:bbrem}
In the language of Bollob\'as and Brightwell \cite{BB} this is a homogeneous partially ordered measure space, for open
intervals. We do not show that it is a box-space in their sense. That would need a unique minimal and a unique maximal
element and closed intervals, and these are not obtained; moreover $\MMp$ is not compact. In the square $[0,1]^2$ with the
product order, $\MM$ is the closed square with the corners $(0,1)$ and $(1,0)$ glued together, and every point of the left
and bottom edges is minimal for $\ll$.
\end{remark}

The next statement is the form of Lemma~\ref{T:prop10-lim} in which the limit is a given similarity $\sigma_{uv}$.

\begin{lemma}[convergence of similarities]\label{H:lem0}
Let $(u_k,v_k)\to(u,v)$ in $\MM\times\MM$ with $V(u,v)>0$. Fix a similarity $\sigma_{uv}$ of $\hJ(u,v)$. Then every subsequence has a further subsequence along which,
for a suitable choice of the similarities $\sigma_{u_kv_k}$ that depends on the subsequence, $\sigma_{u_kv_k}\to\sigma_{uv}$ uniformly on compact subsets of $\hJ(u,v)$ and
$\iota_{u_kv_k}\to\iota_{uv}$ uniformly on each set $\{a\ge t,\ b\ge t\}$, $t>0$.
\end{lemma}

\begin{proof}
For large $k$ we have $V(u_k,v_k)>0$. Fix any choices $\sigma_k=\sigma_{u_kv_k}$, with inverses $\iota_k$. They are
normalised similarities, so they satisfy the Lipschitz bound \ref{sim:N3} and the modulus \ref{sim:N4}, with $V(u_k,v_k)$
in the place of $v$, for arbitrary end points $u_k,v_k\in\MM$. Given a subsequence, Lemma~\ref{T:prop10-lim} gives a
further subsequence and a normalised similarity $\sigma_\infty$ of $\hJ(u,v)$, with inverse $\iota_\infty$, such that
$\sigma_k\to\sigma_\infty$ uniformly on every set $C_j=\{V(u,\cdot)\ge1/j,\ V(\cdot,v)\ge1/j\}$ and
$\iota_k\to\iota_\infty$ uniformly on every set $K_j=\{a\ge1/j,\ b\ge1/j\}$. A compact subset of $\hJ(u,v)$ lies in some
$C_j$, because $V(u,\cdot)$ and $V(\cdot,v)$ are continuous and positive on it, and $\{a\ge t,\ b\ge t\}\subset K_j$ when
$1/j\le t$. By Lemma~\ref{T:prop10-uniq}(b), $\sigma_\infty=\kappa\sigma_{uv}$ for some $\kappa\in K$. The maps
$\kappa^{-1}\sigma_k$ are normalised similarities of the intervals $\hJ(u_k,v_k)$ as well, and along the subsequence
$\kappa^{-1}\sigma_k\to\sigma_{uv}$ uniformly on every $C_j$ and $\iota_k\kappa\to\iota_{uv}$ uniformly on every $K_j$,
because $\kappa$ is an isometry of $\MM$ that maps each $K_j$ onto itself (Lemma~\ref{T:prop10-K}(b)). These are the
suitable choices.
\end{proof}

\subsection{Orbits: minimality and a dichotomy}

\begin{definition}\label{sim:gamma}
Let $\Gamma$ be the pseudogroup of homeomorphisms between open subsets of $\MMp$ that is generated by the maps
\[
\gamma=\iota_{\xi'\zeta'}\circ\kappa\circ\sigma_{\xi\zeta}:\hJ(\xi,\zeta)\to\hJ(\xi',\zeta'),\qquad \kappa\in K,
\]
where $\hJ(\xi,\zeta)$ and $\hJ(\xi',\zeta')$ are intervals of $\MM$. We call these maps the \emph{generators}. The
\emph{orbit} $\Gamma p$ of $p\in\MMp$ is the set of images of $p$ under compositions of generators.
\end{definition}

By Lemma~\ref{sim:super} the intervals are subsets of $\MMp$, and by Lemma~\ref{sim:between} the generators are exactly the
similarities between intervals. A generator takes a point of one interval to the point at the same position of another
interval. The inverse of a generator is a generator, and every $p\in\MMp$ lies in some interval, on which the identity is a
generator. So the orbits are the classes of an equivalence relation on $\MMp$.

\begin{lemma}[composition]\label{T:comp}
For $p\in\MMp$ and every interval $J=\hJ(\xi,\zeta)$, the point $\iota_J(p)$ lies in $\Gamma p$, for every choice of
$\iota_J$. Hence $\sigma_J(O\cap J)=O$ for every orbit $O$: each orbit is itself similar to each of its intersections with
intervals.
\end{lemma}

\begin{proof}
Step 1. There are $x_0,y_0\in\MMp$ with $V(x_0,p)>0$ and $V(p,y_0)>0$. Indeed, by Fubini's theorem
\[
\int V(w,p)\,\dd\lambda(w)=\int_{P_p}a\,\dd\lambda>0 ,
\]
because $a>0$ almost everywhere and $\lambda(P_p)=a(p)>0$. So $V(\cdot,p)>0$ on a set of positive measure, and almost every
point is in $\MMp$. The same argument gives $y_0$.

Step 2. Put $J_0=\hJ(x_0,y_0)$, which contains $p$, $m_0=\sigma_{J_0}(p)$ and $J_1=\hJ(\iota_Jx_0,\iota_Jy_0)$. We show
that $\iota_J(J_0)=J_1$. By \eqref{sim:eq-C1}, $V(\iota_Jx_0,\iota_J\omega)=V(\xi,\zeta)V(x_0,\omega)$ and
$V(\iota_J\omega,\iota_Jy_0)=V(\xi,\zeta)V(\omega,y_0)$ for $\omega\in\MMp$, so $\iota_J(J_0)=J_1\cap J$. Since
$x_0,y_0\in\MMp$, we have $V(\xi,\iota_Jx_0)=a(x_0)V(\xi,\zeta)>0$ and $V(\iota_Jy_0,\zeta)=b(y_0)V(\xi,\zeta)>0$. So for
$q\in J_1$ Lemma~\ref{sim:super} gives $V(\xi,q)>0$ and $V(q,\zeta)>0$, that is, $J_1\subset J$. Also
$V(\iota_Jx_0,\iota_Jy_0)=V(\xi,\zeta)V(x_0,y_0)>0$, so $J_1$ is an interval.

Step 3. The map $\iota_J\circ\iota_{J_0}$ is a similarity of $\MMp$ onto $J_1$. So by Lemma~\ref{sim:between}(b) there is
$\kappa\in K$ with $\iota_J\circ\iota_{J_0}=\iota_{J_1}\circ\kappa$. Then
\[
\iota_J(p)=\iota_J(\iota_{J_0}m_0)=\iota_{J_1}(\kappa m_0)=(\iota_{J_1}\circ\kappa\circ\sigma_{J_0})(p),
\]
which is the image of $p$ under one generator.

Step 4. Let $O$ be an orbit. If $q\in O\cap J$, then $q=\iota_J(\sigma_Jq)$ lies in the orbit of $\sigma_Jq$, so
$\sigma_Jq\in O$. If $p\in O$, then $\iota_Jp\in O\cap J$ and $p=\sigma_J(\iota_Jp)$. So $\sigma_J(O\cap J)=O$.
\end{proof}

\begin{theorem}[minimality]\label{T:thm11}
Every orbit of $\Gamma$ is dense in $\MM$. Consequently every closed $\Gamma$-invariant subset of $\MMp$ is empty or all of
$\MMp$, and every $\Gamma$-invariant function on $\MMp$ that is continuous, or only upper semicontinuous, is constant.
\end{theorem}

\begin{proof}
By Lemma~\ref{T:comp} an orbit meets every interval. By Corollary~\ref{T:cor9} the intervals form a neighbourhood basis at
almost every point of $\MM$, so the closure of an orbit has full measure, and $\MM$ is the support of $\mu$. So the closure
is $\MM$. A non-empty closed invariant subset of $\MMp$ contains an orbit, so it is all of $\MMp$. If $f$ is invariant and
upper semicontinuous and $p\in\MMp$, then $\{f\ge f(p)\}$ is closed in $\MMp$, invariant and not empty, so it is $\MMp$.
This holds for every $p$, so $f$ is constant.
\end{proof}

\begin{theorem}[dichotomy]\label{T:thm12}
Exactly one of the following holds.
\begin{enumerate}[leftmargin=3.2em]
\item[\hT] $\Gamma$ is transitive on $\MMp$: the space is locally homogeneous under similarities of intervals.
\item[\textup{(M)}] Every orbit of $\Gamma$ is a dense meagre $F_\sigma$ subset of $\MMp$. There are then uncountably many
orbits.
\end{enumerate}
\end{theorem}

\begin{proof}
Step 1 (the one-step relation is $\sigma$-compact). Let $T$ and $\Sigma$ be as in Proposition~\ref{T:prop10}(3). The set
$T$ is an open subset of the compact metric space $\MM^3$, so it is locally compact, second countable and
$\sigma$-compact, and so is $T\times T$. The space $\MMp/K$ is Hausdorff and $\Sigma$ is continuous, so
\[
E=\{(t,t')\in T\times T:\Sigma(t)=\Sigma(t')\}
\]
is closed in $T\times T$, hence $\sigma$-compact. For $t=(\xi,p,\zeta)$ and $t'=(\xi',q,\zeta')$ the equation
$\Sigma(t)=\Sigma(t')$ says that $\sigma_{\xi'\zeta'}(q)=\theta\sigma_{\xi\zeta}(p)$ for some $\theta\in K$, that is,
$q=\gamma(p)$ for the generator $\gamma=\iota_{\xi'\zeta'}\theta\sigma_{\xi\zeta}$. So the one-step relation
\[
R_1=\{(p,q):q=\gamma(p)\text{ for a generator }\gamma\}
\]
is the image of $E$ under the continuous map $(t,t')\mapsto(p,q)$, and it is $\sigma$-compact. It is symmetric, and it is
reflexive on $\MMp$.

Step 2 (the orbits are $\sigma$-compact). Let $R=\bigcup_iA_i$ and $S=\bigcup_jB_j$ be $\sigma$-compact relations on
$\MMp$, with $A_i$ and $B_j$ compact. Then
\[
S\circ R=\bigcup_{i,j}\pr_{13}\{(p,q,r):(p,q)\in A_i,\ (q,r)\in B_j\},
\]
and each set in braces is a closed subset of the compact set $\pr_1(A_i)\times\pr_2(A_i)\times\pr_2(B_j)$. So $S\circ R$ is
$\sigma$-compact. Hence every iterate $R_1^n$, and the orbit relation $R=\bigcup_nR_1^n$, is $\sigma$-compact. The orbit of
$p$ is $\pr_2(R\cap(\{p\}\times\MMp))$, which is a countable union of compact sets. So every orbit is an $F_\sigma$ set.

Step 3 (the dichotomy). The space $\MMp$ is an open subset of a compact metric space, so it is a Baire space. Suppose that
some orbit $O$ is not meagre. Then one of its countably many compact pieces has an interior point, so $O$ contains a
non-empty open set $W$. Every $q\in O$ is $g(w)$ for some $w\in W$ and some composition $g$ of generators, which is a
homeomorphism between open sets; so $q$ is an interior point of $O$. So $O$ is open. Every other orbit is dense by
Theorem~\ref{T:thm11} and would meet $O$, so there is no other orbit, and $O=\MMp$. This is \hT.

If all orbits are meagre, they are dense by Theorem~\ref{T:thm11}, and countably many of them cannot cover the Baire space
$\MMp$. This is (M). The two cases exclude each other, because in case \hT\ the only orbit is $\MMp$, which is not meagre in
itself.
\end{proof}

We use \hT\ as the name of the hypothesis that $\Gamma$ is transitive on $\MMp$. Axiom~\AxP\ enters
Theorems~\ref{T:thm11} and~\ref{T:thm12} through Corollary~\ref{T:cor9}.

\subsection{Facts that hold at every point of the completion}

The statements of Section~\ref{sec:completion} on the order, on the clock and on pasts are stated for good points or almost
everywhere. We now extend them to all points of $\MM$. Nothing in this subsection assumes \hT. Put $\tau=V^{1/d}$.

\begin{lemma}[no \hT]\label{E:lem1}
Let $\xi,\eta,\zeta\in\MM$.
\begin{enumerate}[label=\textup{(\alph*)},leftmargin=2.6em]
\item If $\xi\ll\eta$ then $P_\xi\le P_\eta$ and $Q_\eta\le Q_\xi$ almost everywhere.
\item If $\xi\ll\eta\ll\zeta$ then $V(\xi,\zeta)\ge V(\xi,\eta)+V(\eta,\zeta)$, and even
$\tau(\xi,\zeta)\ge\tau(\xi,\eta)+\tau(\eta,\zeta)$. So $\ll$ is a strict partial order on $\MM$.
\item $\hz:=(0,1)$ and $\ho:=(1,0)$ belong to $\MM$, $V(\hz,\xi)=a(\xi)$, $V(\xi,\ho)=b(\xi)$, and $\MMp=\hJ(\hz,\ho)$.
\item $\one_{\hJ(\xi,\zeta)}=Q_\xi\cdot P_\zeta$ almost everywhere, where $\hJ(\xi,\zeta)$ is read as a subset of $M$
through $\Phi$.
\item If $V(\xi,p)>0$ for $\xi,p,r\in\MM$, then
\[
\lambda(P_p\setminus P_r)\le\frac{F(\eta_1/V(\xi,p))}{V(\xi,p)},\qquad
\eta_1=\lambda\bigl((P_p\setminus P_r)\cap Q_\xi\bigr).
\]
In particular, if the past of $p$ inside the future of $\xi$ is contained in the past of $r$, then $P_p\le P_r$. Dually
for futures, with $F'$.
\end{enumerate}
\end{lemma}

\begin{proof}
The points of $G'$ are dense in $\MM$, $V$ is continuous, and for $p,q\in G'$ the relation $p\ll q$ implies $p\prec q$
(Corollary~\ref{T:cor7}(2)).

(a) Take $p_k,q_k\in G'$ with $p_k\to\xi$ and $q_k\to\eta$. Eventually $V(p_k,q_k)>0$, so $p_k\prec q_k$, and
$\past(p_k)\subset\past(q_k)$ and $\fut(q_k)\subset\fut(p_k)$ by transitivity. Pass to the $L^1$-limit.

(b) The first inequality is Lemma~\ref{sim:super}: for $p\prec q\prec r$ in $G'$ the intervals $(p,q)$ and $(q,r)$ are
disjoint subsets of $(p,r)$, and one passes to the limit. The clock inequality holds for almost every triple
$x\prec z\prec y$ in $M$ with $V(x,z)>0$ and $V(z,y)>0$, by \cite[Theorem~3.2(C4)]{P} and Fubini's theorem. Such triples
are dense in the open set $\{(\xi,\eta,\zeta):\xi\ll\eta\ll\zeta\}$ of $\MM^3$, because $\MM^3$ is the support of
$\mu\times\mu\times\mu$, and both sides of the inequality are continuous. So it holds on all of this set. The relation
$\ll$ is transitive by the first inequality. It is irreflexive, because $V(\xi,\xi)=\lambda(Q_\xi\cap P_\xi)=0$: past and
future of a good point are disjoint, and this passes to the limit.

(c) By \ref{T:D3}, $e(\varepsilon)>0$ for every $\varepsilon\in(0,1)$, so there are points of $G'$ with $b>1-\varepsilon$.
Since past and future are disjoint, such a point has $a<\varepsilon$, so its distance to the pair $(0,1)$ is less than
$2\varepsilon$. As $\MM$ is closed, $\hz\in\MM$. Dually $\ho\in\MM$. Then $V(\hz,\xi)=\lambda(1\cdot P_\xi)=a(\xi)$ and
$V(\xi,\ho)=\lambda(Q_\xi\cdot1)=b(\xi)$, and so $\MMp=\hJ(\hz,\ho)$.

(d) We show that $\{w:V(\xi,w)>0\}=Q_\xi$ up to a null set. Let $p_k\in G'$ with $p_k\to\xi$. For $w\in G'$ with
$V(\xi,w)>0$ we get $V(p_k,w)>0$ and so $p_k\prec w$ for large $k$, that is, $\one_{\fut(p_k)}(w)=1$. Along a subsequence
$\one_{\fut(p_k)}\to Q_\xi$ almost everywhere. So $\{w:V(\xi,w)>0\}\subset Q_\xi$ up to a null set. Both sets have
measure $b(\xi)$. This is trivial if $b(\xi)=0$. If $b(\xi)>0$, then the first set is $\hJ(\xi,\ho)$ up to the null set
$\{b=0\}$, and $\mu(\hJ(\xi,\ho))=V(\xi,\ho)=b(\xi)$ by Proposition~\ref{T:prop10}(2) (compare the total masses); this is also part of
Lemma~\ref{A:lemA}. In the same way $\{w:V(w,\zeta)>0\}=P_\zeta$ up to a null set. Multiply.

(e) First let $p,r\in G'$ and let $x\in M$ be any point with $V(x,p)>0$. Put
$\eta_1=\lambda((\past(p)\setminus\past(r))\cap\fut(x))$. The proof of Theorem~\ref{T:thm3} bounds the two sets
$\past(p)\setminus\past(r)$ and $\past(r)\setminus\past(p)$ separately, and we repeat the first half. Let
$w\in\past(p)\setminus\past(r)$ and $A_w=\fut(w)\cap\fut(x)\cap\past(p)$. No $u\in A_w$ is below $r$, since otherwise
$w\prec u\prec r$. So $A_w\subset(\past(p)\setminus\past(r))\cap\fut(x)$ and $\lambda(A_w)\le\eta_1$. By
Lemma~\ref{T:lem2},
\[
\lambda(\past(p)\setminus\past(r))\le\frac{a(p)^2F(\eta_1/a(p))}{V(x,p)}\le\frac{F(\eta_1/V(x,p))}{V(x,p)} ,
\]
because $V(x,p)\le a(p)\le1$ and $F$ is non-decreasing. This used neither $V(x,r)>0$ nor the other difference.

For general $\xi,p,r\in\MM$ with $V(\xi,p)>0$ take $x_k\to\xi$, $p_k\to p$, $r_k\to r$ in $G'$. The left side, the number
$\eta_1$ and the volume $V(x_k,p_k)$ converge to their values at $(\xi,p,r)$. The function $F$ is non-decreasing and
right-continuous, so $\limsup_kF(s_k)\le F(s)$ when $s_k\to s$. So the inequality passes to the limit. The last claim is the
case $\eta_1=0$, because $F(0)=0$. The dual statement is proved in the same way, with the dual half of
Theorem~\ref{T:thm3}.
\end{proof}

\begin{lemma}[restriction; no \hT]\label{E:lem2}
Let $g$ be a composition of generators of $\Gamma$ with domain $U$, and let $x\ll y$ be points of $U$ with
$\hJ(x,y)\subset U$. Then $g(\hJ(x,y))=\hJ(gx,gy)$, and $g|_{\hJ(x,y)}$ is a similarity; it equals
$\iota_{gx,gy}\circ\kappa\circ\sigma_{xy}$ for some $\kappa\in K$. All pairs $p,q\in U$ satisfy $V(gp,gq)=c(g)V(p,q)$ with
one constant $c(g)$.

The same holds when one end point of the interval is the end point of the domain: for a similarity
$s:\MMp\to\hJ(\hz,y)$ and $z\in\MMp$ we have $s(\hJ(\hz,z))=\hJ(\hz,sz)$. More generally, if
$g:\hJ(x,y)\to\hJ(x',y')$ is a similarity between intervals and $v\in\hJ(x,y)$, then
$g(\hJ(x,v))=\hJ(x',gv)$ and $g(\hJ(v,y))=\hJ(gv,y')$.
\end{lemma}

\begin{proof}
First let $g=\gamma:\hJ(\xi,\zeta)\to\hJ(\xi',\zeta')$ be one generator, and $x\ll y$ in $\hJ(\xi,\zeta)$. It is a
bijection that multiplies $V$ by a constant, so $\gamma$ maps $\hJ(x,y)\subset\hJ(\xi,\zeta)$ onto
\[
\{q\in\hJ(\xi',\zeta'):V(\gamma x,q)>0,\ V(q,\gamma y)>0\},
\]
and this is $\hJ(\gamma x,\gamma y)$, because $\hJ(\gamma x,\gamma y)\subset\hJ(\xi',\zeta')$ by Lemma~\ref{E:lem1}(b). The
restriction of $\gamma$ to $\hJ(x,y)$ is a homeomorphism that scales $V$ and $\mu$, so it is a similarity onto
$\hJ(\gamma x,\gamma y)$, and it has the stated form by Lemma~\ref{sim:between}(b): the map
$\sigma_{\gamma x,\gamma y}\circ\gamma\circ\iota_{xy}$ is a homeomorphism of $\MMp$ that preserves $\mu$ and $V$, hence
$\delta$, and extends to an element of $K$. For a composition argue by induction on the number of generators. If
$g=\gamma\circ g_1$, then $\hJ(x,y)$ lies in the domain of $g_1$, so $g_1(\hJ(x,y))=\hJ(g_1x,g_1y)$, and this interval and
its end points lie in the domain of $\gamma$. The constant $c(g)$ is the product of the scales of the generators.

For the second part let $g:\hJ(x,y)\to\hJ(x',y')$ be a similarity and $v\in\hJ(x,y)$. By transitivity of $\ll$,
$\hJ(x,v)=\{p\in\hJ(x,y):V(p,v)>0\}$, and
$g$ maps this set onto $\{q\in\hJ(x',y'):V(q,gv)>0\}$, which is $\hJ(x',gv)$ by transitivity again. The other equation is
dual. The statement on $s$ is the case $x=\hz$, $y=\ho$, $x'=\hz$, since $\MMp=\hJ(\hz,\ho)$.
\end{proof}

\begin{lemma}[central arcs; no \hT]\label{E:lem3}
\begin{enumerate}[label=\textup{(\alph*)},leftmargin=2.6em]
\item For every $t\in(0,1)$ there is $z\in\MM$ with $a(z)=t^d$ and $b(z)=(1-t)^d$.
\item There is a continuous map $c_0:[0,1]\to\MM$ with $c_0(0)=\hz$, $c_0(1)=\ho$, and $c_0(s)\ll c_0(t)$ and
$V(c_0(s),c_0(t))=(t-s)^d$ for $s<t$. For every such map, which we call a \emph{$\hz$--$\ho$ geodesic}, we have
$a(c_0(t))=t^d$, $b(c_0(t))=(1-t)^d$ and
\begin{equation}\label{E:eq-21}
\delta(c_0(s),c_0(t))=t^d-s^d+(1-s)^d-(1-t)^d\qquad(s<t).
\end{equation}
\item $e(\varepsilon)=\lambda\{a>1-\varepsilon\}\ge(\varepsilon/d)^d$ for $\varepsilon\in(0,1)$. Hence the upper box
dimension of $(\MM,\delta)$ is at most $2d+2$.
\item For every $p\in\MMp$: $c_0(t)\ll p$ for all small $t>0$, and $p\ll c_0(t)$ for all $t<1$ near $1$. So any two points
of $\MMp$ have a common lower bound and a common upper bound in $\MMp$.
\item For $x\ll y$ in $\MM$ the map $c=\iota_{xy}\circ c_0:(0,1)\to\hJ(x,y)$ is continuous and increasing for $\ll$, with
$V(x,c(t))=t^dV(x,y)$ and $V(c(t),y)=(1-t)^dV(x,y)$.
\end{enumerate}
\end{lemma}

\begin{proof}
(a) By \cite[Theorem~3.2(C5)]{P}, which is a property of the law and so holds in $M$, for every $\varepsilon>0$ there is a
point $z_\varepsilon\in G'$ with $a(z_\varepsilon)^{1/d}>t-\varepsilon$ and $b(z_\varepsilon)^{1/d}>1-t-\varepsilon$. A
limit point $z$ as $\varepsilon\to0$ has $a(z)^{1/d}\ge t$ and $b(z)^{1/d}\ge1-t$. Both are positive, so
$\hz\ll z\ll\ho$, and $a(z)^{1/d}+b(z)^{1/d}\le\tau(\hz,\ho)=1$ by Lemma~\ref{E:lem1}(b),(c). So both are equalities.

(b) Put $z_0=\hz$, $z_1=\ho$ and let $z_{1/2}$ be the point of (a) for $t=\tfrac12$. If $z_s\ll z_t$ are consecutive points
already defined, insert $z_{(s+t)/2}=\iota_{z_sz_t}(z_{1/2})$ between them. By \eqref{sim:eq-C1} its clock distances to
$z_s$ and $z_t$ are half of $\tau(z_s,z_t)$. This defines $z_t$ for dyadic $t\in[0,1]$, with $\tau$ equal to $2^{-k}$ on
consecutive points of level $k$. For dyadic $s<t$, Lemma~\ref{E:lem1}(b) gives
\[
\tau(z_s,z_t)\ge t-s,\qquad\tau(\hz,z_s)\ge s,\qquad\tau(z_t,\ho)\ge1-t
\]
(the second for $s>0$, the third for $t<1$), and the three numbers add up to at most $\tau(\hz,\ho)=1$. So all are
equalities, and $a(z_t)=t^d$, $b(z_t)=(1-t)^d$. By Lemma~\ref{E:lem1}(a) the pasts increase and the futures decrease along
the chain, so
\[
\delta(z_s,z_t)=a(z_t)-a(z_s)+b(z_s)-b(z_t)=t^d-s^d+(1-s)^d-(1-t)^d .
\]
So $t\mapsto z_t$ is uniformly continuous on the dyadic numbers and extends to a continuous map $c_0:[0,1]\to\MM$. By the
continuity of $V$, $V(c_0(s),c_0(t))=(t-s)^d$ for all $s<t$, and so $c_0(s)\ll c_0(t)$. For any map with these properties
$a(c_0(t))=V(\hz,c_0(t))=t^d$ and $b(c_0(t))=V(c_0(t),\ho)=(1-t)^d$, and the same computation gives \eqref{E:eq-21}.

(c) Let $z=c_0(t)$ with $t^d=1-\varepsilon$. Every $w$ with $z\ll w$ has $a(w)\ge a(z)+V(z,w)>1-\varepsilon$ by
Lemma~\ref{E:lem1}(b), applied to $\hz\ll z\ll w$. By Lemma~\ref{E:lem1}(d),
\[
\mu\{w:z\ll w\}=b(z)=\bigl(1-(1-\varepsilon)^{1/d}\bigr)^d\ge(\varepsilon/d)^d ,
\]
where the last step uses $(1-\varepsilon)^{1/d}\le1-\varepsilon/d$, which holds because $d\ge1$. So
$e(\varepsilon)\ge(\varepsilon/d)^d$. In Theorem~\ref{T:thm5} the number $\theta=(\varepsilon/2)e(\varepsilon/2)$ is then
at least $(\varepsilon/2)(\varepsilon/2d)^d$. So the pasts of the good points are covered by
$O(\varepsilon^{-(d+1)}\log(1/\varepsilon))$ balls of radius $\varepsilon$, and the futures likewise. Products of these
balls cover $\Phi(G)$, where $G$ is the set of good points, and $\MM$ lies in its closure. So the upper box dimension of
$(\MM,\delta)$ is at most $2(d+1)$.

(d) $V(c_0(t),p)\to V(\hz,p)=a(p)>0$ as $t\to0$, and $V(p,c_0(t))\to V(p,\ho)=b(p)>0$ as $t\to1$. For $0<t<1$ the point
$c_0(t)$ lies in $\MMp$. So for two points $p,q\in\MMp$ the point $c_0(t)$ is a common lower bound in $\MMp$ when $t>0$ is
small, and a common upper bound when $t<1$ is near $1$.

(e) For $0<t<1$ we have $c_0(t)\in\MMp$, so $c$ is defined, and it is continuous. By \eqref{sim:eq-C1},
$V(c(s),c(t))=V(x,y)(t-s)^d>0$ for $s<t$, $V(x,c(t))=a(c_0(t))V(x,y)=t^dV(x,y)$ and
$V(c(t),y)=b(c_0(t))V(x,y)=(1-t)^dV(x,y)$.
\end{proof}

We fix one $\hz$--$\ho$ geodesic and call it $c_0$. It is not claimed to be unique at this point, and nothing in this
section uses uniqueness.

\section{Geodesics, regular points and the consequences of transitivity}\label{sec:trans}

Throughout this section $D$ is the law of a self-similar space that satisfies Axiom~\AxP, $d$ is its dimension,
$M$ is the canonical model and $\MM$ is its compact completion with the metric $\delta$. A point $\xi\in\MM$ is a pair
$(P_\xi,Q_\xi)$ of indicator functions, its past and its future, and
\[
a(\xi)=\lambda(P_\xi),\qquad b(\xi)=\lambda(Q_\xi),\qquad V(\xi,\zeta)=\lambda(Q_\xi\cap P_\zeta),
\qquad \xi\ll\zeta\iff V(\xi,\zeta)>0 .
\]
We do not distinguish between an indicator function and its set, $P_\xi\le P_\zeta$ means that the inequality holds
almost everywhere, and we write $\lambda$ also for the image $\mu$ of $\lambda$ on $\MM$. We put
$K=\Aut(M)$ and $\tau=V^{1/d}$, and $\sigma_{\xi\zeta}:\hJ(\xi,\zeta)\to\MMp$ is the similarity of
Proposition~\ref{T:prop10}(2), which is unique up to $K$, with inverse $\iota_{\xi\zeta}$. For an interval
$J=\hJ(\xi,\zeta)$ we also write $\sigma_J$ and $\iota_J$. Elements of $K$ are denoted by $\kappa$.
As before, $\Gamma$ is the pseudogroup generated by the maps $\iota_{\xi'\zeta'}\circ\kappa\circ\sigma_{\xi\zeta}$.

Hypothesis \hT\ is the first alternative of Theorem~\ref{T:thm12}: $\Gamma$ is transitive on $\MMp$. Each statement
below says whether it assumes \hT. No other hypothesis is used unless it is named.

Every statement has a dual, obtained by reversing the order. The reversed space is again self-similar and satisfies
Axiom~\AxP, its completion is $\MM$ with $P$ and $Q$, $a$ and $b$, $\hz$ and $\ho$ exchanged, and \hT\ holds for it if
and only if it holds for the given space.

\subsection{Corners, the clock and regular points}\label{sec:trans-regular}

\begin{lemma}[corners; no \hT]\label{H:lem1}
The pairs of functions $\hz=(0,1)$ and $\ho=(1,0)$ are points of $\MM$. The point $\hz$ is the only point of $\MM$
with $b=1$, and $\ho$ is the only one with $a=1$. Moreover $V(\hz,\xi)=a(\xi)$ and $V(\xi,\ho)=b(\xi)$ for all
$\xi\in\MM$, and $\MMp=\hJ(\hz,\ho)$.
\end{lemma}

\begin{proof}
By \ref{T:D3} the set $\{b>1-\varepsilon\}$ has positive measure for every
$\varepsilon>0$. So there are good points $p_n$ with $\Phi(p_n)\in\MM$ and $b(p_n)\to1$, where
$\Phi(p)=(\one_{\past(p)},\one_{\fut(p)})$. Past and future of a good point are
disjoint, so $a\le1-b$ on good points and, by continuity, on $\MM$. Hence
\[
\|\Phi(p_n)-(0,1)\|=a(p_n)+1-b(p_n)\longrightarrow0 ,
\]
and $\MM$ is closed, so $\hz\in\MM$. If $b(\xi)=1$, then $Q_\xi=1$ almost everywhere and $a(\xi)=0$, so $P_\xi=0$ and
$\xi=\hz$. The claims on $\ho$ are dual. The two formulas are $V(\hz,\xi)=\lambda(1\cdot P_\xi)$ and
$V(\xi,\ho)=\lambda(Q_\xi\cdot1)$, and they give $\MMp=\{a>0,\,b>0\}=\hJ(\hz,\ho)$.
\end{proof}

\begin{lemma}[the clock on $\MM$; geodesic points; no \hT]\label{H:lem2}
\begin{enumerate}[label=\textup{(\arabic*)},leftmargin=2.6em]
\item For all $\xi,p,\zeta\in\MM$ with $\xi\ll p\ll\zeta$,
\[
\tau(\xi,\zeta)\ge\tau(\xi,p)+\tau(p,\zeta).
\]
In particular $a^{1/d}+b^{1/d}\le1$ on $\MM$, and $\ll$ is transitive. If $\xi\ll\zeta$, then $P_\xi\le P_\zeta$ and
$Q_\zeta\le Q_\xi$ almost everywhere, so
\[
\delta(\xi,\zeta)=a(\zeta)-a(\xi)+b(\xi)-b(\zeta).
\]
\item For $\xi\ll\zeta$ and $t\in(0,1)$ the set
\[
G_t(\xi,\zeta)=\{p\in\MM:\ V(\xi,p)=t^dV(\xi,\zeta),\ V(p,\zeta)=(1-t)^dV(\xi,\zeta)\}
\]
is compact and not empty.
\end{enumerate}
\end{lemma}

\begin{proof}
(1) For good points, $V(x,z)>0$ and $V(z,y)>0$ imply $x\prec z\prec y$ by Corollary~\ref{T:cor7}(2), and then
$V(x,y)\ge V(x,z)>0$. Almost every pair with $V>0$ is typical, and for a typical pair $(x,y)$ the inequality holds for
almost every $z$ in the interval, by \cite[Theorem~3.2(C4)]{P}. By Fubini's theorem the inequality holds for
$\lambda^3$-almost every triple of the open set
\[
O=\{(\xi,p,\zeta):V(\xi,p)>0,\ V(p,\zeta)>0\}\subset\MM^3 .
\]
The support of $\lambda^3$ is $\MM^3$, so a set of full measure is dense in $O$, and both sides of the inequality are
continuous. So it holds on all of $O$. In particular $\xi\ll p\ll\zeta$ implies $V(\xi,\zeta)>0$, so $\ll$ is transitive.
With $\xi=\hz$, $\zeta=\ho$ and Lemma~\ref{H:lem1} we get $a^{1/d}+b^{1/d}\le1$ on $\MMp$, and this is trivial where
$a=0$ or $b=0$.

For the inclusions choose good points $x_n\to\xi$ and $y_n\to\zeta$. Then $V(x_n,y_n)>0$ for large $n$, so
$x_n\prec y_n$, and therefore $\one_{\past(x_n)}\le\one_{\past(y_n)}$ and
$\one_{\fut(y_n)}\le\one_{\fut(x_n)}$. These inequalities pass to the $L^1$-limit. The formula for
$\delta$ follows, because $\delta(\xi,\zeta)=\|P_\zeta-P_\xi\|_1+\|Q_\xi-Q_\zeta\|_1$.

(2) First let $\xi=\hz$ and $\zeta=\ho$. By \cite[Theorem~3.2(C5)]{P}, for every $\varepsilon>0$ there is a good point
$p_\varepsilon$, which we may take in $\MM$, with $a(p_\varepsilon)^{1/d}>t-\varepsilon$ and
$b(p_\varepsilon)^{1/d}>1-t-\varepsilon$. A limit point $p$ of the $p_\varepsilon$ as $\varepsilon\to0$ has
$a(p)^{1/d}\ge t$ and $b(p)^{1/d}\ge1-t$, and by (1) both are equalities. So $p\in G_t(\hz,\ho)$. In general apply
$\iota_{\xi\zeta}$ to such a point and use the formulas of Proposition~\ref{T:prop10}(2). The set $G_t(\xi,\zeta)$ is
closed in the compact space $\MM$, because $V$ is continuous.
\end{proof}

\begin{lemma}[regular points; no \hT]\label{H:lem3}
Call $p\in\MMp$ \textup{regular} if $p$ is a limit of points $u\ll p$ and a limit of points $v\gg p$. Let $R$ be the set
of regular points.
\begin{enumerate}[label=\textup{(\arabic*)},leftmargin=2.6em]
\item $R$ has full measure and is a dense $G_\delta$ in $\MMp$.
\item $p\in R$ if and only if the intervals that contain $p$ form a neighbourhood basis at $p$. These intervals can be
taken with end points in $\MMp$.
\item $R$ is $\Gamma$-invariant, and $\sigma_J(p)\in R$ for every interval $J\ni p$ with $p\in R$.
\end{enumerate}
\end{lemma}

\begin{proof}
(1) By Proposition~\ref{T:prop8}(3) and its dual, for almost every $z$ and every $\varepsilon>0$ the sets of points
$x\prec z$ with $\delta(x,z)<\varepsilon$ and of points $y\succ z$ with $\delta(y,z)<\varepsilon$ have positive measure,
and almost every $x\prec z$ has $V(x,z)>0$, likewise for $y$. So $R$ has full measure. Next,
$R=\bigcap_n(A_n\cap B_n)$ with
\[
A_n=\{p\in\MMp:\ \text{there is }u\in\MM\text{ with }V(u,p)>0,\ \delta(u,p)<1/n\},
\]
which is a projection of an open set and hence open, and with $B_n$ defined in the same way with $V(p,u)>0$. So $R$ is a
$G_\delta$. A set of full measure is dense in the open set $\MMp$, because $\MM$ is the support of the measure.

(2) Let $u\ll p\ll v$. For $w\in\hJ(u,v)$ Lemma~\ref{H:lem2}(1) gives $P_u\le P_w\le P_v$ and $Q_v\le Q_w\le Q_u$, and
the same holds for $p$. So
\[
\delta(w,p)\le\delta(u,v)\le\delta(u,p)+\delta(p,v),
\]
and this is small for suitable $u,v$ when $p\in R$. Intervals are open, so they form a neighbourhood basis at $p$.
Points $u\ll p$ close to $p$ have $a(u)>0$, by continuity of $a$, and $b(u)\ge b(p)>0$, so they lie in $\MMp$; the same
holds for points $v\gg p$ close to $p$. Conversely, suppose that the intervals that contain $p$ form a neighbourhood
basis at $p$. Let $\varepsilon>0$ and let $p\in\hJ(u,v)$, where the diameter of $\hJ(u,v)$ is less than $\varepsilon$.
The set $\hJ(u,p)$ is open and not empty, and any $w$ in it has $w\ll p$ and, by transitivity, $w\in\hJ(u,v)$. So
$\delta(w,p)<\varepsilon$. The same argument applies above $p$. So $p\in R$.

(3) A generator $g:J\to J'$ of $\Gamma$ is a homeomorphism that multiplies $V$ by a constant, so it preserves $\ll$ on
$J$. If $u_n\ll p$ and $u_n\to p\in J$, then $u_n\in J$ for large $n$, and $g(u_n)\ll g(p)$ and $g(u_n)\to g(p)$. The same
holds for points above $p$. So $g(p)\in R$ if $p\in R$. The last claim holds because $\sigma_J$ is also a homeomorphism
between open sets that multiplies $V$ by a constant.
\end{proof}

Axiom~\AxP\ enters Lemma~\ref{H:lem3}(1) through Proposition~\ref{T:prop8}.

\begin{lemma}[maximising arcs; connectedness; no \hT]\label{H:lem4}
\begin{enumerate}[label=\textup{(\arabic*)},leftmargin=2.6em]
\item There is a continuous injective map $m:[0,1]\to\MM$ with $m_0=\hz$, $m_1=\ho$ and $V(m_s,m_t)=(t-s)^d$ for $s<t$.
\item Let $m$ be a map as in \textup{(1)}. For $\xi\ll\zeta$ put $\gamma_t=\iota_{\xi\zeta}(m_t)$, $0<t<1$. Then
$\gamma$ is continuous,
\begin{align*}
V(\gamma_s,\gamma_t)&=(t-s)^dV(\xi,\zeta)\quad(s<t),\\
V(\xi,\gamma_t)&=t^dV(\xi,\zeta),\qquad V(\gamma_t,\zeta)=(1-t)^dV(\xi,\zeta).
\end{align*}
If $\xi\in R$, then $\gamma_t\to\xi$ as $t\to0$. If $\zeta\in R$, then $\gamma_t\to\zeta$ as $t\to1$.
\item Any two points of $R$ are joined by an arc in $\MMp$. Hence $\MMp$ is connected, it is locally connected at every
point of $R$, and the set $\mathcal{J}_+=\{(u,v)\in\MMp\times\MMp:u\ll v\}$ is connected.
\end{enumerate}
\end{lemma}

\begin{proof}
(1) We define $m$ on the dyadic numbers. Put $m_0=\hz$ and $m_1=\ho$. If the points $m_{k/2^n}$ are defined with
$V(m_{j/2^n},m_{k/2^n})=((k-j)/2^n)^d$ for $j<k$, choose
\[
m_{(2k+1)/2^{n+1}}\in G_{1/2}\bigl(m_{k/2^n},m_{(k+1)/2^n}\bigr),
\]
which is possible by Lemma~\ref{H:lem2}(2). Then $\tau=2^{-(n+1)}$ for consecutive points of level $n+1$. For two points
$u,v$ of level $n+1$ with indices $i<j$, Lemma~\ref{H:lem2}(1) applied along the chain gives
\[
\tau(u,v)\ge\frac{j-i}{2^{n+1}},\qquad \tau(\hz,u)\ge\frac{i}{2^{n+1}},\qquad \tau(v,\ho)\ge1-\frac{j}{2^{n+1}},
\]
and $\tau(\hz,u)+\tau(u,v)+\tau(v,\ho)\le1$. (If $u=\hz$ or $v=\ho$, the corresponding term is absent.) So all three are
equalities, and the construction continues. By Lemma~\ref{H:lem1} and Lemma~\ref{H:lem2}(1), for dyadic $s<t$,
\[
\delta(m_s,m_t)=t^d-s^d+(1-s)^d-(1-t)^d .
\]
So $m$ is uniformly continuous on the dyadic numbers and extends continuously to $[0,1]$, because $\MM$ is complete. The
formula for $V$ extends by continuity, and $a(m_t)=t^d$ makes $m$ injective.

(2) The map $\gamma$ is continuous as a composition, and the formulas are those of Proposition~\ref{T:prop10}(2). Let
$\xi\in R$, and let $p_n\gg\xi$ with $p_n\to\xi$. Then $V(p_n,\zeta)\to V(\xi,\zeta)>0$, so
$p_n\in\hJ(\xi,\zeta)$ for large $n$, say $p_n=\iota_{\xi\zeta}(z_n)$ with $z_n\in\MMp$, so $a(z_n)>0$. Fix such an $n$.
As $t\to0$, $V(m_t,z_n)\to V(\hz,z_n)=a(z_n)>0$, so $m_t\ll z_n$ and $\gamma_t\ll p_n$ for small $t$. By
Lemma~\ref{H:lem2}(1), $P_\xi\le P_{\gamma_t}\le P_{p_n}$ and $Q_{p_n}\le Q_{\gamma_t}\le Q_\xi$, so
$\delta(\gamma_t,\xi)\le\delta(p_n,\xi)$ for small $t$. Since $\delta(p_n,\xi)\to0$, $\gamma_t\to\xi$. The other end is
dual.

(3) \emph{Step 1: arcs.} Let $p,p'\in R$ and $0<\varepsilon<\min(b(p),b(p'))$. By \ref{T:D3} and
Lemma~\ref{H:lem3}(1) there is $y\in R$ with $a(y)>1-\varepsilon$. Then
\[
V(p,y)=\lambda(Q_p\cap P_y)\ge b(p)+a(y)-1>0 ,
\]
and likewise for $p'$. The map $\gamma$ of (2) from $p$ to $y$, with its end points added, is continuous on $[0,1]$, and
its points have $a\ge a(p)>0$ and $b\ge b(y)>0$, so they lie in $\MMp$. Join $p'$ to $y$ in the same way. So $p$ and $p'$
are joined by a path in $\MMp$, and hence by an arc, because a path between two points of a Hausdorff space contains
an arc between them.

\emph{Step 2: $\MMp$.} By Step 1, $R$ lies in one path component of $\MMp$, and $R$ is dense in $\MMp$. So $\MMp$ is the
closure in $\MMp$ of a connected set, and it is connected. An interval with end points in $\MMp$ is homeomorphic to
$\MMp$, hence connected, and such intervals form a neighbourhood basis at the points of $R$ by Lemma~\ref{H:lem3}(2).

\emph{Step 3: $\mathcal{J}_+$.} Let $(u,v),(u',v')\in\mathcal{J}_+$ with all four points in $R$. As in Step 1 there is
$y\in R$ with $a(y)>1-\min(b(u),b(u'))$, so $y\gg u$ and $y\gg u'$. The homeomorphism $\sigma_{u\ho}$ maps
$R\cap\hJ(u,\ho)$ into $R$ by Lemma~\ref{H:lem3}(3), so by Step 1 the points $v$ and $y$ are joined by an arc $c$ in
$\hJ(u,\ho)$, and $\{u\}\times c\subset\mathcal{J}_+$. In the same way $u$ and $u'$ are joined by an arc $c'$ in
$\hJ(\hz,y)$, so $c'\times\{y\}\subset\mathcal{J}_+$, and $y$ and $v'$ are joined by an arc $c''$ in $\hJ(u',\ho)$, so
$\{u'\}\times c''\subset\mathcal{J}_+$. So $(u,v)$ and $(u',v')$ lie in one path component of $\mathcal{J}_+$. The pairs
with both entries in $R$ have full measure, so they are dense in the open set $\mathcal{J}_+$. So $\mathcal{J}_+$ is
connected.
\end{proof}

The map $c_0$ of Lemma~\ref{E:lem3}(b) is a map as in Lemma~\ref{H:lem4}(1), so part (2) applies to it.

Let $\mathcal{J}^\circ$ be the set of the intervals $\hJ(u,v)$ with $u,v\in\MMp$, together with $\MMp=\hJ(\hz,\ho)$
itself.

\begin{lemma}[sub-intervals; no \hT]\label{H:lem5}
\begin{enumerate}[label=\textup{(\arabic*)},leftmargin=2.6em]
\item Let $g:J\to J'$ be a generator of $\Gamma$ and let $I=\hJ(u,v)\subset J$ with $u,v\in J$ and $u\ll v$. Then
$g(I)=\hJ(gu,gv)$ and $g|_I=\iota_{g(I)}\circ\kappa\circ\sigma_I$ for some $\kappa\in K$. The same holds for $g=\iota_J$
and for $g\in K$. Consequently $\kappa(p)\in\Gamma p$ for $\kappa\in K$ and $p\in\MMp$, so the orbits of $\Gamma$ are
$K$-invariant.
\item Every point of an interval lies in a sub-interval that belongs to $\mathcal{J}^\circ$, and the pseudogroup
generated by the similarities between intervals of $\mathcal{J}^\circ$ has the same orbits as $\Gamma$.
\end{enumerate}
\end{lemma}

\begin{proof}
(1) The map $g$ is a homeomorphism that multiplies $V$ by a constant, so
\[
g(I)=\{z'\in J':V(gu,z')>0,\ V(z',gv)>0\}.
\]
A point $z'\in\hJ(gu,gv)$ lies in $J'$: if $J'=\hJ(\xi',\zeta')$, then $gu\in J'$ gives $\xi'\ll gu\ll z'$, and $\ll$ is
transitive by Lemma~\ref{H:lem2}(1); likewise $z'\ll\zeta'$. So $g(I)=\hJ(gu,gv)$. The map
$\sigma_{g(I)}\circ g\circ\iota_I$ is a homeomorphism of $\MMp$ that preserves $V$ and the measure, so it is the restriction of an element of $K$ by
Lemma~\ref{T:prop10-uniq}(a). The argument uses only that $g$ is a homeomorphism between two intervals that
multiplies $V$ and the measure by a constant, so it holds for $g=\iota_J:\MMp\to J$ and for the restriction of an element
of $K$ to $\MMp$. For $\kappa\in K$ and an interval $I\ni p$ with end points in $\MMp$ this shows that $\kappa|_I$ is a
generator of $\Gamma$. So $\kappa(p)\in\Gamma p$.

(2) Let $p\in\hJ(\xi,\zeta)$. Pick $u\in\hJ(\xi,p)$ and $v\in\hJ(p,\zeta)$. Then $a(u)\ge V(\xi,u)>0$ and
$b(u)\ge V(u,p)>0$, and likewise for $v$, so $u,v\in\MMp$, and $p\in\hJ(u,v)\subset\hJ(\xi,\zeta)$ by transitivity. Also
$u,v\in\hJ(\xi,\zeta)$. By (1) the restriction of a generator $g$ with domain $\hJ(\xi,\zeta)$ to $\hJ(u,v)$ is a
similarity onto $\hJ(gu,gv)$, and $gu,gv\in\MMp$. So it is a similarity between intervals of $\mathcal{J}^\circ$, and the
two pseudogroups have the same orbits.
\end{proof}

\subsection{First consequences of transitivity}\label{sec:trans-first}

\begin{lemma}\label{E:lem4}
Assume \hT. Then for every $p\in\MMp$:
\begin{enumerate}[label=\textup{(\alph*)},leftmargin=2.6em]
\item the intervals $\hJ(x,y)$ with $x,y\in\MMp$ and $x\ll p\ll y$ form a neighbourhood basis of $p$;
\item $p$ is a $\delta$-limit of points $x\ll p$, and a $\delta$-limit of points $y\gg p$.
\end{enumerate}
\end{lemma}

\begin{proof}
By Proposition~\ref{T:prop8}(3) and Corollary~\ref{T:cor9} almost every point has both properties, so there is a point
$z_0\in\MMp$ that has them. By \hT\ there is a composition $g$ of generators of $\Gamma$ with $g(z_0)=p$. It is a
homeomorphism between open subsets of $\MMp$, and it multiplies $V$ by a constant on its domain
(Lemma~\ref{E:lem2}). So it maps points below $z_0$ near $z_0$ to points below $p$, and points above $z_0$ near $z_0$ to
points above $p$. This gives (b).

For (a), by Proposition~\ref{T:prop8}(3) and its dual there are $x\ll z_0\ll y$ with $\delta(x,z_0)$ and $\delta(y,z_0)$
as small as we like, so that $x$ and $y$ lie in the domain of $g$. The interval $\hJ(x,y)$ has small diameter by
Lemma~\ref{E:lem1}(a), because every point of it has its past between $P_x$ and $P_y$ and its future between $Q_y$ and
$Q_x$. So it lies in the domain of $g$ too. By Lemma~\ref{E:lem2}, $g$ maps these intervals onto the intervals
$\hJ(gx,gy)$ around $p$, whose end points are in $\MMp$, and a homeomorphism maps a neighbourhood basis of $z_0$ to a
neighbourhood basis of $p$.
\end{proof}

Here \hT\ is used to pass from almost every point to every point, Axiom~\AxP\ enters through
Proposition~\ref{T:prop8}, and self-similarity through Lemma~\ref{E:lem2}.

\begin{proposition}[a point is determined by its past alone]\label{E:prop5}
Assume \hT. If $p,p'\in\MMp$ and $P_p=P_{p'}$, then $p=p'$. Likewise, if $Q_p=Q_{p'}$, then $p=p'$.
\end{proposition}

\begin{proof}
Let $P_p=P_{p'}$ and let $x\ll p$. Then
\[
V(x,p')=\lambda(Q_x\cap P_{p'})=\lambda(Q_x\cap P_p)=V(x,p)>0 ,
\]
so $x\ll p'$, and $Q_x\ge Q_{p'}$ by Lemma~\ref{E:lem1}(a). By Lemma~\ref{E:lem4}(b) there are $x_k\ll p$ with
$x_k\to p$, so $Q_p=\lim Q_{x_k}\ge Q_{p'}$. Exchanging $p$ and $p'$ gives $Q_{p'}\ge Q_p$. So $Q_p=Q_{p'}$, and the two
points of $\MM\subset L^1\times L^1$ coincide. The second claim is dual.
\end{proof}

The restriction to $\MMp$ matters: all points $\xi\in\MM$ with $a(\xi)=0$ have the same past $P_\xi=0$.

\begin{theorem}\label{E:thm4}
Assume \hT.
\begin{enumerate}[label=\textup{(\alph*)},leftmargin=2.6em]
\item If $x\ll y$ are points of $\MMp$, the map $c=\iota_{xy}\circ c_0:(0,1)\to\hJ(x,y)$ of Lemma~\ref{E:lem3}(e)
extends continuously to $[0,1]$ with $c(0)=x$ and $c(1)=y$. The extension is injective. So $x$ and $y$ are joined by an
arc in $\hJ(x,y)\cup\{x,y\}$ that is a chain for $\ll$.
\item $\MMp$ is arcwise connected, and so is every interval $\hJ(\xi,\zeta)$ with $\xi\ll\zeta$ in $\MM$.
\item $\MMp$ is locally arcwise connected, locally compact, separable and metrisable, and its upper box dimension is at
most $2d+2$. Hence its covering dimension is finite.
\end{enumerate}
\end{theorem}

\begin{proof}
(a) Pasts increase and futures decrease along $c$ by Lemma~\ref{E:lem1}(a), so $P_{c(t)}$ and $Q_{c(t)}$ are monotone in
$t$ and $c(t)$ is $\delta$-Cauchy as $t\to0$. Let $x'$ be the limit. From $x\ll c(t)$ we get $P_x\le P_{x'}$ and
$Q_{x'}\le Q_x$. Also
\[
V(x',y)=\lim_{t\to0}V(c(t),y)=\lim_{t\to0}(1-t)^dV(x,y)=V(x,y).
\]
So $Q_{x'}P_y\le Q_xP_y$ with equal integrals, and the two functions are equal almost everywhere: the futures of $x$ and
$x'$ agree inside the past of $y$. By the dual of Lemma~\ref{E:lem1}(e), applied with $V(x,y)=V(x',y)>0$,
$Q_{x'}=Q_x$. Both points lie in $\MMp$, because $a(x')\ge a(x)>0$ and $b(x')=b(x)>0$. So $x'=x$ by
Proposition~\ref{E:prop5}. The argument at $y$ is dual. The extended map is injective, because
$V(x,c(t))=t^dV(x,y)$ is strictly increasing on $[0,1]$. Its image is a chain, because $c$ is increasing for $\ll$ on
$(0,1)$ and $x\ll c(t)\ll y$ for $0<t<1$.

(b) Given $p,q\in\MMp$, choose $t\in(0,1)$ with $c_0(t)\ll p$ and $c_0(t)\ll q$, by Lemma~\ref{E:lem3}(d). The point
$c_0(t)$ is in $\MMp$. Join $c_0(t)$ to $p$ and to $q$ by (a); the arcs lie in $\MMp$. So $\MMp$ is path-connected, and a
path-connected Hausdorff space is arcwise connected. Every interval is homeomorphic to $\MMp$ by
Proposition~\ref{T:prop10}(2).

(c) $\MMp$ is locally arcwise connected by Lemma~\ref{E:lem4}(a) and (b). It is an open subset of the compact metric space
$\MM$, so it is locally compact, separable and metrisable. The bound on the box dimension is Lemma~\ref{E:lem3}(c). The
covering dimension of a separable metric space is at most its Hausdorff dimension, by Szpilrajn's theorem
\cite[7.5]{AKP}, and the Hausdorff dimension is at most the upper box dimension.
\end{proof}

In this theorem \hT\ enters through Lemma~\ref{E:lem4} and Proposition~\ref{E:prop5}, Axiom~\AxP\ enters through them,
and self-similarity enters through $\iota_{xy}$ and through the clock equality of Lemma~\ref{E:lem3}.

\subsection{Unique continuation and non-branching}\label{sec:trans-uc}

A similarity is a homeomorphism $\gamma$ between intervals with $V(\gamma p,\gamma q)=c\,V(p,q)$ for all $p,q$ that
carries $\lambda$ to $c\,\lambda$; the constant $c=c(\gamma)$ is its scale. Every interval $\hJ(\xi,\zeta)$ lies in
$\MMp$, because $a(q)\ge V(\xi,q)>0$ and $b(q)\ge V(q,\zeta)>0$ for $q$ in it. Let $\FF$ be the set of similarities from
$\MMp$ onto intervals of $\MM$. By Lemma~\ref{sim:between}(b) every element of $\FF$ is
$\iota_{\xi\zeta}\circ\kappa$ with $\kappa\in K$. So it is a generator of $\Gamma$ with domain $\MMp$, and
Lemma~\ref{E:lem2} applies to it.

Let $\mathcal{S}_0\subset\FF$ be the set of the similarities onto intervals $\hJ(\hz,y)$ with $y\in\MMp\cup\{\ho\}$, and
$\mathcal{S}_1\subset\FF$ the set of those onto intervals $\hJ(y,\ho)$ with $y\in\MMp\cup\{\hz\}$. The point $y$ is
called the end point, and it is carried along with the map. Under \hT\ the map determines it: for an element of
$\mathcal{S}_0$ the image $\hJ(\hz,y)$ gives $P_y$ by Lemma~\ref{E:lem1}(d), and $P_y$ gives $y$ by
Proposition~\ref{E:prop5} if $y\in\MMp$ and by Lemma~\ref{H:lem1} if $y=\ho$; the case of $\mathcal{S}_1$ is dual.

A geodesic is a map $c:[0,L]\to\MM$ with $c(s)\ll c(t)$ and $\tau(c(s),c(t))=t-s$ for $s<t$. The map $c_0$ is the
geodesic from $\hz$ to $\ho$ fixed in Lemma~\ref{E:lem3}(b).

\begin{definition}\label{U:defs}
We consider the following statements about $\MM$.
\begin{itemize}[leftmargin=3.6em,labelwidth=3em,align=left]
\item[\hUC] Two elements of $\FF$ that coincide on a non-empty open subset of $\MMp$ are equal.
\item[\hUCz] Two elements of $\mathcal{S}_0$ that coincide on $\hJ(\hz,y_0)$ for some $y_0\in\MMp$ are equal, as maps of
$\MMp$.
\item[\hUCo] Two elements of $\mathcal{S}_1$ that coincide on $\hJ(y_0,\ho)$ for some $y_0\in\MMp$ are equal, as maps of
$\MMp$.
\item[\hPI] If $p,p'\in\MMp$, $O$ is a non-empty open subset of $\MM$ all of whose points are below both $p$ and $p'$, and
$V(u,p)=V(u,p')$ for all $u\in O$, then $p=p'$.
\item[\hPIs] If $p,p'\in\MMp$, $O$ is a non-empty open subset of $\MM$ all of whose points are above both $p$ and $p'$, and
$V(p,u)=V(p',u)$ for all $u\in O$, then $p=p'$.
\item[\hPIz] If $p,p'\in\MMp$ and, for some $\eta>0$, $V(u,p)=V(u,p')$ for all $u\in\MMp$ with $b(u)>1-\eta$, then
$p=p'$.
\item[\hPIo] If $p,p'\in\MMp$ and, for some $\eta>0$, $V(p,u)=V(p',u)$ for all $u\in\MMp$ with $a(u)>1-\eta$, then
$p=p'$.
\item[\hNBp] Two geodesics $[0,L]\to\MMp$ that agree on $[0,\varepsilon]$ for some $\varepsilon>0$ are equal.
\item[\hNBm] Two geodesics $[0,L]\to\MMp$ that agree on $[L-\varepsilon,L]$ for some $\varepsilon>0$ are equal.
\end{itemize}
\end{definition}

Here ``$u$ is below $p$'' means $u\ll p$. None of these statements is assumed unless it is named. Reversing the order
exchanges \hUCz\ with \hUCo, \hPI\ with \hPIs, \hPIz\ with \hPIo\ and \hNBp\ with \hNBm.

\begin{lemma}[corner neighbourhoods]\label{U:lemA}
\begin{enumerate}[label=\textup{(\roman*)},leftmargin=2.6em]
\item \textup{(No \hT.)} For $y\in\MMp$,
\[
\hJ(\hz,y)\subset\{b>b(y)\}\qquad\text{and}\qquad\{b>1-a(y)\}\cap\MMp\subset\hJ(\hz,y).
\]
\item Assume \hT. Let $u\in\MMp$, $p\in\MMp\cup\{\ho\}$, $u\ll p$, and $\varepsilon>0$. There is $\eta>0$ such that every
$q\in\hJ(u,p)$ with $V(q,p)>(1-\eta)V(u,p)$ has $\delta(q,u)<\varepsilon$. Equivalently,
$\iota(\{b>1-\eta\}\cap\MMp)\subset B(u,\varepsilon)$ for every similarity $\iota:\MMp\to\hJ(u,p)$, where
$B(u,\varepsilon)$ is the open $\delta$-ball.
\end{enumerate}
\end{lemma}

\begin{proof}
(i) If $z\ll y$, then $b(z)=V(z,\ho)\ge V(z,y)+V(y,\ho)>b(y)$ by Lemma~\ref{E:lem1}(b),(c). If $z\in\MMp$ and
$b(z)>1-a(y)$, then $V(z,y)=\lambda(Q_z\cap P_y)\ge b(z)+a(y)-1>0$.

(ii) Suppose that there is no such $\eta$. Then there are $q_n\in\hJ(u,p)$ with $V(q_n,p)\to V(u,p)$ and
$\delta(q_n,u)\ge\varepsilon$. By compactness we may pass to a subsequence with a limit $q\in\MM$. From $u\ll q_n$ we
have $P_u\le P_{q_n}$ and $Q_{q_n}\le Q_u$ by Lemma~\ref{E:lem1}(a), so $P_u\le P_q$ and $Q_q\le Q_u$. By continuity
$V(q,p)=V(u,p)>0$, that is, $\lambda(Q_qP_p)=\lambda(Q_uP_p)$ with $Q_qP_p\le Q_uP_p$. So $(Q_u-Q_q)P_p=0$ almost
everywhere. By the dual of Lemma~\ref{E:lem1}(e), applied with $V(u,p)>0$, $Q_u\le Q_q$. So $Q_q=Q_u$,
$b(q)=b(u)>0$ and $a(q)\ge a(u)>0$, and $q=u$ by Proposition~\ref{E:prop5}; this is where \hT\ is used. This contradicts
$\delta(q_n,u)\ge\varepsilon$.

For the second form, let $z\in\MMp$. The map $\iota$ takes $\{z'\in\MMp:z\ll z'\}=\hJ(z,\ho)$ onto
$\{q\in\hJ(u,p):\iota z\ll q\}=\hJ(\iota z,p)$. By Lemma~\ref{E:lem1}(d) the measure of an interval is the value of $V$ at
its end points, so
\[
V(\iota z,p)=\lambda(\hJ(\iota z,p))=V(u,p)\,\lambda(\hJ(z,\ho))=V(u,p)\,b(z).
\]
So $\iota$ maps $\{b>1-\eta\}\cap\MMp$ onto the set of $q\in\hJ(u,p)$ with $V(q,p)>(1-\eta)V(u,p)$.
\end{proof}

\begin{proposition}[reduction to the two corners]\label{U:propB}
Assume \hT. Then \hUC\ holds if and only if \hUCz\ and \hUCo\ hold.
\end{proposition}

\begin{proof}
\hUCz\ and \hUCo\ are special cases of \hUC. Conversely assume both, let $s,s'\in\FF$ coincide on a non-empty open
set, and let $E$ be the interior of $\{s=s'\}\subset\MMp$.

\emph{Step 1: if $u\in E$, $p\in\MMp$ and $u\ll p$, then $\hJ(u,p)\subset E$.} Fix a similarity $\iota:\MMp\to\hJ(u,p)$.
Since $s$ is a generator of $\Gamma$ with domain $\MMp$, Lemma~\ref{E:lem2} gives $s(\hJ(u,p))=\hJ(su,sp)$. So
$t=s\circ\iota$ is a similarity of $\MMp$ onto $\hJ(\xi,sp)$ with $\xi:=su=s'u\in\MMp$, and $t'=s'\circ\iota$ is one onto
$\hJ(\xi,s'p)$. Choose $\varepsilon>0$ with $B(u,\varepsilon)\cap\MMp\subset E$, and then $\eta\in(0,1)$ by
Lemma~\ref{U:lemA}(ii). Then $t=t'$ on $\{b>1-\eta\}\cap\MMp$.

Let $\rho:\hJ(\xi,\ho)\to\MMp$ be a similarity. The interval $\hJ(\xi,sp)$ lies in $\hJ(\xi,\ho)$, and
\[
\rho(\hJ(\xi,sp))=\{z\in\MMp:V(z,\rho(sp))>0\}=\hJ(\hz,\rho(sp)),
\]
because $\rho$ is a bijection that multiplies $V$ by a constant and $sp\in\hJ(\xi,\ho)$. The same holds for $s'p$. So
$\rho t,\rho t'\in\mathcal{S}_0$, and they coincide on $\{b>1-\eta\}\cap\MMp$. This set contains $\hJ(\hz,y_0)$ for
$y_0=c_0(r)$ with $r\in(0,1)$ and $(1-r)^d\ge1-\eta$, by Lemma~\ref{U:lemA}(i), because $b(c_0(r))=(1-r)^d$. By \hUCz,
$\rho t=\rho t'$. So $t=t'$, and $s=s'$ on the open set $\hJ(u,p)$.

\emph{Step 2: if $u\in E$, $p\in\MMp$ and $p\ll u$, then $\hJ(p,u)\subset E$.} This is the dual of Step 1, with \hUCo\ and
the dual of Lemma~\ref{U:lemA}.

\emph{Step 3.} Let $q\in\MMp$ and $u\in E$. By Lemma~\ref{E:lem3}(d) there are $w=c_0(r)\ll w'=c_0(r')$ with
$0<r<r'<1$, both below $u$ and below $q$, and there is $p\gg q$ in $\MMp$. By Step 2, $w'\in\hJ(w,u)\subset E$. By Step 1,
$q\in\hJ(w',p)\subset E$. So $E=\MMp$ and $s=s'$.
\end{proof}

\begin{proposition}[no \hT]\label{U:propC}
\hPIz\ implies \hUCz, and \hPIo\ implies \hUCo.
\end{proposition}

\begin{proof}
Let $s,s'\in\mathcal{S}_0$ with end points $y,y'$ coincide on $\hJ(\hz,y_0)$, $y_0\in\MMp$. The scale of $s$ is
$\lambda(\hJ(\hz,y))=a(y)$, and that of $s'$ is $a(y')$. For $u\ll u'$ in $\hJ(\hz,y_0)$,
\[
a(y)V(u,u')=V(su,su')=V(s'u,s'u')=a(y')V(u,u'),
\]
so the scales agree; call them $c$. Let $p\in\MMp$. For $u\in\hJ(\hz,y_0)$,
\[
V(su,sp)=c\,V(u,p)=V(s'u,s'p)=V(su,s'p).
\]
By Lemma~\ref{E:lem2} the set $s(\hJ(\hz,y_0))$ is $\hJ(\hz,sy_0)$, and by Lemma~\ref{U:lemA}(i) it contains
$\{b>1-a(sy_0)\}\cap\MMp$. So $V(w,sp)=V(w,s'p)$ for all $w\in\MMp$ with $b(w)>1-a(sy_0)$, and $a(sy_0)>0$. Then \hPIz\
gives $sp=s'p$. The second claim is dual.
\end{proof}

\begin{proposition}\label{U:propD}
Assume \hT. Then \hNBp\ implies \hPI, hence \hPIz; and \hNBm\ implies \hPIs, hence \hPIo.
\end{proposition}

\begin{proof}
Assume \hNBp. Let $p,p'\in\MMp$, and let $O$ be a non-empty open subset of $\MM$, all of whose points are below both, with
$V(u,p)=V(u,p')$ on $O$. Take $x\in O\cap\MMp$; this set is not empty, because $\MMp$ contains almost all good points
and is dense in $\MM$. Put $L=\tau(x,p)=\tau(x,p')>0$. By Theorem~\ref{E:thm4}(a) there is a continuous geodesic
$c:[0,L]\to\MMp$ from $x$ to $p$, namely the extension of $c(t)=\iota_{xp}(c_0(t/L))$. Choose $\varepsilon\in(0,L)$ with
$x':=c(\varepsilon)\in O$. Then $\tau(x',p')=\tau(x',p)=L-\varepsilon>0$. Let $c_2:[0,L-\varepsilon]\to\MMp$ be a geodesic
from $x'$ to $p'$, which exists by the same theorem, and put
\[
c'(t)=c(t)\ \text{ for }0\le t\le\varepsilon,\qquad c'(t)=c_2(t-\varepsilon)\ \text{ for }\varepsilon\le t\le L .
\]
We show that $c'$ is a geodesic. For $s<t$ on the same side of $\varepsilon$ there is nothing to prove. Let
$s\le\varepsilon\le t$ and $s<t$. Then $c'(s)\ll c'(t)$ by transitivity of $\ll$, and by Lemma~\ref{E:lem1}(b)
\[
\tau(c'(s),c'(t))\ge(\varepsilon-s)+(t-\varepsilon)=t-s
\]
and
\[
L=\tau(x,p')\ge\tau(x,c'(s))+\tau(c'(s),c'(t))+\tau(c'(t),p')\ge s+(t-s)+(L-t)=L ,
\]
where a term with equal arguments is $0$. So $\tau(c'(s),c'(t))=t-s$. The geodesic $c'$ agrees with $c$ on
$[0,\varepsilon]$, so $p'=c'(L)=c(L)=p$ by \hNBp. This proves \hPI.

\hPIz\ is the case of \hPI\ with
\[
O=\{u\in\MMp:\ b(u)>1-\eta,\ u\ll p,\ u\ll p'\},
\]
which is open and contains $c_0(t)$ for small $t>0$ by Lemma~\ref{E:lem3}(b),(d). The statements for \hNBm\ are dual.
\end{proof}

\begin{corollary}\label{U:cor}
Assume \hT. If \hNBp\ and \hNBm\ hold, then \hUC\ holds.
\end{corollary}

\begin{proof}
By Proposition~\ref{U:propD} we have \hPIz\ and \hPIo. By Proposition~\ref{U:propC} we have \hUCz\ and \hUCo. By
Proposition~\ref{U:propB} we have \hUC.
\end{proof}

\begin{remark}[where the hypotheses enter]\label{U:rem-hyp}
In Lemma~\ref{U:lemA}(ii), \hT\ and Axiom~\AxP\ enter through Proposition~\ref{E:prop5}, and self-similarity enters
through the dual of Lemma~\ref{E:lem1}(e). In Proposition~\ref{U:propB}, \hT\ and Axiom~\AxP\ enter through
Lemma~\ref{U:lemA}, and self-similarity enters through the existence of $\iota$ and $\rho$, where the end points $u$ and $p$
of the interval $\hJ(u,p)$ are in general position. Proposition~\ref{U:propC} uses self-similarity through
Lemma~\ref{E:lem2}. In Proposition~\ref{U:propD}, \hT\ and Axiom~\AxP\ enter through Theorem~\ref{E:thm4}(a), and
self-similarity enters through $\iota_{xp}$ for $x$ and $p$ in general position.
\end{remark}
\section{No preferred direction: the base, transitivity and unique geodesics}\label{sec:isobase}

Throughout this section $D$ is the law of a self-similar space with Axiom \AxP, $d$ is its dimension, and
$M=([0,1],\lambda,\prec)$, $(\MM,\delta)$, $\mu$, $V$, $\ll$, $a=V(\hz,\cdot)$, $b=V(\cdot,\ho)$,
$\MMp=\{a>0,\ b>0\}=\hJ(\hz,\ho)$, $K=\Aut(\MM)$, $\tau=V^{1/d}$, $\sigma_{\xi\zeta}$, $\iota_{\xi\zeta}$ and $\Gamma$
are as before. A point $\xi\in\MM$ is a pair $(P_\xi,Q_\xi)$ of indicator functions, its past and its future, and
$\Phi$ sends a good point of $M$ to the pair of the indicator functions of its past and its future, so that
$\mu=\Phi_*\lambda$. The path $c_0:[0,1]\to\MM$ is the fixed geodesic from $\hz$ to $\ho$ of
Lemma~\ref{E:lem3}(b), and $R$ is the set of regular points of $\MMp$ (Lemma~\ref{H:lem3}). Hypothesis \hT\ says
that $\Gamma$ is transitive on $\MMp$; it is never assumed in this section without being named.

\subsection{The position map and the hypothesis \texorpdfstring{\hIso}{(Iso)}}

We use the following notation.
\begin{itemize}[nosep]
\item $\pi=(a,b):\MM\to[0,1]^2$ and $\Omega=\pi(\MMp)$.
\item $F_\omega=\pi^{-1}(\omega)\cap\MMp$, the fibre over $\omega\in\Omega$.
\item $m=\pi_*\mu$, the law of $(a,b)$.
\item $T_d=\{(\alpha,\beta)\in[0,1]^2:\alpha^{1/d}+\beta^{1/d}\le1\}$ and
  $\dgeo=\{(\alpha,\beta):\alpha^{1/d}+\beta^{1/d}=1,\ 0<\alpha<1\}$.
\item $\omega_t=(t^d,(1-t)^d)$ and $G_t=F_{\omega_t}$ for $0<t<1$; the points of $G_t$ are the geodesic points of
  level $t$.
\item $\GG=\pi^{-1}(\dgeo)=\bigcup_{0<t<1}G_t$.
\item $\Lambda$ is the set of all $p\in\MMp$ for which there are $x\ll p\ll y$ with
  $\tau(x,p)+\tau(p,y)=\tau(x,y)$, that is, the set of points interior to a geodesic.
\end{itemize}

\begin{definition}\label{I:iso}
The law $D$ satisfies \hIso\ if the following holds: if $p,q\in\MMp$ and $\pi(p)=\pi(q)$, then $q=\kappa p$ for some
$\kappa\in K$.
\end{definition}

In plain words: if two events have the same volume of past and of future in the whole interval, then a symmetry of
the interval carries one to the other.

\subsection{Forms of the hypothesis}

\begin{lemma}\label{I:I0.1}
\textup{(No \hT, no \hIso.)}
\begin{enumerate}[label=\textup{(\roman*)},nosep]
\item $a\circ\kappa=a$ and $b\circ\kappa=b$ on $\MM$ for every $\kappa\in K$.
\item The orbit relation $E_K=\{(p,\kappa p):p\in\MM,\ \kappa\in K\}$ is closed in $\MM\times\MM$.
\item Let $Z=\{(p,q)\in\MMp\times\MMp:\pi(p)=\pi(q)\}$. If $q\in Kp$ for all pairs $(p,q)$ of a dense subset of $Z$,
  then \hIso\ holds.
\end{enumerate}
\end{lemma}

\begin{proof}
(i) This is Lemma~\ref{T:prop10-K}(b).

(ii) The group $K$ is compact in the topology of uniform convergence (Lemma~\ref{T:prop10-K}(c)), the action
$K\times\MM\to\MM$ is continuous, and $E_K$ is the image of the compact set $K\times\MM$ under the continuous map
$(\kappa,p)\mapsto(p,\kappa p)$. So $E_K$ is compact.

(iii) The set $E_K\cap(\MMp\times\MMp)$ is closed in $\MMp\times\MMp$ by (ii), and by assumption it contains a dense
subset of $Z$. So it contains $Z$, which is \hIso.
\end{proof}

\begin{lemma}[pointed laws]\label{I:I0.2}
\textup{(No \hT, no \hIso.)} For $p\in\MM$ and $n\ge1$ let $D_p^{(n)}$ be the law of the following finite structure: the
order induced by $n$ independent points $w_1,\dots,w_n$ of $M$ with law $\lambda$, together with the two colourings
$i\mapsto P_p(w_i)$ and $i\mapsto Q_p(w_i)$ \textup{(}``$w_i$ is in the past of $p$'' and ``$w_i$ is in the future of
$p$''\textup{)}. Then:
\begin{enumerate}[label=\textup{(\roman*)},nosep]
\item $p\mapsto D_p^{(n)}$ is continuous on $\MM$ for every $n$;
\item for $p,q\in\MMp$ we have $D_p^{(n)}=D_q^{(n)}$ for all $n$ if and only if $q\in Kp$.
\end{enumerate}
\end{lemma}

\begin{proof}
(i) If $\|P_p-P_{p'}\|_1+\|Q_p-Q_{p'}\|_1<\varepsilon$, then the colourings of $n$ points for $p$ and for $p'$ differ
with probability at most $n\varepsilon$.

(ii) Suppose $q=\kappa p$ with $\kappa\in K$. By Lemma~\ref{T:prop10-K}(a),(b), $\kappa$ is induced by a
measure-preserving almost-everywhere bijection $\beta$ of $M$ that preserves the order almost everywhere, and
$P_{\kappa p}=P_p\circ\beta^{-1}$, $Q_{\kappa p}=Q_p\circ\beta^{-1}$. Applying $\beta$ to the sample gives
$D_p^{(n)}=D_q^{(n)}$ for all $n$.

Conversely, suppose $D_p^{(n)}=D_q^{(n)}$ for all $n$. The laws for different $n$ are consistent, so the laws of the
countable structures (the order on $\N$ induced by an independent sequence with law $\lambda$, with the two
colourings) agree for $p$ and $q$. Hence there is a coupling of two independent sequences $(w_i)$ and $(w'_i)$, each
with law $\lambda$, such that almost surely they induce the same order on $\N$ and
\[
P_p(w_i)=P_q(w'_i),\qquad Q_p(w_i)=Q_q(w'_i)\qquad\text{for all }i.
\]
To obtain it, take $(w_i)$ and draw $(w'_i)$ from a regular conditional law given the countable structure; all spaces
are Polish.

Identify almost every point $w$ of $M$ with $\Phi(w)\in\MM$. By the strong law of large numbers, almost surely, for
all $i,j$ the numbers $V(w_i,w_j)$ and $\delta(w_i,w_j)$ are limits of label frequencies determined by the order on
$\N$ (as in \cite[Lemma~2.6]{P}). So $V(w_i,w_j)=V(w'_i,w'_j)$ and $\delta(w_i,w_j)=\delta(w'_i,w'_j)$. Also almost
surely both sequences are dense in $\MM=\supp\mu$, and the empirical measures of both converge weakly to $\mu$. So
$w_i\mapsto w'_i$ extends to an isometry $\theta$ of $\MM$ onto itself, which preserves $V$ by continuity and $\mu$ as
the limit of the empirical measures.
By Proposition~\ref{T:prop10}(1), $\theta\in K$.

For each $i$, almost surely
\[
V(w_i,p)=\lambda\bigl(\fut(w_i)\cap\{P_p=1\}\bigr)=\lim_{n\to\infty}\frac1n\,\#\{k\le n:\ w_i\prec w_k,\ P_p(w_k)=1\}.
\]
To see this, condition on $w_i$: the set $\fut(w_i)\cap\{P_p=1\}$ is then fixed, the other $w_k$ are independent with
law $\lambda$, and the strong law of large numbers applies; there are countably many $i$. The right-hand side is a
function of the coloured countable structure of $(w_k)$, that is of the order on $\N$ and the colouring
$k\mapsto P_p(w_k)$. In the same way $V(w'_i,q)$ is the same function of the coloured structure of $(w'_k)$ with the
colouring by $P_q$. Under the coupling the two coloured structures are equal almost surely, so $V(w_i,p)=V(w'_i,q)$ for
all $i$. With the colourings by $Q_p$ and $Q_q$ we get $V(p,w_i)=V(q,w'_i)$ for all $i$ in the same way. Since
$\theta\in K$ and $\theta(w_i)=w'_i$,
\[
V(w_i,\theta^{-1}q)=V(\theta w_i,q)=V(w'_i,q)=V(w_i,p),\qquad V(\theta^{-1}q,w_i)=V(p,w_i)\qquad\text{for all }i.
\]
Almost surely the set $\{w_i\}$ is dense in $\MM$, and $V$ is continuous. So $V(\cdot,p)=V(\cdot,\theta^{-1}q)$ and
$V(p,\cdot)=V(\theta^{-1}q,\cdot)$ on all of $\MM$. Both $p$ and $\theta^{-1}q$ lie in $\MMp$, because $a$ and $b$ are
$K$-invariant. By Lemma~\ref{A:lemA}(2), $\delta(p,\theta^{-1}q)=0$. Hence $p=\theta^{-1}q$, that is,
$q=\theta p\in Kp$. Note that the strong law is applied only to sets that are fixed once one point of the sample is
given, and never to a set that depends on $\theta$.
\end{proof}

The next proposition expresses \hIso\ in the original space. For a typical interval $I=(x,y)$ of a self-similar space
with law $D$ and a point $z\in I$, we write $a(z)$ and $b(z)$ for the volumes of the past and of the future of $z$ in
$I$, divided by the volume of $I$. The pointed sample laws of $(I,z)$ are the laws of the order of $z$ and $n$
independent points of $I$, $n\ge1$.

\begin{proposition}\label{I:I0.3}
\begin{enumerate}[label=\textup{(\roman*)},nosep]
\item $(\MM,\delta,\mu,V)$ is determined by $D$ up to an isometry that preserves $\mu$ and $V$. So \hIso\ is a
  property of $D$.
\item \hIso\ holds if and only if there is a continuous map $f$ on $\Omega$ such that, in one \textup{(}equivalently
  every\textup{)} typical interval $I$ of a self-similar space with law $D$, for almost every $z\in I$ the pointed
  sample laws of $(I,z)$ equal $f(a(z),b(z))$.
\item \hIso\ implies: for $z,z'$ outside a null set of $I$, $(a,b)(z)=(a,b)(z')$ implies that $(I,z)$ and $(I,z')$
  have the same pointed sample laws.
\end{enumerate}
The converse of \textup{(iii)} is not proved here.
\end{proposition}

\begin{proof}
(i) The model $M$ is unique up to an almost-everywhere isomorphism (\cite[Theorem~3.12, (M1)]{P}), and $\MM$,
$\delta$, $\mu$, $V$, $a$, $b$, $K$ are built from $M$.

(ii) Let $\sigma_I$ be the similarity from $I$ to $M$. It carries the normalised measure of $I$ to $\lambda$ and
preserves the order almost everywhere. So for almost every $z$ the point $p(z)=\Phi(\sigma_Iz)$ lies in $\MMp$, it
satisfies $\pi(p(z))=(a(z),b(z))$, and the pointed sample laws of $(I,z)$ are the laws $D^{(n)}_{p(z)}$, $n\ge1$. Write
$D_p=(D_p^{(n)})_{n\ge1}$, with the product topology on the sequences of laws.

Suppose \hIso\ holds. By Lemma~\ref{I:I0.2}(ii), $D_p$ is constant on the fibres $F_\omega$, so $D_p=f(\pi(p))$ for a
map $f$ on $\Omega$. The map $p\mapsto D_p$ is continuous by Lemma~\ref{I:I0.2}(i), and $\pi:\MMp\to\Omega$ is a proper
continuous surjection (Proposition~\ref{I:I1.1}, whose proof does not use the present proposition), hence a quotient
map. So $f$ is continuous, and it has the required property in every typical interval.

Conversely, suppose that in one typical interval $I$ the pointed sample laws of $(I,z)$ equal $f(a(z),b(z))$ for
almost every $z$, with $f$ continuous. Then $D_p=f(\pi(p))$ on a set of full measure in $\MMp$. This set is dense in
$\MMp$, and both sides are continuous in $p$, so the equality holds everywhere on $\MMp$. If now $p,q\in\MMp$ and
$\pi(p)=\pi(q)$, then $D_p=D_q$, and Lemma~\ref{I:I0.2}(ii) gives $q\in Kp$.

(iii) By (ii), outside a null set the pointed sample laws of $(I,z)$ are a function of $(a(z),b(z))$.
\end{proof}

\begin{remark}\label{I:rem:forms}
Lemma~\ref{I:I0.1}(iii) asks for a subset that is dense in the fibre product $Z$. The almost-everywhere form in
Proposition~\ref{I:I0.3}(iii) gives less: a null set of points can meet a fibre product in a set that is not in the
closure of the rest. This is why the continuity of $f$ is required in Proposition~\ref{I:I0.3}(ii).
\end{remark}

\subsection{The base}

\begin{proposition}\label{I:I1.1}
\textup{(No \hT, no \hIso.)} The map $\pi:\MMp\to(0,1)^2$ is continuous and proper, and $\Omega$ is closed in
$(0,1)^2$. We have $\pi(\MM)=\supp m$, so $\Omega=\supp(m)\cap(0,1)^2$, and $\Omega$ depends only on the numbers
$\kappa_s$ of \cite[Lemma~3.1]{P}. Moreover $\Omega\subset T_d$, $\dgeo\subset\Omega$, and $\Omega$ is connected.

Assume \hIso. Then $\pi$ induces a homeomorphism $\MMp/K\to\Omega$, $\pi:\MMp\to\Omega$ is an open map, and
$\omega\mapsto F_\omega$ is continuous from $\Omega$ to the compact subsets of $\MMp$ with the Hausdorff distance.
\end{proposition}

\begin{proof}
The functions $a$ and $b$ are continuous on the compact space $\MM$, and $a+b\le1$; so $\pi(\MMp)\subset(0,1)^2$. For
compact $C\subset(0,1)^2$ the set $\pi^{-1}(C)$ is closed in $\MM$ and lies in $\MMp$. So it is compact, and $\pi$ is
proper on $\MMp$. A proper continuous map to a metric space is closed, so $\Omega$ is closed in $(0,1)^2$.

The set $\pi(\MM)$ is compact and carries $m$. Each $\xi\in\MM$ is in $\supp\mu$, so every neighbourhood of $\pi(\xi)$
has positive $m$-measure. Hence $\pi(\MM)=\supp m$. A point of $\MM$ whose image lies in $(0,1)^2$ is in $\MMp$, so
$\Omega=\supp(m)\cap(0,1)^2$. The measure $m$ lives on a compact set and is determined by its mixed moments
$\kappa_{i+j+1}/(\kappa_i\kappa_j)$ (\cite[Lemma~3.1]{P}).

The inclusion $\Omega\subset T_d$ is Lemma~\ref{E:lem1}(b),(c), and $\dgeo\subset\Omega$ is Lemma~\ref{E:lem3}(a). The
space $\MMp$ is connected by Lemma~\ref{H:lem4}(3), which does not use \hT; so $\Omega$ is connected.

Assume \hIso. By Lemma~\ref{I:I0.1}(i) and \hIso\ the fibres of $\pi$ on $\MMp$ are exactly the $K$-orbits, so the
induced map $\MMp/K\to\Omega$ is a continuous closed bijection, hence a homeomorphism. The quotient map by a group
action is open, so $\pi:\MMp\to\Omega$ is open. For an open proper surjection the fibre map is continuous for the
Hausdorff distance: upper semicontinuity follows from properness and lower semicontinuity from openness.
\end{proof}

\begin{proposition}\label{I:I1.2}
\textup{(No \hT, no \hIso.)} If $d>1$, then $\MMp\setminus\GG$ is a non-empty open set: some point of $\MMp$ is not a
geodesic point of $(\hz,\ho)$. Equivalently, $\Omega\ne\dgeo$. \textup{(}If $d=1$, then $D$ is the chain law,
\cite[Theorem~3.2, (C7)]{P}.\textup{)}
\end{proposition}

\begin{proof}
The set $\dgeo$ is closed in $(0,1)^2$, so $\MMp\setminus\GG$ is open. Suppose that it is empty, that is,
$a^{1/d}+b^{1/d}=1$ on $\MMp$. Put $T=a^{1/d}$. Let $t\in(0,1)$, $p=c_0(t)$, and let $z\in\MMp$ with
$V(z,p)=0=V(p,z)$. We claim that $T(z)=t$.

Suppose $T(z)<t$. The set $S=\{s\in(0,1):z\ll c_0(s)\}$ is non-empty (Lemma~\ref{E:lem3}(d)) and closed upwards
(transitivity of $\ll$), and it does not meet $(0,t]$, since otherwise $z\ll p$. Let $s^*=\inf S\in[t,1)$. For $s\in S$
we have $z\in\hJ(\hz,c_0(s))$, and the point $q=\sigma_{\hz c_0(s)}(z)\in\MMp$ has $a(q)=a(z)/s^d$ and
$b(q)=V(z,c_0(s))/s^d$ by Proposition~\ref{T:prop10}(2). The hypothesis $a(q)^{1/d}+b(q)^{1/d}=1$ gives
\[
V(z,c_0(s))=(s-T(z))^d .
\]
Letting $s\downarrow s^*$ we get $V(z,c_0(s^*))=(s^*-T(z))^d\ge(t-T(z))^d>0$. So $z\ll c_0(s^*)$, hence $s^*\in S$ and
$s^*>t$. By continuity of $V$ and $c_0$ also $z\ll c_0(s)$ for $s<s^*$ close to $s^*$. This contradicts the definition
of $s^*$. So $T(z)\ge t$.

The dual argument gives $T(z)\le t$: suppose $T(z)>t$, and let $S'=\{s\in(0,1):c_0(s)\ll z\}$, which is non-empty,
closed downwards, and does not meet $[t,1)$, so that $s_*=\sup S'\le t$. For $s\in S'$ the point
$q'=\sigma_{c_0(s)\ho}(z)\in\MMp$ has $a(q')=V(c_0(s),z)/(1-s)^d$ and $b(q')=b(z)/(1-s)^d=(1-T(z))^d/(1-s)^d$, so the
hypothesis at $q'$ gives $V(c_0(s),z)=(T(z)-s)^d$. Letting $s\uparrow s_*$ we get
$V(c_0(s_*),z)=(T(z)-s_*)^d\ge(T(z)-t)^d>0$, so $c_0(s)\ll z$ for some $s>s_*$, a contradiction. This proves the claim.

Hence the set $N_t$ of points $z\in\MMp$ with $V(z,c_0(t))=0=V(c_0(t),z)$ lies in $\{T=t\}$. By Lemma~\ref{A:lemA},
\[
\mu(N_t)=1-a(p)-b(p)=1-t^d-(1-t)^d ,
\]
which is positive for $d>1$. The sets $\{T=t\}$, $0<t<1$, are pairwise disjoint, and uncountably many pairwise disjoint
sets cannot all have positive measure. So $d=1$.

Finally, $\MMp\setminus\GG=\emptyset$ means $\Omega\subset\dgeo$, and $\dgeo\subset\Omega$ by
Proposition~\ref{I:I1.1}; this is the stated equivalence.
\end{proof}

Under \hIso\ and $d>1$ the base is the whole region: $\Omega=T_d\cap(0,1)^2$. This is Proposition~\ref{I:I1.3}, which
is proved after Theorem~\ref{I:I2}.

\subsection{Transitivity}

For a closed curve $\gamma$ in $\R^2$ and a point $\omega$ not on it we write $\wind(\gamma,\omega)$ for the winding
number of $\gamma$ about $\omega$.

\begin{lemma}[winding]\label{I:W}
\textup{(No \hT, no \hIso.)} Let $e:S^1\to\MMp$ be continuous, and let $\omega_1\in\R^2\setminus\pi(e(S^1))$,
$\omega_1\ne\omega_{1/2}$, be a point about which the closed curve $\pi\circ e$ has non-zero winding number. Then there
are $s\in[0,\tfrac12)$, a similarity $\iota$ of $\MMp$ onto $J_s=\hJ(c_0(s),c_0(1-s))$ and $\theta\in S^1$ with
$\pi(\iota(e(\theta)))=\omega_1$. In particular $\omega_1\in\Omega$, and $F_{\omega_1}$ meets the $\Gamma$-orbit of
$e(\theta)$.
\end{lemma}

\begin{proof}
Let $C=e(S^1)$, a compact subset of $\MMp$. Let $\mathcal X$ be the set of pairs $(s,\iota)$ with $s\in[0,\tfrac12)$ and
$\iota$ a similarity of $\MMp$ onto $J_s$ (where $J_0=\MMp$), with the topology of convergence of $s$ and uniform
convergence of $\iota$ on $C$. Let $\pr:\mathcal X\to[0,\tfrac12)$ be the projection. By
Proposition~\ref{T:prop10}(2) it is surjective. For $j\ge1$ put $E_j=\{a\ge1/j,\ b\ge1/j\}$; the compact set $C$ lies in
one of these sets.

(1) Compactness. If $s_k\to s\in[0,\tfrac12)$ and $(s_k,\iota_k)\in\mathcal X$, then a subsequence of $(\iota_k)$
converges uniformly on each $E_j$ to a similarity $\iota_\infty$ of $\MMp$ onto $J_s$. This is
Lemma~\ref{T:prop10-lim}, applied to the inverses $\iota_k^{-1}$, which are normalised similarities by
Lemma~\ref{sim:between}(a); its hypothesis holds because $V(c_0(s),c_0(1-s))=(1-2s)^d>0$.

(2) Twisting. If $(s,\iota)\in\mathcal X$ and $s_k\to s$, then along a subsequence there are
$(s_k,\iota_k)\in\mathcal X$ with $\iota_k\to\iota$ uniformly on $C$. To see this, take any $\iota'_k$ over $s_k$ and a
limit $\iota'$ of a subsequence by (1). There is $\kappa\in K$ with $\iota'=\iota\circ\kappa$
(Lemma~\ref{sim:between}(b)). Put $\iota_k=\iota'_k\circ\kappa^{-1}$. Since $\kappa^{-1}C$ lies in the same set
$E_j$ as $C$ by Lemma~\ref{I:I0.1}(i), $\iota_k\to\iota'\circ\kappa^{-1}=\iota$ uniformly on $C$.

(3) If $\mathcal S\subset\mathcal X$ is open and closed, then $\pr(\mathcal S)$ is open and closed in $[0,\tfrac12)$: it
is closed by (1) and open by (2).

(4) The elements of $\mathcal X$ over $s=0$ are the restrictions to $\MMp$ of the elements of $K$
(Lemma~\ref{T:prop10-uniq}(a)), and $\pi\circ\kappa=\pi$ for $\kappa\in K$ (Lemma~\ref{I:I0.1}(i)).

(5) For $q\in J_s$ we have $s^d<a(q)<(1-s)^d$ and $s^d<b(q)<(1-s)^d$ by Lemma~\ref{E:lem1}(b). So $\pi(J_s)$ lies in
the open square $(s^d,(1-s)^d)^2$, which contains $\omega_{1/2}$ and shrinks to it as $s\to\tfrac12$.

Suppose the conclusion fails, that is, $\omega_1\notin\pi(\iota(C))$ for all $(s,\iota)\in\mathcal X$. Then
\[
\nu(s,\iota)=\wind(\pi\circ\iota\circ e,\ \omega_1)
\]
is defined on $\mathcal X$. It is locally constant. Indeed, if $(s_k,\iota_k)\to(s,\iota)$, then
$\pi\circ\iota_k\circ e\to\pi\circ\iota\circ e$ uniformly, because $|a(x)-a(y)|\le\delta(x,y)$ and the same holds for
$b$; and two closed curves that are uniformly closer to each other than the distance from $\omega_1$ to one of them
have the same winding number about $\omega_1$. So each level set of $\nu$ is open and closed. By (4),
$\nu=\nu_0:=\wind(\pi\circ e,\omega_1)\ne0$ over $s=0$. By (3) and the connectedness of $[0,\tfrac12)$,
$\pr\{\nu=\nu_0\}=[0,\tfrac12)$. But by (5), for $s$ close to $\tfrac12$ the curve $\pi\circ\iota\circ e$ lies in a
convex set that does not contain $\omega_1$, so $\nu(s,\iota)=0$ for every $\iota$ over $s$. This is a contradiction.

So there are $(s,\iota)\in\mathcal X$ and $\theta\in S^1$ with $\pi(\iota(e(\theta)))=\omega_1$. The point
$\iota(e(\theta))$ lies in $\MMp$, so $\omega_1\in\Omega$; and $\iota(e(\theta))\in\Gamma e(\theta)$ by the composition
Lemma~\ref{T:comp}, in which every similarity of $\MMp$ onto $J_s$ is an admissible choice of $\iota_{J_s}$.
\end{proof}

\begin{theorem}\label{I:I2}
Assume \hIso. Then \hT\ holds: $\Gamma$ is transitive on $\MMp$. Moreover $\Lambda=\MMp$ \textup{(}every point is
interior to a geodesic\textup{)}, and, if $d>1$, $\Omega$ has non-empty interior in $\R^2$.
\end{theorem}

\begin{proof}
If $d=1$, then $D$ is the chain law, $\MM=[0,1]$ with $V(x,y)=\max(y-x,0)$, the similarities are affine maps, and the
claims are clear. Let $d>1$.

Step 1: $\Lambda$ is one orbit, and each point of $\Lambda$ is regular and lies in the interior of a continuous
geodesic arc. Let $p\in\Lambda$, with $x\ll p\ll y$ and $\tau(x,p)+\tau(p,y)=\tau(x,y)$, and put
$t=\tau(x,p)/\tau(x,y)\in(0,1)$. Then $\sigma_{xy}(p)\in G_t$ by Proposition~\ref{T:prop10}(2). By \hIso,
$G_t=K\cdot c_0(t)$, so $p=\iota_{xy}(\kappa c_0(t))$ for some $\kappa\in K$, and $r\mapsto\iota_{xy}(\kappa c_0(r))$,
$0<r<1$, is a continuous arc through $p$, increasing for $\ll$, along which $\tau$ is additive. So $p\in R$. Also
$p\in\Gamma c_0(t)$ by Lemma~\ref{T:comp} and the $K$-invariance of orbits (Lemma~\ref{H:lem5}(1)).

For $0<t'<t<t''<1$ the point $c_0(t)$ is a geodesic point of level $r=(t-t')/(t''-t')$ of $\hJ(c_0(t'),c_0(t''))$. So
by the same argument $c_0(t)\in\Gamma c_0(r)$. For fixed $t$ the number $r$ takes every value in $(0,1)$. So all points
$c_0(r)$, $0<r<1$, lie in one orbit, which we call $O_{\mathrm{geo}}$, and $\Lambda\subset O_{\mathrm{geo}}$.

We prove that $O_{\mathrm{geo}}=\Lambda$. Let $p\in\Lambda$ and let $g$ be a generator of $\Gamma$ defined at $p$. The
domain of $g$ is open, so it contains points $x'\ll p\ll y'$ of the arc through $p$ found above, and
$\tau(x',p)+\tau(p,y')=\tau(x',y')$. The map $g$ multiplies $V$ by a constant, hence $\tau$ by a constant. So
$g(x')\ll g(p)\ll g(y')$ and $\tau(g(x'),g(p))+\tau(g(p),g(y'))=\tau(g(x'),g(y'))$, that is, $g(p)\in\Lambda$. So
$\Lambda$ is invariant under the generators of $\Gamma$, and it contains the points $c_0(r)$. Hence
$O_{\mathrm{geo}}\subset\Lambda$.

So $\Lambda=O_{\mathrm{geo}}=\Gamma c_0(\tfrac12)$, and by Theorem~\ref{T:thm11} it is dense in $\MM$.

Step 2: a loop in $\Lambda$. By Proposition~\ref{I:I1.2} the open set $\MMp\setminus\GG$ is not empty, so it contains a
point $w\in\Lambda$. By Lemma~\ref{E:lem3}(d) there are $0<s<t<1$ with $c_0(s)\ll w\ll c_0(t)$. The points $c_0(s)$,
$w$, $c_0(t)$ are regular by Step 1. By Lemma~\ref{H:lem4}(2), applied with the arc $c_0$, the geodesic arcs
$\gamma_1=\iota_{c_0(s)w}\circ c_0$ and $\gamma_2=\iota_{wc_0(t)}\circ c_0$ extend continuously to $[0,1]$ with end
points $c_0(s),w$ and $w,c_0(t)$. Their interior points are in $\Lambda$. Let $e$ be the loop that consists of $c_0$
from $s$ to $t$, then $\gamma_2$ backwards, then $\gamma_1$ backwards. It lies in $\Lambda=O_{\mathrm{geo}}$.

Step 3: the projection. Along a chain for $\ll$, $a$ is strictly increasing and $b$ is strictly decreasing
(Lemma~\ref{E:lem1}(b)). So $\pi\circ c_0|_{[s,t]}$ is the graph of $f_A(\alpha)=(1-\alpha^{1/d})^d$ over $[s^d,t^d]$,
and $\pi\circ\gamma_1$ followed by $\pi\circ\gamma_2$ is the graph of a continuous strictly decreasing function $f_B$
on $[s^d,t^d]$ with the same end values. We have $f_B\le f_A$ because $\Omega\subset T_d$, and
$f_B(a(w))=b(w)<f_A(a(w))$ because $w\notin\GG$. The set
\[
U=\{(\alpha,\beta):s^d<\alpha<t^d,\ f_B(\alpha)<\beta<f_A(\alpha)\}
\]
is open and not empty, and $U\cap\dgeo=\emptyset$.

For $\omega_1=(\alpha_0,\beta_0)\in U$ the winding number of $\pi\circ e$ about $\omega_1$ is $-1$. Indeed, the graph
of $f_A$ avoids the closed downward vertical ray from $\omega_1$, and the graph of $f_B$ avoids the closed upward
vertical ray. Take the continuous branch of the angle about $\omega_1$ on the complement of the downward ray with
values in $(-\pi/2,3\pi/2)$. In it the left end point $(s^d,f_A(s^d))$ has an angle $\theta_l\in(\pi/2,3\pi/2)$ and the
right end point $(t^d,f_A(t^d))$ an angle $\theta_r\in(-\pi/2,\pi/2)$. In the branch on the complement of the upward
ray with values in $(-3\pi/2,\pi/2)$ the two points have the angles $\theta_l-2\pi$ and $\theta_r$. The total change
of the angle along $\pi\circ e$ is
\[
(\theta_r-\theta_l)+(\theta_l-2\pi-\theta_r)=-2\pi .
\]

Step 4: conclusion. Let $\omega_1\in U$. Then $\omega_1\notin\pi(e(S^1))$, and $\omega_1\ne\omega_{1/2}$ because
$\omega_{1/2}\in\dgeo$. By Lemma~\ref{I:W} there are a similarity $\iota$ and $\theta\in S^1$ with
$\pi(\iota(e(\theta)))=\omega_1$ and $\iota(e(\theta))\in\Gamma e(\theta)=O_{\mathrm{geo}}$. Orbits of $\Gamma$ are
$K$-invariant (Lemma~\ref{H:lem5}(1)), so by \hIso\ $F_{\omega_1}=K\cdot\iota(e(\theta))\subset O_{\mathrm{geo}}$. Hence
$U\subset\Omega$, which proves the last claim of the theorem, and $\pi^{-1}(U)\subset O_{\mathrm{geo}}$. The set
$\pi^{-1}(U)$ is open and not empty. So $O_{\mathrm{geo}}$ is not meagre, and Theorem~\ref{T:thm12} gives \hT. Then
$\MMp=O_{\mathrm{geo}}=\Lambda$.
\end{proof}

\begin{remark}[where the hypotheses enter]\label{I:rem:I2}
Hypothesis \hIso\ is used in Step 1, where $G_t$ is one $K$-orbit, so that all geodesic points lie in one
$\Gamma$-orbit, and in Step 4, where an orbit that meets a fibre contains it, so that an open subset of the plane set
$\Omega$ pulls back to an open subset of an orbit. Axiom \AxP\ is used through Theorem~\ref{T:thm11} (dense orbits;
this rests on Proposition~\ref{T:prop8}, by which a point is a limit of its past) and through Theorem~\ref{T:thm12}.
Self-similarity is used through Proposition~\ref{T:prop10} and Lemma~\ref{I:W}.
\end{remark}

\begin{proposition}[the base is the whole region]\label{I:I1.3}
\begin{enumerate}[label=\textup{(\roman*)},nosep]
\item \textup{(No \hT, no \hIso.)} If $d>1$, there are $w_k\in\MMp$ with $\pi(w_k)\to(0,0)$.
\item Assume \hIso\ and $d>1$. Then
  \[
  \Omega=T_d\cap(0,1)^2=\{(\alpha,\beta)\in(0,1)^2:\alpha^{1/d}+\beta^{1/d}\le1\},
  \]
  and $\pi(\MM)=T_d$. \textup{(}If $d=1$, then $\Omega=\dgeo$.\textup{)}
\end{enumerate}
\end{proposition}

\begin{proof}
(i) Let $p=c_0(\tfrac12)$. The set of $z\in\MMp$ with $V(z,p)=0=V(p,z)$ has measure $1-2^{1-d}>0$ by
Lemma~\ref{A:lemA}. The measure $\mu$ has no atoms, because $\lambda$ has none and $\Phi$ is injective on a set of full
measure. So we can take such a point $z\ne p$.

The set $S=\{s\in(0,1):c_0(s)\ll z\}$ is non-empty (Lemma~\ref{E:lem3}(d)), an initial segment of $(0,1)$ (transitivity)
and open (continuity). It does not contain $\tfrac12$. So $s_z=\sup S\in(0,\tfrac12]$ and $V(c_0(s_z),z)=0$. Dually,
$t_z=\inf\{t\in(0,1):z\ll c_0(t)\}\in[\tfrac12,1)$ and $V(z,c_0(t_z))=0$. If $s_z=t_z$, then both are $\tfrac12$ and
$c_0(s)\ll z\ll c_0(t)$ for all $s<\tfrac12<t$, so by Lemma~\ref{E:lem1}(a)
\[
\delta(z,p)\le t^d-s^d+(1-s)^d-(1-t)^d\longrightarrow0\qquad(s\uparrow\tfrac12,\ t\downarrow\tfrac12),
\]
and $z=p$, a contradiction. So $s_z<t_z$. For small $\varepsilon>0$ put $x_\varepsilon=c_0(s_z-\varepsilon)$ and
$y_\varepsilon=c_0(t_z+\varepsilon)$. Then $z\in\hJ(x_\varepsilon,y_\varepsilon)$, and by
Proposition~\ref{T:prop10}(2)
\[
\pi(\sigma_{x_\varepsilon y_\varepsilon}(z))
=\frac{(V(x_\varepsilon,z),\ V(z,y_\varepsilon))}{(t_z-s_z+2\varepsilon)^d}\longrightarrow(0,0)
\qquad(\varepsilon\to0).
\]

(ii) By Theorem~\ref{I:I2}, \hT\ holds. Let $\omega_1=(\alpha_1,\beta_1)$ with $\alpha_1,\beta_1>0$ and
$\alpha_1^{1/d}+\beta_1^{1/d}<1$. Take $w$ from (i) with $a(w)<\alpha_1$ and $b(w)<\beta_1$, and take $0<s<t<1$ with
$c_0(s)\ll w\ll c_0(t)$ and $t^d>\alpha_1$ (Lemma~\ref{E:lem3}(d)). By Theorem~\ref{E:thm4}(a), which assumes \hT, the
geodesic arcs from $c_0(s)$ to $w$ and from $w$ to $c_0(t)$ are continuous up to their end points. Let $e$ be the loop
of Step 2 of the proof of Theorem~\ref{I:I2} for this $w$, and let $f_A$, $f_B$ be as in Step 3 there.

We have $a\ge s^d$ along the loop, so $s^d\le a(w)<\alpha_1<t^d$. The point of the graph of $f_B$ over $\alpha_1$ lies on
the second arc, where $b\le b(w)$. So $f_B(\alpha_1)\le b(w)<\beta_1<f_A(\alpha_1)$. By the computation of Step 3 the
winding number of $\pi\circ e$ about $\omega_1$ is $-1$; and $\omega_1\ne\omega_{1/2}$. By Lemma~\ref{I:W},
$\omega_1\in\Omega$.

So $\Omega$ contains all $(\alpha,\beta)\in(0,1)^2$ with $\alpha^{1/d}+\beta^{1/d}<1$. By Proposition~\ref{I:I1.1} it is
closed in $(0,1)^2$ and lies in $T_d$. So $\Omega=T_d\cap(0,1)^2$. Since $\MMp$ is dense in the compact space $\MM$,
$\pi(\MM)$ is the closure of $\Omega$, which is $T_d$. If $d=1$, then $D$ is the chain law and
$\Omega=\{(t,1-t):0<t<1\}=\dgeo$.
\end{proof}

\subsection{Results from the literature}

We quote the statements used below and in the next sections.

\begin{theorem}[{\cite[Theorem~5.2.12]{LD}}, after Gleason, Montgomery, Yamabe and Zippin]\label{I:lit:LD5212}
``Let $M$ be a metric space that is connected, locally connected, locally compact, and has finite topological
dimension. Assume that the isometry group $\mathrm{Isom}(M)$ of $M$ acts transitively on $M$. Then $\mathrm{Isom}(M)$
has the structure of a Lie group with finitely many connected components, and $M$ has the structure of a smooth
manifold for which the action $\mathrm{Isom}(M)\curvearrowright M$ is smooth.''
\end{theorem}

It is proved in \cite{LD} from the following theorem, which is proved there from the Gleason--Yamabe theorem.

\begin{theorem}[{\cite[Theorem~5.2.3]{LD}}]\label{I:lit:LD523}
``Let $G$ be a topological group that is locally compact and second countable. Let $X$ be a Hausdorff topological space
that is connected, locally connected, locally compact, and finite-dimensional. Assume that $G$ acts on $X$
continuously, faithfully, and transitively. Then $G$ is a Lie group.''
\end{theorem}

\begin{remark}\label{I:rem:MZ}
A related statement is in the book of Montgomery and Zippin \cite[Section~6.3, page~243]{MZ}. The notes \cite{LD} say
of it that it needs an extra hypothesis (``Property A'') and that ``a clean argument for the above statement is not
present in the literature''. We therefore quote \cite{LD} and not the book.
\end{remark}

\begin{theorem}[Szpilrajn's theorem, {\cite[7.5]{AKP}}]\label{I:lit:Szp}
``Let $X$ be a separable metric space. Assume $\operatorname{TopDim}X\ge m$. Then $\operatorname{HausMes}_mX>0$. In
particular, $\operatorname{TopDim}X\le\operatorname{HausDim}X$.''
\end{theorem}

Here $\operatorname{TopDim}$ is the covering dimension. The definition in \cite{AKP} is worded for compact spaces; for a
separable metric space that is not compact we use the statement in the form of Hurewicz and Wallman
\cite[Theorem~VII~2]{HW}, with the covering dimension in the usual sense, which \cite{AKP} cite for it.

In \cite{AKP} this is a consequence of Theorems V~8 and VII~2 of the book of Hurewicz and Wallman.

\begin{theorem}[{\cite[Corollary~2B.4, page~172]{Hatcher}}]\label{I:lit:Hat2B4}
``If $M$ is a compact $n$-manifold and $N$ is a connected $n$-manifold, then an embedding $h:M\to N$ must be
surjective, hence a homeomorphism.''
\end{theorem}

An $n$-manifold in \cite{Hatcher} is a Hausdorff space locally homeomorphic to $\R^n$; the corollary follows from
invariance of domain, \cite[Theorem~2B.3]{Hatcher}.

\subsection{Unique geodesics}

We use three elementary facts.

(i) The Hausdorff dimension of a metric space is at most its upper box dimension. Indeed, a cover by $N(\varepsilon)$
sets of diameter at most $\varepsilon$ gives
$\mathcal H^s_\varepsilon\le N(\varepsilon)\varepsilon^s\to0$ along a sequence $\varepsilon\to0$ for every $s$ above
the box dimension.

(ii) If every point $x$ of a metric space $X$ has, for every $\varepsilon>0$, an $\eta>0$ such that $B(x,\eta)$ lies in
one connected subset of $B(x,\varepsilon)$, then $X$ is locally connected. Indeed, let $U$ be open, $C$ a component of
$U$, $x\in C$ and $B(x,\varepsilon)\subset U$. The connected subset of $B(x,\varepsilon)$ that contains $B(x,\eta)$
meets $C$, so it lies in $C$. So $C$ is open.

(iii) The upper box dimension of $(\MM,\delta)$ is at most $2d+2$. This is Proposition~\ref{T:dim}; see also
Lemma~\ref{E:lem3}(c).

\begin{theorem}[unique geodesics]\label{I:I4.1}
Assume \hIso. Then $G_t=\{c_0(t)\}$ for every $t\in(0,1)$. Consequently:
\begin{enumerate}[label=\textup{(\alph*)},nosep]
\item $\GG=c_0((0,1))$, and $\pi$ maps $\GG$ homeomorphically onto $\dgeo$;
\item every $\kappa\in K$ fixes $c_0$ pointwise;
\item for $x\ll y$ in $\MM$ and $0<t<1$ there is exactly one $z\in\hJ(x,y)$ with $\tau(x,z)=t\,\tau(x,y)$ and
  $\tau(z,y)=(1-t)\,\tau(x,y)$, namely $\iota_{xy}(c_0(t))$, for every choice of $\iota_{xy}$; the set of all
  $z\in\hJ(x,y)$ with $\tau(x,z)+\tau(z,y)=\tau(x,y)$ is the arc $\iota_{xy}(c_0((0,1)))$.
\end{enumerate}
\end{theorem}

Hypothesis \hT\ holds here by Theorem~\ref{I:I2}, but the proof does not use it.

\begin{proof}
Fix $t$, put $p=c_0(t)$, and for $\rho\in(0,1]$ let
\[
J_\rho=\hJ(c_0(u),c_0(v)),\qquad u=u(\rho)=t(1-\rho),\quad v=v(\rho)=t+(1-t)\rho .
\]
Then $J_1=\MMp$, $V(c_0(u),c_0(v))=\rho^d$, and $p$ is a geodesic point of level $t$ of $J_\rho$. Let $\mathcal Y$ be
the set of pairs $(\rho,\iota)$ with $\rho\in(0,1]$ and $\iota$ a similarity of $\MMp$ onto $J_\rho$. A sequence
converges in $\mathcal Y$ if $\rho_k\to\rho$ and $\iota_k\to\iota$ uniformly on each set $E_j=\{a\ge1/j,\ b\ge1/j\}$.
Fix $j$ with $G_t\subset E_j$.

Step 0: $\iota(G_t)\subset G_t$ and $p\in\iota(G_t)$ for $(\rho,\iota)\in\mathcal Y$. Let $q\in G_t$ and $z=\iota(q)$. By
Proposition~\ref{T:prop10}(2), $\tau(c_0(u),z)=\rho t$ and $\tau(z,c_0(v))=\rho(1-t)$. By Lemma~\ref{E:lem1}(b) (and
trivially if $\rho=1$),
\[
\tau(\hz,z)\ge u+\rho t=t,\qquad \tau(z,\ho)\ge\rho(1-t)+1-v=1-t,\qquad \tau(\hz,z)+\tau(z,\ho)\le1 .
\]
So $z\in G_t$. Also $\tau(c_0(u),p)=\rho t$ and $\tau(p,c_0(v))=\rho(1-t)$, so $\iota^{-1}(p)\in G_t$.

Step 1: the set $\mathcal Y_p=\{(\rho,\iota)\in\mathcal Y:\iota(p)=p\}$ meets every level $\rho$. Take any $\iota$ over
$\rho$, which exists by Proposition~\ref{T:prop10}(2). By Step 0 and \hIso, $\iota^{-1}(p)=\kappa p$ with $\kappa\in K$.
Then $(\rho,\iota\circ\kappa)\in\mathcal Y_p$.

Step 2: the projection $\pr:\mathcal Y_p\to(0,1]$ maps open and closed sets to open and closed sets. The argument is
that of Lemma~\ref{I:W}.
\begin{enumerate}[label=\textup{(\arabic*)},nosep]
\item If $(\rho_k,\iota_k)\in\mathcal Y_p$ and $\rho_k\to\rho>0$, then a subsequence converges in $\mathcal Y$
  (Lemmas~\ref{T:prop10-lim} and~\ref{sim:between}(a)), and the limit fixes $p$, so it lies in $\mathcal Y_p$.
\item If $(\rho,\iota)\in\mathcal Y_p$ and $\rho_k\to\rho$, then along a subsequence there are elements of
  $\mathcal Y_p$ over $\rho_k$ that converge to $(\rho,\iota)$. Take $(\rho_k,\iota'_k)\in\mathcal Y_p$ by Step 1, a
  limit $(\rho,\iota')\in\mathcal Y_p$ of a subsequence by (1), and $\kappa\in K$ with $\iota'=\iota\circ\kappa$
  (Lemma~\ref{sim:between}(b)). Then $\kappa p=\iota^{-1}(\iota'(p))=\iota^{-1}(p)=p$, so
  $(\rho_k,\iota'_k\circ\kappa^{-1})\in\mathcal Y_p$, and these elements converge to $(\rho,\iota)$ because
  $\kappa^{-1}E_i=E_i$ for every $i$.
\end{enumerate}
By (1) the image of an open and closed set is closed, and by (2) it is open. Since $(0,1]$ is connected, a non-empty
open and closed subset of $\mathcal Y_p$ projects onto $(0,1]$.

Step 3: shrinking. For $z\in J_\rho$, Lemma~\ref{E:lem1}(a) gives $P_{c_0(u)}\le P_z\le P_{c_0(v)}$ and
$P_{c_0(u)}\le P_p\le P_{c_0(v)}$, and the reverse inequalities for futures. So
\[
\delta(z,p)\le v^d-u^d+(1-u)^d-(1-v)^d=:\Delta(\rho),\qquad \Delta(\rho)\to0\quad(\rho\to0).
\]

Step 4: for $q\in G_t$ the set $C_q=\{\iota(q):(\rho,\iota)\in\mathcal Y_p\}\cup\{p\}$ is a connected subset of $G_t$
that contains $p$ and $q$. We have $C_q\subset G_t$ by Step 0, and $q\in C_q$ because $(1,\id)\in\mathcal Y_p$. Let
\[
Y_q=\{(\rho,\iota(q)):(\rho,\iota)\in\mathcal Y_p\}\cup\{(0,p)\}\subset[0,1]\times G_t .
\]
The set $Y_q$ is compact: a sequence of elements $(\rho_k,\iota_k(q))$ with $\rho_k\to\rho>0$ has a subsequence that
converges in $Y_q$ by (1), and if $\rho_k\to0$ then $\iota_k(q)\to p$ by Step 3. Suppose $Y_q=A\sqcup B$ with $A,B$
closed, $(0,p)\in B$ and $A\ne\emptyset$. The map $(\rho,\iota)\mapsto(\rho,\iota(q))$ from $\mathcal Y_p$ onto
$Y_q\setminus\{(0,p)\}$ is continuous, and $A$ is open and closed in $Y_q\setminus\{(0,p)\}$. So the preimage of $A$ is
open, closed and non-empty, and by Step 2 it contains elements over a sequence $\rho_k\to0$. Their images lie in $A$ and
converge to $(0,p)$ by Step 3. Since $A$ is closed, $(0,p)\in A$, a contradiction. So $Y_q$ is connected, and $C_q$ is
its image under the projection to $G_t$.

Step 5: $G_t$ is connected and locally connected. It is connected by Step 4. Let $\varepsilon>0$, and choose $\rho_1$
with $\Delta(\rho)<\varepsilon$ for $\rho\le\rho_1$ (Step 3). The set
$\{\iota|_{E_j}:(\rho,\iota)\in\mathcal Y_p,\ \rho\ge\rho_1\}$ is compact for uniform convergence by (1), hence
equicontinuous. So there is $\eta>0$ with
\[
\delta(\iota(q),p)=\delta(\iota(q),\iota(p))<\varepsilon\qquad\text{whenever }q\in E_j,\ \delta(q,p)<\eta,\ \rho\ge\rho_1 .
\]
So for $q\in G_t$ with $\delta(q,p)<\eta$ the connected set $C_q$ lies in $B(p,\varepsilon)$. All these sets contain $p$,
so their union is a connected subset of $B(p,\varepsilon)\cap G_t$ that contains $B(p,\eta)\cap G_t$. The group $K$ acts
on $G_t$ transitively by \hIso\ and by isometries, so the same holds at every point of $G_t$ with the same $\eta$. By
fact (ii), $G_t$ is locally connected.

Step 6: $G_t$ is a closed manifold. The space $(G_t,\delta)$ is a compact, connected, locally connected metric space.
Its upper box dimension is at most $2d+2$ by fact (iii), so its topological dimension is finite by fact (i) and
Theorem~\ref{I:lit:Szp}. Its isometry group contains the image of $K$, which is transitive. By
Theorem~\ref{I:lit:LD5212}, $G_t$ is a smooth manifold. It is compact and connected, so it is a compact connected
$n$-manifold for one $n\ge0$.

Step 7: $G_t$ is a point. Let $(\rho,\iota)\in\mathcal Y$. The map $\iota|_{G_t}$ is continuous and injective on a compact
space, so it is an embedding of $G_t$ into $G_t$ (Step 0). By Theorem~\ref{I:lit:Hat2B4} it is surjective:
$G_t=\iota(G_t)\subset J_\rho$. This holds for every $\rho\in(0,1]$. By Step 3, every point $z$ of $G_t$ has
$\delta(z,p)\le\Delta(\rho)$ for every $\rho$, so $G_t=\{p\}$.

It remains to prove the consequences. (a) We have $\GG=\bigcup_tG_t=c_0((0,1))$ and $\pi(c_0(t))=\omega_t$. The map $c_0$ is
continuous and injective, and $t$ is a continuous function of $\omega_t$; so $\pi:\GG\to\dgeo$ is a homeomorphism.
(b) Every $\kappa\in K$ preserves $a$ and $b$ (Lemma~\ref{I:I0.1}(i)), so $\kappa G_t=G_t$, that is,
$\kappa c_0(t)=c_0(t)$ for $0<t<1$; for $t=0,1$ this follows by continuity. (c) By Proposition~\ref{T:prop10}(2) the map
$\sigma_{xy}$ carries the set of all $z\in\hJ(x,y)$ with $\tau(x,z)=t\,\tau(x,y)$ and $\tau(z,y)=(1-t)\,\tau(x,y)$ onto
$G_t=\{c_0(t)\}$. The map $\iota_{xy}$ is unique up to $K$, and $K$ fixes $c_0(t)$. If
$\tau(x,z)+\tau(z,y)=\tau(x,y)$ with $z\in\hJ(x,y)$, then $z$ is in this set for $t=\tau(x,z)/\tau(x,y)\in(0,1)$; this
gives the last statement.
\end{proof}

\begin{remark}[where the hypotheses enter]\label{I:rem:I4.1}
Hypothesis \hIso\ is used in Step 1 (some similarity onto $J_\rho$ fixes $p$), in Step 5 (homogeneity of $G_t$) and in
Step 6 (transitive isometry group). Self-similarity gives similarities onto $J_\rho$ for a continuum of scales $\rho$,
which is what Step 2 needs, and it is used through Proposition~\ref{T:prop10}. Axiom \AxP\ is used only through the
existence of $\MM$ and Proposition~\ref{T:prop10}.
\end{remark}
\section{Rigidity along the axis, the Lie group and the manifold}\label{sec:isolie}

\subsection{Similarities and axis intervals}\label{sec:isolie-sim}

Throughout this section \hIso{} is assumed; it is repeated in each statement. By Theorem~\ref{I:I4.1},
$K$ fixes $c_0$ pointwise and geodesics are unique, and by Theorem~\ref{I:I2}, \hT{} holds. We write
\[
  P=\{(s,t):0\le s<t\le 1\},\qquad P^\circ=\{(s,t):0<s<t<1\},\qquad J(s,t)=\hJ(c_0(s),c_0(t)),
\]
and call $J(s,t)$, $(s,t)\in P$, an \emph{axis interval} of $\MM$. So $J(0,1)=\MMp$ and
$V(c_0(s),c_0(t))=(t-s)^d$.

Similarities between intervals are defined in Definition~\ref{T:similarity}: a similarity
$g:J\to J'$ is a homeomorphism with $V(gp,gq)=c\,V(p,q)$ and $g_*(\mu|_J)=c^{-1}\mu|_{J'}$ for a constant
$c>0$. The maps $\sigma_{\xi\zeta}$ and $\iota_{\xi\zeta}$ of Proposition~\ref{T:prop10}(2) are similarities, and
compositions and inverses of similarities are similarities. For an interval $J$ we write $\Aut(J)$ for the
group of similarities $J\to J$, and $\sigma_J$, $\iota_J=\sigma_J^{-1}$ for a fixed choice of the maps of
Proposition~\ref{T:prop10}(2).

\begin{lemma}[similarities between intervals]\label{I:simfacts}
Assume \hIso. Let $J=\hJ(x,y)$ and $J'=\hJ(x',y')$ be intervals of $\MM$, $x\ll y$, $x'\ll y'$.
\begin{enumerate}[label=\textup{(\alph*)}]
\item A similarity $\MMp\to\MMp$ has $c=1$ and is the restriction of an element of $K$; conversely every
  element of $K$ restricts to a similarity $\MMp\to\MMp$. The similarities $J\to J'$ are exactly the maps
  $\iota_{J'}\circ\kappa\circ\sigma_J$, $\kappa\in K$. In particular $\Aut(J)=\iota_JK\sigma_J$.
\item Let $g:J\to J'$ be a similarity with constant $c$, and put $gx:=x'$, $gy:=y'$. Then
  $V(gu,gv)=c\,V(u,v)$ for $u,v\in J\cup\{x,y\}$ with $u\ll v$, and $g(\hJ(u,v))=\hJ(gu,gv)$ for all such $u,v$;
  the restriction of $g$ to $\hJ(u,v)$ is a similarity.
\item A similarity $g:J\to J'$ maps the geodesic from $x$ to $y$ onto the geodesic from $x'$ to $y'$, affinely in
  the parameter: $g(\iota_J(c_0(r)))=\iota_{J'}(c_0(r))$ for $0<r<1$.
\item A similarity $g$ between the axis intervals $J(s,t)$ and $J(s',t')$ satisfies $g(c_0(r))=c_0(Ar)$ for
  $s<r<t$, where $A$ is the increasing affine map with $As=s'$, $At=t'$, and it maps $J(r,r')$ onto $J(Ar,Ar')$
  for $s\le r<r'\le t$.
\item Let $(\xi_k,\zeta_k)\to(\xi,\zeta)$ in $\MM\times\MM$ with $V(\xi,\zeta)>0$, and let $\iota_k$ be
  similarities of $\MMp$ onto $\hJ(\xi_k,\zeta_k)$. Then along a subsequence $\iota_k\to\iota_\infty$ uniformly on
  each set $\{a\ge 1/j,\ b\ge 1/j\}$ and $\iota_k^{-1}\to\iota_\infty^{-1}$ uniformly on compact subsets of
  $\hJ(\xi,\zeta)$, where $\iota_\infty$ is a similarity of $\MMp$ onto $\hJ(\xi,\zeta)$.
\end{enumerate}
Parts \textup{(a)}, \textup{(b)} and \textup{(e)} do not use \hIso.
\end{lemma}

\begin{proof}
(a) Let $g:\MMp\to\MMp$ be a similarity. Both sides of $g_*(\mu|_{\MMp})=c^{-1}\mu|_{\MMp}$ have positive finite
total mass, and $g_*$ does not change the total mass, so $c=1$. So $g$ preserves $\mu$ and $V$, and by
Lemma~\ref{T:prop10-uniq}(a)
it is the restriction of an element of $K$. Conversely, an element of $K$ preserves $\mu$ and $V$
(Proposition~\ref{T:prop10}(1)) and maps $\MMp$ onto itself (Lemma~\ref{I:I0.1}(i)). If $g:J\to J'$ is a
similarity, then $\sigma_{J'}\circ g\circ\iota_J$ is a similarity $\MMp\to\MMp$, hence the restriction of some
$\kappa\in K$, and $g=\iota_{J'}\kappa\sigma_J$. Conversely such a map is a composition of similarities.

(b) Write $g=\iota_{J'}\kappa\sigma_J$ as in (a). By Proposition~\ref{T:prop10}(2) and
Lemma~\ref{I:I0.1}(i), for $u\in J$,
\[
  \frac{V(x',gu)}{V(x',y')}=a(\kappa\sigma_Ju)=a(\sigma_Ju)=\frac{V(x,u)}{V(x,y)},\qquad
  \frac{V(gu,y')}{V(x',y')}=b(\sigma_Ju)=\frac{V(u,y)}{V(x,y)},
\]
and $c=V(x',y')/V(x,y)$. This is the first claim when $u=x$ or $v=y$; for $u,v\in J$ it is the definition. Let
$u\ll v$ be in $J\cup\{x,y\}$. If $q\in\hJ(u,v)$, then $q\in J$ by transitivity of $\ll$
(Lemma~\ref{E:lem1}(b)), and likewise $\hJ(gu,gv)\subset J'$. Since $g$ is a bijection $J\to J'$ that multiplies
$V$ by a constant (end points included),
\[
  g(\hJ(u,v))=\{q'\in J':V(gu,q')>0,\ V(q',gv)>0\}=\hJ(gu,gv).
\]
(For $u,v\in J$ this is Lemma~\ref{E:lem2}.) The restriction of $g$ is a homeomorphism that satisfies the two
identities of a similarity with the same constant $c$.

(c) By the two displayed identities of (b), $g$ maps a point $z\in J$ with $\tau(x,z)=r\tau(x,y)$ and
$\tau(z,y)=(1-r)\tau(x,y)$ to a point $z'\in J'$ with $\tau(x',z')=r\tau(x',y')$ and
$\tau(z',y')=(1-r)\tau(x',y')$. By Theorem~\ref{I:I4.1}(c) these points are $\iota_J(c_0(r))$ and
$\iota_{J'}(c_0(r))$.

(d) The point $c_0(s+(t-s)r)$ lies in $J(s,t)$ and has clock distances $(t-s)r$ and $(t-s)(1-r)$ to the end points
of $J(s,t)$; so by Theorem~\ref{I:I4.1}(c) it is $\iota_{J(s,t)}(c_0(r))$. The same holds for $J(s',t')$. So the
first claim is (c), and the second is (b).

(e) By Lemma~\ref{H:lem0}
there are, along a subsequence, similarities $\iota'_k$ of $\MMp$ onto $\hJ(\xi_k,\zeta_k)$ and a similarity
$\iota'_\infty$ onto $\hJ(\xi,\zeta)$ with the two convergence properties. By (a), $\iota_k=\iota'_k\kappa_k$ with
$\kappa_k\in K$. Since $K$ is compact in the topology of uniform convergence (Proposition~\ref{T:prop10}(1)), we
may assume $\kappa_k\to\kappa$ uniformly. Put $\iota_\infty=\iota'_\infty\kappa$. The set
$E_j=\{a\ge1/j,\ b\ge1/j\}$ is compact and $K$-invariant, and $\iota'_\infty$ is uniformly continuous on it, so
$\iota'_k\kappa_k\to\iota'_\infty\kappa$ uniformly on $E_j$. And
$\iota_k^{-1}=\kappa_k^{-1}(\iota'_k)^{-1}\to\kappa^{-1}(\iota'_\infty)^{-1}$ uniformly on compact subsets of
$\hJ(\xi,\zeta)$, because the $\kappa_k^{-1}$ are isometries that converge uniformly to $\kappa^{-1}$.
\end{proof}

\subsection{Facts about compact groups}\label{sec:isolie-compact}

The following is quoted from D.~B.~Lim's expository notes \cite{Lim}. There a representation of $G$ is ``a pair
$(\pi,V)$ where $V$ is a finite-dimensional $\mathbb{C}$-vector space and $\pi:G\to\GL(V)$ a continuous group
homomorphism'', and ``a matrix coefficient is a function $\Pi:G\to\mathbb{C}$ such that $\Pi(g)=L(\pi(g)v)$ for
some representation $(\pi,V)$ of $G$, $v\in V$ and $L\in V^*$''. The notes also state (Section~2.1): ``Given a
compact (not necessarily Hausdorff) group $G$, there is a regular Borel measure $\mu_L$ that is left-invariant and
unique up to multiplication by a constant'', where compactness ``ensures the left and right-invariant measures
coincide''; and ``the complex conjugate of a matrix coefficient is also a matrix coefficient''.

\begin{theorem}[Peter--Weyl; {\cite[Proposition~3.4]{Lim}}]\label{I:lit:PW}
``Let $G$ be a compact Hausdorff group. The space of matrix coefficients is dense in $C(G)$.''
\end{theorem}

Here $C(G)$ carries the supremum norm. The facts in the next lemma are standard. We include the proofs because
they are often stated for compact Lie groups only, and $K$ is not yet known to be a Lie group.

\begin{lemma}\label{I:F}
Let $G$ be a compact Hausdorff group with normalised Haar measure $\dd k$. Representations are continuous and
finite-dimensional over $\mathbb{C}$.
\begin{enumerate}[label=\textup{(F\arabic*)}]
\item A representation of $G$ is unitary for some inner product, hence a direct sum of irreducible ones.
\item The characters of irreducible unitary representations have norm $1$ in $L^2(G)$, and characters of
  inequivalent ones are orthogonal.
\item Two unitary representations of $G$ with different characters have characters at $L^2$-distance at
  least $1$; equal characters imply equivalence.
\item Irreducible unitary representations separate the points of $G$.
\item A unitary $n\times n$ matrix of trace $n$ is the identity.
\end{enumerate}
\end{lemma}

\begin{proof}
(F1) Average an inner product over $G$; the result is an invariant inner product. Orthogonal complements of
invariant subspaces are invariant, so induction on the dimension gives the decomposition.

(F2) For irreducible unitary $(\rho,W)$, $(\rho',W')$ consider the operator
\[
  \mathcal{P}(T)=\int\rho(k)T\rho'(k)^{-1}\,\dd k\qquad\text{on }\Hom(W',W).
\]
By invariance of Haar measure
$\mathcal{P}(T)\in\Hom_G(W',W)$, and $\mathcal{P}(T)=T$ for $T\in\Hom_G(W',W)$. So $\mathcal{P}$ is a projection
onto $\Hom_G(W',W)$, whose dimension is $1$ if $\rho\cong\rho'$ and $0$ otherwise (Schur's lemma). The trace of
$\mathcal{P}$ is this dimension, and it equals $\int\chi_\rho(k)\overline{\chi_{\rho'}(k)}\,\dd k$, because the
operator $T\mapsto\rho(k)T\rho'(k)^{-1}$ has trace $\chi_\rho(k)\chi_{\rho'}(k^{-1})$.

(F3) By (F1) and (F2) the two characters are $\sum_im_i\chi_i$ and $\sum_im_i'\chi_i$ with integers
$m_i,m_i'\ge0$ and the characters $\chi_i$ of finitely many pairwise inequivalent irreducible representations. The
squared distance is $\sum_i(m_i-m_i')^2$. It is an integer; if it is $0$, all multiplicities agree and the
representations are equivalent, and otherwise it is at least $1$.

(F4) For $g\ne1$ take $f\in C(G)$ with $f(g)\ne f(1)$. By Theorem~\ref{I:lit:PW} some matrix coefficient
$L(\pi(\cdot)v)$ takes different values at $g$ and $1$. So $\pi(g)\ne1$, and by (F1) some irreducible summand
$\rho$ of $\pi$, unitary for a suitable inner product, has $\rho(g)\ne1$.

(F5) The matrix is diagonalisable, and its eigenvalues have modulus $1$ and sum $n$; so all of them are $1$.
\end{proof}

\subsection{Rigidity}\label{sec:isolie-rig}

\begin{theorem}[rigidity along the axis]\label{I:R}
Assume \hIso.
\begin{enumerate}[label=\textup{(R\arabic*)},start=1]
\item[\textup{(R1)}] Let $(s,t)\in P$, $J=J(s,t)$, and let $\iota:\MMp\to J$ be a similarity. Then
  $\varphi_\iota(\kappa)=\iota^{-1}\circ\kappa\circ\iota$ defines a topological automorphism $\varphi_\iota$ of the
  group $K$. Equivalently, $\kappa\mapsto\kappa|_J$ is an isomorphism of $K$ onto $\Aut(J)$: an element of $K$ that
  is the identity on $J$ is the identity, and every automorphism of $J$ is the restriction of exactly one element
  of $K$.
\item[\textup{(R1$'$)}] More generally, if $J_1$ is an interval with end points $x\ll y$ in $\MM$, and
  $J\subset J_1$ is an interval whose end points lie on the geodesic from $x$ to $y$ (the end points $x$, $y$
  allowed), then $\alpha\mapsto\alpha|_J$ is an isomorphism of $\Aut(J_1)$ onto $\Aut(J)$.
\item[\textup{(R2)}] If $\kappa\in K$ is the identity on a non-empty open subset of $\MM$, then $\kappa=\id$.
\item[\textup{(R3)}] For $(s,t)\in P$ and a similarity $\sigma:J(s,t)\to\MMp$, the rule
  $\Psi_{s,t}(\pi(w))=\pi(\sigma w)$ defines a homeomorphism $\Psi_{s,t}$ of $\Omega_{s,t}=\pi(J(s,t))$ (an open
  subset of $\Omega$) onto $\Omega$, independent of $\sigma$. So for $w,w'\in J(s,t)$: $w'\in Kw$ if and only if
  $\sigma w'\in K\sigma w$ (the position of a point in an axis interval determines its $K$-orbit).
\end{enumerate}
\end{theorem}

\begin{proof}[Proof of \textup{(R1)}]
Step 1: $\varphi_\iota$ is a continuous homomorphism $K\to K$. An element $\kappa\in K$ fixes $c_0(s)$ and
$c_0(t)$ (Theorem~\ref{I:I4.1}(b)) and preserves $V$, so $\kappa J=J$, and $\iota^{-1}\kappa\iota$ is a similarity of
$\MMp$ onto itself, that is, an element of $K$ (Lemma~\ref{I:simfacts}(a)). Clearly $\varphi_\iota$ is a
homomorphism. If $\kappa_n\to\kappa$ uniformly, then $\iota^{-1}\kappa_n\iota\to\iota^{-1}\kappa\iota$ pointwise on
$\MMp$, hence uniformly on $\MM$, because these maps are isometries of the compact space $\MM$ and $\MMp$ is dense.

By Lemma~\ref{I:simfacts}(a) the other similarities of $\MMp$ onto $J$ are $\iota\kappa_0$, $\kappa_0\in K$, and
$\varphi_{\iota\kappa_0}(\kappa)=\kappa_0^{-1}\varphi_\iota(\kappa)\kappa_0$. So for a class function $\chi$ on $K$
the function $X_\chi(s,t)=\chi\circ\varphi_\iota$ on $K$ depends on $(s,t)$ only.

Step 2: $X_\chi:P\to L^2(K)$ is continuous for every continuous class function $\chi$. Let
$(s_k,t_k)\to(s,t)$ in $P$, and let $\iota_k$ be similarities of $\MMp$ onto $J(s_k,t_k)$. The map $c_0$ is
continuous on $[0,1]$ (Lemma~\ref{E:lem3}(b)), so by Lemma~\ref{I:simfacts}(e) a subsequence has
$\iota_k\to\iota_\infty$ uniformly on each $\{a\ge1/j,\ b\ge1/j\}$ and $\iota_k^{-1}\to\iota_\infty^{-1}$ uniformly
on compact subsets of $J(s,t)$, with $\iota_\infty$ a similarity onto $J(s,t)$. Fix $\kappa\in K$ and $m\in\MMp$.
Then $\kappa\iota_km\to\kappa\iota_\infty m\in J(s,t)$. These points lie in one compact subset of $J(s,t)$ for
large $k$, so $\iota_k^{-1}\kappa\iota_km\to\iota_\infty^{-1}\kappa\iota_\infty m$. Hence
$\varphi_{\iota_k}(\kappa)\to\varphi_{\iota_\infty}(\kappa)$ pointwise on $\MMp$, so in $K$ (as in Step 1), and
$\chi(\varphi_{\iota_k}(\kappa))\to\chi(\varphi_{\iota_\infty}(\kappa))$, for every $\kappa\in K$. By dominated
convergence $X_\chi(s_k,t_k)\to X_\chi(s,t)$ in $L^2(K)$ along the subsequence. Every subsequence of the given
sequence has such a further subsequence, so the whole sequence converges.

Step 3: representations are preserved. Let $\rho$ be an irreducible unitary representation of $K$, of
dimension $n$. Then $X_{\chi_\rho}(s,t)$ is the character of the $n$-dimensional unitary representation
$\rho\circ\varphi_\iota$. By Lemma~\ref{I:F}(F3) distinct characters of this kind have distance at least $1$ in
$L^2(K)$. The set $P$ is convex, hence connected, so the continuous map $X_{\chi_\rho}$ is constant, equal to its
value $\chi_\rho$ at $(0,1)$ (where we may take $\iota=\id$). By (F3),
\begin{equation}\label{I:eq:rhophi}
  \rho\circ\varphi_\iota\cong\rho\quad\text{for all $(s,t)\in P$ and all irreducible unitary $\rho$.}
\end{equation}

Step 4: $\varphi_\iota$ is injective. Suppose $\varphi_\iota(\kappa)=\id$ and $\kappa\ne\id$. Take $\rho$
with $\rho(\kappa)\ne1$ (Lemma~\ref{I:F}(F4)). By \eqref{I:eq:rhophi} there is an invertible $U$ with
$\rho(\kappa)=U\rho(\varphi_\iota(\kappa))U^{-1}=1$. This is a contradiction.

Step 5: $\varphi_\iota$ is surjective. The image $H=\varphi_\iota(K)$ is a compact subgroup. Suppose
$H\ne K$. The compact Hausdorff space $K/H$ has at least two points, so there is a non-constant $f\in C(K)$ with
$f(kh)=f(k)$ for $h\in H$; subtracting a constant, we may assume $\int f=0$, and $f\ne0$. For an irreducible unitary
representation $(\rho,W)$ put $\rho(f)=\int f(k)\rho(k)\,\dd k$. Then $\rho(f)\rho(h)=\rho(f)$ for $h\in H$, by right
invariance of Haar measure and of $f$ under $H$.

Let $\rho$ be non-trivial. Then $\rho|_H$ has no non-zero fixed vector: such a vector would be fixed by the
representation $\rho\circ\varphi_\iota\cong\rho$ of $K$, which is irreducible and non-trivial. The orthogonal
complement of the span of the ranges of the operators $\rho(h)-1$, $h\in H$, is the space of $H$-fixed vectors,
because $\rho(h)^*=\rho(h^{-1})$. So these ranges span $W$, and $\rho(f)(\rho(h)-1)=0$ gives $\rho(f)=0$. For the
trivial $\rho$, $\rho(f)=\int f=0$.

So $\int fm=0$ for every matrix coefficient $m$ of an irreducible unitary representation, hence, by
Lemma~\ref{I:F}(F1), for every matrix coefficient $m$. The matrix coefficients are dense in $C(K)$ and closed under
conjugation (Theorem~\ref{I:lit:PW} and the text before it). So $\int|f|^2=0$ and $f=0$, a contradiction.

Step 6: conclusion. A continuous bijective homomorphism of compact Hausdorff groups is a homeomorphism. So
$\varphi_\iota$ is a topological automorphism. Since $\Aut(J)=\iota K\iota^{-1}$ and
$\kappa|_J=\iota\varphi_\iota(\kappa)\iota^{-1}$, the second formulation is equivalent to the first.
\end{proof}

\begin{proof}[Proof of \textup{(R1$'$)}]
A similarity $\sigma:J_1\to\MMp$ maps the geodesic from $x$ to $y$ onto the arc $c_0$, and $J$ onto an axis
interval $J(s,t)$ (Lemma~\ref{I:simfacts}(b),(c)). It conjugates $\Aut(J_1)$ to $K$ and $\Aut(J)$ to
$\Aut(J(s,t))$, and it carries the restriction $\alpha\mapsto\alpha|_J$ to $\kappa\mapsto\kappa|_{J(s,t)}$. Apply
(R1).
\end{proof}

\begin{proof}[Proof of \textup{(R3)}]
Put $\iota=\sigma^{-1}$. Well defined. If $w,w'\in J(s,t)$ and $\pi(w')=\pi(w)$, then $w'=\kappa w$ with
$\kappa\in K$ by \hIso, so $\sigma w'=(\sigma\kappa\sigma^{-1})\sigma w$ with
$\sigma\kappa\sigma^{-1}=\varphi_\iota(\kappa)\in K$, and $\pi(\sigma w')=\pi(\sigma w)$ by
Lemma~\ref{I:I0.1}(i). Another similarity $J(s,t)\to\MMp$ is $\kappa_0\sigma$ with $\kappa_0\in K$, and
$\pi\circ\kappa_0=\pi$; so $\Psi_{s,t}$ does not depend on $\sigma$.

Injective. If $\pi(\sigma w')=\pi(\sigma w)$ then $\sigma w'=\kappa'\sigma w$ with $\kappa'\in K$ by \hIso.
By (R1), $\kappa'=\varphi_\iota(\kappa)$ for some $\kappa\in K$, so $w'=\kappa w$ and $\pi(w')=\pi(w)$.

Onto. The map $\sigma$ is onto $\MMp$, and $\pi(\MMp)=\Omega$.

Homeomorphism. The map $\pi:\MMp\to\Omega$ is the quotient map by $K$ and is open
(Proposition~\ref{I:I1.1}, Lemma~\ref{I:I0.1}), and $J(s,t)$ is open and $K$-invariant. So $\Omega_{s,t}$ is open in
$\Omega$, and $\pi|_{J(s,t)}$ is a continuous open map onto $\Omega_{s,t}$. Since $\Psi_{s,t}\circ\pi=\pi\circ\sigma$
on $J(s,t)$ and $\Psi_{s,t}^{-1}\circ\pi=\pi\circ\sigma^{-1}$ on $\MMp$, both $\Psi_{s,t}$ and its inverse are
continuous. The last statement of (R3) follows, because $K$-orbits in $\MMp$ are the fibres of $\pi$ by \hIso{} and
Lemma~\ref{I:I0.1}(i).
\end{proof}

\begin{proof}[Proof of \textup{(R2)}]
Let $\kappa$ be the identity on the open set $U\ne\emptyset$, and let $H$ be the closure in $K$ of the group
generated by $\kappa$. Then $H$ is a compact group and every $h\in H$ is the identity on $U$.

Step 1: the set $\Fix(H)$. It is closed, and it contains $c_0([0,1])$ (Theorem~\ref{I:I4.1}(b)). It contains
the geodesic between any two of its points $x\ll y$: an element $h\in H$ fixes $x$ and $y$ and preserves $V$, so it
maps the geodesic point of level $r$ of $\hJ(x,y)$ to the geodesic point of level $r$, which is unique
(Theorem~\ref{I:I4.1}(c)).

Step 2: an interval in $U$. The set $\MMp$ is dense in $\MM$, so there is $p\in U\cap\MMp$. By
Lemma~\ref{E:lem4}(a) (which uses \hT) there are points $x\ll p\ll y$ of $\MMp$ with $\hJ(x,y)\subset U$. By
Theorem~\ref{E:thm4}(a) (which uses \hT) $x$ and $y$ lie in the closure of $\hJ(x,y)$. So $x,y\in\Fix(H)$.

Step 3: a path of intervals. Choose $s_0,t_0\in(0,1)$ with $c_0(s_0)\ll x$ and $y\ll c_0(t_0)$
(Lemma~\ref{E:lem3}(d)); then $s_0<t_0$. Let $\gamma_1:[0,1]\to\MMp$ be the geodesic from $c_0(s_0)$ to $x$ and
$\gamma_2:[0,1]\to\MMp$ the geodesic from $y$ to $c_0(t_0)$; they are continuous on $[0,1]$ by
Theorem~\ref{E:thm4}(a). Define a path $r\mapsto(\xi_r,\zeta_r)$, $r\in[0,1]$, by
\[
  (\xi_r,\zeta_r)=
  \begin{cases}
    \bigl(c_0(2rs_0),\,c_0(1-2r(1-t_0))\bigr), & r\le\tfrac12,\\
    \bigl(\gamma_1(2r-1),\,\gamma_2(2-2r)\bigr), & r\ge\tfrac12.
  \end{cases}
\]
It is continuous, and it runs from $(\hz,\ho)$ to $(x,y)$ inside $\Fix(H)^2$ by Step 1. Since $\xi_r\ll x$ or
$\xi_r=x$, and $y\ll\zeta_r$ or $y=\zeta_r$, we have $V(\xi_r,\zeta_r)\ge V(x,y)>0$ (Lemma~\ref{E:lem1}(b)).

Step 4: characters along the path. For each $r$ let $\iota_r$ be a similarity of $\MMp$ onto
$\hJ(\xi_r,\zeta_r)$. Every $h\in H$ fixes $\xi_r$ and $\zeta_r$, so it maps this interval onto itself, and
$\psi_r(h)=\iota_r^{-1}h\iota_r$ defines a continuous homomorphism $\psi_r:H\to K$, determined by $r$ up to conjugation
in $K$ (as in Step 1 of the proof of (R1)). Let $\rho$ be an irreducible unitary representation of $K$ of dimension
$n$. Then $Y_\rho(r)=\chi_\rho\circ\psi_r$ depends on $r$ only and is the character of an $n$-dimensional unitary
representation of $H$.

The map $r\mapsto Y_\rho(r)\in L^2(H)$ is continuous, by the argument of Step 2 of the proof of (R1): if $r_k\to r$,
then by Lemma~\ref{I:simfacts}(e) a subsequence has $\iota_{r_k}\to\iota_\infty$ and
$\iota_{r_k}^{-1}\to\iota_\infty^{-1}$ in the sense stated there, with $\iota_\infty$ a similarity onto
$\hJ(\xi_r,\zeta_r)$; so for $h\in H$ and $m\in\MMp$ we get
$\iota_{r_k}^{-1}h\iota_{r_k}m\to\iota_\infty^{-1}h\iota_\infty m$, hence $\psi_{r_k}(h)\to\iota_\infty^{-1}h\iota_\infty$
in $K$, and dominated convergence gives $Y_\rho(r_k)\to Y_\rho(r)$ in $L^2(H)$ along the subsequence.

The values of $Y_\rho$ lie in a set in which distinct elements have distance at least $1$ (Lemma~\ref{I:F}(F3)), so
$Y_\rho$ is constant. At $r=0$ the map $\iota_0$ is in $K$, and $Y_\rho(0)=\chi_\rho|_H$. At $r=1$ the interval is
$\hJ(x,y)\subset U$, on which every $h\in H$ is the identity, so $\psi_1(h)=\id$ and $Y_\rho(1)=n$. Characters are
continuous and Haar measure has full support, so $\chi_\rho(h)=n$ for every $h\in H$, and $\rho(h)=1$ by
Lemma~\ref{I:F}(F5). This holds for every $\rho$; by (F4), $H=\{\id\}$.
\end{proof}

\begin{corollary}[what this gives for unique continuation]\label{I:R4}
Assume \hIso.
\begin{enumerate}[label=\textup{(\roman*)}]
\item No $\kappa\in K$, $\kappa\ne\id$, is the identity on a set $\hJ(\hz,w)$ or $\hJ(w,\ho)$ with $w\in\MMp$.
\item \hUC{} (Definition~\ref{U:defs}) holds if and only if the following configuration \textup{(B)} and its dual do
  not occur. \textup{(B)}: there are similarities $s,s'$ of $\MMp$ onto intervals $\hJ(\hz,y)$, $\hJ(\hz,y')$,
  $y,y'\in\MMp\cup\{\ho\}$, a number $\theta\in(0,1)$ and a sequence $r_n\downarrow\theta$ such that $s=s'$ on
  $\hJ(\hz,c_0(\theta))$ and $s(c_0(r_n))\ne s'(c_0(r_n))$ for all $n$.
\end{enumerate}
\end{corollary}

Since $s\circ c_0$ and $s'\circ c_0$ are the geodesics from $\hz$ to $y$ and to $y'$ (Lemma~\ref{I:simfacts}(c)),
\textup{(B)} says that two geodesics from $\hz$ agree up to a point and then separate.

\begin{proof}
(i) The sets $\hJ(\hz,w)$ and $\hJ(w,\ho)$ are open and not empty (Lemma~\ref{E:lem3}(d)); apply (R2).

(ii) Suppose first that (B) occurs. Then $s$ and $s'$ coincide on the non-empty open set $\hJ(\hz,c_0(\theta))$ and are
different, so \hUC{} fails. The dual configuration is treated in the same way.

Suppose now that neither (B) nor its dual occurs, and that \hUC{} fails. By Theorem~\ref{I:I2}, \hT{} holds, so by
Proposition~\ref{U:propB} one of \hUCz{}, \hUCo{} fails. The hypotheses are symmetric under reversal of the order,
so we may assume that \hUCz{} fails: there are similarities $s\ne s'$ of $\MMp$ onto intervals $\hJ(\hz,y)$,
$\hJ(\hz,y')$ with $y,y'\in\MMp\cup\{\ho\}$ that coincide on $\hJ(\hz,y_0)$ for some $y_0\in\MMp$.

Step 1: a threshold. Let $\Theta=\{r\in(0,1):s=s'\text{ on }\hJ(\hz,c_0(r))\}$ and $\theta=\sup\Theta$. The set
$\Theta$ is not empty: $c_0(r)\ll y_0$ for small $r$ (Lemma~\ref{E:lem3}(d)), and then
$\hJ(\hz,c_0(r))\subset\hJ(\hz,y_0)$ by transitivity. It is an initial segment of $(0,1)$, because
$c_0(r')\ll c_0(r)$ for $r'<r$. If $q\in\MMp$ and $q\ll c_0(\theta)$, then $q\ll c_0(r)$ for $r<\theta$ close to
$\theta$, by continuity of $V$ and $c_0$. So $\hJ(\hz,c_0(\theta))=\bigcup_{r<\theta}\hJ(\hz,c_0(r))$ and $s=s'$ on
$\hJ(\hz,c_0(\theta))$. If $\theta=1$, this set is $\hJ(\hz,\ho)=\MMp$, which contradicts $s\ne s'$. So
$\theta\in(0,1)$, and no $r\in(\theta,1)$ is in $\Theta$.

Step 2: an automorphism. Since (B) does not occur for $s,s',\theta$, there is $\theta_2\in(\theta,1)$ with
$s(c_0(\theta_2))=s'(c_0(\theta_2))=:y_2$. Let $s_2$ be a similarity of $\MMp$ onto $J(0,\theta_2)=\hJ(\hz,c_0(\theta_2))$.
By Lemma~\ref{I:simfacts}(b), $s\circ s_2$ and $s'\circ s_2$ are similarities of $\MMp$ onto the same interval
$\hJ(\hz,y_2)$. So $s'\circ s_2=s\circ s_2\circ\kappa$ with $\kappa\in K$ (Lemma~\ref{I:simfacts}(a)). Here
$\kappa\ne\id$, because $\theta_2\notin\Theta$, that is, $s\ne s'$ somewhere on $\hJ(\hz,c_0(\theta_2))=s_2(\MMp)$. By
Lemma~\ref{I:simfacts}(d), $s_2$ maps $J(0,\theta/\theta_2)$ onto $J(0,\theta)$, on which $s=s'$. Since $s\circ s_2$ is
injective, $\kappa$ is the identity on $\hJ(\hz,c_0(\theta/\theta_2))$. This contradicts (i).
\end{proof}

\begin{remark}[where the hypotheses enter]\label{I:rem:R}
\hIso{} is used for the following: $K$ fixes the axis, so that $\kappa J=J$ and $\varphi_\iota$ exists; geodesics are
unique, so that $\Fix(H)$ contains the geodesic between any two of its related points; and (R3) uses \hIso{} itself.
Self-similarity gives a connected family of intervals $J(s,t)$, $(s,t)\in P$, all similar to $\MMp$, that joins $J$ to
$\MMp$. Axiom~\AxP{} enters (R1) and (R3) only through Proposition~\ref{T:prop10}; (R2) uses \hT{}
(Lemma~\ref{E:lem4}, Theorem~\ref{E:thm4}).
\end{remark}

\subsection{Further results from the literature}

Besides Theorems~\ref{I:lit:LD523} and~\ref{I:lit:Szp} we use the following statements.

\begin{theorem}[{\cite[Theorem~5.1.3]{LD}}]\label{I:lit:LD513}
``Let $X$ be a locally compact Hausdorff space. Let $G$ be a locally compact group with a countable basis. Let
$G\curvearrowright X$ be a continuous action. Let $x\in X$. Then the stabilizer subgroup $G_x$ at $x$ is closed.
Moreover, if the action is transitive, then the map $gG_x\mapsto g\cdot x$ is a homeomorphism between $G/G_x$ and $X$.''
\end{theorem}

\begin{theorem}[{\cite[Theorem~5.1.6]{LD}}]\label{I:lit:LD516}
``Let $G$ be a Lie group and $H<G$ a closed subgroup. Then, the topological space $G/H$ admits the structure of a
differentiable manifold. Moreover, there is a unique manifold structure for which the action $G\times G/H\to G/H$ is
smooth.''
\end{theorem}

The notes \cite{LD} give a sketch of the proof of this theorem.

\begin{theorem}[Closed subgroups are regular, {\cite[Theorem~4.3.4]{LD}}]\label{I:lit:LD434}
``Let $G$ be a Lie group and $H<G$ a subgroup. If $H$ is a closed subset of $G$, then $H$ is a regular Lie subgroup of
$G$.''
\end{theorem}

\begin{theorem}[{\cite[Theorem~4.3.2]{LD}}]\label{I:lit:LD432}
``Let $G$ and $H$ be Lie groups. Every continuous homomorphism $\varphi:G\to H$ is smooth.''
\end{theorem}

\begin{theorem}[invariance of domain, {\cite[Theorem~2B.3]{Hatcher}}]\label{I:lit:Hat2B3}
``If $U$ is an open set in $\R^n$ and $h:U\to\R^n$ is an embedding, or more generally just a continuous injection, then
the image $h(U)$ is an open set in $\R^n$.''
\end{theorem}

The plan is as follows. Local connectedness of a fibre $F_\omega$ is not available beforehand, so Theorem~\ref{I:lit:LD523}
cannot be applied directly to the action of $K$ on $F_\omega$. We construct a locally compact group that acts
transitively on open subsets of the complement of the axis in an unbounded space, and we apply the theorem to it. That
the base $\Omega$ has dimension two is what makes the orbits open.

\subsection{Free positions}

\begin{lemma}[free positions]\label{I:I3.1}
Assume \hIso. Let $w\in\MMp\setminus\GG$. For $(s,t)\in P$ put $\mathsf{p}_w(s,t)=\pi(\iota w)$, where $\iota$ is a
similarity of $\MMp$ onto $J(s,t)$. Then $\mathsf{p}_w:P\to\Omega$ is well defined, continuous and injective, and
$\mathsf{p}_w(P^\circ)$ is an open subset of $\R^2$.
\end{lemma}

\begin{proof}
Well defined: another similarity onto $J(s,t)$ is $\iota\kappa_0$ with $\kappa_0\in K$. By the surjectivity in
Theorem~\ref{I:R}(R1), $\iota\kappa_0=\kappa'\iota$ with $\kappa'\in K$, and $\pi\circ\kappa'=\pi$.

Continuous: let $(s_k,t_k)\to(s,t)$ in $P$. By Lemma~\ref{I:simfacts}(e) every subsequence has a further subsequence
with $\iota_kw\to\iota_\infty w$, where $\iota_\infty$ is a similarity onto $J(s,t)$, and $\pi$ is continuous. So
$\mathsf{p}_w(s_k,t_k)\to\mathsf{p}_w(s,t)$.

Injective: let $\mathsf{p}_w(s,t)=\mathsf{p}_w(s',t')$, with similarities $\iota$, $\iota'$ onto $J(s,t)$ and
$J(s',t')$. By \hIso, $\iota'w=\kappa\iota w$ with $\kappa\in K$, and $\kappa\iota$ is again a similarity onto
$J(s,t)$. So we may assume $\iota w=\iota'w=:u$. Put $\ell=t-s$, $\ell'=t'-s'$. Then
\[
  \begin{aligned}
  V(c_0(s),u)&=a(w)\ell^d, & V(u,c_0(t))&=b(w)\ell^d,\\
  V(c_0(s'),u)&=a(w)(\ell')^d, & V(u,c_0(t'))&=b(w)(\ell')^d.
  \end{aligned}
\]
For $r<r'$ with $c_0(r')\ll u$ we have $\tau(c_0(r),u)\ge(r'-r)+\tau(c_0(r'),u)$ (Lemma~\ref{E:lem1}(b)). So
$r\mapsto V(c_0(r),u)$ is strictly decreasing where it is positive, and likewise $r\mapsto V(u,c_0(r))$ is strictly
increasing where it is positive. If $\ell=\ell'$, this gives $s=s'$ and $t=t'$.

Otherwise we may assume $\ell'<\ell$. Then $s<s'$ and $t'<t$. So $\theta=\iota^{-1}\iota'$ is a similarity of $\MMp$
onto an axis interval $J(s^\circ,t^\circ)$ with $0<s^\circ<t^\circ<1$ (Lemma~\ref{I:simfacts}(d)), and $\theta w=w$.
Put $A(r)=s^\circ+(t^\circ-s^\circ)r$. By Lemma~\ref{I:simfacts}(d), $\theta(c_0(r))=c_0(Ar)$, and $\theta^n$ is a
similarity of $\MMp$ onto $J(A^n0,A^n1)$, which therefore contains $\theta^nw=w$. As $n\to\infty$, $A^n0\uparrow r^*$
and $A^n1\downarrow r^*$, where $r^*$ is the fixed point of the contraction $A$. By Lemma~\ref{E:lem1}(b),
$a(w)^{1/d}\ge A^n0\to r^*$ and $b(w)^{1/d}\ge1-A^n1\to1-r^*$. Hence $a(w)^{1/d}+b(w)^{1/d}\ge1$. The reverse inequality
holds on $\MMp$ (Proposition~\ref{I:I1.1}), so $w\in\GG$, a contradiction.

Open: $P^\circ$ is open in $\R^2$, and $\mathsf{p}_w$ is a continuous injection of $P^\circ$ into
$\Omega\subset\R^2$. Apply Theorem~\ref{I:lit:Hat2B3}.
\end{proof}

\subsection{The unbounded space}\label{sec:isolie-hX}

\begin{definition}[the unbounded space]\label{I:hX}
Assume \hIso. Fix a similarity $e:\MMp\to J(\tfrac13,\tfrac23)$. The space $\hX$ is the direct limit of
$\MMp\xrightarrow{e}\MMp\xrightarrow{e}\cdots$: the set of classes $[(k,x)]$ of pairs $(k,x)$, $k\in\{0,1,2,\dots\}$,
$x\in\MMp$, under the equivalence relation generated by $(k,x)\sim(k+1,ex)$. Put
\[
  j_k(x)=[(k,x)],\qquad X_k=j_k(\MMp),
\]
so that $j_k=j_{k+1}\circ e$ and $X_0\subset X_1\subset\cdots$. A subset $W$ of $\hX$ is open if and only if
$j_k^{-1}(W)$ is open in $\MMp$ for every $k$. Put
\begin{align*}
  \hV(j_kx,j_ky)&=3^{dk}V(x,y), & \hmu|_{X_k}&=3^{dk}(j_k)_*\mu|_{\MMp},
\end{align*}
\[
  \hc(u)=j_k\bigl(c_0(\tfrac12+3^{-k}(u-\tfrac12))\bigr)\qquad\text{for }|u-\tfrac12|<3^k/2.
\]
Lemma~\ref{I:hXprops}(d) shows that these do not depend on the choice of $k$.
The map $\hc:\R\to\hX$ and its image are called the \emph{axis} of $\hX$. We write $x\ll y$ for $\hV(x,y)>0$ and
$\htau=\hV^{1/d}$. For real $u<u'$ the set
\[
  \hJ(u,u')=\{x\in\hX:\hc(u)\ll x\ll\hc(u')\}
\]
is called an \emph{axis interval} of $\hX$. For an increasing affine map $A$ of $\R$ we write
$A\hJ(u,u')=\hJ(Au,Au')$. We put $u_k^\pm=\tfrac12\pm3^k/2$. A \emph{similarity} between open subsets of $\hX$ is a
homeomorphism $g$ with $\hV(gx,gy)=c\,\hV(x,y)$ and $g_*\hmu=c^{-1}\hmu$ (on the sets in question) for a constant $c>0$.
\end{definition}

\begin{lemma}[properties of $\hX$]\label{I:hXprops}
Assume \hIso.
\begin{enumerate}[label=\textup{(\alph*)}]
\item The map $e$ is an open embedding, $e(c_0(r))=c_0((1+r)/3)$, and the closure of $e(\MMp)$ in $\MM$ lies in the
  compact set $\{a\ge3^{-d},\ b\ge3^{-d}\}\subset\MMp$.
\item Each $j_k$ is a homeomorphism of $\MMp$ onto $X_k$, and $X_k$ is open in $\hX$. The closure of $X_k$ in $\hX$ is
  a compact subset of $X_{k+1}$. Every compact subset of $\hX$ lies in some $X_k$.
\item $\hX$ is locally compact, Hausdorff, second countable and locally connected.
\item $\hV$, $\hmu$ and $\hc$ are well defined, $\hV$ is continuous, and $\hmu(X_k)=3^{dk}$.
\item $\hc:\R\to\hX$ is a closed embedding, $\hV(\hc(u),\hc(u'))=(u'-u)^d$ for $u<u'$, and
  $\hc(u)\ll\hc(u')$ if and only if $u<u'$.
\item The relation $\ll$ is a strict partial order on $\hX$, and $X_k=\hJ(u_k^-,u_k^+)$. If $x,y\in X_k$ and
  $x\ll z\ll y$, then $z\in X_k$. If $u_k^-\le u<u'\le u_k^+$, then $\hJ(u,u')=j_k(J(r,r'))$ with
  $r=3^{-k}(u-u_k^-)$, $r'=3^{-k}(u'-u_k^-)$; so the axis intervals of $\hX$ contained in $X_k$ with such end points are
  the images of the axis intervals of $\MM$. Every finite set of points of $\hX$ and every finite set of axis
  intervals lies in one $X_k$.
\item Lemma~\ref{E:lem1}, Theorem~\ref{I:I4.1} and Theorem~\ref{I:R} hold in $\hX$ for $\hV$, in the following sense.
  For $x\ll y\ll z$ in $\hX$, $\htau(x,z)\ge\htau(x,y)+\htau(y,z)$; and $\hmu(\{z:x\ll z\ll y\})=\hV(x,y)$ for
  $x,y\in\hX$. For $x\ll y$ in $\hX$ and $0<r<1$ there is exactly one $z$ with $\htau(x,z)=r\htau(x,y)$ and
  $\htau(z,y)=(1-r)\htau(x,y)$; for $x=\hc(u)$, $y=\hc(u')$ it is $\hc(u+r(u'-u))$. If
  $\hJ\subset\hJ_1$ are axis intervals of $\hX$, then $\alpha\mapsto\alpha|_{\hJ}$ is an isomorphism of the group of
  similarities $\hJ_1\to\hJ_1$ onto the group of similarities $\hJ\to\hJ$. A similarity $X_k\to X_k$ that is the
  identity on a non-empty open subset of $X_k$ is the identity. Parts (R1) and (R3) of Theorem~\ref{I:R} hold in each
  copy $X_k$ of $\MMp$.
\item Let $g$ be a similarity of an axis interval $\hJ(u,u')$ onto an axis interval $\hJ(v,v')$, and let $A$ be the
  increasing affine map with $Au=v$, $Au'=v'$. Then $g(\hc(r))=\hc(Ar)$ for $u<r<u'$, $g$ maps every axis interval
  $\hJ\subset\hJ(u,u')$ onto $A\hJ$, and its restriction to $\hJ$ is a similarity. Any two axis intervals of $\hX$ are
  similar.
\end{enumerate}
\end{lemma}

\begin{proof}
(a) A similarity is a homeomorphism onto its image, which is the open set $J(\frac13,\frac23)$. The formula is
Lemma~\ref{I:simfacts}(d). If $z\in J(\frac13,\frac23)$, then $a(z)^{1/d}\ge\tau(\hz,c_0(\frac13))=\frac13$ and
$b(z)^{1/d}\ge\tau(c_0(\frac23),\ho)=\frac13$ (Lemma~\ref{E:lem1}(b)). The set $\{a\ge3^{-d},b\ge3^{-d}\}$ is closed in
the compact space $\MM$ and lies in $\MMp$.

(b) Since $e$ is injective, $j_k$ is injective. It is continuous by the definition of the topology. Let
$W\subset\MMp$ be open. For $m\ge k$, $j_m^{-1}(j_k(W))=e^{m-k}(W)$, and for $m<k$,
$j_m^{-1}(j_k(W))=(e^{k-m})^{-1}(W)$; these sets are open because $e$ is an open embedding. So $j_k$ is an open map, and
$X_k=j_k(\MMp)$ is open.

Two points of $\hX$ lie in a common $X_k$, which is open and Hausdorff, so $\hX$ is Hausdorff. Let $C$ be the closure of
$e(\MMp)$ in $\MM$, a compact subset of $\MMp$ by (a). Then $j_{k+1}(C)$ is compact, hence closed in $\hX$, it contains
$X_k=j_{k+1}(e(\MMp))$, and it lies in $X_{k+1}$. So the closure of $X_k$ is a compact subset of $X_{k+1}$. The sets
$X_k$ form an increasing open cover of $\hX$, so every compact set lies in one of them.

(c) Hausdorff was shown in (b). $\MMp$ is an open subset of a compact metric space, so it is locally compact and second
countable. $\hX$ is the union of the countably many open sets $X_k\cong\MMp$, so it has both properties. By
Theorem~\ref{I:I2}, \hT{} holds. So by Lemma~\ref{E:lem4}(a) the intervals around a point of $\MMp$ form a
neighbourhood basis of it, and each is homeomorphic to $\MMp$, which is connected by Theorem~\ref{E:thm4}(b). So $\MMp$
is locally connected, and so is $\hX$.

(d) The map $e$ has the constant $c=V(c_0(\frac13),c_0(\frac23))=3^{-d}$. So $V(ex,ey)=3^{-d}V(x,y)$ and
$3^{d(k+1)}V(ex,ey)=3^{dk}V(x,y)$: $\hV$ is well defined, and it is continuous because it is so on each open set
$X_k\times X_k$. Also $e_*(\mu|_{\MMp})=3^d\mu|_{J(1/3,2/3)}$. So
\[
  3^{d(k+1)}\bigl((j_{k+1})_*\mu|_{\MMp}\bigr)\big|_{X_k}=3^{d(k+1)}(j_{k+1})_*\bigl(\mu|_{J(1/3,2/3)}\bigr)
  =3^{dk}(j_{k+1})_*e_*\mu|_{\MMp}=3^{dk}(j_k)_*\mu|_{\MMp}.
\]
The measures on the sets $X_k$ are consistent and define one Borel measure $\hmu$ on $\hX$, with
$\hmu(X_k)=3^{dk}\mu(\MMp)=3^{dk}$. For the axis, let $r=\frac12+3^{-k}(u-\frac12)\in(0,1)$. Then
$(1+r)/3=\frac12+3^{-(k+1)}(u-\frac12)$, and $j_k(c_0(r))=j_{k+1}(e(c_0(r)))=j_{k+1}(c_0((1+r)/3))$ by (a). So $\hc$ is
well defined.

(e) For $u<u'$ and $k$ large, $\hV(\hc(u),\hc(u'))=3^{dk}(3^{-k}(u'-u))^d=(u'-u)^d$. If $u\ge u'$, then
$\hV(\hc(u),\hc(u'))=3^{dk}V(c_0(r),c_0(r'))$ with $r\ge r'$, which is $0$ because $\ll$ is a strict partial order on
$\MM$ (Lemma~\ref{E:lem1}(b)). In particular $\hc$ is injective. It is continuous, because $c_0$ and the maps $j_k$ are.

We show that $\hc^{-1}(X_k)=(u_k^-,u_k^+)$. The inclusion $\supset$ is clear. Put $A(r)=(1+r)/3$. By
Lemma~\ref{I:simfacts}(d) $e$ maps $J(r,r')$ onto $J(Ar,Ar')$, so
\begin{equation}\label{I:eq:en}
  e^n(\MMp)=J(A^n0,A^n1)=J\bigl(\tfrac12(1-3^{-n}),\,\tfrac12(1+3^{-n})\bigr).
\end{equation}
Let $\hc(u)\in X_k$, and take $m\ge k$ with $|u-\frac12|<3^m/2$. Then
$c_0(\frac12+3^{-m}(u-\frac12))\in e^{m-k}(\MMp)$, and by \eqref{I:eq:en} and the order on the arc $c_0$,
$3^{-m}|u-\frac12|<\frac12 3^{-(m-k)}$, that is, $|u-\frac12|<3^k/2$. This proves the claim. Now let $C\subset\hX$ be
compact. By (b) $C\subset X_k$ for some $k$, so $\hc^{-1}(C)$ is closed and bounded, hence compact. So $\hc$ is a proper
continuous injection into a locally compact Hausdorff space, that is, a closed embedding.

(f) Any three points of $\hX$ lie in one $X_k$, on which $\ll$ is the relation $\ll$ of $\MMp$ read through $j_k$; so
$\ll$ is a strict partial order. Let $u_k^-\le u<u'\le u_k^+$, and let $x\in\hX$. Take $m>k$ with $x\in X_m$, and put
$\tilde r=\frac12+3^{-m}(u-\frac12)$, $\tilde r'=\frac12+3^{-m}(u'-\frac12)$, both in $(0,1)$. Then
$x\in\hJ(u,u')$ if and only if $x\in j_m(J(\tilde r,\tilde r'))$. With $r,r'\in[0,1]$ as in the statement,
$A^{m-k}r=\frac12+3^{-(m-k)}(r-\frac12)=\tilde r$, because $r-\frac12=3^{-k}(u-\frac12)$, and likewise
$A^{m-k}r'=\tilde r'$. So $j_m(J(\tilde r,\tilde r'))=j_m(e^{m-k}(J(r,r')))=j_k(J(r,r'))$. This proves
$\hJ(u,u')=j_k(J(r,r'))$; for $u=u_k^-$, $u'=u_k^+$ it gives $\hJ(u_k^-,u_k^+)=X_k$. If $x,y\in X_k$ and $x\ll z\ll y$,
then $\hc(u_k^-)\ll x\ll z\ll y\ll\hc(u_k^+)$, so $z\in X_k$. The last statement holds because the sets $X_k$ increase
to $\hX$ and $u_k^\pm\to\pm\infty$.

(g) Finitely many points lie in one $X_k$, and $j_k$ multiplies $V$ by $3^{dk}$, $\tau$ by $3^k$ and $\mu$ by $3^{dk}$.
So the inequality for $\htau$ is Lemma~\ref{E:lem1}(b). For $x,y\in X_k$ the set $\{z:x\ll z\ll y\}$ lies in $X_k$ by (f)
and is $j_k(\hJ(j_k^{-1}x,j_k^{-1}y))$; so its measure is $\hV(x,y)$ by Lemma~\ref{A:lemA}(1). The points $z$ of the third
statement satisfy $x\ll z\ll y$, so they lie in $X_k$ as well, and Theorem~\ref{I:I4.1}(c) gives existence and
uniqueness; for points of the axis the formula follows from (e). For axis intervals $\hJ\subset\hJ_1$ take $k$ with the
end points of both in $[u_k^-,u_k^+]$. By (f) they are images under $j_k$ of axis intervals of $\MM$, and $j_k$ conjugates
similarities to similarities, because it multiplies $V$ and $\mu$ by the same constant. So the statement is
Theorem~\ref{I:R}(R1$'$). The statement on $X_k\to X_k$ is Theorem~\ref{I:R}(R2), read through $j_k$: a similarity $X_k\to X_k$ is
$j_k\kappa j_k^{-1}$ with $\kappa\in K$ (Lemma~\ref{I:simfacts}(a)), and $\MMp$ is open in $\MM$. Parts (R1) and (R3) are carried over by $j_k$ in the same
way.

(h) Take $k$ with $u,u',v,v'\in[u_k^-,u_k^+]$. By (f), both intervals are images under $j_k$ of axis intervals of $\MM$,
and $j_k^{-1}gj_k$ is a similarity between these. The parameter $r$ of $c_0$ and the parameter of $\hc$ are related by an
increasing affine map. So the first statements are Lemma~\ref{I:simfacts}(b),(d). Two axis intervals of $\MM$ are similar
by Proposition~\ref{T:prop10}(2), so the same holds in $\hX$.
\end{proof}

\begin{lemma}[a metric of finite Hausdorff dimension]\label{I:I3.2}
Assume \hIso. For $x\in\hX$ put $\hat P_x=\{z\in\hX:z\ll x\}$ and $\hat F_x=\{z\in\hX:x\ll z\}$. For $x,y\in\hX$
and $j\ge0$ let
\[
  \tilde\delta_j(x,y)=3^{-dj}\bigl[\hmu(X_j\cap(\hat P_x\sd\hat P_y))+\hmu(X_j\cap(\hat F_x\sd\hat F_y))\bigr],
\]
and $\mathbf D=\sum_{j\ge0}2^{-j}\tilde\delta_j$. Then $\mathbf D$ is a metric on $\hX$ that induces its topology, and the
Hausdorff dimension of $(\hX,\mathbf D)$ is at most $(1+d\log_23)(2d+2)$. Hence every subset of $\hX$ has finite
topological dimension.
\end{lemma}

\begin{proof}
Each $\tilde\delta_j$ is a pseudometric with values in $[0,2]$, because $\hmu(X_j)=3^{dj}$. We use two facts.

(i) For $x,y\in X_j$, $\tilde\delta_j(x,y)=\delta(j_j^{-1}x,j_j^{-1}y)=:\delta_j(x,y)$. This is
Lemma~\ref{A:lemA}(2), read through $j_j$.

(ii) For $j\le m$, $\tilde\delta_j\le3^{d(m-j)}\tilde\delta_m$, because $X_j\subset X_m$.

Step 1: metric and topology. If $x\ne y$ lie in $X_j$ then $\tilde\delta_j(x,y)=\delta_j(x,y)>0$; so $\mathbf D$ is a
metric. Let $x_n\to x$ in $\hX$ and $x\in X_m$. For every $j\ge m$ we have $x_n\in X_m\subset X_j$ eventually and
$\delta_j(x_n,x)\to0$, since $j_j$ is a homeomorphism onto the open set $X_j$. By (ii), $\tilde\delta_j(x_n,x)\to0$ for
all $j$, and $\mathbf D(x_n,x)\to0$ by dominated convergence of the series.

Conversely let $\mathbf D(x_n,x)\to0$ and $x\in X_m$. Put $\alpha=\hc(u_{m+1}^-)$ and $\beta=\hc(u_{m+1}^+)$, so that
$X_{m+1}=\{z:\alpha\ll z\ll\beta\}$. If $x_n\notin X_{m+1}$, then $x_n\ll\beta$ fails or $\alpha\ll x_n$ fails. In the
first case $\hat F_{x_n}\cap X_{m+1}=\emptyset$ by transitivity, and
\[
  \tilde\delta_{m+1}(x_n,x)\ge3^{-d(m+1)}\hmu(X_{m+1}\cap\hat F_x)=b(j_{m+1}^{-1}x)>0
\]
by Lemma~\ref{A:lemA}(1). In the second case likewise $\tilde\delta_{m+1}(x_n,x)\ge a(j_{m+1}^{-1}x)>0$. Since
$\tilde\delta_{m+1}(x_n,x)\le2^{m+1}\mathbf D(x_n,x)\to0$, we get $x_n\in X_{m+1}$ eventually and
$\delta_{m+1}(x_n,x)\to0$, so $x_n\to x$ in $\hX$. Both topologies are first countable and have the same convergent
sequences, so they agree.

Step 2: dimension. Let $\eta>0$. The upper box dimension of $(\MM,\delta)$ is at most $2d+2$ (Proposition~\ref{T:dim}),
so for $0<r\le1$ it is covered by at most $C_\eta r^{-(2d+2+\eta)}$ sets of diameter at most
$r$. Let $x,y\in X_m$ and $M\ge m$. By (i) and (ii),
\[
  \mathbf D(x,y)\le\sum_{j\le M}2^{-j}3^{d(M-j)}\delta_M(x,y)+\sum_{j>M}2^{1-j}\le2\cdot3^{dM}\delta_M(x,y)+2^{1-M}.
\]
Given a small $\varepsilon>0$, let $M$ be the least integer with $2^{1-M}\le\varepsilon/2$; then $M\ge m$ for small
$\varepsilon$, and $2^M<8/\varepsilon$, so $3^{dM}<(8/\varepsilon)^{d\log_23}$. A cover of $(X_M,\delta_M)$ by sets of
diameter at most $r=\varepsilon/(4\cdot3^{dM})$ gives a cover of $X_m$ by sets of $\mathbf D$-diameter at most
$\varepsilon$, in number at most
\[
  C_\eta\Bigl(\frac{4\cdot3^{dM}}{\varepsilon}\Bigr)^{2d+2+\eta}
  =O\bigl(\varepsilon^{-(1+d\log_23)(2d+2+\eta)}\bigr).
\]
So the upper box dimension of $(X_m,\mathbf D)$ is at most $(1+d\log_23)(2d+2)$, and so is its Hausdorff dimension, which
is never larger than the upper box dimension. Hausdorff dimension does not increase under countable unions. This proves
the bound for $\hX=\bigcup_mX_m$. A subset of the separable metric space $(\hX,\mathbf D)$ is a separable metric space of
at most the same Hausdorff dimension, so the last sentence follows from Theorem~\ref{I:lit:Szp}.
\end{proof}

\subsection{\texorpdfstring{The group $\hG$}{The group G}}\label{sec:isolie-G}

\begin{lemma}[unique extension; the group $\hG$]\label{I:I3.3}
Assume \hIso.
\begin{enumerate}[label=\textup{(\roman*)}]
\item Let $\hJ\subset\hJ_1$ be axis intervals of $\hX$, $g:\hJ\to\hJ'$ a similarity onto an axis interval, $A$ the
  increasing affine map of $\R$ with $g(\hc(u))=\hc(Au)$, and $\hJ_1'=A\hJ_1$ (the axis interval with the end points
  moved by $A$). Then there is exactly one similarity $g_1:\hJ_1\to\hJ_1'$ with $g_1|_{\hJ}=g$.
\item Let $\hG$ be the set of bijections $g$ of $\hX$ for which there is an increasing affine map $A_g$ such that, for
  every $k$, $g|_{X_k}$ is a similarity of $X_k$ onto $A_gX_k$. Then $\hG$ is a group of homeomorphisms of $\hX$;
  $g(\hc(u))=\hc(A_gu)$; $g\mapsto A_g$ is a homomorphism onto $\Aff(\R)$; for every $k$, $g\mapsto g|_{X_k}$ is a
  bijection of $\hG$ onto the set of similarities of $X_k$ onto axis intervals; and the kernel $\hK$ of $g\mapsto A_g$
  is mapped by $g\mapsto j_0^{-1}gj_0$ isomorphically onto $K$ (acting on $\MMp$).
\end{enumerate}
\end{lemma}

\begin{proof}
(i) By Lemma~\ref{I:hXprops}(f), (h) we may work in a copy $X_m$ of $\MMp$ that contains $\hJ_1\cup\hJ_1'$. There is a
similarity $h:\hJ_1\to\hJ_1'$. By Lemma~\ref{I:hXprops}(h) it maps the axis segment of $\hJ_1$ onto that of $\hJ_1'$ by
an increasing affine map that agrees with $A$ at the two end points. So $h(\hc(u))=\hc(Au)$ and $h(\hJ)=A\hJ=\hJ'$. The
map $g\circ(h|_{\hJ})^{-1}$ is a similarity $\hJ'\to\hJ'$, so it is the restriction of exactly one similarity
$\alpha:\hJ_1'\to\hJ_1'$ (Lemma~\ref{I:hXprops}(g)). Put $g_1=\alpha h$; then $g_1|_{\hJ}=g$.

If $g_1,g_2:\hJ_1\to\hJ_1'$ are two extensions, then $g_2g_1^{-1}$ is a similarity $\hJ_1'\to\hJ_1'$ that is the identity
on $\hJ'$, so it is the identity, again by Lemma~\ref{I:hXprops}(g).

(ii) Step 1: $\hG$ is a group. Let $g\in\hG$. Since $g|_{X_k}$ maps $X_k=\hJ(u_k^-,u_k^+)$ onto
$\hJ(A_gu_k^-,A_gu_k^+)$, Lemma~\ref{I:hXprops}(h) gives $g(\hc(u))=\hc(A_gu)$, first for $u_k^-<u<u_k^+$ and then,
letting $k$ vary, for all $u$; in particular $A_g$ is determined by $g$. The same lemma shows that the restriction of $g$
to any axis interval $\hJ$ is a similarity onto $A_g\hJ$. So for $g,h\in\hG$ the map $gh|_{X_k}$ is a similarity of $X_k$
onto $A_gA_hX_k$, and $gh\in\hG$ with $A_{gh}=A_gA_h$. For given $k$ there is $m$ with $X_k\subset A_gX_m$, and
$(g|_{X_m})^{-1}$ restricts to a similarity of $X_k$ onto $A_g^{-1}X_k$; so $g^{-1}\in\hG$. The sets $X_k$ and $A_gX_k$
are open and $g|_{X_k}$ is a homeomorphism between them, so $g$ is a homeomorphism.

Step 2: restriction to $X_k$ is a bijection. Let $g_0$ be a similarity of $X_k$ onto an axis interval, with affine map
$A$. By (i) it extends uniquely to similarities $X_l\to AX_l$, $l>k$. They are compatible by uniqueness, and their union
is a bijection $g$ of $\hX=\bigcup_lX_l$ onto $\bigcup_lAX_l=\hX$. For $l<k$, $g|_{X_l}$ is a restriction of $g_0$ to an
axis interval, hence a similarity onto $AX_l$. So $g\in\hG$. An element of $\hG$ with restriction $g_0$ to $X_k$ has the
affine map $A$ and restricts on each $X_l$, $l>k$, to the extension of $g_0$, so it equals $g$.

Step 3: the homomorphism $g\mapsto A_g$. It is a homomorphism by Step 1. For $A\in\Aff(\R)$ there is a similarity of
$X_0$ onto $AX_0$ (Lemma~\ref{I:hXprops}(h)), and its extension $g\in\hG$ of Step 2 has $A_g=A$. So the map is onto. Its
kernel $\hK$ corresponds by Step 2 (with $k=0$) to the group of similarities $X_0\to X_0$, which is $j_0Kj_0^{-1}$
(Lemma~\ref{I:simfacts}(a)).
\end{proof}

\begin{lemma}[topology of $\hG$]\label{I:I3.4}
Assume \hIso. Give $\hG$ the compact-open topology, that is, the topology of uniform convergence on compact subsets of
$(\hX,\mathbf D)$; it is metrisable, because every compact set lies in some $X_k$, whose closure is compact.
\begin{enumerate}[label=\textup{(\roman*)}]
\item If $g_n\in\hG$ and $A_{g_n}\to A$ in $\Aff(\R)$, then a subsequence of $(g_n)$ converges in $\hG$ to some $g$ with
  $A_g=A$, and $g_n^{-1}\to g^{-1}$ along it.
\item $\hG$ is a locally compact, second countable topological group, $g\mapsto A_g$ is continuous, $\hK$ is compact,
  and $g\mapsto j_0^{-1}gj_0$ is a homeomorphism $\hK\to K$. The action $\hG\times\hX\to\hX$ is continuous.
\item If $g\in\hG$ is the identity on a non-empty open subset of $\hX$, then $g=\id$.
\end{enumerate}
\end{lemma}

\begin{proof}
(i) Fix $k$ and choose $m$ such that $X_k$, $AX_k$ and all $A_{g_n}X_k$ lie in $X_{m-1}$. Read in the copy
$X_m\cong\MMp$, the maps $g_n|_{X_k}$ are $\iota_n\circ\sigma$, where $\sigma$ is a fixed similarity of the axis interval
$X_k$ onto $\MMp$ and $\iota_n$ are similarities of $\MMp$ onto axis intervals whose end points converge to those of
$AX_k$. By Lemma~\ref{I:simfacts}(e)
a subsequence has $\iota_n\to\iota_\infty$ uniformly on the sets $\{a\ge1/j,\ b\ge1/j\}$ and
$\iota_n^{-1}\to\iota_\infty^{-1}$ uniformly on compact subsets of $AX_k$, where $\iota_\infty$ is a similarity onto
$AX_k$. So $g_n|_{X_k}\to\iota_\infty\sigma$ uniformly on compact subsets of $X_k$, and
$g_n^{-1}\to(\iota_\infty\sigma)^{-1}$ uniformly on compact subsets of $AX_k$. The convergence is uniform for
$\mathbf D$, because $\mathbf D$ and the metric $\delta_m$ of $X_m$ induce the same topology and are therefore uniformly
equivalent on the compact closure of $X_{m-1}$.

A diagonal subsequence works for all $k$. The limits are compatible and define an injective map $g$ on
$\hX=\bigcup_kX_k$ with image $\bigcup_kAX_k=\hX$, whose restriction to each $X_k$ is a similarity onto $AX_k$. So
$g\in\hG$ and $A_g=A$. Every compact subset of $\hX$ lies in some $X_k$ and in some $AX_l$, so $g_n\to g$ and
$g_n^{-1}\to g^{-1}$ in $\hG$.

(ii) If $g_n\to g$ in $\hG$, then $\hc(A_{g_n}u)=g_n\hc(u)\to g\hc(u)=\hc(A_gu)$ for $u=0,1$, and $\hc$ is a closed
embedding, so $A_{g_n}\to A_g$. So $g\mapsto A_g$ is continuous. Composition is continuous for the compact-open topology
on the homeomorphisms of a locally compact Hausdorff space, and so is the action. For the inversion let $g_n\to g$. By
(i), applied to $g_n^{-1}$ (whose affine maps $A_{g_n}^{-1}$ converge to $A_g^{-1}$), every subsequence of $(g_n^{-1})$
has a further subsequence that converges to some $h\in\hG$, and $gh=\lim g_ng_n^{-1}=\id$ along it, so $h=g^{-1}$. Hence
$g_n^{-1}\to g^{-1}$.

For a compact set $C\subset\Aff(\R)$ the set $\{g\in\hG:A_g\in C\}$ is compact by (i) and metrisability. If $C$ is a
neighbourhood of the identity, this set is a neighbourhood of the identity in $\hG$, because $g\mapsto A_g$ is
continuous. So $\hG$ is locally compact. $\Aff(\R)$ is a countable union of compact sets, so $\hG$ is a countable union of
compact sets; being metrisable, it is separable and hence second countable. The set $\hK=\{A_g=\id\}$ is compact. The map
$g\mapsto j_0^{-1}gj_0$ is a bijection $\hK\to K$ (Lemma~\ref{I:I3.3}(ii)). It is continuous: convergence in $\hK$
implies pointwise convergence on $\MMp$ of isometries of $\MM$, and $\MMp$ is dense in the compact space $\MM$, so the
convergence is uniform. A continuous bijection of a compact space onto a Hausdorff space is a homeomorphism.

(iii) Let $g$ be the identity on the open set $U\ne\emptyset$. By Lemma~\ref{E:lem4}(b) (which uses \hT), read in a copy
$X_k$ that meets $U$, there are points $x\ll p$ in $U$. Write $A_g(u)=\lambda u+c$ with $\lambda>0$. By
Lemma~\ref{I:hXprops}(e) $g$ multiplies $\hV$ by $\lambda^d$. So $\hV(x,p)=\hV(gx,gp)=\lambda^d\hV(x,p)$ gives
$\lambda=1$. Suppose $c>0$. Take $u$ with $\hc(u)\ll p$ (Lemma~\ref{E:lem3}(d)). Then
\[
  \hV(\hc(u+c),p)=\hV(g\hc(u),gp)=\hV(\hc(u),p)>0,
\]
while $\htau(\hc(u),p)\ge c+\htau(\hc(u+c),p)$ by Lemma~\ref{I:hXprops}(e),(g). This is a contradiction. If $c<0$, the
same argument applies to $g^{-1}$. So $g\in\hK$. For a $k$ such that $X_k$ meets $U$, $g|_{X_k}$ is a similarity
$X_k\to X_k$ that is the identity on a non-empty open set, so $g|_{X_k}=\id$ (Lemma~\ref{I:hXprops}(g), that is,
Theorem~\ref{I:R}(R2)), and $g=\id$ by Lemma~\ref{I:I3.3}(ii).
\end{proof}

\begin{lemma}[open orbits]\label{I:I3.5}
Assume \hIso. For every $w\in\hX$ off the axis, the orbit $\hG w$ is open in $\hX$, and it does not meet the axis.
\end{lemma}

\begin{proof}
$\hG$ maps the axis onto itself, so the orbit of $w$ does not meet it. Let $w\in X_k$ and identify $X_k$ with $\MMp$.
Then $w\in\MMp\setminus\GG$, because the axis of $X_k$ is $\GG$ (Theorem~\ref{I:I4.1}(a)). Choose $(s,t)\in P^\circ$ with
$w\in J(s,t)$ (Lemma~\ref{E:lem3}(d)), a similarity $\iota:\MMp\to J(s,t)$, and put $w''=\iota^{-1}w$. Then
$w''\notin\GG$, because $\iota$ maps $\GG$ into $\GG$ (Lemma~\ref{I:simfacts}(d)). We have
$\pi(w)=\mathsf{p}_{w''}(s,t)$, and by Lemma~\ref{I:I3.1} the set $N=\pi^{-1}(\mathsf{p}_{w''}(P^\circ))\cap\MMp$ is an
open subset of $\MMp$ that contains $w$.

Let $w_1\in N$. Then $\pi(w_1)=\pi(\iota_1w'')$ for a similarity $\iota_1$ of $\MMp$ onto some $J(s_1,t_1)$ with
$(s_1,t_1)\in P^\circ$. By \hIso, $w_1=\kappa\iota_1w''$ with $\kappa\in K$, that is, $w_1=(\kappa\iota_1\iota^{-1})w$. The
map $\kappa\iota_1\iota^{-1}$ is a similarity of the axis interval $J(s,t)$ of $X_k$ onto the axis interval
$J(s_1,t_1)$. By Lemma~\ref{I:I3.3}(i) it extends to a similarity of $X_k$ onto an axis interval, and by
Lemma~\ref{I:I3.3}(ii) it is the restriction of an element of $\hG$. So $w_1\in\hG w$, and $N\subset\hG w$.

So $w$ is an interior point of $\hG w$. Every point of $\hG w$ is off the axis and has the same orbit, so the same holds
at every point of the orbit.
\end{proof}

\subsection{The Lie group and the manifold}\label{sec:isolie-thm}

\begin{theorem}\label{I:I3}
Assume \hIso. Then:
\begin{enumerate}[label=\textup{(\roman*)}]
\item $K$ is a compact Lie group.
\item Every fibre $F_\omega$, $\omega\in\Omega$, is a compact manifold (possibly of dimension $0$, and then finite),
  namely $K/K_w$ for $w\in F_\omega$, where $K_w$ is the stabiliser of $w$. In particular every fibre is locally
  connected, and an infinite totally disconnected fibre is impossible.
\item $\MMp$ is a connected topological manifold.
\end{enumerate}
\end{theorem}

\begin{proof}
If $d=1$, then $D$ is the chain law \cite[Theorem~3.2 (C7)]{P}, $\MMp=(0,1)$, $K$ is trivial, and the three statements
hold. Let $d>1$.

Step 1: a Lie group acting on an open set. By Proposition~\ref{I:I1.2} there is $w\in X_0\cong\MMp$ off the axis. The
orbit $O=\hG w$ is open (Lemma~\ref{I:I3.5}), and $\hX$ is locally connected (Lemma~\ref{I:hXprops}(c)). Let $X$ be the
component of $w$ in $O$; it is open. Elements of $\hG$ permute the components of $O$, so
\[
  \hG_X=\{g\in\hG:gX=X\}=\{g\in\hG:gw\in X\}.
\]
The action is continuous, so $\hG_X$ is an open subgroup of $\hG$. It is also closed, hence locally compact and second
countable (Lemma~\ref{I:I3.4}(ii)). It acts on $X$ continuously; transitively, because every point of $X\subset O$ is $gw$
for some $g\in\hG$, and $gw\in X$ gives $g\in\hG_X$; and faithfully, by Lemma~\ref{I:I3.4}(iii), because $X$ is open and
not empty. The space $X$ is Hausdorff, connected, locally connected, locally compact (Lemma~\ref{I:hXprops}(c)), and of
finite topological dimension (Lemma~\ref{I:I3.2}). By Theorem~\ref{I:lit:LD523}, $\hG_X$ is a Lie group.

Step 2: proof of (i). $L=\hK\cap\hG_X$ is a closed subgroup of $\hG_X$, hence a Lie group
(Theorem~\ref{I:lit:LD434}), and it is an open subgroup of the compact group $\hK\cong K$. A topological group $\hK$ with
an open subgroup $L$ that is a Lie group is a Lie group. Indeed, the left translates of the charts of $L$ form an atlas of
$\hK$: two of them overlap only on a common coset of $L$, where the change of charts is a left translation of $L$. For
$g,h\in\hK$ and $x\in L\cap hLh^{-1}$, $y\in L$,
\[
  (gx)(hy)=gh\,(h^{-1}xh)\,y,\qquad (gx)^{-1}=g^{-1}\,(gx^{-1}g^{-1})\quad(x\in L\cap g^{-1}Lg).
\]
So in these charts the group operations are composed of operations of $L$, of left translations, and of conjugations
between open subgroups of $L$. The latter are continuous homomorphisms of Lie groups, hence smooth
(Theorem~\ref{I:lit:LD432}). So the group operations are smooth near every point. Hence $\hK$ is a Lie group, and so is
$K$, which is isomorphic to $\hK$ as a topological group by Lemmas~\ref{I:I3.3}(ii) and~\ref{I:I3.4}(ii); it is
compact.

Step 3: proof of (ii). The fibre $F_\omega$ is compact (Proposition~\ref{I:I1.1}). $K$ acts on it continuously
(Lemma~\ref{I:I0.1}) and transitively, by \hIso. By Theorem~\ref{I:lit:LD513}, $F_\omega$ is homeomorphic to $K/K_w$ for
$w\in F_\omega$, and $K_w$ is closed; by Theorem~\ref{I:lit:LD516} this is a manifold. A compact manifold of dimension $0$
is finite, and a manifold of positive dimension is not totally disconnected.

Step 4: proof of (iii). By Theorems~\ref{I:lit:LD513} and~\ref{I:lit:LD516}, $X\cong\hG_X/(\hG_X)_w$ is a manifold. So the
point $w$ of $\MMp\cong X_0$ has a neighbourhood homeomorphic to an open subset of some $\R^N$. By \hT{}
(Theorem~\ref{I:I2}), for every $q\in\MMp$ a composition of generators of $\Gamma$, which is a homeomorphism between open
subsets of $\MMp$, maps $w$ to $q$. So every point of $\MMp$ has such a neighbourhood, with the same $N$. Finally $\MMp$ is
Hausdorff and second countable, and it is connected by Theorem~\ref{E:thm4}(b).
\end{proof}

\begin{proposition}[the group $\hG$ is a Lie group]\label{I:rem:hGLie}
Assume \hIso\ and $d>1$. Then $\hG$ is a Lie group, and it is an extension of $\Aff(\R)$ by the compact Lie group
$\hK\cong K$.
\end{proposition}

\begin{proof}
By Step~1 of the proof of Theorem~\ref{I:I3}, $\hG$ has an open subgroup $\hG_X$ that is a Lie group. Step~2 of that
proof shows that a topological group with an open subgroup that is a Lie group is a Lie group: it is written there for
the group $\hK$ and its open subgroup $L$, and it uses nothing about them except that $L$ is an open subgroup and a Lie
group. Applied to $\hG$ and $\hG_X$ it shows that $\hG$ is a Lie group. By Lemma~\ref{I:I3.3}(ii) the map $g\mapsto A_g$
is a homomorphism of $\hG$ onto $\Aff(\R)$ with kernel $\hK$, and $\hK$ is compact and isomorphic to $K$ by
Lemmas~\ref{I:I3.3}(ii) and~\ref{I:I3.4}(ii).
\end{proof}

\begin{remark}\label{I:rem:I3a}
The hypothesis ``finite-dimensional'' of Theorem~\ref{I:lit:LD523} is read as ``of finite topological dimension'', as in
Theorem~\ref{I:lit:LD5212}, which \cite{LD} derives from it.
\end{remark}

\begin{remark}\label{I:rem:I3b}
Local connectedness of the fibres is a consequence of the Lie structure here, and not an input.
\end{remark}

\begin{remark}\label{I:rem:I3c}
We do not prove, and do not use, the existence of slices over the interior of $\Omega$. It would follow from the slice
theorem for actions of compact Lie groups.
\end{remark}

\begin{remark}[where the hypotheses enter]\label{I:rem:I3d}
\hIso{} is used for the following: $K$ fixes the axis and geodesics are unique, which gives Theorem~\ref{I:R} and the
affine action on the axis; the proof of injectivity in Lemma~\ref{I:I3.1} starts from it; and in Lemma~\ref{I:I3.5} it
gives $w_1=\kappa\iota_1w''$; it gives (R3); and in Step~3 of the proof of Theorem~\ref{I:I3} it makes $K$ transitive on
a fibre. With a base of dimension two and a two-parameter family of axis intervals, \hIso{} makes the
orbits open. Self-similarity gives the embedding $e$, the continuum of axis intervals, and the limits of similarities.
Axiom~\AxP{} enters through \hT{} (Theorem~\ref{I:I2}), which is used for local connectedness, for (R2) and hence for
faithfulness, and for the passage from the points off the axis to the points of the axis in
Theorem~\ref{I:I3}(iii).
\end{remark}
\section{Geodesics do not branch; unique continuation, extension and null coordinates}\label{sec:isogeod}

Throughout this section $D$ is the law of a self-similar space with Axiom~\AxP, $d$ is its dimension, and \hIso\ is
assumed; it is repeated in each statement. By Theorem~\ref{I:I2}, \hT\ then holds. We write
\[
J(s,t)=\hJ(c_0(s),c_0(t)),\qquad 0\le s<t\le1,
\]
for the axis intervals, so that $J(0,1)=\MMp$ and $V(c_0(s),c_0(t))=(t-s)^d$. We use the following statement several times and call it \emph{limits of similarities}; it is
Lemma~\ref{I:simfacts}(e):
if $(\xi_k,\zeta_k)\to(\xi,\zeta)$ in $\MM\times\MM$ with $V(\xi,\zeta)>0$, and $\iota_k$ is a similarity of $\MMp$
onto $\hJ(\xi_k,\zeta_k)$, then along a subsequence $\iota_k\to\iota_\infty$ uniformly on each set
$\{a\ge1/j,\ b\ge1/j\}$, and $\iota_k^{-1}\to\iota_\infty^{-1}$ uniformly on each set
$\{p: V(\xi,p)\ge1/j,\ V(p,\zeta)\ge1/j\}$, where $\iota_\infty$ is a similarity of $\MMp$ onto $\hJ(\xi,\zeta)$.

\subsection{Geodesics from the bottom point}

For $w\in\MMp$ let
\[
\Gamma_w=\{z\in\MMp: z\ll w,\ \tau(\hz,z)+\tau(z,w)=\tau(\hz,w)\}\cup\{w\}.
\]
By Theorem~\ref{I:I4.1}(c), $\Gamma_w\setminus\{w\}=\iota(c_0((0,1)))$ for every similarity
$\iota:\MMp\to\hJ(\hz,w)$; this is the geodesic arc from $\hz$ to $w$. We write $\gamma_w(r)=\iota(c_0(r))$ for
$0<r<1$, and $\gamma_w(1)=w$; by the same theorem this does not depend on the choice of $\iota$. We use five facts.
\begin{enumerate}[label=\textup{(g\arabic*)},leftmargin=3.2em]
\item\label{I:g1} $\Gamma_w$ is a chain for $\ll$, and for $z\in\Gamma_w$ the set $\Gamma_z$ consists of the points of
$\Gamma_w$ up to and including $z$. This follows from the uniqueness of geodesics, Theorem~\ref{I:I4.1}(c).
\item\label{I:g2} $\gamma_w$ is continuous on $(0,1]$. On $(0,1)$ this is Lemma~\ref{E:lem3}(e). At $1$ it is
Theorem~\ref{E:thm4}(a), which holds under \hT, applied to the geodesic from $\gamma_w(\frac12)\in\MMp$ to $w$; that
geodesic is the second half of $\gamma_w$.
\item\label{I:g3} For fixed $r<1$ the map $w\mapsto\gamma_w(r)$ is continuous on $\MMp$. This follows from limits of
similarities, because $K$ fixes $c_0(r)$ and therefore every limit similarity onto $\hJ(\hz,w)$ maps $c_0(r)$ to
$\gamma_w(r)$.
\item\label{I:g4} If $s$ is a similarity of $\MMp$ onto an interval $\hJ(\hz,y)$, then $s(\Gamma_w)=\Gamma_{sw}$.
Indeed, by the last sentence of Lemma~\ref{E:lem2}, $s\circ\iota_{\hz w}$ is a similarity of $\MMp$ onto
$\hJ(\hz,sw)$.
\item\label{I:g5} $\Gamma_{c_0(t)}=c_0((0,t])$, and $\GG=c_0((0,1))$ is closed in $\MMp$, because
$\GG=\{a^{1/d}+b^{1/d}=1\}\cap\MMp$.
\end{enumerate}
Let
\[
\mathcal B=\{w\in\MMp:\Gamma_w\cap\GG\ne\emptyset\}.
\]
A point $w$ is in $\mathcal B$ if the geodesic from $\hz$ to $w$ starts along the axis, or if $w$ is on the axis.

\subsection{No branching}

\begin{theorem}[no branching at the axis]\label{I:I4.2}
Assume \hIso. Then $\mathcal B=\GG$. Equivalently, if $w\in\MMp$ is not on the axis, $0<\theta<1$ and
$c_0(\theta)\ll w$, then
\[
\tau(\hz,w)>\theta+\tau(c_0(\theta),w).
\]
Dually, if $w\in\MMp$ is not on the axis, $0<\theta<1$ and $w\ll c_0(\theta)$, then
$\tau(w,\ho)>(1-\theta)+\tau(w,c_0(\theta))$.
\end{theorem}

\begin{proof}
By \ref{I:g5}, $\GG\subset\mathcal B$. Suppose that there is a point $w_0\in\mathcal B\setminus\GG$.

Step 0 (invariance). We note three facts.

(b1) $\mathcal B$ is $K$-invariant. This is \ref{I:g4} for $s=\kappa\in K$, together with $\kappa(\GG)=\GG$.

(b2) If $\iota$ is a similarity of $\MMp$ onto $J(0,t)$, $0<t\le1$, then $w\in\mathcal B$ if and only if
$\iota w\in\mathcal B$. Indeed $\Gamma_{\iota w}=\iota(\Gamma_w)$ by \ref{I:g4}, and $\iota(\GG)=\GG\cap J(0,t)$.

(b3) If $w\in\mathcal B$ then $\Gamma_w\subset\mathcal B$. Let $c_0(\theta)\in\Gamma_w$ and $z\in\Gamma_w$. If
$c_0(\theta)$ is not after $z$ on the chain $\Gamma_w$, then $c_0(\theta)\in\Gamma_z$ by \ref{I:g1}. Otherwise
$z\in\Gamma_{c_0(\theta)}\subset\GG$ by \ref{I:g1} and \ref{I:g5}. In both cases $z\in\mathcal B$.

Step 1 (the take-off point). Let $R_0=\{r\in(0,1]:\gamma_{w_0}(r)\in\GG\}$. This set is non-empty because
$w_0\in\mathcal B$; it is closed in $(0,1]$ by \ref{I:g2} and \ref{I:g5}; it is an initial segment of $(0,1]$ by
\ref{I:g1} and \ref{I:g5}; and $1\notin R_0$. So $R_0=(0,\rho_0]$ with $0<\rho_0<1$. Put
\[
c_0(\theta_0)=\gamma_{w_0}(\rho_0),\qquad \alpha_0=\theta_0^d,\qquad \beta_{\max}=(1-\theta_0)^d.
\]

Step 2 ($\mathcal B$ contains a neighbourhood of the axis). For $r\in[\rho_0,1]$ let $z_r=\gamma_{w_0}(r)$. Then
$z_r\in\mathcal B$ by (b3), and $a(z_r)=(r/\rho_0)^d\alpha_0$. Let $\iota^{(r)}$ be a similarity of $\MMp$ onto
$J(0,\rho_0/r)$ and put $\zeta_r=\iota^{(r)}z_r$. Then $\zeta_r\in\mathcal B$ by (b2), and
$a(\zeta_r)=(\rho_0/r)^da(z_r)=\alpha_0$. The number $\beta(r):=b(\zeta_r)$ does not depend on the choice of
$\iota^{(r)}$, because by Theorem~\ref{I:R}(R1) every other choice is $\kappa'\iota^{(r)}$ with $\kappa'\in K$, and $K$
preserves $b$. The function $\beta$ is continuous on $[\rho_0,1]$, by \ref{I:g2} and limits of similarities.

For $r=\rho_0$ we have $z_{\rho_0}=c_0(\theta_0)$ and $\iota^{(\rho_0)}\in K$, so
$\beta(\rho_0)=b(c_0(\theta_0))=\beta_{\max}$. For $r=1$ we have $z_1=w_0\notin\GG$, so $\zeta_1$ is off the axis, and
$\beta_1:=\beta(1)<\beta_{\max}$. By the intermediate value theorem every $\beta\in[\beta_1,\beta_{\max}]$ is a value
$\beta(r)$. On $\{a=\alpha_0\}\cap\MMp$ we have $b\le\beta_{\max}$. So if $a(w)=\alpha_0$ and $b(w)\ge\beta_1$, then
$\pi(w)=\pi(\zeta_r)$ for some $r$, hence $w\in K\zeta_r$ by \hIso, and $w\in\mathcal B$ by (b1). This proves
\begin{equation}\label{I:eqslice}
\{w\in\MMp: a(w)=\alpha_0,\ b(w)\ge\beta_1\}\subset\mathcal B.
\end{equation}

Now let $0<r_0<1$ and $w_n\to c_0(r_0)$. We show that $w_n\in\mathcal B$ for large $n$. If $a(w_n)\ge\alpha_0$ put
$t_n=(\alpha_0/a(w_n))^{1/d}$ and $w_n'=\iota_nw_n$, where $\iota_n$ is a similarity of $\MMp$ onto $J(0,t_n)$. If
$a(w_n)<\alpha_0$ put $t_n=(a(w_n)/\alpha_0)^{1/d}$. Along the indices of this second kind,
$t_n\to t_\infty=\min(1,r_0/\theta_0)>r_0$ and
\[
V(w_n,c_0(t_n))\to V(c_0(r_0),c_0(t_\infty))>0,
\]
so $w_n\in J(0,t_n)$ for large $n$, and we put $w_n'=\iota_n^{-1}w_n$ with $\iota_n$ a similarity of $\MMp$ onto
$J(0,t_n)$. In both cases $a(w_n')=\alpha_0$, and $w_n\in\mathcal B$ if and only if $w_n'\in\mathcal B$, by (b2).
Every subsequence of $(w_n')$ has a further subsequence that converges to $c_0(\theta_0)$, by limits of similarities and
because a similarity of $\MMp$ onto $J(0,t)$ maps $c_0(r)$ to $c_0(tr)$. So $w_n'\to c_0(\theta_0)$ and
$b(w_n')\to\beta_{\max}>\beta_1$. Hence $w_n'\in\mathcal B$ for large $n$ by \eqref{I:eqslice}, and $w_n\in\mathcal B$
for large $n$. It follows that the interior $U_0$ of $\mathcal B$ contains $\GG$.

Step 3 (all geodesics from $\hz$ start along the axis). On $\MMp$ write $w\sim w'$ if
$\Gamma_w\cap\Gamma_{w'}\ne\emptyset$. This is an equivalence relation. Only transitivity needs a proof. If
$z\in\Gamma_w\cap\Gamma_{w'}$ and $z'\in\Gamma_{w'}\cap\Gamma_{w''}$, then $z$ and $z'$ are comparable or equal on the
chain $\Gamma_{w'}$, and the earlier one lies in $\Gamma$ of the later one by \ref{I:g1}; hence it lies in
$\Gamma_w\cap\Gamma_{w''}$.

Each class is open. Let $w\in\MMp$, $\iota=\iota_{\hz w}$ and $U_w=\iota(U_0)$, an open set that contains
$\Gamma_w\setminus\{w\}=\iota(\GG)$. For $u\in U_w$ the set $\Gamma_{\iota^{-1}u}$ contains some $c_0(\theta)$, so
$\Gamma_u=\iota(\Gamma_{\iota^{-1}u})$, by \ref{I:g4}, contains $\iota(c_0(\theta))\in\Gamma_w$; that is, $u\sim w$. If
$w'$ is close to $w$, then $\gamma_{w'}(\frac12)\in U_w$ by \ref{I:g3}, so $w'\sim\gamma_{w'}(\frac12)\sim w$.

$\MMp$ is connected by Theorem~\ref{E:thm4}(b), so there is only one class. Every $w\in\MMp$ therefore satisfies
$w\sim c_0(\frac12)$, and $\Gamma_{c_0(1/2)}\subset\GG$. So $\mathcal B=\MMp$.

Step 4 (contradiction). Take $r\in(\rho_0,1)$ and $w_1=\gamma_{w_0}(r)$. Then $c_0(\theta_0)\ll w_1$, so $w_1$ lies in
$J=J(\theta_0,1)$. Let $\sigma:J\to\MMp$ be a similarity. The geodesic arc from $c_0(\theta_0)$ to $w_1$ is
$\gamma_{w_0}((\rho_0,r))$, by uniqueness. It does not meet $\GG$, by Step 1, and $w_1\notin\GG$. The map $\sigma$
carries this arc onto $\Gamma_{\sigma w_1}\setminus\{\sigma w_1\}$ and maps $J\setminus\GG$ into $\MMp\setminus\GG$. So
$\Gamma_{\sigma w_1}\cap\GG=\emptyset$, that is, $\sigma w_1\notin\mathcal B$. This contradicts Step 3.

So $\mathcal B=\GG$. Let $w\in\MMp\setminus\GG$ and $c_0(\theta)\ll w$. By the clock inequality of
Lemma~\ref{E:lem1}(b), $\tau(\hz,w)\ge\theta+\tau(c_0(\theta),w)$. Equality would give $c_0(\theta)\in\Gamma_w$ and
$w\in\mathcal B=\GG$. So the inequality is strict. Conversely, the strict inequality for all such $w$ and $\theta$ says
that $\Gamma_w\cap\GG=\emptyset$ for $w\notin\GG$.

The dual statement follows by reversing the order. The law of the reversed order is again self-similar with
Axiom~\AxP, and it satisfies \hIso\ with the same group $K$; the roles of $a$ and $b$ are exchanged, and the curve
$t\mapsto c_0(1-t)$ takes the place of $c_0$. Under this exchange geodesic arcs from $\hz$ become geodesic arcs to $\ho$, the
slice $\{a=\alpha_0\}$ becomes a slice $\{b=\mathrm{const}\}$, and the intervals $J(0,t)$ become the intervals
$J(1-t,1)$.
\end{proof}

\begin{corollary}[\hNBp\ and \hNBm]\label{I:I4.3}
Assume \hIso. Let $c,c':[0,L]\to\MMp$ be two geodesics, that is, maps with $c(s)\ll c(t)$ and $\tau(c(s),c(t))=t-s$ for
$s<t$, and the same for $c'$. If $c$ and $c'$ agree on $[0,\varepsilon]$ for some $\varepsilon>0$, then $c=c'$.
Likewise, if they agree on $[L-\varepsilon,L]$ for some $\varepsilon>0$, then $c=c'$.
\end{corollary}

\begin{proof}
By Theorem~\ref{I:I4.1}(c), $c|_{(0,L)}$ is the geodesic arc from $c(0)$ to $c(L)$, and $c$ is continuous on $[0,L]$ by
Theorem~\ref{E:thm4}(a). The same holds for $c'$. Suppose that $c\ne c'$ and that they agree on $[0,\varepsilon]$. Let
$\theta^*=\sup\{t:c=c'\text{ on }[0,t]\}$. By continuity $c=c'$ on $[0,\theta^*]$, and $\theta^*\in[\varepsilon,L)$.
Put $x=c(0)$ and $y=c(L)$, and let $\sigma:\hJ(x,y)\to\MMp$ be a similarity, so that $\sigma c(t)=c_0(t/L)$ for
$0<t<L$.

There are $t_1>\theta^*$ arbitrarily close to $\theta^*$ with $c'(t_1)\ne c(t_1)$. Since
$c'(t_1)\to c'(\theta^*)=c(\theta^*)\ll y$ as $t_1\to\theta^*$, we may choose $t_1<L$ such that $w=c'(t_1)\ll y$. Also
$x=c'(0)\ll w$, so $w\in\hJ(x,y)$. We have $\sigma w\notin\GG$. Otherwise $\sigma w=c_0(t_1/L)$, because
$a(\sigma w)=V(x,w)/V(x,y)=(t_1/L)^d$, and then $w=c(t_1)$, which is false.

The geodesic arc from $x$ to $w$ is $c'((0,t_1))$, which contains $c'(\theta^*/2)=c(\theta^*/2)$. So
$\Gamma_{\sigma w}$ contains $\sigma c(\theta^*/2)=c_0(\theta^*/(2L))$, and $\sigma w\in\mathcal B\setminus\GG$. This
contradicts Theorem~\ref{I:I4.2}. The second statement follows in the same way from the dual statement in
Theorem~\ref{I:I4.2}.
\end{proof}

\begin{remark}[where the hypotheses enter]
Hypothesis \hIso\ enters in Step 2 of the proof of Theorem~\ref{I:I4.2}: the fibres of $\pi$ are $K$-orbits, so a curve
of points of $\mathcal B$ that crosses the slice $\{a=\alpha_0\}$ of the two-dimensional base fills a neighbourhood of
the axis in $\MMp$. It also enters through the uniqueness of geodesics, Theorem~\ref{I:I4.1}, which is used everywhere.
Self-similarity enters through the similarities onto $J(0,t)$, the maps $\iota_{\hz w}$ and the map $\sigma$.
Axiom~\AxP\ enters through \hT, in \ref{I:g2} (a geodesic converges to its end point) and in the connectedness of
$\MMp$. Hypothesis \hT\ is itself a consequence of \hIso, by Theorem~\ref{I:I2}. Corollary~\ref{I:I4.3} holds for all
geodesics in $\MMp$, not only for almost all.
\end{remark}

\subsection{Unique continuation}

\begin{theorem}[unique continuation]\label{I:I5}
Assume \hIso. Then \hUC\ holds: two similarities of $\MMp$ onto intervals of $\MM$ that agree on a non-empty open
subset of $\MMp$ are equal.
\end{theorem}

\begin{proof}
\hT\ holds by Theorem~\ref{I:I2}, and \hNBp\ and \hNBm\ hold by Corollary~\ref{I:I4.3}. By Proposition~\ref{U:propD},
which assumes \hT, \hNBp\ implies \hPIz\ and \hNBm\ implies \hPIo. By Proposition~\ref{U:propC}, \hPIz\ implies \hUCz\
and \hPIo\ implies \hUCo. By Proposition~\ref{U:propB}, which assumes \hT, \hUCz\ and \hUCo\ together imply \hUC.
\end{proof}

\begin{remark}\label{I:I5rem}
Two ways in which unique continuation could fail are therefore excluded under \hIso. First, two similarities of $\MMp$
onto intervals $\hJ(\hz,y)$ and $\hJ(\hz,y')$ cannot agree on a set $\hJ(\hz,c_0(\theta))$, $0<\theta<1$, and differ at
points $c_0(r_n)$ with $r_n\downarrow\theta$; this is the branching of two geodesics from $\hz$ with a fixed past, and
it is excluded by Theorem~\ref{I:I5}. Secondly, no $\kappa\in K$ other than the identity is the identity on a set
$\hJ(\hz,w)$ with $w\in\MMp$; this is Theorem~\ref{I:R}(R2). The same holds for the dual configurations at $\ho$.
Compare Corollary~\ref{I:R4}.
\end{remark}

\subsection{Extension of geodesics and of similarities}

\begin{lemma}[a geodesic from $\hz$ can be prolonged]\label{I:I6.1}
Assume \hIso. For every $w\in\MMp$ there are $w'\in\MMp$ and $\rho\in(0,1)$ with $w=\gamma_{w'}(\rho)$; that is,
$w\ll w'$ and $w$ lies on the geodesic arc from $\hz$ to $w'$. Dually, for every $w\in\MMp$ there is $w'\in\MMp$ with
$w'\ll w$ such that $w$ lies on the geodesic arc from $w'$ to $\ho$.
\end{lemma}

\begin{proof}
If $w=c_0(t)$, take $w'=c_0(t')$ with $t<t'<1$. Let $w\notin\GG$; then $d>1$. Put $\alpha=a(w)$ and $\beta=b(w)$. By
Theorem~\ref{I:I4.1}(a) and $\Omega\subset T_d$ we have $\beta<(1-\alpha^{1/d})^d$. By Proposition~\ref{I:I1.3} there is
$w''\in\MMp$ with $\pi(w'')=(\alpha,\beta/2)$.

Step 1. For $\rho<1$ close to $1$ we have $w''\in J(0,\rho)$. Let $v_\rho=\sigma_\rho w''$, where $\sigma_\rho$ is a
similarity of $J(0,\rho)$ onto $\MMp$, and let $y_\rho=\gamma_{v_\rho}(\rho)$. Then $a(v_\rho)=\alpha/\rho^d$,
$a(y_\rho)=\rho^da(v_\rho)=\alpha$ and $y_\rho\ll v_\rho$. So $P_{y_\rho}\le P_{v_\rho}$ by Lemma~\ref{E:lem1}(a), and
\[
\|P_{v_\rho}-P_{y_\rho}\|_1=\alpha/\rho^d-\alpha\to0\qquad(\rho\to1).
\]
Along any sequence $\rho\to1$ pass to a subsequence with $v_\rho\to v$ and $y_\rho\to y$ in $\MM$. By limits of
similarities, applied to the similarities $\sigma_\rho^{-1}$ of $\MMp$ onto $J(0,\rho)$, whose limit is a similarity of
$\MMp$ onto itself, $v=\kappa w''$ for some $\kappa\in K$. Also $P_y=P_v$ and $a(y)=\alpha>0$. Since
$Q_{y_\rho}\ge Q_{v_\rho}$, we have $b(y)\ge b(v)=\beta/2>0$. So $y,v\in\MMp$ have the same past, and $y=v$ by
Proposition~\ref{E:prop5}, which assumes \hT. Hence $b(y_\rho)\to b(w'')=\beta/2$ as $\rho\to1$. Fix $\rho<1$ with
$b(y_\rho)<\beta$ and $\alpha':=\alpha/\rho^d<1$.

Step 2. Let $\beta'_{\max}=(1-\alpha'^{1/d})^d$. For $\beta'\in(0,\beta'_{\max}]$ choose $v(\beta')\in\MMp$ with
$\pi(v(\beta'))=(\alpha',\beta')$, which is possible by Proposition~\ref{I:I1.3}, and put
$H(\beta')=b(\gamma_{v(\beta')}(\rho))$. By \hIso\ and $\gamma_{\kappa v}=\kappa\gamma_v$ for $\kappa\in K$, the value
$H(\beta')$ does not depend on the choice of $v(\beta')$. The function $H$ is continuous: if
$\beta'_k\to\beta'\in(0,\beta'_{\max}]$, then the points $v(\beta'_k)$ stay in a compact subset of $\MMp$, because $\pi$
is proper (Proposition~\ref{I:I1.1}); every limit point $v$ of them has $\pi(v)=(\alpha',\beta')$; and
$H(\beta'_k)\to b(\gamma_v(\rho))=H(\beta')$ along the corresponding subsequence by \ref{I:g3}.

The only point of $\MMp$ over $(\alpha',\beta'_{\max})$ is $c_0(\alpha'^{1/d})$, and $\rho\alpha'^{1/d}=\alpha^{1/d}$, so
\[
H(\beta'_{\max})=b(c_0(\rho\alpha'^{1/d}))=(1-\alpha^{1/d})^d>\beta .
\]
On the other hand $a(v_\rho)=\alpha'$, so $H(b(v_\rho))=b(y_\rho)<\beta$. By the intermediate value theorem
$H(\beta')=\beta$ for some $\beta'$. Then $y=\gamma_{v(\beta')}(\rho)$ has $\pi(y)=(\rho^d\alpha',\beta)=\pi(w)$, so by
\hIso\ there is $\kappa\in K$ with $w=\kappa y=\gamma_{\kappa v(\beta')}(\rho)$. Take $w'=\kappa v(\beta')$.

The dual statement follows by reversing the order, as in the proof of Theorem~\ref{I:I4.2}.
\end{proof}

\begin{proposition}[geodesics extend; \hExt]\label{I:I6.2}
Assume \hIso.
\begin{enumerate}[label=\textup{(\roman*)},leftmargin=2.6em]
\item For $x\ll y$ in $\MMp$ there are $u,w\in\MMp$ with $u\ll x$ and $y\ll w$ such that $x$ and $y$ lie on the geodesic
arc from $u$ to $w$.
\item \hExt\ holds: every similarity $f:\hJ(x,y)\to\hJ(x',y')$ between intervals with end points in $\MMp$ extends to a
similarity $F:\hJ(u,w)\to\hJ(u',w')$ with $u\ll x$, $y\ll w$, $u'\ll x'$, $y'\ll w'$, all in $\MMp$. Here one can take
$x$ and $y$ to be the geodesic points of levels $\varepsilon$ and $1-\varepsilon$ of $\hJ(u,w)$, and $x'$ and $y'$ those
of $\hJ(u',w')$, for one $\varepsilon\in(0,\frac12)$; for given intervals $\hJ(u,w)$ and $\hJ(u',w')$ with this property
the extension $F$ is unique.
\end{enumerate}
\end{proposition}

\begin{proof}
(i) Since $x\ll y\ll\ho$, we have $y\in\hJ(x,\ho)$. Transport Lemma~\ref{I:I6.1} by a similarity $\hJ(x,\ho)\to\MMp$:
there is $w\in\hJ(x,\ho)$ with $y\ll w$ such that $y$ lies on the geodesic arc from $x$ to $w$. Then
$x\in\hJ(\hz,w)$. Transport the dual statement of Lemma~\ref{I:I6.1} by a similarity $\hJ(\hz,w)\to\MMp$: there is
$u\in\hJ(\hz,w)$ with $u\ll x$ such that $x$ lies on the geodesic arc from $u$ to $w$. The part of that arc above $x$ is
the geodesic arc from $x$ to $w$, by uniqueness, and it contains $y$.

(ii) Take $u,w$ for $(x,y)$ and $u',w'$ for $(x',y')$ from (i). Let $\eta$ be the geodesic from $u$ to $w$,
parametrised by the level, with $x=\eta(r_1)$ and $y=\eta(r_2)$, $0<r_1<r_2<1$. For small $\varepsilon>0$ put
\[
s_2-s_1=\frac{r_2-r_1}{1-2\varepsilon},\qquad s_1=r_1-\varepsilon(s_2-s_1).
\]
Then $0<s_1<r_1<r_2<s_2<1$, and in $\hJ(\eta(s_1),\eta(s_2))$ the points $x$ and $y$ are the geodesic points of levels
$\varepsilon$ and $1-\varepsilon$. Do the same for $(x',y')$ with the same $\varepsilon$, and rename the new intervals
$\hJ(u,w)$ and $\hJ(u',w')$.

Let $h:\hJ(u,w)\to\hJ(u',w')$ be any similarity. It preserves levels on the geodesic, so $hx=x'$, $hy=y'$, and
$h(\hJ(x,y))=\hJ(x',y')$ by Lemma~\ref{E:lem2}. By Theorem~\ref{I:R}(R1$'$) the element
$f\circ(h|_{\hJ(x,y)})^{-1}$ of $\Aut(\hJ(x',y'))$ is the restriction of exactly one $\alpha\in\Aut(\hJ(u',w'))$. Then
$F=\alpha h$ extends $f$. If $F_1$ and $F_2$ are two extensions, then $F_2F_1^{-1}\in\Aut(\hJ(u',w'))$ is the identity on
$\hJ(x',y')$, hence it is the identity, again by Theorem~\ref{I:R}(R1$'$).
\end{proof}

\begin{remark}[where the hypotheses enter]
In Lemma~\ref{I:I6.1}, \hIso\ is used twice in Step 2: for the function $H$ to be well defined, and to pass from
$\pi(y)=\pi(w)$ to $w\in Ky$. Axiom~\AxP\ is used in Step 1, through \hT\ and Proposition~\ref{E:prop5}, and through
Proposition~\ref{I:I1.3}. Proposition~\ref{I:I6.2}(ii) uses in addition that the restriction
$\Aut(\hJ(u',w'))\to\Aut(\hJ(x',y'))$ is an isomorphism, which rests on \hIso\ and on the existence of similarities for a
continuum of scales.
\end{remark}

\subsection{Null coordinates}

We now work in the unbounded space $\hX$ of Definition~\ref{I:hX}, with its axis $\hc:\R\to\hX$, volume $\hV$, clock
$\htau=\hV^{1/d}$, the open subsets $X_k$, each a copy of $\MMp$, the group $\hG$ with the homomorphism
$g\mapsto A_g$ of $\hG$ onto $\Aff(\R)$, $g(\hc(s))=\hc(A_gs)$, and its compact kernel $\hK\cong K$; see
also Lemmas~\ref{I:hXprops}, \ref{I:I3.3} and~\ref{I:I3.4}.
We write $\hJ(s,t)=\{z\in\hX:\hc(s)\ll z\ll\hc(t)\}$ for the axis intervals of $\hX$.

\begin{lemma}[null coordinates]\label{I:I6.3}
Assume \hIso\ and $d>1$. For $z\in\hX$ put
\[
u(z)=\sup\{s:\hc(s)\ll z\},\qquad v(z)=\inf\{s:z\ll\hc(s)\},\qquad \Delta=\{(u,v)\in\R^2:u<v\}.
\]
\begin{enumerate}[label=\textup{(\alph*)},leftmargin=2.6em]
\item $\hG$ is transitive on $\hX\setminus\hc(\R)$.
\item $-\infty<u(z)\le v(z)<\infty$; $u(gz)=A_gu(z)$ and $v(gz)=A_gv(z)$ for $g\in\hG$; $\hc(t)\ll z$ if and only if
$t<u(z)$, and $z\ll\hc(t)$ if and only if $v(z)<t$; and $u(z)=v(z)=t$ if and only if $z=\hc(t)$.
\item $z\mapsto(u(z),v(z))$ induces a bijection of $(\hX\setminus\hc(\R))/\hK$ onto $\Delta$. So a point of $\hX$ is
determined up to $\hK$ by its two null coordinates.
\item $\Phi(u,v)=\hV(\hc(0),z)$, for any $z$ with $(u(z),v(z))=(u,v)$, $0<u\le v$, is well defined;
$\Phi(\lambda u,\lambda v)=\lambda^d\Phi(u,v)$ for $\lambda>0$; and $\Phi(u,v)\ge u^d=\Phi(u,u)$. Put
$\varphi(r)=\Phi(1,r)$ for $r\ge1$.
\item The set $S_C=\{z\gg\hc(1):\hV(\hc(0),z)\le C\}$ has compact closure in $\hX$ for every $C<\infty$ if and only if
$\varphi(r)\to\infty$ as $r\to\infty$.
\end{enumerate}
\end{lemma}

\begin{proof}
(a) $\hG$ maps the axis onto itself by Lemma~\ref{I:I3.3}(ii), and the orbits of points off the axis are open by
Lemma~\ref{I:I3.5}. Identify $X_0$ with $\MMp$. Then
$X_0\setminus\hc(\R)=\MMp\setminus\GG=\pi^{-1}(\Omega\setminus\dgeo)$ by Theorem~\ref{I:I4.1}. The traces of the
$\hG$-orbits on this set are open, pairwise disjoint and $K$-invariant. By \hIso\ each trace is $\pi^{-1}$ of its image,
so the images are pairwise disjoint; they are open because, under \hIso, $\pi:\MMp\to\Omega$ is the quotient map of the
action of $K$ (Proposition~\ref{I:I1.1}), and such a map is open. By Proposition~\ref{I:I1.3},
\[
\Omega\setminus\dgeo=\{(\alpha,\beta):\alpha,\beta>0,\ \alpha^{1/d}+\beta^{1/d}<1\},
\]
which is connected. So $X_0\setminus\hc(\R)$ lies in one orbit. Every point of $\hX$ lies in some $X_k$ and is carried
into $X_0$ by an element $g$ of $\hG$ with $A_gX_k=X_0$. This proves (a).

(b) The point $z$ lies in some $X_k=\hJ(u_k^-,u_k^+)$. If $\hc(s)\ll z\ll\hc(t)$ then $s<t$, because $\ll$ is a strict
partial order and $\hc(s)\ll\hc(t)$ if and only if $s<t$. So $u_k^-\le u(z)\le v(z)\le u_k^+$. The equivariance holds
because $g$ preserves $\ll$ and $g\hc(s)=\hc(A_gs)$.

If $\hc(t)\ll z$, then $\hV(\hc(t'),z)>0$ for $t'$ near $t$, because $\hV$ is continuous, so $t<u(z)$. If $t<u(z)$, then
$\hc(t)\ll\hc(s)\ll z$ for some $s>t$. The statement for $v$ is proved in the same way. In particular
$u(\hc(t))=v(\hc(t))=t$.

Conversely let $u(z)=v(z)=t$. If $x\ll\hc(t)$, then $x\ll\hc(s)$ for some $s<t$ by continuity, and $\hc(s)\ll z$, so
$x\ll z$. If $x\ll z$, then for every $s'>t$ we have $z\ll\hc(s')$ and, by Lemma~\ref{E:lem1},
\[
\htau(x,\hc(s'))\ge\htau(x,z)+\htau(z,\hc(s'))\ge\htau(x,z);
\]
by continuity $\htau(x,\hc(t))\ge\htau(x,z)>0$. So $z$ and $\hc(t)$ have the same past. Read this in a copy
$X_k\cong\MMp$ that contains both points. By Lemma~\ref{A:lemA}, $P_\xi=\{V(\cdot,\xi)>0\}$ almost everywhere for
$\xi\in\MMp$, and by Proposition~\ref{E:prop5}, which holds because \hT\ holds by Theorem~\ref{I:I2}, a point $\xi$ of
$\MMp$ is determined by $P_\xi$. So $z=\hc(t)$.

(c) By (b) the map is $\hK$-invariant, maps the complement of the axis into $\Delta$, and is equivariant for
$g\mapsto A_g$, which is onto $\Aff(\R)$. The group $\Aff(\R)$ acts simply transitively on $\Delta$, and
$\hX\setminus\hc(\R)$ is not empty because $d>1$ (Proposition~\ref{I:I1.2}). So the map is onto. If $z$ and $z'$ have
the same image, then $z'=gz$ with $g\in\hG$ by (a), and $A_g$ fixes $u(z)<v(z)$, so $A_g=\id$ and $g\in\hK$.

(d) For $\kappa\in\hK$ we have $\hV(\hc(0),\kappa z)=\hV(\kappa\hc(0),\kappa z)=\hV(\hc(0),z)$. With (c) for $u<v$, and
with the last statement of (b) for $u=v$, this shows that $\Phi$ is well defined. Let $g\in\hG$ with
$A_g(s)=\lambda s$. Then $g$ multiplies $\hV$ by the constant $\lambda^d$, as one sees on the axis, and fixes $\hc(0)$;
with (b) this gives the homogeneity. For $0<s<u(z)$ we have $\htau(\hc(0),z)\ge s+\htau(\hc(s),z)\ge s$, so
$\Phi(u,v)\ge u^d$, and $\Phi(u,u)=\hV(\hc(0),\hc(u))=u^d$.

(e) By (b), $z\gg\hc(1)$ if and only if $u(z)>1$. Let $\varphi(r)\to\infty$, let $z\in S_C$ and put
$(u,v)=(u(z),v(z))$. Then $1<u\le C^{1/d}$ and $\varphi(v/u)=\Phi(u,v)/u^d<C$, so
$v/u\le R_C:=\sup\{r\ge1:\varphi(r)\le C\}<\infty$, and $z\in\hJ(1,C^{1/d}R_C+1)$, a set whose closure is compact.
Conversely suppose that $\varphi(r_n)\le M$ for a sequence $r_n\to\infty$, and let $z_n$ have null coordinates
$(2,2r_n)$. Then $z_n\in S_{2^dM}$. If a subsequence converged to a point $z\in\hX$, then $z\ll\hc(T)$ for some $T$,
hence $z_n\ll\hc(T)$ for large $n$ in the subsequence, by continuity of $\hV$; that is, $2r_n=v(z_n)<T$, a
contradiction. So $S_{2^dM}$ does not have compact closure.
\end{proof}

\begin{remark}\label{I:phi}
Under the hypotheses of Lemma~\ref{I:I6.3}, $\varphi(r)>1$ for every $r>1$. By Lemma~\ref{I:I6.3}(d),
$\varphi(r)\ge1$. Suppose that $\varphi(r)=1$ for some $r>1$, and let $z$ have null coordinates $u(z)=1$, $v(z)=r$. If
$x\ll\hc(1)$, then $x\ll\hc(s)$ for some $s<1$ by continuity, and $\hc(s)\ll z$ by Lemma~\ref{I:I6.3}(b), so $x\ll z$.
So the set of points between $\hc(0)$ and $z$ contains $\hJ(0,1)$. Both sets have the same volume, because
$\hV(\hc(0),z)=\varphi(r)=1=\hV(\hc(0),\hc(1))$, so they are equal up to a null set. Take $T>r$. Then $z$ and $\hc(1)$
lie in $\hJ(0,T)$, which is a copy of $\MMp$, and in this copy they have the same past by Lemma~\ref{A:lemA}. So
$z=\hc(1)$ by Proposition~\ref{E:prop5}, and $v(z)=1$ by Lemma~\ref{I:I6.3}(b), a contradiction. This argument gives no
rate of growth for $\varphi$.
\end{remark}

\begin{remark}[where the hypotheses enter]
In Lemma~\ref{I:I6.3}(a), \hIso\ is used in the step that each trace of an orbit is $\pi^{-1}$ of its image, and
through Lemma~\ref{I:I3.5}. Parts (c), (d) and (e) rest on (a) and (b). Axiom~\AxP\ is used in the last statement of
(b), through Proposition~\ref{E:prop5}, and in (a) through Proposition~\ref{I:I1.3}. Self-similarity enters through the
group $\hG$.
\end{remark}
\section{Geodesics are straight in null coordinates}\label{sec:straight}

Throughout this section $D$ is the law of a self-similar ordered probability space with Axiom~\AxP, of dimension $d>1$,
and \hIso\ holds (standing assumptions). By Theorem~\ref{I:I2}, \hT\ then holds. We work in the unbounded space $\hX$ of
Definition~\ref{I:hX}, with $\hc$, $\hV$, $\htau=\hV^{1/d}$, $X_k$, $j_k$, $\hG$, $g\mapsto A_g$ and $\hK$ as in
Section~\ref{sec:isolie}, and with the null coordinates $u$, $v$ and the function $\Phi$ of Lemma~\ref{I:I6.3}. We write
\[
o=\hc(0),\qquad F(o)=\{z\in\hX:o\ll z\},\qquad \Dp=\{(u,v)\in\R^2:0<u\le v\},
\]
$\hJ(x,y)=\{z\in\hX:x\ll z\ll y\}$ for $x\ll y$ in $\hX$, and $\hJ(s,t)=\hJ(\hc(s),\hc(t))$ for real $s<t$. The letters
$a$ and $b$ denote real numbers in this section, not the volume functions of $\MM$.

\subsection{The statement and the route}

The statement to be proved is the following.
\begin{itemize}[leftmargin=2.6em]
\item[\hS] For every $z\in\hX$ with $o\ll z$ and every $\rho\in(0,1)$, the unique point $y$ with $o\ll y\ll z$,
$\htau(o,y)=\rho\,\htau(o,z)$ and $\htau(y,z)=(1-\rho)\,\htau(o,z)$ satisfies $(u(y),v(y))=(\rho u(z),\rho v(z))$.
\end{itemize}
Lemma~\ref{S:S0} shows that $y$ exists and is unique, and it gives an equivalent form of the equation. The proof of
\hS\ has five parts.

(1) The similarity that carries the axis to the geodesic $\eta$ from $o$ to $z$ carries back the axis to another geodesic
from $o$. This gives an exact identity, the two-point identity of Lemma~\ref{S:S5}, between the volume function $\Phi$ of
futures of axis points and the volume function $\Phi^*$ of pasts of axis points. It uses the translations along the axis.

(2) The reverse triangle inequality along the axis makes the difference quotients of $\Phi^{1/d}$ and $(\Phi^*)^{1/d}$ at
the axis monotone (Lemma~\ref{S:S3}). So $(\Phi^*)^{1/d}$ has a one-sided derivative at the axis, and the identity turns
into a first-variation formula: the derivative of $s\mapsto\htau(\hc(s),z)$ at $s=0$ depends only on the initial direction
of the geodesic from $o$ to $z$ (Lemma~\ref{S:S6}).

(3) If no straight geodesic other than the axis came near the axis, all geodesics from $o$ to points near the axis would
have one and the same initial direction. The first variation would then be constant near the axis, and the strict
inequality in Theorem~\ref{I:I4.2} excludes that (Proposition~\ref{S:strip}).

(4) Straight geodesics arbitrarily near the axis force $\Phi=\Phi^*=(uv)^{d/2}$ (Proposition~\ref{S:S9}).

(5) With this $\Phi$ the two-point identity is an algebraic identity whose only solutions are straight
(Theorem~\ref{S:thm}).

\subsection{Preliminaries}

We use the following facts on $\hX$ without further mention. Let $x\ll y$ in $\hX$. Both points lie in some $X_k$, and then
$\hJ(x,y)\subset X_k$ is the image under $j_k$ of an interval of $\MM$ (Lemma~\ref{I:hXprops}(f)). So by
Proposition~\ref{T:prop10}(2), read through $j_k$, there is a similarity $\iota$ of $\MMp$ onto $\hJ(x,y)$, and
\begin{equation}\label{S:iota}
\hV(\iota p,\iota q)=\hV(x,y)\,V(p,q),\quad \hV(x,\iota p)=\hV(x,y)\,V(\hz,p),\quad
\hV(\iota p,y)=\hV(x,y)\,V(p,\ho)
\end{equation}
for $p,q\in\MMp$. An element $g\in\hG$ with
$A_g(s)=\lambda s+c$ multiplies $\hV$ by $\lambda^d$ and $\htau$ by $\lambda$, as one sees on the axis
(Lemma~\ref{I:hXprops}(e)). For every $\lambda>0$ and $c\in\R$ there is such a $g$ (Lemma~\ref{I:I3.3}(ii)). The
inequality $\htau(x,z)\ge\htau(x,y)+\htau(y,z)$ for $x\ll y\ll z$ is Lemma~\ref{I:hXprops}(g).

\begin{lemma}[the statement is well posed]\label{S:S0}
Let $o\ll z$, $\rho\in(0,1)$ and $\tau=\htau(o,z)$.
\begin{enumerate}[label=\textup{(\alph*)},leftmargin=2.6em]
\item There is exactly one $y$ with $o\ll y\ll z$, $\htau(o,y)=\rho\tau$ and $\htau(y,z)=(1-\rho)\tau$. Write
$y=\eta_z(\rho\tau)$. The map $\eta_z:(0,\tau)\to\hJ(o,z)$ is continuous, $\eta_z(s)\ll\eta_z(t)$ and
$\htau(\eta_z(s),\eta_z(t))=t-s$ for $s<t$, and $\eta_z(t)\to o$ as $t\to0$ and $\eta_z(t)\to z$ as $t\to\tau$. Put
$\eta_z(\tau)=z$.
\item For $g\in\hG$ with $A_g(s)=\rho s$: $(u(y),v(y))=(\rho u(z),\rho v(z))$ if and only if $y\in\hK\cdot gz$.
\item For $\kappa\in\hK$: $\eta_{\kappa z}=\kappa\circ\eta_z$. For $g\in\hG$ with $A_g(s)=\lambda s$, $\lambda>0$:
$\eta_{gz}(\lambda t)=g(\eta_z(t))$.
\end{enumerate}
\end{lemma}

\begin{proof}
(a) The points $o$ and $z$ lie in one copy $X_k\cong\MMp$. Theorem~\ref{I:I4.1}(c) gives existence, uniqueness and
$y=\iota(c_0(\rho))$ for a similarity $\iota$ of $\MMp$ onto $\hJ(o,z)$. So $\eta_z(t)=\iota(c_0(t/\tau))$, which is
continuous and increasing with $\hV(\eta_z(s),\eta_z(t))=(t-s)^d$ by \eqref{S:iota}. The limits at the end points are
Theorem~\ref{E:thm4}(a), which assumes \hT.

(b) By Lemma~\ref{I:I6.3}(b), $(u(gz),v(gz))=(\rho u(z),\rho v(z))$. If $y=\kappa gz$ with $\kappa\in\hK$, the null
coordinates of $y$ and $gz$ agree, because $u\circ\kappa=u$ and $v\circ\kappa=v$ (as $A_\kappa=\id$). Conversely, suppose
that the null coordinates of $y$ and $gz$ agree. If $u(y)\ne v(y)$, then $y\in\hK gz$ by Lemma~\ref{I:I6.3}(c). If
$u(y)=v(y)$, both points are the same axis point by Lemma~\ref{I:I6.3}(b).

(c) The map $\kappa$ fixes $o$ and preserves $\hV$; the map $g$ fixes $o$ and multiplies $\hV$ by $\lambda^d$. Apply the
uniqueness in (a).
\end{proof}

\begin{lemma}[null coordinates]\label{S:S1}
\begin{enumerate}[label=\textup{(\alph*)},leftmargin=2.6em]
\item $u,v:\hX\to\R$ are continuous. The map $N=(u,v):\hX\to\{(u,v)\in\R^2:u\le v\}$ is proper and onto, and its fibres are
the $\hK$-orbits. Hence a function on $\hX$ that is continuous and $\hK$-invariant is a continuous function of $(u,v)$.
\item If $x\ll y$ then $u(x)<u(y)$ and $v(x)<v(y)$.
\item If $(u(z_n),v(z_n))\to(t,t)$ then $z_n\to\hc(t)$.
\end{enumerate}
\end{lemma}

\begin{proof}
(a) Step 1 (continuity). The set $\{u>s\}=\{z:\hc(s)\ll z\}$ is open. The set $\{u\ge s\}$ is closed: if $u(z_n)\ge s$ and
$z_n\to z$, then for $s'<s''<s$
\[
\htau(\hc(s'),z_n)\ge(s''-s')+\htau(\hc(s''),z_n)\ge s''-s',
\]
so $\htau(\hc(s'),z)\ge s''-s'>0$ and $s'<u(z)$; as $s'<s$ is arbitrary, $u(z)\ge s$. So $u$ is continuous. The argument for
$v$ is dual.

Step 2 (onto, fibres). Both follow from Lemma~\ref{I:I6.3}(b),(c), the fibres as in the proof of Lemma~\ref{S:S0}(b).

Step 3 (proper). If $|u(z)|,|v(z)|\le T$ then $\hc(-T-1)\ll z\ll\hc(T+1)$, and the closure of an axis interval is compact,
because the interval lies in some $X_k$ (Lemma~\ref{I:hXprops}(b),(f)). The preimage of a compact set is closed and lies in
such an interval, so it is compact.

Step 4 (quotient map). $N$ is a closed map: if $F\subset\hX$ is closed, $x_n\in F$ and $N(x_n)\to y$, then the $x_n$ lie in
a compact set, a subsequence converges to some $x\in F$, and $N(x)=y$. A continuous closed surjection is a quotient map,
because a set whose preimage is closed is the image of a closed set. This gives the last statement of (a).

(b) For $s<u(x)$ we have $\htau(\hc(s),y)\ge\htau(\hc(s),x)+\htau(x,y)\ge\htau(x,y)$. By continuity
$\htau(\hc(u(x)),y)\ge\htau(x,y)>0$, so $u(x)<u(y)$ by Lemma~\ref{I:I6.3}(b). The argument for $v$ is dual.

(c) For $\varepsilon>0$ we have $t-\varepsilon<u(z_n)\le v(z_n)<t+\varepsilon$ eventually, so
$z_n\in\hJ(t-\varepsilon,t+\varepsilon)$ by Lemma~\ref{I:I6.3}(b). Work in a copy $X_k\cong\MMp$ that contains
$\hc(t-\varepsilon)$ and $\hc(t+\varepsilon)$ for all small $\varepsilon$, with the metric $\delta$ of $\MM$. Every point
$w$ of this interval has its past between those of $\hc(t-\varepsilon)$ and $\hc(t+\varepsilon)$ and its future between
theirs (Lemma~\ref{E:lem1}(a)), and so has $\hc(t)$. Since $\delta$ is the sum of the $L^1$ distances of the pasts and of
the futures, $\delta(w,\hc(t))\le\delta(\hc(t-\varepsilon),\hc(t+\varepsilon))$. The right side tends to $0$ as
$\varepsilon\to0$, because $\hc$ is continuous.
\end{proof}

\subsubsection*{The two volume functions}
For $0<u\le v$, $\Phi(u,v)=\hV(o,z)$, where $z$ is any point with $(u(z),v(z))=(u,v)$ (Lemma~\ref{I:I6.3}(d)). For
$0<a\le b$ let
\[
\Phi^*(a,b)=\hV(y,o),\qquad y\text{ any point with }(u(y),v(y))=(-b,-a).
\]
This is well defined for the same reason: $\kappa o=o$ for $\kappa\in\hK$, and Lemma~\ref{I:I6.3}(b),(c) applies. Put
\[
f=\Phi^{1/d},\qquad f^*=(\Phi^*)^{1/d},\qquad \tilde\varphi(r)=f(1,r),\qquad \tilde\varphi^*(r)=f^*(1,r)\qquad(r\ge1).
\]
So $\tilde\varphi=\varphi^{1/d}$ with the function $\varphi$ of Lemma~\ref{I:I6.3}(d).

\begin{lemma}[properties of $f$ and $f^*$]\label{S:S2}
\begin{enumerate}[label=\textup{(\alph*)},leftmargin=2.6em]
\item $f$ and $f^*$ are continuous on $\Dp$ and positively homogeneous of degree $1$, and $f(u,u)=u=f^*(u,u)$. The function
$f$ extends continuously by $f(0,v)=0$ to $\{0\le u\le v,\ v>0\}$, and so does $f^*$. So $f(u,v)=u\,\tilde\varphi(v/u)$, the
functions $\tilde\varphi$ and $\tilde\varphi^*$ are continuous, and $\tilde\varphi(r)/r\to0$ and $\tilde\varphi^*(r)/r\to0$
as $r\to\infty$.
\item (Translation.) For every $z$ and $s<u(z)$: $\htau(\hc(s),z)=f(u(z)-s,v(z)-s)$. For every $y$ and $s>v(y)$:
$\htau(y,\hc(s))=f^*(s-v(y),s-u(y))$.
\item $u\le f(u,v)\le v$, so $1\le\tilde\varphi(r)\le r$. The same holds for $f^*$ and $\tilde\varphi^*$.
\item (Strictness.) If $z$ is not on the axis and $0<\theta<u(z)$, then $f(u,v)>\theta+f(u-\theta,v-\theta)$ with
$(u,v)=(u(z),v(z))$. Dually $f^*(a,b)>\theta+f^*(a-\theta,b-\theta)$ for $0<\theta<a<b$. In particular
$\tilde\varphi(r)>1$ and $\tilde\varphi^*(r)>1$ for $r>1$.
\end{enumerate}
\end{lemma}

\begin{proof}
(a) The function $\hV(o,\cdot)$ is continuous and $\hK$-invariant, so it is a continuous function of $(u,v)$ by
Lemma~\ref{S:S1}(a). It vanishes where $u=0<v$, because $o\ll z$ fails there (Lemma~\ref{I:I6.3}(b)). The homogeneity is
Lemma~\ref{I:I6.3}(d), and the same proof applies to $\Phi^*$, as do the other arguments, with $\hV(\cdot,o)$. On the axis
$\hV(o,\hc(u))=u^d=\hV(\hc(-u),o)$. Finally $f(0,1)=0$ and homogeneity give $\tilde\varphi(r)/r=f(1/r,1)\to0$, and the same
for $\tilde\varphi^*$.

(b) Let $g\in\hG$ with $A_g(x)=x-s$. It multiplies $\hV$ by $1$, maps $\hc(s)$ to $o$, and
$(u(gz),v(gz))=(u(z)-s,v(z)-s)$ by Lemma~\ref{I:I6.3}(b). The same $g$ gives the second formula.

(c) Let $(u(z),v(z))=(u,v)$. For $0<s<u$, $f(u,v)\ge s+\htau(\hc(s),z)\ge s$. For $s>v$,
$s=\htau(o,\hc(s))\ge\htau(o,z)+\htau(z,\hc(s))\ge f(u,v)$. The argument for $f^*$ is dual.

(d) Step 1 (the form of Theorem~\ref{I:I4.2} in $\hX$). We have $X_0=\hJ(0,1)=j_0(\MMp)$, $\hc(\theta)=j_0(c_0(\theta))$ for
$0<\theta<1$, and $\hV(j_0x,j_0y)=V(x,y)$. We also have
\begin{equation}\label{S:bottom}
\hV(o,j_0x)=V(\hz,x)\qquad(x\in\MMp).
\end{equation}
Indeed $o=j_1(c_0(\frac13))$ and $j_0x=j_1(ex)$, so $\hV(o,j_0x)=3^dV(c_0(\frac13),ex)$. The map $e$ is a similarity of
$\MMp$ onto $\hJ(c_0(\frac13),c_0(\frac23))$, and $V(c_0(\frac13),ex)=3^{-d}V(\hz,x)$ by Proposition~\ref{T:prop10}(2). In
the same way $\hc(1)=j_1(c_0(\frac23))$ and $\hV(j_0x,\hc(1))=V(x,\ho)$. So Theorem~\ref{I:I4.2} reads: for
$w\in\hJ(0,1)$ off the axis and $0<\theta'<u(w)$,
\[
\htau(o,w)>\theta'+\htau(\hc(\theta'),w),
\]
and dually, for $w\in\hJ(0,1)$ off the axis and $v(w)<\theta'<1$,
$\htau(w,\hc(1))>(1-\theta')+\htau(w,\hc(\theta'))$.

Step 2 (general points). For general $z$ off the axis with $o\ll z$ take $g\in\hG$ with $A_g(x)=\lambda x$,
$\lambda v(z)<1$. Then $gz\in\hJ(0,1)$ is off the axis. Dividing the inequality for $w=gz$, $\theta'=\lambda\theta$ by
$\lambda$ gives the claim, by (b). For the dual claim let $(u(y),v(y))=(-b,-a)$ and take $g\in\hG$ with
$A_g(x)=\lambda x+1$, $\lambda b<1$. Then $gy\in\hJ(0,1)$ is off the axis. Dividing the dual inequality for $w=gy$,
$\theta'=1-\lambda\theta$ by $\lambda$ gives the claim, again by (b).

Step 3 (the last statement). Let $r>1$. By the strict inequality with $\theta=\frac12$ and by (c),
\[
\tilde\varphi(r)=f(1,r)>\tfrac12+f(\tfrac12,r-\tfrac12)\ge\tfrac12+\tfrac12=1,
\]
and the same for $\tilde\varphi^*$.
\end{proof}

\begin{lemma}[monotone difference quotients at the axis]\label{S:S3}
For $x>0$ put
\[
\chi(x)=\frac{\tilde\varphi(1+x)-1}{x},\qquad \chi^*(x)=\frac{\tilde\varphi^*(1+x)-1}{x},
\]
\[
m^*(x)=1-\chi^*(x)=\frac{1+x-\tilde\varphi^*(1+x)}{x}.
\]
\begin{enumerate}[label=\textup{(\alph*)},leftmargin=2.6em]
\item $\chi$ and $\chi^*$ are non-increasing on $(0,\infty)$, with values in $(0,1]$. So the limits
$c=\lim_{x\downarrow0}\chi(x)=\sup\chi$ and $c^*=\lim_{x\downarrow0}\chi^*(x)=\sup\chi^*$ exist, and $0<c\le1$, $0<c^*\le1$.
\item $\chi(x)+\chi^*(x)\le1$ for all $x$. So $c+c^*\le1$, and $0<c^*<1$.
\item $m^*$ is non-decreasing, $m^*(x)\downarrow1-c^*>0$ as $x\downarrow0$, and $1-c^*\le m^*(x)<1$ for all $x>0$.
\item For $0<a<b$: $f^*(a,b)=b-(b-a)\,m^*\bigl((b-a)/a\bigr)$.
\end{enumerate}
\end{lemma}

\begin{proof}
(a) Let $n$ be a point with $(u(n),v(n))=(0,1)$ (Lemma~\ref{I:I6.3}(c)). For $C>0$ put
$\beta(C)=\htau(\hc(-C),n)-C$; here $\hc(-C)\ll n$ because $-C<u(n)$. For $C'>C$,
\[
\htau(\hc(-C'),n)\ge\htau(\hc(-C'),\hc(-C))+\htau(\hc(-C),n)=(C'-C)+\htau(\hc(-C),n).
\]
So $\beta$ is non-decreasing. Let $x>0$ and $g\in\hG$ with $A_g(s)=xs+1$. Then $g$ multiplies $\htau$ by $x$,
$g\hc(-1/x)=o$ and $(u(gn),v(gn))=(1,1+x)$. So
\[
\tilde\varphi(1+x)=\htau(o,gn)=x\,\htau(\hc(-1/x),n),\qquad \chi(x)=\beta(1/x),
\]
and $\chi$ is non-increasing. By Lemma~\ref{S:S2}(c),(d), $\chi(x)\le1$ and $\chi(x)>0$.

For $\chi^*$ let $n^*$ have $(u(n^*),v(n^*))=(-1,0)$ and put $\beta^*(C)=\htau(n^*,\hc(C))-C$ for $C>0$. This is
non-decreasing by the same inequality, $\htau(n^*,\hc(C'))\ge\htau(n^*,\hc(C))+C'-C$. With $A_g(s)=xs-1$ we have
$(u(gn^*),v(gn^*))=(-1-x,-1)$ and $g\hc(1/x)=o$, so $\tilde\varphi^*(1+x)=x\,\htau(n^*,\hc(1/x))$ and
$\chi^*(x)=\beta^*(1/x)$. The bounds follow as before.

(b) Let $(u(z),v(z))=(1,1+x)$. Then $o\ll z\ll\hc(2+x)$, and by Lemma~\ref{S:S2}(b)
\[
2+x\ge\htau(o,z)+\htau(z,\hc(2+x))=\tilde\varphi(1+x)+f^*(1,1+x)=\tilde\varphi(1+x)+\tilde\varphi^*(1+x).
\]
Subtract $2$ and divide by $x$. Letting $x\downarrow0$ gives $c+c^*\le1$, and $c^*\le1-c<1$.

(c) This follows from (a) and (b).

(d) Put $x=(b-a)/a$. Then $f^*(a,b)=a\,\tilde\varphi^*(1+x)$ and $\tilde\varphi^*(1+x)=1+x-x\,m^*(x)$.
\end{proof}

\begin{remark}[where the hypotheses enter]
Hypothesis \hIso\ makes $\Phi$ and $\Phi^*$ functions of two numbers (Lemma~\ref{I:I6.3}) and gives unique geodesics.
Axiom~\AxP\ enters in Lemma~\ref{S:S2}(d), through Theorem~\ref{I:I4.2}, and in the continuity at the end points in
Lemma~\ref{S:S0}(a). Self-similarity is used for a continuum of scales and for intervals whose lower end point is not $o$:
in Lemma~\ref{S:S2}(b) (translations along the axis) and in Lemma~\ref{S:S3}(a) (every zoom factor $x$, and the additivity
$\htau(\hc(-C'),\hc(-C))=C'-C$ along the whole axis).
\end{remark}

\subsection{Leaves: the projected geodesics from \texorpdfstring{$o$}{o}}

\begin{lemma}[rays and leaves]\label{S:S4}
\begin{enumerate}[label=\textup{(\alph*)},leftmargin=2.6em]
\item (Rays.) For every $z\in F(o)$ there are $T_z\in(\htau(o,z),\infty]$ and a map $\eta^z:(0,T_z)\to F(o)$ with
$\htau(o,\eta^z(t))=t$, with $\eta^z(s)\ll\eta^z(t)$ and $\htau(\eta^z(s),\eta^z(t))=t-s$ for $s<t$, and with
$\eta^z(\htau(o,z))=z$, such that every $w\in F(o)$ with $\eta_w(\htau(o,z))=z$ (that is, $z$ lies on the geodesic from $o$
to $w$, or $w=z$) is a point $\eta^z(t)$. Moreover $\eta^z|_{(0,t]}=\eta_{\eta^z(t)}$. If $T_z<\infty$, then
$v(\eta^z(t))\to\infty$ as $t\to T_z$.
\item (Leaves.) The curve $\ell_z(t)=(U_z(t),W_z(t)):=\bigl(u(\eta^z(t)),v(\eta^z(t))\bigr)$, $0<t<T_z$, is a continuous
curve in $\Dp$ with $f(\ell_z(t))=t$; $U_z$ and $W_z$ are strictly increasing, and $U_z(t),W_z(t)\to0$ as $t\to0$. It
depends only on $(u(z),v(z))$. Two leaves that have a point in common are equal. For $\lambda>0$ and $g\in\hG$ with
$A_g(x)=\lambda x$: $T_{gz}=\lambda T_z$ and $\ell_{gz}(t)=\lambda\ell_z(t/\lambda)$. So the leaves form a partition of
$\Dp$ that is invariant under the dilations $D_\lambda(u,v)=(\lambda u,\lambda v)$.
\item (Dichotomy.) Let $r_z(t)=W_z(t)/U_z(t)$. Either $r_z$ is constant, and we say that the leaf is \emph{straight}; then
$T_z=\infty$ and $\ell_z(t)=t\,(p,q)$ with $f(p,q)=1$. Or $r_z$ is strictly monotone, and we call the leaf a
\emph{spiral}.
\item (Limits of leaves.) If $z_n\in F(o)$ and $(u(z_n),v(z_n))\to(p,q)\in\Dp$, then for every $\rho\in(0,1)$
\[
\ell_{z_n}(\rho\,\htau(o,z_n))\to\ell_{z_*}(\rho\,\htau(o,z_*)),\qquad\text{where }(u(z_*),v(z_*))=(p,q).
\]
\item Let $\mathcal S$ be the set of $r\ge1$ such that the leaf through $(1,r)$ is straight; $1\in\mathcal S$ (the axis).
If a spiral leaf has $\lim_{t\to0}r_z(t)=r_0<\infty$, then $r_0\in\mathcal S$. If it has $T_z=\infty$ and
$\lim_{t\to\infty}r_z(t)=r_\infty<\infty$, then $r_\infty\in\mathcal S$. If $T_z<\infty$ then $r_z(t)\to\infty$ as
$t\to T_z$.
\end{enumerate}
\end{lemma}

\begin{proof}
(a) Step 1 (prolongation in $\hX$). For every $z\in F(o)$ there is $w\gg z$ with $\eta_w(\htau(o,z))=z$. To see this, take
$g\in\hG$ with $A_g(x)=\lambda x$ and $gz\in\hJ(0,1)=j_0(\MMp)$. Lemma~\ref{I:I6.1} gives $w'\in\MMp$ and $\rho<1$ with
$j_0^{-1}gz=\gamma_{w'}(\rho)$. By \eqref{S:bottom} and uniqueness, $j_0$ maps the geodesic from $\hz$ to $w'$ onto the
geodesic from $o$ to $j_0w'$. So $gz$ lies on the latter, and by Lemma~\ref{S:S0}(c) $w=g^{-1}j_0w'$ has the property.

Step 2 (definition of $\eta^z$). Let $\mathcal P_z$ be the set of $w\in F(o)$ with $\eta_w(\htau(o,z))=z$. Let
$w,w'\in\mathcal P_z$ with $L=\htau(o,w)\le\htau(o,w')$. The geodesics $\eta_w$ and $\eta_{w'}|_{[0,L]}$, with value $o$ at
$0$, agree on $[0,\htau(o,z)]$, where both are $\eta_z$, by the uniqueness of the geodesic from $o$ to $z$. So they are
equal by Corollary~\ref{I:I4.3}, applied in a copy $X_k$. So we may define $\eta^z(t):=w$ for $w\in\mathcal P_z$,
$t=\htau(o,w)$, and $\eta^z|_{(0,\htau(o,z)]}=\eta_z$. The set of times $\htau(o,w)$, $w\in\mathcal P_z$, is an interval: if $w\in\mathcal P_z$ and
$\htau(o,z)\le t\le\htau(o,w)$, then $\eta_w(t)\in\mathcal P_z$, because the geodesic from $o$ to $\eta_w(t)$ is the
initial part of $\eta_w$ (Theorem~\ref{I:I4.1}(c)). So $\eta^z$ is well defined on an interval with upper end
$T_z:=\sup_{w\in\mathcal P_z}\htau(o,w)$, and it has the stated properties. The supremum is not attained, by Step 1 at a
point $w$ that attains it.

Step 3 (the case $T_z<\infty$). Suppose that $v(\eta^z(t_n))\le C$ for some $t_n\uparrow T_z<\infty$. The points
$\eta^z(t_n)$ lie in $\hJ(0,C+1)$, whose closure is compact. A subsequence converges to some $w$, and by continuity of
$\hV$ we have $\htau(o,w)=T_z$ and $\htau(\eta^z(t),w)=T_z-t$ for all $t<T_z$. So $\eta^z(t)=\eta_w(t)$; in particular
$w\in\mathcal P_z$ and the supremum is attained, a contradiction. So $v(\eta^z(t))\to\infty$, since $v\circ\eta^z$ is
monotone by Lemma~\ref{S:S1}(b).

(b) Step 1. Continuity follows from Lemmas~\ref{S:S0}(a) and~\ref{S:S1}(a), monotonicity from Lemma~\ref{S:S1}(b), and the
limits at $0$ from $\eta^z(t)\to o$. By the definition of $f$, $f(\ell_z(t))=\htau(o,\eta^z(t))=t$. By
Lemma~\ref{S:S0}(c), $\kappa\mathcal P_z=\mathcal P_{\kappa z}$ and $\eta^{\kappa z}=\kappa\eta^z$ for $\kappa\in\hK$; so
$\ell_z$ depends only on $(u(z),v(z))$, by Lemma~\ref{S:S1}(a). In the same way $g\mathcal P_z=\mathcal P_{gz}$ gives the
statement on dilations.

Step 2. We have $\eta^w=\eta^z$ for every point $w=\eta^z(t)$ of a ray. If $t\ge\htau(o,z)$, then
$\mathcal P_w=\{w''\in\mathcal P_z:\htau(o,w'')\ge t\}$. Indeed, if $\eta_{w''}(t)=w$, then $\eta_{w''}|_{(0,t]}=\eta_w$
passes through $z$; and conversely, if $w''\in\mathcal P_z$ and $\htau(o,w'')\ge t$, then $\eta_{w''}(t)=\eta^z(t)=w$. So
the two rays have the same points after time $t$ and the same geodesic $\eta_w$ before it. If $t<\htau(o,z)$, exchange the
roles of $w$ and $z$.

Step 3. Let $\ell_z(t)=\ell_{z'}(t')$. Then $t=t'$, the value of $f$, and $\eta^{z'}(t)=\kappa\eta^z(t)$ for some
$\kappa\in\hK$ by Lemma~\ref{S:S1}(a). By Step 2,
\[
\eta^{z'}=\eta^{\eta^{z'}(t)}=\eta^{\kappa\eta^z(t)}=\kappa\,\eta^{\eta^z(t)}=\kappa\,\eta^z ,
\]
so the two leaves are equal. Every point of $\Dp$ is $(u(z),v(z))$ for some $z\in F(o)$, so the leaves form a partition of
$\Dp$.

(c) Step 1. Suppose that $r_z(t_1)=r_z(t_2)$ with $t_1<t_2$, and put $\varrho=t_2/t_1$. The points $\ell_z(t_2)$ and
$\varrho\,\ell_z(t_1)$ have the same ratio and the same value of $f$, so they are equal. By (b) the leaves $\ell_z$ and
$D_\varrho\ell_z$ are equal. So $T_z=\varrho T_z$, hence $T_z=\infty$, and $r_z(t)=r_z(t/\varrho)$ for all $t$.

Step 2. Suppose that $r_z$ is not constant on $[t_1,t_2]$. Then it has there a maximum or a minimum different from
$r_z(t_1)=r_z(t_2)$, attained at an interior point $t_m$; say a maximum. For small $h>0$ let
$q=\max(r_z(t_m-h),r_z(t_m+h))\le r_z(t_m)$. The function $r_z$ takes the value $q$ at $t_m-h$ or at $t_m+h$ and, by the
intermediate value theorem, also at a point of the other closed half $[t_m,t_m+h]$ or $[t_m-h,t_m]$. So there are
$t_a^{(k)}<t_b^{(k)}$ with $t_b^{(k)}-t_a^{(k)}\to0$, $t_a^{(k)}\ge t_1$ and $r_z(t_a^{(k)})=r_z(t_b^{(k)})$. By Step 1,
$r_z(t)=r_z(t/\varrho_k)$ for all $t$, with $\varrho_k=t_b^{(k)}/t_a^{(k)}\to1$ and $\varrho_k>1$. For $t>0$ and
$t'\in(0,t)$ choose integers $i_k$ with $t\varrho_k^{-i_k}\to t'$. Then $r_z(t)=r_z(t\varrho_k^{-i_k})\to r_z(t')$. So
$r_z$ is constant, a contradiction.

Step 3. Hence $r_z$ is constant on $[t_1,t_2]$, and then on $(0,\infty)$ by $r_z(t)=r_z(t/\varrho)=r_z(\varrho t)$. So a
leaf whose ratio is not injective is straight, and by Step 1 it has $T_z=\infty$. A continuous injective function on an
interval is strictly monotone. For a straight leaf $\ell_z(t)$ has constant ratio and $f(\ell_z(t))=t$, so
$\ell_z(t)=t\,\ell_z(1)$.

(d) By Lemma~\ref{S:S1}(a) the $z_n$ lie in a compact set, and every limit point $z'$ of a subsequence has
$(u(z'),v(z'))=(p,q)$, so $z'=\kappa z_*$ with $\kappa\in\hK$. Along the subsequence
$\eta_{z_n}(\rho\,\htau(o,z_n))\to\eta_{z'}(\rho\,\htau(o,z'))$ by fact~\ref{I:g3} of Section~\ref{sec:isogeod}, read in an
interval $\hJ(o,\hc(T))$ that contains the points: a similarity $\iota$ of $\MMp$ onto this interval carries the geodesics
from $\hz$ onto the geodesics from $o$, with the same fraction of the length, by \eqref{S:iota}. Since $(u,v)$ is continuous and $\hK$-invariant, the claim
follows.

(e) Let $r_z(t)\to r_0<\infty$ as $t\to0$. For $\lambda\to\infty$ let $z_\lambda$ be a point with
\[
(u(z_\lambda),v(z_\lambda))=\lambda\ell_z(1/\lambda)=\frac{1}{\tilde\varphi(r_z(1/\lambda))}\,\bigl(1,r_z(1/\lambda)\bigr),
\]
where we used $f(\ell_z(t))=t$. These points converge to $(p,q)=\tilde\varphi(r_0)^{-1}(1,r_0)$. The leaf of $z_\lambda$ is
$D_\lambda\ell_z$ by (b), and $\htau(o,z_\lambda)=1$. At time $\rho\in(0,1)$ this leaf is at
\[
\lambda\ell_z(\rho/\lambda)=\frac{\rho}{\tilde\varphi(r_z(\rho/\lambda))}\,\bigl(1,r_z(\rho/\lambda)\bigr)\to\rho\,(p,q).
\]
By (d) the leaf through $(p,q)$ is at $\rho(p,q)$ at time $\rho$, for all $\rho\le1$. Its ratio is not injective, so it is
straight by (c), and $r_0\in\mathcal S$. The case $t\to\infty$ is the same with $\lambda\to0$. For the last claim,
$U_z(t)\le t$ by Lemma~\ref{S:S2}(c), and $W_z(t)\to\infty$ by (a).
\end{proof}

\begin{remark}[where the hypotheses enter]
Hypothesis \hIso\ is used for the statement that a leaf depends only on $(u(z),v(z))$ (the fibres are $\hK$-orbits), for
unique geodesics and for non-branching. Axiom~\AxP\ is used for non-branching and prolongation (Corollary~\ref{I:I4.3},
Lemma~\ref{I:I6.1}). Self-similarity for a continuum of scales gives the dilations $D_\lambda$ for every $\lambda$, which
are used in (c) and (e).
\end{remark}

\subsection{Reciprocity and the two-point identity}

\begin{lemma}[reciprocity and the two-point identity]\label{S:S5}
Let $z\in F(o)$ and $\ell=\ell_z=(U,W)$ on $(0,T)$, $T=T_z$. Write $\alpha=U^{-1}$ and $\alpha^*=W^{-1}$ for the inverse
functions; $U$ and $W$ are increasing homeomorphisms of $(0,T)$ onto intervals $(0,U_\infty)$ and $(0,W_\infty)$,
$U_\infty\le W_\infty$.
\begin{enumerate}[label=\textup{(\alph*)},leftmargin=2.6em]
\item (Reciprocity.) The curve $s\mapsto(\alpha^*(s),\alpha(s))$, $0<s<U_\infty$, is a leaf or a part of one, parametrised
by $f$. In particular $f(\alpha^*(s),\alpha(s))=s$.
\item (Two-point identity.) For $0<t<T$ and $0<s<U(t)$:
\begin{equation}\label{S:2P}
f(U(t)-s,\,W(t)-s)=f^*(t-\alpha(s),\,t-\alpha^*(s)).
\end{equation}
\end{enumerate}
\end{lemma}

\begin{proof}
Step 1 (the map $\mathsf b$). Fix $t_1<T$ and put $z_1=\eta^z(t_1)$, so that $\eta^z|_{(0,t_1]}=\eta_{z_1}$. Both
$\hJ(o,\hc(t_1))$ and $\hJ(o,z_1)$ are intervals of one copy $X_k\cong\MMp$. Let $\mathsf b$ be the composition of the
inverse of a similarity of $\MMp$ onto $\hJ(o,\hc(t_1))$ with a similarity of $\MMp$ onto $\hJ(o,z_1)$, so that
$\mathsf b:\hJ(o,\hc(t_1))\to\hJ(o,z_1)$. By \eqref{S:iota} and $\hV(o,\hc(t_1))=t_1^d=\hV(o,z_1)$, $\mathsf b$ is a
bijection with $\hV(\mathsf bx,\mathsf by)=\hV(x,y)$ and $\hV(o,\mathsf bx)=\hV(o,x)$. It maps the geodesic from $o$ to
$\hc(t_1)$ onto the geodesic from $o$ to $z_1$ with the same parameter (Lemma~\ref{I:simfacts}(c)): $\mathsf
b(\hc(t))=\eta^z(t)$ for $0<t<t_1$.

Step 2 (the points $y_s$). Let $0<s<U(t_1)=u(z_1)$. Then $\hc(s)\in\hJ(o,z_1)$ by Lemma~\ref{I:I6.3}(b). Put
$y_s=\mathsf b^{-1}(\hc(s))$. For $0<t<t_1$, by Lemma~\ref{I:I6.3}(b),
\begin{align*}
\hc(t)\ll y_s&\iff\eta^z(t)\ll\hc(s)\iff W(t)<s,\\
y_s\ll\hc(t)&\iff\hc(s)\ll\eta^z(t)\iff s<U(t).
\end{align*}
Since $o\ll y_s\ll\hc(t_1)$ and $s<U(t_1)\le W(t_1)$, this gives
\[
u(y_s)=\sup\{t:\hc(t)\ll y_s\}=\alpha^*(s),\qquad v(y_s)=\inf\{t:y_s\ll\hc(t)\}=\alpha(s).
\]

Step 3 (proof of (a)). We have $\hV(o,y_s)=\hV(o,\hc(s))=s^d$, so $f(\alpha^*(s),\alpha(s))=s$. For $s<s'<U(t_1)$,
$\hV(y_s,y_{s'})=\hV(\hc(s),\hc(s'))=(s'-s)^d$. So $y_s$ lies on the geodesic from $o$ to $y_{s'}$, at parameter $s$, and
the curve $s\mapsto(\alpha^*(s),\alpha(s))$, $s\le s'$, is the leaf $\ell_{y_{s'}}$ up to time $s'$. Let $t_1\to T$; the
leaves obtained for different $s'$ have points in common, so they are one leaf (Lemma~\ref{S:S4}(b)).

Step 4 (proof of (b)). Let $s<U(t)$ and $t<t_1<T$. Then $\hc(s)\ll\eta^z(t)$, both in $\hJ(o,z_1)$, and by
Lemma~\ref{S:S2}(b)
\[
f(U(t)-s,W(t)-s)^d=\hV(\hc(s),\eta^z(t))=\hV(y_s,\hc(t))=f^*(t-v(y_s),t-u(y_s))^d .
\]
Insert the null coordinates of $y_s$ from Step 2.
\end{proof}

\begin{lemma}[increment formula; first variation]\label{S:S6}
Let $(u,v)=\ell(t)$ be a point of a leaf $\ell=(U,W)$ with $u<v$, and let $0<h<u$. Put $\varepsilon_1=\alpha(h)$ and
$\varepsilon_2=\alpha^*(h)$, so that $\varepsilon_2<\varepsilon_1<t$ and $U(\varepsilon_1)=h=W(\varepsilon_2)$. Then
\begin{equation}\label{S:INC}
f(u,v)-f(u-h,v-h)=\varepsilon_2+(\varepsilon_1-\varepsilon_2)\,
m^*\Bigl(\frac{\varepsilon_1-\varepsilon_2}{t-\varepsilon_1}\Bigr),
\end{equation}
and consequently
\begin{equation}\label{S:INCp}
(1-c^*)\varepsilon_1+c^*\varepsilon_2\le f(u,v)-f(u-h,v-h)\le\varepsilon_1 .
\end{equation}
\end{lemma}

\begin{proof}
Here $\varepsilon_2<\varepsilon_1$ because the leaf is not the axis, so that $U<W$ on it (Lemma~\ref{S:S4}(b)). Use \eqref{S:2P} with $s=h$ and
Lemma~\ref{S:S3}(d) with $a=t-\varepsilon_1$, $b=t-\varepsilon_2$:
\[
f(u-h,v-h)=t-\varepsilon_2-(\varepsilon_1-\varepsilon_2)\,
m^*\Bigl(\frac{\varepsilon_1-\varepsilon_2}{t-\varepsilon_1}\Bigr),
\]
and $f(u,v)=t$. This is \eqref{S:INC}, and \eqref{S:INCp} follows from Lemma~\ref{S:S3}(c).
\end{proof}

\begin{remark}
The upper bound in \eqref{S:INCp} is also the reverse triangle inequality for $\hc(h)$, $\eta(\varepsilon_1)$ and
$\eta(t)$, where $\eta$ is a geodesic with leaf $\ell$: $\hc(h)$ is a limit of the points $\hc(s)\ll\eta(\varepsilon_1)$,
$s<h$, and $\eta(\varepsilon_1)\ll\eta(t)$.
\end{remark}

\begin{lemma}[straight leaves]\label{S:S7}
Let $r\in\mathcal S$, $r>1$, and $k=\sqrt r$. Then the leaf through $(1,r)$ is $t\mapsto t\,(1/k,k)$; $\tilde\varphi(r)=\sqrt
r$; and
\begin{equation}\label{S:ST}
\tilde\varphi(x)=\sqrt r\,\tilde\varphi^*(x/r)\qquad\text{for all }x>r.
\end{equation}
\end{lemma}

\begin{proof}
The leaf is $t\,(p,q)$ with $q=rp$ and $f(p,q)=1$, that is, $p\,\tilde\varphi(r)=1$. Here $\alpha(s)=s/p$ and
$\alpha^*(s)=s/q$, and Lemma~\ref{S:S5}(a) gives $f(s/q,s/p)=s$, that is, $q^{-1}\tilde\varphi(q/p)=1$. So
$\tilde\varphi(r)=q=1/p$. Hence $pq=1$, $p=1/k$ and $q=k$.

Now \eqref{S:2P} at $t=1$, $0<s<1/k$, reads $f(1/k-s,k-s)=f^*(1-ks,1-s/k)$. Put
\[
x=\frac{k-s}{1/k-s}=\frac{k(k-s)}{1-ks}.
\]
The left side is $\frac{1-ks}{k}\,\tilde\varphi(x)$, and the right side is
\[
(1-ks)\,\tilde\varphi^*\Bigl(\frac{k-s}{k(1-ks)}\Bigr)=(1-ks)\,\tilde\varphi^*(x/k^2).
\]
As $s$ runs over $(0,1/k)$, $x$ runs over $(k^2,\infty)$.
\end{proof}

\begin{remark}[where the hypotheses enter]
Self-similarity gives the similarity $\mathsf b$ between two intervals with lower end point $o$, and also the translations
along the axis (Lemma~\ref{S:S2}(b)), which are applied to $\hV(\hc(s),\eta^z(t))$, the volume of an interval whose lower
end point is not $o$. Hypothesis \hIso\ gives unique geodesics, so that $\mathsf b$ maps the axis to the geodesic, and the
functions $\Phi$ and $\Phi^*$. Axiom~\AxP\ enters through Lemma~\ref{S:S3}(c): the bounds \eqref{S:INCp} hold for any value of $c^*$, and the axiom
gives $c^*<1$, so that the lower bound is positive.
\end{remark}

\subsection{The axis is not isolated among the straight leaves}

\begin{lemma}[one-sided derivatives]\label{S:S8}
Let $G:[0,S]\to\R$ be continuous and $M\in\R$.
\begin{enumerate}[label=\textup{(\roman*)},leftmargin=2.6em]
\item If $\limsup_{h\downarrow0}(G(s+h)-G(s))/h\le M$ for every $s\in[0,S)$, then $G(S)-G(0)\le MS$.
\item If $\liminf_{h\downarrow0}(G(s+h)-G(s))/h\ge M$ for every $s\in[0,S)$, then $G(S)-G(0)\ge MS$.
\end{enumerate}
\end{lemma}

\begin{proof}
(i) Let $\varepsilon>0$, $H(s)=G(s)-G(0)-(M+\varepsilon)s$ and $s^*=\sup\{s\in[0,S]:H\le0\text{ on }[0,s]\}$. By continuity
$H(s^*)\le0$. If $s^*<S$, the hypothesis at $s^*$ gives $H(s^*+h)-H(s^*)\le-\varepsilon h/2<0$ for all small $h>0$, so
$H\le0$ on $[0,s^*+h]$, a contradiction. So $H(S)\le0$. Let $\varepsilon\to0$. (ii) Apply (i) to $-G$ and $-M$.
\end{proof}

\begin{proposition}[no strip at the axis]\label{S:strip}
The number $1$ is not an isolated point of $\mathcal S$: there are $r_n\in\mathcal S$, $r_n>1$, with $r_n\to1$.
\end{proposition}

\begin{proof}
Suppose not, and let $r_+=\inf(\mathcal S\setminus\{1\})\in(1,\infty]$. Fix a point of $\Dp$ with ratio $r_0\in(1,r_+)$, and
let $\ell=(U,W)$ on $(0,T)$ be the leaf through it, $r=W/U$. It is not straight, so $r$ is strictly monotone
(Lemma~\ref{S:S4}(c)). Let $(\rho_-,\rho_+)$ be its range, an open interval that contains $r_0$.

Step 1 (the sector). Every point $(u,v)$ of $\Dp$ with $v/u\in(\rho_-,\rho_+)$ lies on exactly one leaf $D_\lambda\ell$,
$\lambda>0$: take $t$ with $r(t)=v/u$ and $\lambda=u/U(t)$; uniqueness holds because $r$ is injective. The leaf through the
point is $D_\lambda\ell$ by Lemma~\ref{S:S4}(b). So no $\rho\in(\rho_-,\rho_+)$ is in $\mathcal S$. We call the set of these
points the sector.

Step 2 (three cases). Case I: $r$ is increasing. Then $r(t)\to\rho_-<r_0$ as $t\to0$. By Lemma~\ref{S:S4}(e)
$\rho_-\in\mathcal S$, so $\rho_-=1$.

Otherwise $r$ is decreasing. Then $r(t)\to\rho_+$ as $t\to0$ and $r(t)\to\rho_-$ as $t\to T$. Since $r$ is bounded near
$T$, Lemma~\ref{S:S4}(e) gives $T=\infty$ and $\rho_-\in\mathcal S$, so $\rho_-=1$. If $\rho_+<\infty$, then
$\rho_+\in\mathcal S$ by Lemma~\ref{S:S4}(e), so $\rho_+\ge r_+$; and no element of $\mathcal S$ lies in $(1,\rho_+)$. So
$\rho_+=r_+<\infty$. This is Case II. If $\rho_+=\infty$, we are in Case III; then $\mathcal S=\{1\}$, and the sector is all
of $\Dp$ off the axis.

Step 3 (the function $G$). In each case fix a point $(u,v)$ of the sector and put
\[
G(s)=f(u,v)-f(u-s,v-s)\qquad(0\le s\le u).
\]
Here $f(0,\cdot)=0$, and $G$ is continuous on $[0,u]$, by Lemma~\ref{S:S2}(a). By Lemma~\ref{S:S2}(d), $G(s)>s$ for $0<s<u$.
The ratio of $z_s:=(u-s,v-s)$ increases with $s$, from $v/u$ to $\infty$. For $s$ with $z_s$ in the sector,
$G(s+h)-G(s)=f(z_s)-f(z_s-(h,h))$ is the increment \eqref{S:INC} at the point $z_s$, on the leaf $D_{\lambda_s}\ell$
through $z_s$. The inverse functions of a leaf $D_\lambda\ell$ are $\alpha_\lambda(h)=\lambda\alpha(h/\lambda)$ and
$\alpha^*_\lambda(h)=\lambda\alpha^*(h/\lambda)$.

Step 4 (two limits). For the leaf $\ell$ put $t'=\alpha(h)$ and $t''=\alpha^*(h)$. Because $f(\ell(t))=t$,
\[
\frac{h}{\alpha(h)}=\frac{U(t')}{t'}=\frac1{\tilde\varphi(r(t'))},\qquad
\frac{h}{\alpha^*(h)}=\frac{W(t'')}{t''}=\frac{r(t'')}{\tilde\varphi(r(t''))}.
\]
As $h\to0$, $t',t''\to0$.

Step 5 (Case I). Here $r(t')\to1$, so $\alpha(h)/h\to\tilde\varphi(1)=1$, and the same holds for every $D_\lambda\ell$. By
\eqref{S:INCp}, $\limsup_{h\downarrow0}(G(s+h)-G(s))/h\le1$ for all $s\in[0,s_0)$, where $s_0>0$ is such that $z_s$ is in
the sector for $s<s_0$. By Lemma~\ref{S:S8}(i), $G(s_0')\le s_0'$ for $0<s_0'<s_0$. This contradicts $G(s_0')>s_0'$.

Step 6 (Case II). Here $r(t'),r(t'')\to r_+$, so $\alpha(h)/h\to k_1:=\tilde\varphi(r_+)$ and
$\alpha^*(h)/h\to k_2:=\tilde\varphi(r_+)/r_+$, and the limits are the same for every $D_\lambda\ell$. In \eqref{S:INC} at a
point $z_s$ of the sector, with $t=f(z_s)$ fixed, $\varepsilon_1,\varepsilon_2\to0$, the argument of $m^*$ tends to $0$, and
$m^*\to1-c^*$ by Lemma~\ref{S:S3}(c). So the right derivative of $G$ exists at every $s$ with $z_s$ in the sector and equals
\[
D_0=k_2+(k_1-k_2)(1-c^*),
\]
one and the same number for all points of the sector. By Lemma~\ref{S:S8}(i),(ii), $G(s)=D_0s$ as long as $z_{s'}$ is in
the sector for $0\le s'<s$. Apply this to $(u,v)=(1,1+\varepsilon)$, $0<\varepsilon<r_+-1$, and a fixed $s\in(0,1)$. For
$\varepsilon<(r_+-1)(1-s)$ the ratio $(1+\varepsilon-s')/(1-s')$ stays below $r_+$ for $s'\le s$, so
\[
f(1,1+\varepsilon)-f(1-s,1+\varepsilon-s)=D_0s .
\]
Let $\varepsilon\to0$. Since $f$ is continuous and $f(1,1)-f(1-s,1-s)=s$, we get $D_0=1$. So $G(s)=s$ for small $s$ at every
point of the sector, which contradicts $G(s)>s$.

Step 7 (Case III, preparation). Here $z_s$ is in the sector for all $s\in[0,u)$. Let
$L=\limsup_{\rho\to\infty}\tilde\varphi(\rho)\in[1,\infty]$. As $h\to0$, $r(t'')\to\infty$, so
$\alpha^*(h)/h=\tilde\varphi(r(t''))/r(t'')\to0$ by Lemma~\ref{S:S2}(a), and the same holds for every $D_\lambda\ell$.

Step 8 (Case III with $L<\infty$). For every $D_\lambda\ell$ we have
\[
\limsup_{h\downarrow0}\frac{\alpha_\lambda(h)}{h}=\limsup_{h\downarrow0}\tilde\varphi(r(t'))\le L .
\]
By \eqref{S:INC}, with
$m^*\to1-c^*$, $\limsup_{h\downarrow0}(G(s+h)-G(s))/h\le(1-c^*)L$ for every $s\in[0,u)$. By Lemma~\ref{S:S8}(i) and
continuity at $s=u$, $f(u,v)=G(u)\le(1-c^*)Lu$. This holds for every point $(u,v)$ of $\Dp$ off the axis, so
$\tilde\varphi(\rho)\le(1-c^*)L$ for all $\rho>1$. Hence $L\le(1-c^*)L$ and $c^*\le0$, which contradicts
Lemma~\ref{S:S3}(a).

Step 9 (Case III with $L=\infty$). Put $\Pi(x)=\alpha(x)/x$ for $0<x<U_\infty$. Then $\Pi(x)=\tilde\varphi(r(\alpha(x)))$.
As $x\to0$, $r(\alpha(x))\to\infty$ continuously, so it takes every large value, and hence $\limsup_{x\to0}\Pi(x)=L=\infty$.
Since $\alpha$ is increasing, $\Pi(x')\ge\Pi(x)\,x/x'$ for $x'\ge x$.

Let $\Lambda(s):=\lambda_s$, the $\lambda$ with $z_s\in D_\lambda\ell$. This function is continuous and positive on $[0,u)$,
because
\[
\lambda_s=\frac{u-s}{U(t_s)},\qquad t_s=r^{-1}\Bigl(\frac{v-s}{u-s}\Bigr).
\]
Let $E=[0,u/2]$, $\varrho_0=\min_E\Lambda>0$ and $\varsigma=\max(2,\max_E\Lambda/\varrho_0)$, so that
$\Lambda(E)\subset[\varrho_0,\varsigma\varrho_0]$. Let $M>0$. Choose $x$ so small that $\Pi(x)\ge M$ and
$h:=\varsigma\varrho_0x<u/4$. For every integer $j\ge0$ with $jh\le u/2$ we have $h<u-jh$. So $h/\lambda<U_\infty$ for the leaf $D_\lambda\ell$
through $z_{jh}$, whose first null coordinate takes the value $u-jh$, and $\alpha_\lambda(h)$ is defined. Then
\eqref{S:INCp} at $z_{jh}$
gives, with $\lambda=\Lambda(jh)\in[\varrho_0,\varsigma\varrho_0]$,
\[
G((j+1)h)-G(jh)\ge(1-c^*)\,\alpha_\lambda(h)=(1-c^*)\,h\,\Pi(h/\lambda).
\]
Here $h/\lambda\in[x,\varsigma x]$, so $\Pi(h/\lambda)\ge\Pi(x)\,x/(h/\lambda)\ge\Pi(x)/\varsigma\ge M/\varsigma$. There are
at least $u/(2h)$ such $j$. The intervals $[jh,(j+1)h]$ are non-overlapping subintervals of $[0,u]$. The function $G$ is
non-decreasing, by Lemma~\ref{S:S2}(d) at the points $z_s$ and continuity, and $G(u)-G(0)=f(u,v)$. So
\[
f(u,v)\ge\frac{u}{2h}\,(1-c^*)\,h\,\frac{M}{\varsigma}=\frac{(1-c^*)Mu}{2\varsigma}.
\]
The number $\varsigma$ depends only on $\ell$ and $(u,v)$, $M$ is arbitrary, and $1-c^*>0$ by Lemma~\ref{S:S3}(b). This is a
contradiction.
\end{proof}

\begin{remark}[where the hypotheses enter]
Axiom~\AxP\ enters through the strict inequality $G(s)>s$ (Theorem~\ref{I:I4.2}), used directly in Cases I
and II and for the monotonicity of $G$ in Case III, and through $0<c^*<1$ in Case III: $c^*>0$ comes from $\tilde\varphi^*>1$, that is, from the dual statement of
Theorem~\ref{I:I4.2}, and $c^*<1$ comes from $c>0$ and $c+c^*\le1$, that is, from $\tilde\varphi>1$
(Lemma~\ref{S:S3}(a),(b)). Self-similarity
beyond the intervals with lower end point $o$ enters through \eqref{S:INC}, that is, through \eqref{S:2P} and
Lemma~\ref{S:S3}. Hypothesis \hIso\ is used in Lemma~\ref{S:S4}: the base is two-dimensional, and the sector is swept by the
dilates of one leaf.
\end{remark}

\subsection{The volume functions are those of the Lorentz cone}

\begin{proposition}\label{S:S9}
$\tilde\varphi(x)=\tilde\varphi^*(x)=\sqrt x$ for all $x\ge1$. That is,
\[
\Phi(u,v)=\Phi^*(u,v)=(uv)^{d/2}\qquad\text{for }0<u\le v.
\]
In particular $\varphi(r)=\Phi(1,r)=r^{d/2}\to\infty$ as $r\to\infty$, so the condition in Lemma~\ref{I:I6.3}(e) holds.
\end{proposition}

\begin{proof}
Let $r_n\in\mathcal S$, $r_n>1$, $r_n\to1$ (Proposition~\ref{S:strip}). By \eqref{S:ST},
$\tilde\varphi(x)=\sqrt{r_n}\,\tilde\varphi^*(x/r_n)$ for $x>r_n$. For fixed $x>1$ let $n\to\infty$. Since $\tilde\varphi^*$
is continuous, $\tilde\varphi(x)=\tilde\varphi^*(x)$. So \eqref{S:ST} reads $\tilde\varphi(x)=\sqrt r\,\tilde\varphi(x/r)$
for $r\in\mathcal S\setminus\{1\}$ and $x>r$. Since $\tilde\varphi(r)=\sqrt r$ by Lemma~\ref{S:S7}, it holds for $x\ge r$.

Put $\psi(y)=\log\tilde\varphi(e^y)-y/2$ for $y\ge0$. Then $\psi$ is continuous, $\psi(0)=0$, and $\psi(y)=\psi(y-l)$
whenever $l=\log r$, $r\in\mathcal S\setminus\{1\}$ and $y\ge l$. Let $l_n=\log r_n\to0$ and $y>0$. Write $y=jl_n+\varrho_n$
with an integer $j\ge0$ and $0\le\varrho_n<l_n$. Applying the relation $j$ times (the argument stays $\ge l_n$ before each
step) gives $\psi(y)=\psi(\varrho_n)$. As $n\to\infty$, $\varrho_n\to0$ and $\psi(\varrho_n)\to\psi(0)=0$. So $\psi\equiv0$.
\end{proof}

\subsection{Straightness}

\begin{theorem}[straightness]\label{S:thm}
Let $D$ be the law of a self-similar ordered probability space with Axiom~\AxP, of dimension $d>1$, and assume \hIso. Then
\hS\ holds: for every $z\in\hX$ with $o\ll z$ and every $\rho\in(0,1)$, the point $y=\eta_z(\rho\,\htau(o,z))$ satisfies
$(u(y),v(y))=(\rho u(z),\rho v(z))$. Equivalently, every leaf is straight, $\mathcal S=[1,\infty)$, and the leaf through $z$
is
\[
t\mapsto\frac{t}{\htau(o,z)}\,(u(z),v(z)),
\]
defined for all $t>0$.
\end{theorem}

\begin{proof}
Let $\ell=(U,W)$ on $(0,T)$ be the leaf of $z$, $\alpha=U^{-1}$ and $\alpha^*=W^{-1}$. By Proposition~\ref{S:S9},
$f(u,v)=f^*(u,v)=\sqrt{uv}$. So $U(t)W(t)=t^2$, because $f(\ell(t))=t$, and the square of \eqref{S:2P} reads, for
$0<s<U(t)$,
\[
(U(t)-s)(W(t)-s)=(t-\alpha(s))(t-\alpha^*(s)),
\]
that is,
\[
s\,(U(t)+W(t))=t\,(\alpha(s)+\alpha^*(s))-\alpha(s)\alpha^*(s)+s^2 .
\]
Fix $s\in(0,U_\infty)$. The right side is an affine function of $t$, so $U+W$ is affine on the interval $(\alpha(s),T)$,
which is the set of $t$ with $U(t)>s$. These intervals increase to $(0,T)$ as $s\downarrow0$, and two affine functions that
agree on an interval are equal. So $U(t)+W(t)=At+B$ on $(0,T)$ with constants $A$ and $B$. As $t\to0$, $U(t)+W(t)\to0$ by
Lemma~\ref{S:S4}(b), so $B=0$. Hence $U(t)+W(t)=At$, $U(t)W(t)=t^2$ and $U\le W$, which gives
\[
U(t)=\frac{A-\sqrt{A^2-4}}{2}\,t,\qquad W(t)=\frac{A+\sqrt{A^2-4}}{2}\,t .
\]
The ratio $W/U$ is constant. So the leaf is straight, $T=\infty$ and $\ell(t)=t\,\ell(1)$ by Lemma~\ref{S:S4}(c). With
$\tau=\htau(o,z)$ we get $(u(z),v(z))=\ell(\tau)=\tau\,\ell(1)$, and the null coordinates of $\eta_z(\rho\tau)$ are
$\ell(\rho\tau)=\rho\tau\,\ell(1)=\rho\,(u(z),v(z))$.
\end{proof}

\begin{corollary}\label{S:S10}
\begin{enumerate}[label=\textup{(\alph*)},leftmargin=2.6em]
\item $\hV(\hc(s),z)=\bigl((u(z)-s)(v(z)-s)\bigr)^{d/2}$ for $s<u(z)$, and
$\hV(z,\hc(s))=\bigl((s-u(z))(s-v(z))\bigr)^{d/2}$ for $s>v(z)$.
\item Every geodesic from an axis point is defined for all times, and its null coordinates are affine functions of the time,
linear when the axis point is $o$: for the geodesic $\eta$ from $o$ through $z$, $(u(\eta(t)),v(\eta(t)))=t\,(1/k,k)$ with
$k=(v(z)/u(z))^{1/2}$.
\item For every $C<\infty$ the set $\{z\gg\hc(1):\hV(o,z)\le C\}$ has compact closure in $\hX$.
\item For $g_\rho\in\hG$ with $A_{g_\rho}(s)=\rho s$, $0<\rho<1$, and every $z\in F(o)$:
$\eta_z(\rho\,\htau(o,z))\in\hK\cdot g_\rho z$. So the geodesic contraction about $o$ is the zoom along the axis, up to
$\hK$.
\end{enumerate}
\end{corollary}

\begin{proof}
(a) This is Proposition~\ref{S:S9} with Lemma~\ref{S:S2}(b). (b) This is Theorem~\ref{S:thm} with Lemma~\ref{S:S7} and
translation along the axis. (c) This is Proposition~\ref{S:S9} with Lemma~\ref{I:I6.3}(e). (d) This is
Theorem~\ref{S:thm} with Lemma~\ref{S:S0}(b).
\end{proof}
\section{Flat spacetime}\label{sec:flat}

Throughout this section $D$ is the law of a self-similar ordered probability space with Axiom~\AxP, of dimension
$d>1$, and \hIso\ holds. These are the standing assumptions of the section, and they are not repeated in the statements.
We write $o=\hc(0)$. By Theorem~\ref{S:thm}, geodesics from $o$ are straight in null coordinates:
\begin{itemize}[leftmargin=2.6em,labelwidth=2em,align=left]
\item[\hS] For every $z\in\hX$ with $o\ll z$ and every $\rho\in(0,1)$, the unique point $y$ with $o\ll y\ll z$,
$\htau(o,y)=\rho\,\htau(o,z)$ and $\htau(y,z)=(1-\rho)\,\htau(o,z)$ has $(u(y),v(y))=(\rho\,u(z),\rho\,v(z))$.
\end{itemize}
We use \hS\ freely, exactly in this form; its transfer to other base points and to other geodesics is proved below. We
also use the two radar formulas of Corollary~\ref{S:S10}(a), which follow from Proposition~\ref{S:S9}:
\begin{equation}\label{F:radar}
\begin{aligned}
\htau(\hc(s),z)^2&=(u(z)-s)(v(z)-s)&&\text{for }s<u(z),\\
\htau(z,\hc(s))^2&=(s-u(z))(s-v(z))&&\text{for }s>v(z).
\end{aligned}
\end{equation}
We prove that $\hX$, with its order, its clock and its measure, is Minkowski space of dimension $d$ with Lebesgue
measure (Theorem~\ref{F:mink}), and that $D$ is the law of the Lorentz cone $\Lc_d$ (Corollary~\ref{F:main}).

The proof goes as follows. By the radar formulas the square of the clock along two geodesic lines is a polynomial in the
two parameters (Lemma~\ref{F:two}). So the radar time of one line is an affine function along every other line, and the
functions that are affine along all lines give a chart of $\hX$ in which all lines are straight
(Proposition~\ref{F:chart}). In this chart the order is given by one convex cone, the clock is translation invariant, and
the measure is Lebesgue measure; the last fact also gives that $d$ is the dimension of the manifold. Finally the square
of the clock is a quadratic form, and the cone is a Lorentz cone. The only theorem quoted from the literature is
invariance of domain, Theorem~\ref{I:lit:Hat2B3}.

\subsection{The facts used}\label{sec:flat-facts}

We work in the unbounded space $\hX$ of Definition~\ref{I:hX}. It is the increasing union of the open sets
$X_k=\hJ(u_k^-,u_k^+)$, each of which is a copy of $\MMp$ by $j_k$. For $x,y\in\hX$ put
\[
I^+(x)=\{y:x\ll y\},\qquad I^-(x)=\{y:y\ll x\},\qquad \hJ(x,y)=I^+(x)\cap I^-(y) .
\]
The sets $I^\pm(x)$ are open, because $\hV$ is continuous. The set $\hJ(\hc(s),\hc(t))$ is the axis interval denoted
$\hJ(s,t)$ before. A \emph{geodesic} is a map $c$ from an interval $I\subset\R$ to $\hX$ with $c(s)\ll c(t)$ and
$\htau(c(s),c(t))=t-s$ for all $s<t$ in $I$.

\begin{lemma}\label{F:facts}
\begin{enumerate}[label=\textup{(X\arabic*)},leftmargin=3.2em]
\item\label{F:X1} The relation $\ll$ is a strict partial order on $\hX$, and
$\htau(x,z)\ge\htau(x,y)+\htau(y,z)$ for $x\ll y\ll z$. We have $\hmu(\hJ(x,y))=\hV(x,y)$. For $x\ll y$ the set
$\hJ(x,y)$ lies in every $X_k$ that contains $x$ and $y$, and its closure in $\hX$ is compact. Any two points of $\hX$
have a common lower bound and a common upper bound on the axis.
\item\label{F:X2} \textup{(Similarities.)} For $x\ll y$ and $x'\ll y'$ in $\hX$ there is a similarity
$f:\hJ(x,y)\to\hJ(x',y')$, that is, a homeomorphism that multiplies $\hV$ and $\hmu$ by the constant
$\hV(x',y')/\hV(x,y)$. Every similarity preserves $\ll$.
\item\label{F:X3} \textup{(Unique geodesic points.)} For $x\ll y$ and $0<\rho<1$ there is exactly one point
$p\in\hJ(x,y)$ with $\htau(x,p)=\rho\,\htau(x,y)$ and $\htau(p,y)=(1-\rho)\,\htau(x,y)$. We write $p=\jn{x}{y}{\rho}$.
\item\label{F:X4} \textup{(Geodesics.)} For $x\ll y$ and $L=\htau(x,y)$ there is exactly one geodesic $c:[0,L]\to\hX$
with $c(0)=x$ and $c(L)=y$, namely $c(t)=\jn{x}{y}{t/L}$ for $0<t<L$; it is continuous. A similarity that multiplies
$\hV$ by $\lambda^d$ maps geodesics in its domain to geodesics, with the parameter multiplied by $\lambda$. A similarity
$f:\hJ(x,y)\to\hJ(x',y')$ satisfies $f(\jn{x}{y}{\rho})=\jn{x'}{y'}{\rho}$ for $0<\rho<1$. So it maps the interior points of
the geodesic from $x$ to $y$ onto those of the geodesic from $x'$ to $y'$, with the parameter multiplied by $\lambda$, where
$\lambda^d$ is its constant.
\item\label{F:X5} \textup{(No branching.)} Two geodesics $[\alpha,\beta]\to\hX$ that agree on
$[\alpha,\alpha+\varepsilon]$, or on $[\beta-\varepsilon,\beta]$, for some $\varepsilon>0$, are equal.
\item\label{F:X6} \textup{(Extension.)} For $x\ll y$ there are $x^-\ll x$ and $y^+\gg y$ such that $x$ and $y$ lie on the
geodesic from $x^-$ to $y^+$.
\item\label{F:X7} $\hX$ is a topological manifold. We denote its dimension by $N$.
\item\label{F:X8} For $g\in\hG$ with $A_g(s)=\lambda s+c$ we have $\hV(gx,gy)=\lambda^d\hV(x,y)$,
$\hmu(gE)=\lambda^d\hmu(E)$ for Borel sets $E$, $u(gz)=A_gu(z)$ and $v(gz)=A_gv(z)$. The map $g\mapsto A_g$ is onto $\Aff(\R)$, and its kernel $\hK$ fixes the axis pointwise. We have
$\hc(s)\ll z$ if and only if $s<u(z)$, and $z\ll\hc(s)$ if and only if $s>v(z)$. Two points off the axis with the same
null coordinates $(u,v)$ lie in one $\hK$-orbit, and a point with $u=v=t$ is $\hc(t)$.
\end{enumerate}
\end{lemma}

\begin{proof}
Any finite set of points of $\hX$ and any compact subset of $\hX$ lies in one $X_k$ (Lemma~\ref{I:hXprops}(b),(f)). If
$x,y\in X_k$ and $x\ll z\ll y$, then $z\in X_k$ (Lemma~\ref{I:hXprops}(f)). The map $j_k$ multiplies $V$ and $\mu$ by
$3^{dk}$ and $\tau$ by $3^k$. So statements on intervals and geodesics of $\MMp$ can be read in $\hX$.

\ref{F:X1} The first three statements are Lemma~\ref{I:hXprops}(f),(g); they come from Lemma~\ref{E:lem1}(b) and
Lemma~\ref{A:lemA}(1). The set $\hJ(x,y)$ lies in $X_k$ if $x,y\in X_k$, and the closure of $X_k$ is compact
(Lemma~\ref{I:hXprops}(b)). By Lemma~\ref{I:I6.3}(b), $\hc(s)\ll z$ for $s<u(z)$ and $z\ll\hc(s)$ for $s>v(z)$; this gives
the common bounds.

\ref{F:X2} In a copy $X_k$ that contains the four points, take $\iota_{x'y'}\circ\sigma_{xy}$
(Proposition~\ref{T:prop10}(2)). A similarity multiplies $\hV$ by a positive constant, so it preserves $\ll$.

\ref{F:X3} This is Lemma~\ref{I:hXprops}(g), that is, Theorem~\ref{I:I4.1}(c).

\ref{F:X4} In a copy $X_k$, the points $\jn{x}{y}{r}$, $0<r<1$, are the points $\iota_{xy}(c_0(r))$
(Theorem~\ref{I:I4.1}(c)). So $c(t)=\jn{x}{y}{t/L}$ is a geodesic on $(0,L)$, and with $c(0)=x$ and $c(L)=y$ it is a
geodesic on $[0,L]$ (Proposition~\ref{T:prop10}(2), Lemma~\ref{E:lem3}(b),(e)). It is continuous by
Theorem~\ref{E:thm4}(a), because \hT\ holds by Theorem~\ref{I:I2}. Every geodesic from $x$ to $y$ on $[0,L]$ has this form
by \ref{F:X3}. The second statement follows from the definition of a geodesic, and the third is
Lemma~\ref{I:simfacts}(c), read in a copy $X_k$ that contains the four end points.

\ref{F:X5} Let $c,c':[\alpha,\beta]\to\hX$ be the two geodesics. Their end points lie in one $X_k$, and then so do all their
points, by \ref{F:X1}. Since $\htau=3^k\tau$ in $X_k\cong\MMp$, the map
$t\mapsto j_k^{-1}c(\alpha+3^kt)$, $0\le t\le3^{-k}(\beta-\alpha)$, is a geodesic of $\MMp$ in the sense of
Corollary~\ref{I:I4.3}, and so is the map obtained from $c'$. So the statement is Corollary~\ref{I:I4.3}.

\ref{F:X6} The points $x$ and $y$ lie in one $X_k$. Apply Proposition~\ref{I:I6.2}(i) in this copy of $\MMp$.

\ref{F:X7} By Theorem~\ref{I:I3}(iii), $\MMp$ is a connected manifold. $\hX$ is Hausdorff and second countable
(Lemma~\ref{I:hXprops}(c)) and an increasing union of open copies of $\MMp$.

\ref{F:X8} By Lemma~\ref{I:I3.3}(ii), $g|_{X_k}$ is a similarity of $X_k$ onto $A_gX_k$ for every $k$, and its constant is
$\lambda^d$, by comparison on the axis (Lemma~\ref{I:hXprops}(e)). The formulas for $u(gz)$ and $v(gz)$ and the statements on
$\ll$ are Lemma~\ref{I:I6.3}(b), the statements on $g\mapsto A_g$ are Lemma~\ref{I:I3.3}(ii), and the last sentence is
Lemma~\ref{I:I6.3}(b),(c).
\end{proof}

By uniqueness in \ref{F:X4}, the part of a geodesic between two of its points is the geodesic between these points.

\begin{lemma}[\hS\ at every point of the axis]\label{F:axis}
Let $s_0\in\R$, $z\gg\hc(s_0)$, $0<\rho<1$ and $y=\jn{\hc(s_0)}{z}{\rho}$. Then
\[
u(y)-s_0=\rho\,(u(z)-s_0)\qquad\text{and}\qquad v(y)-s_0=\rho\,(v(z)-s_0).
\]
\end{lemma}

\begin{proof}
Take $g\in\hG$ with $A_g(s)=s+s_0$, by \ref{F:X8}. It preserves $\hV$, so $g^{-1}y=\jn{o}{g^{-1}z}{\rho}$. By \hS,
$(u,v)(g^{-1}y)=\rho\,(u,v)(g^{-1}z)$. By \ref{F:X8}, $u(g^{-1}w)=u(w)-s_0$ and $v(g^{-1}w)=v(w)-s_0$ for all $w\in\hX$.
\end{proof}

\subsection{Lines and global similarities}\label{sec:flat-lines}

For $\lambda>0$ let $g_\lambda$ denote an element of $\hG$ with $A_{g_\lambda}(s)=\lambda s$. It exists and is unique up
to $\hK$, by \ref{F:X8}; it fixes $o$ and multiplies $\htau$ by $\lambda$. A \emph{line} is a geodesic $\R\to\hX$.

\begin{lemma}[rays from $o$]\label{F:rays}
Let $z\gg o$, $L=\htau(o,z)$, and let $\eta:[0,L]\to\hX$ be the geodesic from $o$ to $z$.
\begin{enumerate}[label=\textup{(\alph*)},leftmargin=2.6em]
\item For every $\lambda>1$ there is $\kappa\in\hK$ such that $t\mapsto\kappa g_\lambda\eta(t/\lambda)$,
$0\le t\le\lambda L$, is a geodesic that extends $\eta$.
\item $\eta$ extends to a geodesic $[0,\infty)\to\hX$ in exactly one way, and $(u,v)(\eta(t))=(t/L)\,(u(z),v(z))$ for all
$t>0$.
\end{enumerate}
\end{lemma}

\begin{proof}
(a) The map $c(t)=g_\lambda\eta(t/\lambda)$, $0\le t\le\lambda L$, is the geodesic from $o$ to $g_\lambda z$, by
\ref{F:X4}. By \hS\ for the point $g_\lambda z$ and $\rho=1/\lambda$, and by \ref{F:X8},
\[
(u,v)(c(L))=\lambda^{-1}(u,v)(g_\lambda z)=(u,v)(z) .
\]
So $c(L)=\kappa^{-1}z$ for some $\kappa\in\hK$, by \ref{F:X8}; if $z$ is on the axis, then $c(L)=z$ and we take
$\kappa=\id$. The map $\kappa\circ c$ is a geodesic from $o$, because $\kappa$ fixes $o$ and preserves $\hV$, and
$\kappa c(L)=z$. Its restriction to $[0,L]$ is the geodesic from $o$ to $z$, that is, $\eta$, by \ref{F:X4}.

(b) For existence use (a) for all $\lambda>1$. Two such extensions agree on their common domain by \ref{F:X5}, so they
fit together. Uniqueness is \ref{F:X5} as well. For $t<L$ the formula is \hS, and for $t=L$ it is trivial. For $t>L$
apply \hS\ to the point $\eta(t)$ and $\rho=L/t$; this gives $(u,v)(z)=(L/t)\,(u,v)(\eta(t))$.
\end{proof}

\begin{lemma}[lines through $o$]\label{F:lines}
\begin{enumerate}[label=\textup{(\alph*)},leftmargin=2.6em]
\item Every geodesic $c:[\alpha,\beta]\to\hX$ with $\alpha\le0\le\beta$, $\alpha<\beta$ and $c(0)=o$ extends to a line, in
exactly one way.
\item Let $\eta$ be a line with $\eta(0)=o$. For every $\lambda>0$ there is $\kappa\in\hK$ with
$\kappa g_\lambda\eta(t/\lambda)=\eta(t)$ for all $t\in\R$. Consequently there are numbers $0<u_+\le v_+$ and
$u_-\le v_-<0$ with
\[
(u,v)(\eta(t))=(tu_+,tv_+)\quad\text{and}\quad(u,v)(\eta(-t))=(tu_-,tv_-)\qquad\text{for all }t>0 .
\]
\end{enumerate}
\end{lemma}

\begin{proof}
(a) Step 1: we may assume $\alpha<0<\beta$. Let $\alpha=0$. By \ref{F:X6} there are $x^-\ll o$ and $y^+\gg c(\beta)$ such
that $o$ and $c(\beta)$ lie on the geodesic from $x^-$ to $y^+$. The part of that geodesic between $o$ and $c(\beta)$ is
the geodesic from $o$ to $c(\beta)$, which is $c$, by \ref{F:X4}. So $c$ extends to $[-\varepsilon,\beta]$ with
$\varepsilon=\htau(x^-,o)>0$. If $\beta=0$, the same argument applies to $c(\alpha)\ll o$.

Step 2: existence. Let $\alpha<0<\beta$. For $\lambda>1$ let $\kappa_\lambda\in\hK$ be as in Lemma~\ref{F:rays}(a) for
$z=c(\beta)$, and put $c_\lambda(t)=\kappa_\lambda g_\lambda c(t/\lambda)$ for $\lambda\alpha\le t\le\lambda\beta$. This
is a geodesic, and $c_\lambda=c$ on $[0,\beta]$. On $[\alpha,\beta]$ the geodesics $c_\lambda$ and $c$ agree on the final
segment $[0,\beta]$, so they are equal by \ref{F:X5}. So $c_\lambda$ extends $c$. For $1<\lambda<\lambda'$, $c_\lambda$ and
$c_{\lambda'}$ are geodesics on $[\lambda\alpha,\lambda\beta]$ that agree on $[\alpha,\beta]$. By \ref{F:X5}, applied on
$[\alpha,\lambda\beta]$ (initial segment) and then on $[\lambda\alpha,\lambda\beta]$ (final segment), they are equal there.
So the $c_\lambda$ fit together to a line.

Step 3: uniqueness. Two lines that agree on $[\alpha,\beta]$ agree on every $[-n,n]\supset[\alpha,\beta]$, by \ref{F:X5}
applied twice in the same way.

(b) Let $\lambda>1$, and let $\kappa$ be as in Lemma~\ref{F:rays}(a) for $z=\eta(1)$ and the geodesic $\eta|_{[0,1]}$.
Then $t\mapsto\kappa g_\lambda\eta(t/\lambda)$ is a line that agrees with $\eta$ on $[0,1]$; by (a) it is $\eta$. For
$\lambda=1$ take $\kappa=g_1^{-1}$. Let $\lambda<1$. By the case already proved, $\eta(t)=\kappa'g_{1/\lambda}\eta(\lambda t)$
for some $\kappa'\in\hK$ and all $t$. So $g'\eta(t)=\eta(\lambda t)$ with $g'=(\kappa'g_{1/\lambda})^{-1}\in\hG$ and
$A_{g'}(s)=\lambda s$, and $g'=\kappa g_\lambda$ with $\kappa\in\hK$ by \ref{F:X8}, because both elements have the same image
in $\Aff(\R)$.

With \ref{F:X8} it follows that $(u,v)(\eta(\lambda t))=\lambda\,(u,v)(\eta(t))$ for all $\lambda>0$ and $t\in\R$. Put
$(u_\pm,v_\pm)=(u,v)(\eta(\pm1))$. Since $o\ll\eta(1)$, we have $u_+>0$, and since $\eta(-1)\ll o$, we have $v_-<0$, by
\ref{F:X8}.
\end{proof}

\begin{lemma}[global similarities]\label{F:GL}
Let $\Sim(\hX)$ be the group of homeomorphisms $g$ of $\hX$ onto itself for which there is a constant $c_g>0$ with
$\hV(gx,gy)=c_g\hV(x,y)$ for all $x,y\in\hX$ and $\hmu(gE)=c_g\hmu(E)$ for all Borel sets $E\subset\hX$. Then
$\hG\subset\Sim(\hX)$, with $c_g=\lambda^d$ if $A_g(s)=\lambda s+c$. Put $\Sim_1(\hX)=\{g\in\Sim(\hX):c_g=1\}$.
\begin{enumerate}[label=\textup{(\alph*)},leftmargin=2.6em]
\item For every line $\eta$ with $\eta(0)=o$ there is $h\in\Sim_1(\hX)$ with $h\circ\hc=\eta$.
\item $\Sim(\hX)$ is transitive on $\hX$.
\item Every geodesic $c:[\alpha,\beta]\to\hX$, $\alpha<\beta$, extends to a line, in exactly one way, and for every line
$\eta$ there is $g\in\Sim_1(\hX)$ with $g\circ\hc=\eta$. Consequently, with
\[
u_\eta(z)=\sup\{s:\eta(s)\ll z\},\qquad v_\eta(z)=\inf\{s:z\ll\eta(s)\},
\]
we have $u_\eta=u\circ g^{-1}$, $v_\eta=v\circ g^{-1}$ and $-\infty<u_\eta\le v_\eta<\infty$; $\eta(s)\ll z$ if and only
if $s<u_\eta(z)$; $z\ll\eta(s)$ if and only if $s>v_\eta(z)$; and $u_\eta(z)=v_\eta(z)=t$ if and only if $z=\eta(t)$.
Moreover \hS\ holds relative to $\eta$ and each of its points: for $s_0\in\R$, $z\gg\eta(s_0)$, $0<\rho<1$ and
$y=\jn{\eta(s_0)}{z}{\rho}$ we have $u_\eta(y)-s_0=\rho\,(u_\eta(z)-s_0)$ and $v_\eta(y)-s_0=\rho\,(v_\eta(z)-s_0)$.
\end{enumerate}
\end{lemma}

\begin{proof}
The statement on $\hG$ is \ref{F:X8} and the definition of $\hG$ in Lemma~\ref{I:I3.3}(ii).

(a) For $n\ge1$ put $J_n=\hJ(\hc(-n),\hc(n))$ and $J_n'=\hJ(\eta(-n),\eta(n))$, and let $h_n:J_n\to J_n'$ be a similarity,
which exists by \ref{F:X2}. Its constant is $(2n)^d/(2n)^d=1$, and $h_n(\hc(t))=\eta(t)$ for $|t|<n$ by \ref{F:X4}.

Step 1: we may assume $h_{n+1}|_{J_n}=h_n$ for all $n$. The map $h_{n+1}$ preserves $\ll$ and maps $\hc(\pm n)$ to
$\eta(\pm n)$, so it maps $J_n$ onto $J_n'$ (Lemma~\ref{I:simfacts}(b)), and $\alpha_n=h_n^{-1}\circ h_{n+1}|_{J_n}$ is a
similarity of the axis interval $J_n$ onto itself that fixes the axis pointwise. By Lemma~\ref{I:I3.3}(i), $\alpha_n$ is
the restriction of a similarity $\tilde\alpha_n$ of $J_{n+1}$ onto itself, and $\tilde\alpha_n$ fixes the axis points of
$J_{n+1}$ as well. Replace $h_{n+1}$ by $h_{n+1}\circ\tilde\alpha_n^{-1}$, inductively in $n$.

Step 2: the union. Let $h$ be the union of the maps $h_n$. It is defined on $\bigcup_nJ_n=\hX$ (by \ref{F:X8}), it is
injective, it is a homeomorphism onto the open set $O_\eta=\bigcup_nJ_n'$, and it preserves $\hV$ and $\hmu$, because any
two points and any compact set lie in one $J_n$.

Step 3: $O_\eta=\hX$. Let $z\in\hX$. By Lemma~\ref{F:lines}(b), $v(\eta(-n))=nv_-\to-\infty$ and
$u(\eta(n))=nu_+\to\infty$. For large $n$ choose $s,s'$ with $v(\eta(-n))<s<u(z)$ and $v(z)<s'<u(\eta(n))$. Then
$\eta(-n)\ll\hc(s)\ll z\ll\hc(s')\ll\eta(n)$ by \ref{F:X8}, so $z\in J_n'$.

(b) $\hG$ is transitive on the axis. Let $x$ be off the axis, let $s<u(x)$, and let $g\in\hG$ with
$A_g(r)=r-s$, so that $g\hc(s)=o$. Then $gx\gg o$. The geodesic from $o$ to $gx$ extends to a line $\eta$
(Lemma~\ref{F:lines}(a)), and with $h$ from (a) and $L=\htau(o,gx)$ we have $h(\hc(L))=\eta(L)=gx$. So $x$ lies in the
$\Sim(\hX)$-orbit of $\hc(L)$.

(c) Choose $\alpha'\in[\alpha,\beta]$. By (b) there is $g_0\in\Sim(\hX)$ with $g_0(o)=c(\alpha')$; composing $g_0$ with a
dilation $g_\lambda$, which fixes $o$, we may take $g_0\in\Sim_1(\hX)$. The map $t\mapsto g_0^{-1}c(t+\alpha')$ is a
geodesic that passes through $o$ at the parameter $0$. It extends to a line $\eta_0$ (Lemma~\ref{F:lines}(a)), and
$t\mapsto g_0\eta_0(t-\alpha')$ is a line that extends $c$. Uniqueness follows from \ref{F:X5} as in the proof of
Lemma~\ref{F:lines}(a).

Given a line $\eta$, take $g_0\in\Sim_1(\hX)$ with $g_0(o)=\eta(0)$, put $\eta_0=g_0^{-1}\circ\eta$, take $h$ from (a) for
$\eta_0$, and put $g=g_0h$. Then $g\circ\hc=g_0\circ\eta_0=\eta$. The listed properties are those of $u$ and $v$ in
\ref{F:X8} and Lemma~\ref{I:I6.3}(b), transported by $g$, and the last statement is Lemma~\ref{F:axis} transported by $g$.
\end{proof}

\begin{remark}[where the hypotheses enter]\label{F:rem-lines}
Straightness \hS\ enters in Lemma~\ref{F:rays}(a): the dilation maps a ray from $o$ to a ray that is equivalent to it
under $\hK$. Everything else in this subsection rests on that. \hIso\ enters through the fact that equal null
coordinates imply the same $\hK$-orbit, and through unique geodesics, no branching and extension. Axiom~\AxP\ enters
through \ref{F:X4}, \ref{F:X5} and \ref{F:X6}, which rest on \hT, and self-similarity through the similarities between all
intervals.
\end{remark}

\subsection{The quadratic law along every line}\label{sec:flat-quad}

For a line $\eta$ put $t_\eta=(u_\eta+v_\eta)/2$ and $N_\eta=u_\eta v_\eta$. These are functions on $\hX$.

\begin{theorem}[quadratic law]\label{F:F2}
For every line $\eta$ and every $z\in\hX$,
\begin{align*}
\htau(\eta(s),z)^2&=(u_\eta(z)-s)(v_\eta(z)-s)=s^2-2s\,t_\eta(z)+N_\eta(z)&&\text{for }s<u_\eta(z),\\
\htau(z,\eta(s))^2&=(s-u_\eta(z))(s-v_\eta(z))=s^2-2s\,t_\eta(z)+N_\eta(z)&&\text{for }s>v_\eta(z),
\end{align*}
and $\eta(s)$ and $z$ are not related by $\ll$ for $u_\eta(z)\le s\le v_\eta(z)$. The functions $u_\eta$, $v_\eta$,
$t_\eta$ and $N_\eta$ are continuous on $\hX$, and $t_\eta(\eta(s))=s$.
\end{theorem}

\begin{proof}
For the axis the two formulas are \eqref{F:radar}, that is, Corollary~\ref{S:S10}(a), and the statement on unrelated
points is \ref{F:X8}. For a line $\eta=g\circ\hc$ with $g\in\Sim_1(\hX)$ (Lemma~\ref{F:GL}(c)) we have
$\htau(\eta(s),z)=\htau(\hc(s),g^{-1}z)$, $\htau(z,\eta(s))=\htau(g^{-1}z,\hc(s))$, $u_\eta=u\circ g^{-1}$ and
$v_\eta=v\circ g^{-1}$.

For the continuity it is enough to consider the axis; see also Lemma~\ref{S:S1}. Let $z_0\in\hX$ and $s_1<s_2<u(z_0)$. On
the open set $I^+(\hc(s_2))$, which contains $z_0$, the functions
\[
z\mapsto\htau(\hc(s_i),z)^2=s_i^2-2s_i\,t_{\hc}(z)+N_{\hc}(z),\qquad i=1,2,
\]
are continuous. Their difference gives the continuity of $t_{\hc}$, and then $N_{\hc}$ is continuous. Finally
$u=t_{\hc}-(t_{\hc}^2-N_{\hc})^{1/2}$ and $v=t_{\hc}+(t_{\hc}^2-N_{\hc})^{1/2}$. The last statement holds because
$u_\eta(\eta(s))=v_\eta(\eta(s))=s$ (Lemma~\ref{F:GL}(c)).
\end{proof}

\subsection{The clock along two lines}\label{sec:flat-two}

\begin{lemma}[two lines]\label{F:two}
Let $\eta$, $\zeta$ be lines and $E=\{(s,s')\in\R^2:\eta(s)\ll\zeta(s')\}$. There are real numbers $B=B(\eta,\zeta)$,
$c_{10}$, $c_{01}$, $c_{00}$ such that
\begin{equation}\label{F:eq41}
\htau(\eta(s),\zeta(s'))^2=s^2+s'^2-2B\,ss'+c_{10}s+c_{01}s'+c_{00}\qquad\text{on }E,
\end{equation}
and, for all $s,s'\in\R$,
\begin{equation}\label{F:eq42}
\begin{aligned}
t_\eta(\zeta(s'))&=Bs'-c_{10}/2,&\qquad N_\eta(\zeta(s'))&=s'^2+c_{01}s'+c_{00},\\
t_\zeta(\eta(s))&=Bs-c_{01}/2,&N_\zeta(\eta(s))&=s^2+c_{10}s+c_{00}.
\end{aligned}
\end{equation}
In particular $s'\mapsto t_\eta(\zeta(s'))$ is affine with slope $B(\eta,\zeta)$, and $B(\eta,\zeta)=B(\zeta,\eta)$;
moreover $B(\eta,\eta)=1$.
\end{lemma}

\begin{proof}
Lines are continuous, because they have the form $g\circ\hc$ (Lemma~\ref{F:GL}(c)). Put $U(s')=u_\eta(\zeta(s'))$. This is
a continuous real function (Theorem~\ref{F:F2}), and $E=\{s<U(s')\}$ (Lemma~\ref{F:GL}(c)). So $E$ is a non-empty open
connected set, the image of the half-plane $\{s<0\}$ under the homeomorphism $(s,s')\mapsto(s+U(s'),s')$ of $\R^2$. Let
$q(s,s')=\htau(\eta(s),\zeta(s'))^2$ on $E$.

Step 1. Fix $s'$. By Theorem~\ref{F:F2} for the line $\eta$ and the point $z=\zeta(s')$,
\begin{equation}\label{F:two-i}
q(s,s')=s^2-2s\,t_\eta(\zeta(s'))+N_\eta(\zeta(s'))\qquad\text{for all }s<U(s') .
\end{equation}

Step 2. Fix $s$. By the second formula of Theorem~\ref{F:F2} for the line $\zeta$ and the point $z=\eta(s)$,
\begin{equation}\label{F:two-ii}
q(s,s')=s'^2-2s'\,t_\zeta(\eta(s))+N_\zeta(\eta(s))\qquad\text{for all }s'>v_\zeta(\eta(s)),
\end{equation}
that is, for all $s'$ with $(s,s')\in E$.

Step 3. Let $I\times I'\subset E$ be an open rectangle and let $s_0,s_1,s_2\in I$ be distinct, with Lagrange polynomials
$L_0,L_1,L_2$; these have degree $2$ and $L_k(s_j)=1$ if $j=k$, $L_k(s_j)=0$ if $j\ne k$. By \eqref{F:two-i},
$q(s,s')=\sum_kL_k(s)\,q(s_k,s')$ on $I\times I'$, and by \eqref{F:two-ii} each $q(s_k,\cdot)$ is a polynomial of degree at
most $2$ on $I'$. So $q=\sum_{i,j\le2}c_{ij}s^is'^j$ on $I\times I'$. By \eqref{F:two-i} the coefficient of $s^2$, which is
$c_{20}+c_{21}s'+c_{22}s'^2$, equals $1$ on $I'$; so $c_{20}=1$ and $c_{21}=c_{22}=0$. By \eqref{F:two-ii} the coefficient
of $s'^2$, which is $c_{02}+c_{12}s$, equals $1$ on $I$; so $c_{02}=1$ and $c_{12}=0$. So $q$ has the form \eqref{F:eq41} on
$I\times I'$, with $B=-c_{11}/2$. Two polynomials that agree on a non-empty open set are equal, so the coefficients found
on two overlapping rectangles agree. The coefficients are therefore locally constant on the connected set $E$, hence
constant.

Step 4. Fix $s'$. The polynomials in $s$ given by \eqref{F:two-i} and by \eqref{F:eq41} agree on the non-empty open
interval $s<U(s')$, so their coefficients agree. This is the first line of \eqref{F:eq42}. Fix $s$. The set of $s'$ with
$(s,s')\in E$ is a non-empty open half-line, because it is $\{s'>v_\zeta(\eta(s))\}$ and $v_\zeta(\eta(s))<\infty$.
Comparing \eqref{F:two-ii} with \eqref{F:eq41} gives the second line of \eqref{F:eq42}.

Step 5: symmetry. Apply what has been proved to the pair $(\zeta,\eta)$ in place of $(\eta,\zeta)$. By the first line of
\eqref{F:eq42} for that pair, $s\mapsto t_\zeta(\eta(s))$ is affine with slope $B(\zeta,\eta)$. By the second line of
\eqref{F:eq42} for the pair $(\eta,\zeta)$ its slope is $B(\eta,\zeta)$. Finally $t_\eta(\eta(s))=s$
(Theorem~\ref{F:F2}) gives $B(\eta,\eta)=1$.
\end{proof}

\begin{definition}\label{F:A}
$\cA$ is the set of continuous functions $f:\hX\to\R$ such that $f\circ\zeta:\R\to\R$ is affine for every line $\zeta$. It
is a real vector space and contains the constants.
\end{definition}

\begin{corollary}\label{F:tA}
$t_\eta\in\cA$ for every line $\eta$.
\end{corollary}

\begin{proof}
$t_\eta$ is continuous by Theorem~\ref{F:F2}, and it is affine along every line by Lemma~\ref{F:two}.
\end{proof}

\begin{lemma}[an element of $\cA$ is determined by a germ]\label{F:germ}
If $f\in\cA$ vanishes on a non-empty open set, then $f=0$.
\end{lemma}

\begin{proof}
Let $Z$ be the interior of $f^{-1}(0)$, and let $x\in Z$. For $y\in I^+(x)$ the geodesic from $x$ to $y$ lies on a line
$\zeta$ with $\zeta(0)=x$ (Lemma~\ref{F:GL}(c)). The set $\zeta^{-1}(Z)$ is open and contains $0$, and $f\circ\zeta$ is affine
and vanishes on it. So $f\circ\zeta=0$ and $f(y)=0$. Hence $I^+(x)\subset f^{-1}(0)$, and since $I^+(x)$ is open,
$I^+(x)\subset Z$. In the same way $I^-(x)\subset Z$. For any $y\in\hX$ take $w$ with $x\ll w$ and $y\ll w$, by
\ref{F:X1}. Then $w\in Z$, and $y\in I^-(w)\subset Z$ by the same statement for the point $w$.
\end{proof}

\begin{lemma}[joins are continuous]\label{F:join}
The map $(x,y,\rho)\mapsto\jn{x}{y}{\rho}$ of \ref{F:X3} is continuous from $\{(x,y,\rho):x\ll y,\ 0<\rho<1\}$ to $\hX$.
\end{lemma}

\begin{proof}
Let $(x_k,y_k,\rho_k)\to(x,y,\rho)$ in this set and $p_k=\jn{x_k}{y_k}{\rho_k}$. For large $k$ the points $x_k,y_k$ lie in
one $X_m$, and then $p_k\in\hJ(x_k,y_k)\subset X_m$ by \ref{F:X1}, and the closure of $X_m$ is compact. Let $p$ be a limit
point of $(p_k)$. By continuity of $\hV$, $\htau(x,p)=\rho\,\htau(x,y)>0$ and $\htau(p,y)=(1-\rho)\,\htau(x,y)>0$. So
$p\in\hJ(x,y)$ and $p=\jn{x}{y}{\rho}$ by \ref{F:X3}. So $p_k\to\jn{x}{y}{\rho}$.
\end{proof}

\begin{remark}[where the hypotheses enter]\label{F:rem-two}
Lemma~\ref{F:two} uses Theorem~\ref{F:F2} twice, for two different lines. This is where the radar formula has to hold relative
to every line, and not only relative to the axis; it does because every line is the image of the axis under a global
similarity (Lemma~\ref{F:GL}(c)). Lemma~\ref{F:germ} uses that every pair $x\ll y$ lies on a line.
Lemma~\ref{F:join} uses unique geodesics, hence \hIso.
\end{remark}

\subsection{The affine chart}\label{sec:flat-chart}

\begin{lemma}\label{F:dimA}
$\dim\cA\le N+1$, where $N$ is the dimension of the manifold $\hX$.
\end{lemma}

\begin{proof}
Suppose that $1,f_1,\dots,f_m\in\cA$ are linearly independent with $m>N$, and put
$\ch_m=(f_1,\dots,f_m):\hX\to\R^m$.

Step 1: a chain. For every $x$ the set $\ch_m(I^+(x))$ lies in no affine hyperplane of $\R^m$. Indeed, if
$\sum_ia_if_i=a_0$ on the non-empty open set $I^+(x)$, then $\sum_ia_if_i-a_0=0$ on $\hX$ by Lemma~\ref{F:germ}, and all
$a_i$ are $0$. So there is a chain $x_0\ll x_1\ll\dots\ll x_m$ with $\ch_m(x_0),\dots,\ch_m(x_m)$ affinely independent:
choose $x_k\in I^+(x_{k-1})$ with $\ch_m(x_k)$ outside the affine span of the earlier images; that span lies in a hyperplane
because $k\le m$.

Step 2: an injective map. For $\rho=(\rho_1,\dots,\rho_m)\in(0,1)^m$ put $p_0=x_0$ and
$p_k=\jn{p_{k-1}}{x_k}{\rho_k}$, $1\le k\le m$. This is defined because $p_{k-1}\ll x_k$: we have $p_0=x_0\ll x_1$, and
$p_{k-1}\ll x_{k-1}\ll x_k$ for $k\ge2$. Then $\Theta(\rho)=p_m$ is a continuous map $(0,1)^m\to\hX$ (Lemma~\ref{F:join}).
The point $p_k$ lies on the geodesic from $p_{k-1}$ to $x_k$, at the fraction $\rho_k$ of its length, and that geodesic
lies on a line (Lemma~\ref{F:GL}(c)). So for every $f\in\cA$,
\[
f(p_k)=(1-\rho_k)f(p_{k-1})+\rho_kf(x_k) .
\]
Hence $\ch_m(\Theta(\rho))=\sum_{k=0}^mq_k\,\ch_m(x_k)$ with
\[
q_m=\rho_m,\qquad q_k=\rho_k\prod_{j>k}(1-\rho_j)\quad(1\le k<m),\qquad q_0=\prod_{j\ge1}(1-\rho_j),
\]
and $\sum_kq_k=1$. The points $\ch_m(x_k)$ are affinely independent, so the numbers $q_k$ are determined by
$\ch_m(\Theta(\rho))$, and they determine $\rho_m=q_m$, $\rho_{m-1}=q_{m-1}/(1-\rho_m)$, and so on. So $\Theta$ is
injective.

Step 3: contradiction. Let $\rho^0\in(0,1)^m$, let $\psi:W\to\R^N$ be a chart of $\hX$ at $\Theta(\rho^0)$, that is, a
homeomorphism of an open set $W$ onto an open subset of $\R^N$, and let $P'\subset\Theta^{-1}(W)$ be an open box around
$\rho^0$. Let $S=\{\rho\in P':\rho_j=\rho^0_j\text{ for }j>N\}$, which we regard as an open subset of $\R^N$. The map
$\psi\circ\Theta|_S$ is a continuous injection into $\R^N$, so its image is open (Theorem~\ref{I:lit:Hat2B3}). Take
$\rho^i\in P'\setminus S$ with $\rho^i\to\rho^0$, which is possible because $m>N$. Then
$\psi\Theta(\rho^i)\to\psi\Theta(\rho^0)\in\psi\Theta(S)$, so $\psi\Theta(\rho^i)\in\psi\Theta(S)$ for large $i$. This
contradicts the injectivity of $\psi\circ\Theta$ on $P'$.
\end{proof}

Let $n+1=\dim\cA$; here $n\ge0$ because $\cA$ contains the constants, and $n\le N$ by Lemma~\ref{F:dimA}. Let
$1,f_1,\dots,f_n$ be a basis of $\cA$, and put
\[
\ch=(f_1,\dots,f_n):\hX\to\R^n .
\]

\begin{lemma}\label{F:inj}
$\ch$ is injective.
\end{lemma}

\begin{proof}
Let $\ch(x)=\ch(y)$; then $f(x)=f(y)$ for all $f\in\cA$. By \ref{F:X1} and Lemma~\ref{F:GL}(c) there are a point $p$ with
$p\ll x$ and $p\ll y$, and lines $\eta$, $\eta'$ with $\eta(0)=\eta'(0)=p$, $\eta(a)=x$ and $\eta'(a')=y$, where
$a=\htau(p,x)$ and $a'=\htau(p,y)$. For $f\in\cA$ and $s\in\R$,
\[
f(\eta(s))=f(p)+\frac sa\,(f(x)-f(p)),\qquad f(\eta'(s))=f(p)+\frac s{a'}\,(f(y)-f(p)),
\]
so
\[
f(\eta'(s))=f(\eta(\lambda s))\qquad\text{for all }f\in\cA,\ s\in\R,\quad\text{with }\lambda=a/a' .
\]

For $f=t_\eta$ (Corollary~\ref{F:tA}) this gives $t_\eta(\eta'(s))=t_\eta(\eta(\lambda s))=\lambda s$, so
$B(\eta,\eta')=\lambda$. For $f=t_{\eta'}$ it gives $s=t_{\eta'}(\eta'(s))=t_{\eta'}(\eta(\lambda s))$, so
$t_{\eta'}(\eta(s))=s/\lambda$ and $B(\eta',\eta)=1/\lambda$. By Lemma~\ref{F:two}, $\lambda=1/\lambda$. So $\lambda=1$,
$a=a'$, and $t_\eta(\eta'(s))=s$ for all $s$.

Let $s>0$. Then $\eta(0)=p\ll\eta'(s)$, so $0<u_\eta(\eta'(s))$, and by Theorem~\ref{F:F2} at the parameter $0$,
$N_\eta(\eta'(s))=\htau(p,\eta'(s))^2=s^2$. So $u_\eta+v_\eta=2s$ and $u_\eta v_\eta=s^2$ at the point $\eta'(s)$. Hence
$u_\eta(\eta'(s))=v_\eta(\eta'(s))=s$, and $\eta'(s)=\eta(s)$ by Lemma~\ref{F:GL}(c). For $s=a$ this is $y=x$.
\end{proof}

\begin{proposition}[the chart]\label{F:chart}
We have $n=N$, and $\ch$ is a homeomorphism of $\hX$ onto an open subset $Y$ of $\R^N$. For every line $\zeta$ there is
$w_\zeta\in\R^N\setminus\{0\}$ with $\ch(\zeta(s))=\ch(\zeta(0))+s\,w_\zeta$ for all $s\in\R$. For every line $\eta$ there
are a linear form $\ell_\eta$ on $\R^N$ and a constant with $t_\eta=\ell_\eta\circ\ch+\mathrm{const}$, so that
\begin{equation}\label{F:eq51}
B(\eta,\zeta)=\ell_\eta(w_\zeta)=\ell_\zeta(w_\eta),\qquad\ell_\eta(w_\eta)=1 .
\end{equation}
\end{proposition}

\begin{proof}
We have $n\le N$ by Lemma~\ref{F:dimA}. Regard $\ch$ as a map into $\R^N=\R^n\times\R^{N-n}$. For a chart
$\psi:W\to\R^N$ of $\hX$ the map $\ch\circ\psi^{-1}$ is a continuous injection of an open subset of $\R^N$ into $\R^N$
(Lemma~\ref{F:inj}), so its image is open (Theorem~\ref{I:lit:Hat2B3}). The image lies in $\R^n\times\{0\}$, which has
empty interior if $n<N$. So $n=N$, and $\ch$ maps open sets to open sets. So $\ch$ is a homeomorphism onto the open set
$Y=\ch(\hX)$.

Each $f_i\circ\zeta$ is affine, so $\ch(\zeta(s))=\ch(\zeta(0))+s\,w_\zeta$, and $w_\zeta\ne0$ because $\ch$ is injective.
By Corollary~\ref{F:tA}, $t_\eta\in\cA$ is a linear combination of $1,f_1,\dots,f_N$. The number $B(\eta,\zeta)$ is the slope
of $t_\eta\circ\zeta$, which is $\ell_\eta(w_\zeta)$. The symmetry and $B(\eta,\eta)=1$ are in Lemma~\ref{F:two}.
\end{proof}

\begin{remark}[where the hypotheses enter]\label{F:rem-chart}
That $\hX$ is a manifold, with a dimension, is Theorem~\ref{I:I3}, which uses \hIso\ and Axiom~\AxP. The proof of
Lemma~\ref{F:inj} uses the symmetry $B(\eta,\eta')=B(\eta',\eta)$, in which the two lines are treated alike, with \hS\
relative to both, and the fact that $u_\eta=v_\eta$ only on $\eta$. The latter rests on the statement that a point is
determined by its past, hence on Axiom~\AxP.
\end{remark}

\subsection{The cone, the clock and the measure in the chart}\label{sec:flat-cone}

For $x\in\hX$ put $C_x=\ch(I^+(x))-\ch(x)\subset\R^N$. We write $\bar S$ for the closure of a set $S\subset\R^N$.

\begin{lemma}\label{F:Cx}
For every $x\in\hX$:
\begin{enumerate}[label=\textup{(\alph*)},leftmargin=2.6em]
\item $C_x$ is a non-empty open set, $0\notin C_x$, and $C_x=\{s\,w_\zeta:s>0,\ \zeta\text{ a line with }\zeta(0)=x\}$; so
$\lambda C_x=C_x$ for $\lambda>0$;
\item $\ch(I^-(x))=\ch(x)-C_x$.
\end{enumerate}
\end{lemma}

\begin{proof}
(a) The set $I^+(x)$ is open and non-empty by \ref{F:X1}, $\ch$ is an open injective map (Proposition~\ref{F:chart}), and
$x\notin I^+(x)$. This gives the first two statements. For $y\in I^+(x)$ take the line $\zeta$ with $\zeta(0)=x$ and
$\zeta(a)=y$, $a=\htau(x,y)$ (Lemma~\ref{F:GL}(c)). Then $\ch(y)-\ch(x)=a\,w_\zeta$. Conversely, for a line $\zeta$ with
$\zeta(0)=x$ and $s>0$ we have $\zeta(s)\in I^+(x)$ and $\ch(\zeta(s))-\ch(x)=s\,w_\zeta$.

(b) For such $\zeta$ and $s>0$ we have $\zeta(-s)\in I^-(x)$ and $\ch(\zeta(-s))=\ch(x)-s\,w_\zeta$, so
$\ch(x)-C_x\subset\ch(I^-(x))$. If $y\ll x$, take the line $\zeta$ with $\zeta(-a)=y$ and $\zeta(0)=x$, where
$a=\htau(y,x)$. Then $\ch(y)=\ch(x)-a\,w_\zeta$.
\end{proof}

\begin{proposition}[one cone]\label{F:cone}
\begin{enumerate}[label=\textup{(\alph*)},leftmargin=2.6em]
\item $C_x$ does not depend on $x$. We call it $C$.
\item $C$ is a non-empty open convex cone, $0\notin C$, $C\cap(-C)=\emptyset$, and $\bar C+C\subset C$.
\item $Y=\R^N$, and for $x,y\in\hX$ we have $x\ll y$ if and only if $\ch(y)-\ch(x)\in C$.
\item $\bar C$ contains no line: if $q\in\bar C$ and $-q\in\bar C$, then $q=0$.
\end{enumerate}
\end{proposition}

\begin{proof}
(a) Let $x\ll y$ and $c=\ch(y)-\ch(x)\in C_x$. From $I^+(y)\subset I^+(x)$ we get $c+C_y\subset C_x$. From
$I^-(x)\subset I^-(y)$ and Lemma~\ref{F:Cx}(b) we get $\ch(x)-C_x\subset\ch(y)-C_y$, that is, $c+C_x\subset C_y$. Multiply
the first inclusion by $\lambda>0$ and use Lemma~\ref{F:Cx}(a): $\lambda c+C_y\subset C_x$ for all $\lambda>0$. Let
$w\in C_y$. Since $C_y$ is open, $w-\lambda c\in C_y$ for some small $\lambda>0$, and
$w=\lambda c+(w-\lambda c)\in C_x$. So $C_y\subset C_x$. The second inclusion gives $C_x\subset C_y$ in the same way. So
$C_x=C_y$ when $x\ll y$, and two arbitrary points have a common lower bound by \ref{F:X1}.

(b) By Lemma~\ref{F:Cx}, $C$ is open and non-empty, $0\notin C$, and $\lambda C=C$ for $\lambda>0$. Let $c,c'\in C$ and
$x\in\hX$. Then $\ch(x)+c\in\ch(I^+(x))$, say $\ch(x)+c=\ch(y)$ with $y\gg x$, and $\ch(y)+c'\in\ch(I^+(y))$, say
$\ch(y)+c'=\ch(z)$ with $z\gg y$. Then $z\gg x$ and $c+c'=\ch(z)-\ch(x)\in C$. So $C+C\subset C$, and $C$ is convex. If
$c\in C$ and $-c\in C$, then $0\in C$, which is false; so $C\cap(-C)=\emptyset$. If $k=\lim k_j$ with $k_j\in C$, and
$w\in C$, then $w+k-k_j\in C$ for large $j$, because $C$ is open, and $w+k=(w+k-k_j)+k_j\in C$.

(c) For $p\in Y$ we have $p+C\subset Y$ and $p-C\subset Y$ by Lemma~\ref{F:Cx}. So $p+C-C\subset Y$. Moreover $C-C=\R^N$:
for $v\in\R^N$ and $c\in C$ we have $c+\varepsilon v\in C$ for small $\varepsilon>0$, and
$v=\varepsilon^{-1}(c+\varepsilon v)-\varepsilon^{-1}c$. So $Y=\R^N$. For the equivalence, $\ch(y)-\ch(x)\in C=C_x$ if and
only if $\ch(y)\in\ch(I^+(x))$, if and only if $y\in I^+(x)$, because $\ch$ is injective.

(d) Let $q,-q\in\bar C$. By (b), $C+q\subset C$ and $C-q\subset C$, so $C+q=C$. For $x\ll y$ the set
\[
\ch(\hJ(x,y))=(\ch(x)+C)\cap(\ch(y)-C)
\]
is then invariant under the translation by $q$. It is not empty, and its closure is compact, by \ref{F:X1} and because $\ch$
is a homeomorphism onto $\R^N$. So $q=0$.
\end{proof}

\begin{lemma}[the clock is translation invariant]\label{F:clock}
There is a continuous function $\theta:C\to(0,\infty)$ with $\theta(\lambda c)=\lambda\theta(c)$ for $\lambda>0$ and
\[
\htau(x,y)=\theta(\ch(y)-\ch(x))\qquad\text{for all }x\ll y .
\]
Put $\Sigma=\{c\in C:\theta(c)=1\}$. Then $\{w_\zeta:\zeta\text{ a line}\}=\Sigma$, the set $\Sigma$ spans $\R^N$, and the
linear form $\ell_\eta$ of Proposition~\ref{F:chart} depends only on $w_\eta$: there are linear forms $\ell_w$,
$w\in\Sigma$, with $\ell_\eta=\ell_{w_\eta}$, and $\ell_w(w')=\ell_{w'}(w)$ and $\ell_w(w)=1$ for $w,w'\in\Sigma$.
\end{lemma}

\begin{proof}
Step 1: parallel lines have the same speed. Let $\zeta,\zeta'$ be lines with $w_{\zeta'}=\varrho\,w_\zeta$, $\varrho>0$. By
\eqref{F:eq51},
\begin{align*}
B(\zeta,\zeta')&=\ell_\zeta(w_{\zeta'})=\varrho\,\ell_\zeta(w_\zeta)=\varrho,\\
B(\zeta',\zeta)&=\ell_{\zeta'}(w_\zeta)=\varrho^{-1}\ell_{\zeta'}(w_{\zeta'})=\varrho^{-1}.
\end{align*}
By Lemma~\ref{F:two}, $\varrho=\varrho^{-1}$, so $\varrho=1$.

Step 2: the function $\theta$. Let $c\in C$ and $x\in\hX$, and let $y=\ch^{-1}(\ch(x)+c)$; then $y\gg x$
(Proposition~\ref{F:cone}(c)). With the line $\zeta$ for which $\zeta(0)=x$ and $\zeta(a)=y$, $a=\htau(x,y)$, we have
$c=a\,w_\zeta$. For another point $x'$, with $y'$, $\zeta'$, $a'$ defined in the same way, $c=a'w_{\zeta'}$. So
$w_{\zeta'}=(a/a')\,w_\zeta$, and $a=a'$ by Step 1. So $\theta(c):=\htau(x,\ch^{-1}(\ch(x)+c))$ does not depend on $x$. It is
continuous, because $\hV$ and $\ch^{-1}$ are. Since $\ch^{-1}(\ch(x)+\lambda c)=\zeta(\lambda a)$, we have
$\theta(\lambda c)=\lambda\theta(c)$.

Step 3: the set $\Sigma$. For a line $\zeta$, $\theta(w_\zeta)=\htau(\zeta(0),\zeta(1))=1$. Conversely $w\in\Sigma$ is
$s\,w_\zeta$ for a line $\zeta$ and some $s>0$ (Lemma~\ref{F:Cx}(a)), and $s=\theta(w)=1$. The set
$C=\bigcup_{s>0}s\Sigma$ is open and non-empty, so $\Sigma$ spans $\R^N$.

Step 4: the linear forms. If $w_\eta=w_{\eta'}$, then for every line $\zeta$, by \eqref{F:eq51},
\[
\ell_\eta(w_\zeta)=\ell_\zeta(w_\eta)=\ell_\zeta(w_{\eta'})=\ell_{\eta'}(w_\zeta) .
\]
The vectors $w_\zeta$ span $\R^N$, so $\ell_\eta=\ell_{\eta'}$. The symmetry and $\ell_w(w)=1$ are \eqref{F:eq51}.
\end{proof}

\begin{theorem}[the measure and the dimension]\label{F:meas}
$N=d$: the manifold dimension of $\hX$, hence of $\MMp$, is the dimension $d$ of the law. In particular $d$ is an integer.
Moreover $\ch_*\hmu=\varkappa\,\Leb$ for a constant $\varkappa>0$, where $\Leb$ is Lebesgue measure on $\R^d$.
\end{theorem}

\begin{proof}
Until $N=d$ is proved, $\Leb$ denotes Lebesgue measure on $\R^N$. The measure $\mathsf m=\ch_*\hmu$ is a Borel measure
on $\R^N$ that is finite on compact sets, because $\hmu(X_k)=3^{dk}$ and every compact subset of $\hX$ lies in some $X_k$
(Lemma~\ref{I:hXprops}(b),(d)).

Step 1: balls of a norm. Fix $c_*\in C$ and put $I_0=(-c_*+C)\cap(c_*-C)$. This set is open, convex and symmetric
($-I_0=I_0$), it contains $0$, and it is bounded, because its closure is compact as in the proof of
Proposition~\ref{F:cone}(d). So $I_0$ is the open unit ball of a norm $\|\cdot\|$ on $\R^N$, and the open balls of this
norm are
\[
\mathsf B(p,r)=p+rI_0=(p-rc_*+C)\cap(p+rc_*-C)=\ch(\hJ(x_-,x_+)),\qquad\ch(x_\pm)=p\pm rc_* .
\]
Here we used $rC=C$, and $x_-\ll x_+$ and the last equality hold by Proposition~\ref{F:cone}(c). By \ref{F:X1} and
Lemma~\ref{F:clock},
\begin{align*}
\mathsf m(\mathsf B(p,r))&=\hV(x_-,x_+)=\theta(2rc_*)^d=g(r):=(2\theta(c_*))^d\,r^d,\\
\Leb(\mathsf B(p,r))&=h(r):=\Leb(I_0)\,r^N
\end{align*}
for all $p\in\R^N$ and $r>0$. So each of the two measures gives the same value to all balls of radius $r$.

Step 2: comparison of the two measures. Let $U\subset\R^N$ be a non-empty bounded open set. Then $0<\mathsf m(U)<\infty$
and $0<\Leb(U)<\infty$, because $U$ contains a ball. For every $p\in U$ we have
$\Leb(U\cap\mathsf B(p,r))=h(r)$ for all small $r$. We use Fatou's lemma, along any sequence $r\to0$, and then
Fubini's theorem for the Borel function $\one_U(p)\one_U(q)\one[\|p-q\|<r]$ and the $\sigma$-finite measures $\mathsf m$ and
$\Leb$:
\begin{align*}
\mathsf m(U)&=\int_U\lim_{r\to0}\frac{\Leb(U\cap\mathsf B(p,r))}{h(r)}\,\dd\mathsf m(p)
\le\liminf_{r\to0}\frac1{h(r)}\int_U\Leb(U\cap\mathsf B(p,r))\,\dd\mathsf m(p)\\
&=\liminf_{r\to0}\frac1{h(r)}\int_U\mathsf m(U\cap\mathsf B(q,r))\,\dd\Leb(q)
\le\liminf_{r\to0}\frac{g(r)}{h(r)}\,\Leb(U) .
\end{align*}
In the same way $\Leb(U)\le\liminf_{r\to0}\bigl(h(r)/g(r)\bigr)\,\mathsf m(U)$. Here
$g(r)/h(r)=\varkappa\,r^{d-N}$ with $\varkappa=(2\theta(c_*))^d/\Leb(I_0)$.

Step 3: conclusion. If $d>N$, the first inequality gives $\mathsf m(U)=0$; if $d<N$, the second gives $\Leb(U)=0$.
Both are false, so $d=N$, and then $\mathsf m(U)\le\varkappa\,\Leb(U)\le\mathsf m(U)$. Two Borel measures on $\R^d$ that
are finite on compact sets and agree on bounded open sets are equal. So $\mathsf m=\varkappa\,\Leb$. Finally
$\MMp\cong X_0$ is an open subset of $\hX$, so it has the same dimension.
\end{proof}

The argument of Step~2, that two uniformly distributed measures are proportional, is due to Christensen \cite{Christensen}. It is
written out here in full, and nothing is quoted.

\begin{remark}[where the hypotheses enter]\label{F:rem-cone}
Proposition~\ref{F:cone}(a) uses lines through every point in both time directions, that is, the extension of geodesics,
which rests on \hIso\ and Axiom~\AxP. Part (d) uses that intervals have compact closure. Lemma~\ref{F:clock} uses the
symmetry of $B$ again. Theorem~\ref{F:meas} uses $\hmu(\hJ(x,y))=\hV(x,y)=\htau(x,y)^d$, where the exponent is the dimension
$d$ of \ref{P:clock}, through $\hV(\hc(s),\hc(t))=(t-s)^d$.
\end{remark}

\subsection{The quadratic form and the Lorentz cone}\label{sec:flat-lorentz}

From here on $N=d$.

\begin{proposition}[the quadratic form]\label{F:quad}
There is a symmetric bilinear form $\beta$ on $\R^d$ with
\begin{align*}
\theta(c)^2&=\beta(c,c)&&\text{for }c\in C,\\
\theta(p+c)^2&=\theta(p)^2+2\beta(p,c)+\theta(c)^2&&\text{for }p,c\in C,
\end{align*}
$\beta(p,w)=\ell_w(p)$ for $p\in\R^d$ and $w\in\Sigma$, and $\beta(k,k)=0$ for every $k$ in the boundary
$\partial C=\bar C\setminus C$.
\end{proposition}

\begin{proof}
Step 1: $\theta(p+sw)^2=\theta(p)^2+2s\,\ell_w(p)+s^2$ for $p\in C$, $w\in\Sigma$ and $s\ge0$. Let $x\in\hX$, let $\eta$ be a
line with $\eta(0)=x$ and $w_\eta=w$ (Lemma~\ref{F:Cx}(a) and Lemma~\ref{F:clock}), and let $z=\ch^{-1}(\ch(x)+p)$. Then
$z\gg x$, so $u_\eta(z)>0$. By Theorem~\ref{F:F2}, for $s'\le0$,
\[
\htau(\eta(s'),z)^2=s'^2-2s'\,t_\eta(z)+N_\eta(z) .
\]
Here $\htau(\eta(s'),z)=\theta(\ch(z)-\ch(\eta(s')))=\theta(p-s'w)$ by Lemma~\ref{F:clock};
$N_\eta(z)=\htau(\eta(0),z)^2=\theta(p)^2$, by the case $s'=0$; and, since $t_\eta(x)=t_\eta(\eta(0))=0$,
\[
t_\eta(z)=t_\eta(z)-t_\eta(x)=\ell_\eta(\ch(z)-\ch(x))=\ell_w(p)
\]
by Proposition~\ref{F:chart} and Lemma~\ref{F:clock}. Put $s=-s'$.

Step 2. For $p\in\R^d$ and $c\in C$ put $\beta(p,c)=\theta(c)\,\ell_{c/\theta(c)}(p)$; it is linear in $p$. By Step 1 with
$w=c/\theta(c)$ and $s=\theta(c)$,
\[
\theta(p+c)^2=\theta(p)^2+2\beta(p,c)+\theta(c)^2\qquad\text{for }p,c\in C .
\]
The left side is symmetric in $(p,c)$, so $\beta(p,c)=\beta(c,p)$ for $p,c\in C$.

Step 3: $\beta$ extends to a symmetric bilinear form. Let $c,c'\in C$ and $a,a'>0$. For $p\in C$, by Step 2 and linearity in
the first argument,
\[
\beta(p,ac+a'c')=\beta(ac+a'c',p)=a\beta(c,p)+a'\beta(c',p)=a\beta(p,c)+a'\beta(p,c') .
\]
Both sides are linear in $p$ and agree on the open set $C$, so they agree for all $p\in\R^d$. So $c\mapsto\beta(\cdot,c)$ is
an additive, positively homogeneous map of $C$ into the dual space of $\R^d$. It extends to a linear map on
$C-C=\R^d$, by $c_1-c_2\mapsto\beta(\cdot,c_1)-\beta(\cdot,c_2)$, which is well defined by additivity. The extended $\beta$ is
bilinear, and it is symmetric because it is symmetric on $C\times C$ and $C$ spans $\R^d$. For $w\in\Sigma$ we have
$\beta(p,w)=\ell_w(p)$, because $\theta(w)=1$.

Step 4. Step 2 with $p=c$ gives $4\theta(c)^2=\theta(2c)^2=2\theta(c)^2+2\beta(c,c)$. So $\theta(c)^2=\beta(c,c)$.

Step 5. Let $k\in\partial C$, $x\in\hX$ and $y=\ch^{-1}(\ch(x)+k)$. Take $c_j\in C$ with $c_j\to k$, and put
$y_j=\ch^{-1}(\ch(x)+c_j)$; then $y_j\to y$. Since $k\notin C$, the relation $x\ll y$ does not hold
(Proposition~\ref{F:cone}(c)), and $\hV(x,y)=0$. By continuity of $\hV$,
$\beta(c_j,c_j)^{d/2}=\theta(c_j)^d=\hV(x,y_j)\to0$, and $\beta(c_j,c_j)\to\beta(k,k)$. So $\beta(k,k)=0$.
\end{proof}

\begin{theorem}[the cone is a Lorentz cone]\label{F:lorentz}
Let $e_0=w_{\hc}=\ch(\hc(1))-\ch(\hc(0))$ and $H=\{h\in\R^d:\beta(e_0,h)=0\}$. Then $\beta(e_0,e_0)=1$, $\beta$ is negative
definite on $H$, $\R^d=\R e_0\oplus H$, and
\[
C=\{te_0+h:h\in H,\ t>(-\beta(h,h))^{1/2}\} .
\]
\end{theorem}

\begin{proof}
We have $e_0\in\Sigma$ (Lemma~\ref{F:clock}), so $\beta(e_0,e_0)=1$, $e_0\notin H$, $\R^d=\R e_0\oplus H$, and
$\beta(te_0+h,te_0+h)=t^2+\beta(h,h)$ for $h\in H$.

Step 1: $\beta(h,h)<0$ for $h\in H\setminus\{0\}$. Let $h\in H$ and suppose that $\beta(h,h)\ge0$; we show that $h=0$. For
$\vartheta\in[0,\pi]$ let $e_\vartheta=\cos\vartheta\,e_0+\sin\vartheta\,h$, which is $e_0$ for $\vartheta=0$. Then
$\beta(e_\vartheta,e_\vartheta)=\cos^2\vartheta+\sin^2\vartheta\,\beta(h,h)$. We have $e_0\in C$ and $e_\pi=-e_0\notin C$
(Proposition~\ref{F:cone}(b)). Let
\[
\vartheta^*=\sup\{\vartheta:e_{\vartheta'}\in C\text{ for all }\vartheta'\in[0,\vartheta]\} .
\]
Since $C$ is open, $\vartheta^*>0$ and $e_{\vartheta^*}\notin C$; and $e_{\vartheta^*}\in\bar C$. So
$e_{\vartheta^*}\in\partial C$, and by Proposition~\ref{F:quad}, $\cos^2\vartheta^*+\sin^2\vartheta^*\,\beta(h,h)=0$. Both
terms are non-negative. So $\cos\vartheta^*=0$, $\vartheta^*=\pi/2$, $\beta(h,h)=0$, and $h=e_{\pi/2}\in\bar C$. The same
argument for $-h$ gives $-h\in\bar C$. By Proposition~\ref{F:cone}(d), $h=0$.

Step 2: the cone. Put $|h|=(-\beta(h,h))^{1/2}$, a Euclidean norm on $H$, and $C_\pm=\{te_0+h:h\in H,\ \pm t>|h|\}$. These
are two disjoint open convex sets with union $\{c:\beta(c,c)>0\}$. The set $C$ is connected, contains $e_0\in C_+$, and lies
in $\{c:\beta(c,c)>0\}$ (Proposition~\ref{F:quad}); so $C\subset C_+$. The set $C$ is closed in $C_+$, because a point $k$ of
$\bar C\setminus C$ has $\beta(k,k)=0$ and is not in $C_+$. Since $C_+$ is connected and $C$ is open and non-empty,
$C=C_+$.
\end{proof}

\begin{remark}[where the hypotheses enter]\label{F:rem-lorentz}
Step 1 of the proof of Proposition~\ref{F:quad} is the quadratic law, Theorem~\ref{F:F2}, read in the chart. This is where
\hS\ and, through the radar formula, \hIso\ are decisive. Theorem~\ref{F:lorentz} uses $C\cap(-C)=\emptyset$, which holds
because $\ll$ is a strict order, and the fact that $\bar C$ contains no line, which holds because intervals have compact
closure. Axiom~\AxP\ enters through the chart.
\end{remark}

\subsection{Minkowski space}\label{sec:flat-mink}

Let $Q_d(t,x)=t^2-|x|^2$ for $(t,x)\in\R\times\R^{d-1}$, let $e_d=(1,0)$, and let
\[
\mathcal D_d=\{p\in\R^d:p\in\inter\Lc_d,\ e_d-p\in\inter\Lc_d\}
\]
be the diamond of the Lorentz cone $\Lc_d=\{t\ge|x|\}$ (Section~\ref{sec:setting-cones}).

\begin{theorem}[$\hX$ is Minkowski space]\label{F:mink}
Choose a basis $h_1,\dots,h_{d-1}$ of $H$ with $\beta(h_i,h_i)=-1$ and $\beta(h_i,h_j)=0$ for $i\ne j$. Let $T$ be the linear
map $te_0+\sum_ix_ih_i\mapsto(t,x_1,\dots,x_{d-1})$, and let
\[
\Psi=T\circ(\ch-\ch(o)):\hX\to\R^d .
\]
Then $\Psi$ is a homeomorphism of $\hX$ onto $\R^d$ with $\Psi(\hc(s))=(s,0)$, and
\begin{align*}
x\ll y&\iff\Psi(y)-\Psi(x)\in\inter\Lc_d,\\
\hV(x,y)&=Q_d(\Psi(y)-\Psi(x))^{d/2}\qquad\text{for }x\ll y,\\
\Psi_*\hmu&=\Leb/\Leb(\mathcal D_d) .
\end{align*}
In particular $\Psi(X_0)=\mathcal D_d$.
\end{theorem}

\begin{proof}
The map $\ch$ is a homeomorphism onto $\R^d$ (Proposition~\ref{F:chart}, Proposition~\ref{F:cone}(c),
Theorem~\ref{F:meas}), and $T$ is a linear isomorphism. We have $\ch(\hc(s))=\ch(o)+se_0$, so
$\Psi(\hc(s))=sT(e_0)=(s,0)$. By Theorem~\ref{F:lorentz}, $T(C)=\{t>|x|\}=\inter\Lc_d$, and
$\theta(c)^2=\beta(c,c)=Q_d(Tc)$ for $c\in C$ (Proposition~\ref{F:quad}). With Proposition~\ref{F:cone}(c) and
Lemma~\ref{F:clock} this gives the statement on the order and $\hV(x,y)=\htau(x,y)^d=Q_d(\Psi(y)-\Psi(x))^{d/2}$.

By Theorem~\ref{F:meas}, $\Psi_*\hmu=\varkappa'\Leb$ for a constant $\varkappa'>0$. By Lemma~\ref{I:hXprops}(f),
$X_0=\hJ(\hc(0),\hc(1))$, because $u_0^-=0$ and $u_0^+=1$. So
$\Psi(X_0)=\{p:p\in\inter\Lc_d,\ e_d-p\in\inter\Lc_d\}=\mathcal D_d$, and by \ref{F:X1},
\[
1=\hV(\hc(0),\hc(1))=\hmu(X_0)=\varkappa'\Leb(\mathcal D_d) . \qedhere
\]
\end{proof}

\begin{corollary}\label{F:main}
Let $D$ be the law of a self-similar ordered probability space with Axiom~\AxP, of dimension $d>1$, that satisfies \hIso.
Then $d$ is an integer and $D$ is the law of the Lorentz cone $\Lc_d$: for every $m\ge1$, $D_m$ is the law of the order
induced by $m$ independent points of $\mathcal D_d$ with normalised Lebesgue measure, for the order $x<y$ if and only if
$y-x\in\inter\Lc_d$.
\end{corollary}

\begin{proof}
The number $d$ is an integer by Theorem~\ref{F:meas}.

Step 1: from $\MMp$ to the diamond. By Definition~\ref{I:hX} and Lemma~\ref{I:hXprops}(b), for $k=0$, the map
$j_0:\MMp\to X_0$ is a homeomorphism with $\hV(j_0\xi,j_0\zeta)=V(\xi,\zeta)$ and $(j_0)_*(\mu|_{\MMp})=\hmu|_{X_0}$. So
$\Xi=\Psi\circ j_0:\MMp\to\mathcal D_d$ is a homeomorphism that carries $\mu|_{\MMp}$ to the normalised Lebesgue measure
$\nu_d$ of $\mathcal D_d$, and $\xi\ll\zeta$ if and only if $\Xi(\xi)<\Xi(\zeta)$, for all $\xi,\zeta\in\MMp$
(Theorem~\ref{F:mink}). Moreover $\mu(\MM\setminus\MMp)=0$, because $\mu(\hJ(\hz,\ho))=V(\hz,\ho)=1$
(Lemma~\ref{A:lemA}(1) and Lemma~\ref{E:lem1}(c)).

Step 2: from the canonical model to $\MM$. By \cite[Theorem~3.12(1)]{P}, quoted in \ref{P:model}, the space
$M=([0,1],\lambda,\prec)$ has the whole-space sample laws $D_m$, $m\ge1$. Let $\Phi:M\to\MM$ be the map
\eqref{T:eq-Phi}, which is defined almost everywhere as a map into $\MM$; then $\mu=\Phi_*\lambda$
(Definition~\ref{T:completion}). For $\lambda\times\lambda$-almost every pair $(p,q)$,
\[
p\prec q\iff V(p,q)>0\iff\Phi(p)\ll\Phi(q) .
\]
This is Corollary~\ref{T:cor7}(2), a statement about the whole space $M$: for $p,q$ in the set $G'$ of good points $p$ with
$\Phi(p)\in\MM$, which has full measure, $p\ll q$ implies $p\prec q$, and for almost every pair $p\prec q$ we have $p\ll q$.
Here $p\ll q$ means $V(\Phi(p),\Phi(q))>0$, and $V(\Phi(p),\Phi(q))=\lambda(\fut(p)\cap\past(q))=V(p,q)$
(Definition~\ref{T:completion}).

Step 3: conclusion. The map $\Xi\circ\Phi$ is defined almost everywhere on $M$, it carries $\lambda$ to $\nu_d$, and
$p\prec q$ if and only if $\Xi\Phi(p)<\Xi\Phi(q)$, for almost every pair $(p,q)$. If $w_1,\dots,w_m$ are independent with law
$\lambda$, then almost surely every pair $(w_i,w_j)$, $i\ne j$, is in that set of pairs. So the order induced by
$w_1,\dots,w_m$ in $M$ is the order induced by $\Xi\Phi(w_1),\dots,\Xi\Phi(w_m)$ in $(\mathcal D_d,<)$, and the points
$\Xi\Phi(w_i)$ are independent with law $\nu_d$. So $D_m$ is the $m$-point sample law of $(\mathcal D_d,\nu_d,<)$. This is
the law of $\Lc_d$. Indeed the law of a homogeneous cone is the common law of its intervals with normalised Lebesgue
measure (\cite[Section~2.1]{P}, Section~\ref{sec:setting-cones}), $\mathcal D_d$ is the interval $(0,e_d)$, and every
interval inside $\mathcal D_d$ is the image of $\mathcal D_d$ under an affine map that preserves the order and multiplies
Lebesgue measure by a constant, so its sample laws are those of $\mathcal D_d$.
\end{proof}

\begin{corollary}[the model of the interval is the diamond]\label{F:Xi}
Under the hypotheses of Corollary~\ref{F:main}, the map $\Xi=\Psi\circ j_0$ is a homeomorphism of $\MMp$ onto
$\mathcal D_d$. For all $\xi,\zeta\in\MMp$,
\[
\xi\ll\zeta\iff\Xi(\zeta)-\Xi(\xi)\in\inter\Lc_d,\qquad V(\xi,\zeta)=Q_d\bigl(\Xi(\zeta)-\Xi(\xi)\bigr)^{d/2}\quad\text{for }\xi\ll\zeta,
\]
and $\Xi$ carries $\mu|_{\MMp}$ to the normalised Lebesgue measure $\nu_d$ of $\mathcal D_d$.
\end{corollary}

\begin{proof}
This is Step~1 of the proof of Corollary~\ref{F:main}; the formula for $V$ follows from $\hV(j_0\xi,j_0\zeta)=V(\xi,\zeta)$
and the formula for $\hV$ in Theorem~\ref{F:mink}.
\end{proof}

So $\Xi$ preserves and reflects the relation $\ll$ everywhere, not only almost everywhere. Exceptional null sets enter
only in the passage from $M$ to $\MM$.
\section{Cones and examples}\label{sec:cones}

In the first two subsections we show that among the laws of homogeneous convex cones exactly those of the Lorentz cones
satisfy \hIso. In the last one we compute four kinds of examples and say where each hypothesis is needed.

\subsection{The space \texorpdfstring{$\MM$}{M} of a cone law}

We fix conventions. $C\subset\R^n$ is a closed convex cone with non-empty interior that contains no line; $x<y$ means
$y-x\in\inter C$, and $x\le y$ means $y-x\in C$. We have $C+\inter C\subset\inter C$. The cone is \emph{homogeneous} if
the group $\Aut(C)$ of linear maps $g$ with $gC=C$ is transitive on $\inter C$. Fix $e\in\inter C$. The \emph{diamond} is
\[
\mathcal D=\inter C\cap(e-\inter C),
\]
an open bounded convex set with closure $\bar{\mathcal D}=C\cap(e-C)$, and $\nu$ is Lebesgue measure on $\mathcal D$
divided by $\operatorname{vol}(\mathcal D)$. For $x<y$ the interval is $(x,y)=(x+\inter C)\cap(y-\inter C)$; if
$x,y\in\mathcal D$ it lies in $\mathcal D$. For $v\in C$ put $\phi(v)=\operatorname{vol}(C\cap(v-C))$, so that
$\phi(sv)=s^n\phi(v)$ for $s\ge0$. The \emph{law of $C$} is the sequence of whole-space sample laws of
$(\mathcal D,\nu,<)$; see \cite[Section~2.1]{P}. For $p\in\bar{\mathcal D}$ let
\[
\bar\Phi(p)=(P_p,Q_p)=\bigl(\one_{\mathcal D\cap(p-\inter C)},\one_{\mathcal D\cap(p+\inter C)}\bigr)
\in L^1(\mathcal D,\nu)\times L^1(\mathcal D,\nu).
\]

\begin{lemma}\label{I:conelaw}
Let $C$ be homogeneous.
\begin{enumerate}[label=\textup{(\roman*)},leftmargin=2.6em]
\item For $x<y$ in $\R^n$ there is an affine bijection $h$ of $\R^n$ that maps $\mathcal D$ onto $(x,y)$, satisfies
$p<q\iff h(p)<h(q)$, and carries $\nu$ to normalised Lebesgue measure on $(x,y)$.
\item $(\mathcal D,\nu,<)$ is an ordered probability space and is self-similar; condition \textup{(S2)} of
\cite[Definition~2.2]{P} holds for every pair $x<y$ of $\mathcal D$. Its law is the law of $C$, and it satisfies
Axiom~\AxP.
\item If $p\in\mathcal D$, $q\in\bar{\mathcal D}$ and $\mathcal D\cap(p-\inter C)\subset q-\inter C$ up to a null set,
then $p\le q$. Dually, if $q\in\mathcal D$, $p\in\bar{\mathcal D}$ and $\mathcal D\cap(q+\inter C)\subset p+\inter C$
up to a null set, then $p\le q$. In particular two different points of $\mathcal D$ have different pasts, and different
futures, modulo null sets.
\item The space $\MM$ of the law of $C$ is $\bar\Phi(\bar{\mathcal D})$, with $\mu=\bar\Phi_*\nu$. The map $\bar\Phi$ is
continuous on $\bar{\mathcal D}$, $\bar\Phi^{-1}(\MMp)=\mathcal D$, and the restriction $\Phi$ of $\bar\Phi$ to
$\mathcal D$ is a homeomorphism of $\mathcal D$ onto $\MMp$.
\item For $p,q\in\bar{\mathcal D}$, $V(\bar\Phi p,\bar\Phi q)>0$ if and only if $p<q$. For $p<q$ in $\mathcal D$,
\[
V(\Phi p,\Phi q)=\nu((p,q))=\phi(q-p)/\phi(e).
\]
\end{enumerate}
\end{lemma}

\begin{proof}
(i) Choose $g\in\Aut(C)$ with $g(e)=y-x$ and put $h(p)=x+g(p)$. Since $g(\inter C)=\inter C$, we have
$h(\inter C)=x+\inter C$ and $h(e-\inter C)=x+g(e)-\inter C=y-\inter C$, so $h(\mathcal D)=(x,y)$. Also
$h(q)-h(p)=g(q-p)$, and an affine map multiplies Lebesgue measure by a constant.

(iii) The set $\mathcal D\cap(p-\inter C)$ is open and $q-C$ is closed; an open set that lies in a closed set up to a null
set lies in it. For $c\in\inter C$ and small $\varepsilon>0$ the point $p-\varepsilon c$ lies in
$\mathcal D\cap(p-\inter C)$, because $\mathcal D$ is open and $p\in\mathcal D$. So $p-\varepsilon c\in q-C$, and
$\varepsilon\to0$ gives $p\in q-C$. The dual is the same with signs reversed. If $p,q\in\mathcal D$ have the same past up
to null sets, then $p\le q\le p$, so $p-q\in C\cap(-C)=\{0\}$; likewise for futures.

(ii) The graph $\{(p,q):q-p\in\inter C\}$ is open, hence Borel, and $<$ is a strict partial order because
$\inter C+\inter C\subset\inter C$ and $0\notin\inter C$. By (i), for every pair $x<y$ of $\mathcal D$ the space
$((x,y),\nu(\,\cdot\mid(x,y)),<)$ is isomorphic to $(\mathcal D,\nu,<)$, so its sample laws are the whole-space sample
laws of $\mathcal D$. This is (S2). Every pair $x<y$ of $\mathcal D$ has $V(x,y)>0$, since $(x,y)$ is open and not empty,
and the set of pairs $x<y$ is open and not empty, since it contains $(e/3,2e/3)$; so it has positive measure. This is
(S1), and it gives (S3) by the symmetry of $D_2$ under exchange of the labels.

For Axiom~\AxP\ let $z_1,z_2,\dots$ be independent with law $\nu$ and let
$\eta=\nu(\operatorname{past}(z_1)\setminus\operatorname{past}(z_2))$. The probability that $z_1,z_2$ are incomparable
and every one of $z_3,\dots,z_m$ that is below $z_1$ is below $z_2$ equals
\[
\E\bigl[\one\{z_1,z_2\text{ incomparable}\}(1-\eta)^{m-2}\bigr],
\]
which tends to $\P(z_1,z_2\text{ incomparable},\ \eta=0)$. If $\eta=0$ then $z_1\le z_2$ by (iii); together with
incomparability this puts $z_2-z_1$ in $\partial C$, a Lebesgue null set because it is the boundary of a convex set. By
Fubini's theorem this has probability $0$. The statement for futures is dual.

(iv) If $p_k\to p$ in $\bar{\mathcal D}$, then $\one_{p_k-\inter C}\to\one_{p-\inter C}$ pointwise off the null set
$p-\partial C$, and likewise for $p+\inter C$; by dominated convergence $\bar\Phi$ is continuous. The set
$\bar\Phi(\bar{\mathcal D})$ is compact and carries $\Phi_*\nu$, so it contains the closed support of $\Phi_*\nu$.
Conversely, if $U$ is open and meets $\bar\Phi(\bar{\mathcal D})$, then $\bar\Phi^{-1}(U)$ is a non-empty relatively open
subset of $\bar{\mathcal D}$, so it meets the dense open set $\mathcal D$ in a non-empty open set, and $\Phi_*\nu(U)>0$.
So $\bar\Phi(\bar{\mathcal D})$ is the closed support of $\Phi_*\nu$.

This is the space $\MM$ of the law. By (ii) and (iii), $(\mathcal D,\nu,<)$ is a Borel ordered probability space whose
whole-space sample laws are the law of $C$, and no two of its points are twins. Carried to $[0,1]$ by a Borel isomorphism
of measure spaces it is an almost twin-free model of the law in the sense of \cite[Theorem~3.12(1)]{P}. By the uniqueness
in that theorem there is a measure-preserving bijection $\psi$ off null sets between this model and the canonical model
$M$ that preserves the order for almost every pair. By Fubini's theorem, for almost every $p$ the map $\psi$ carries the
past of $p$ onto the past of $\psi p$ up to a null set, and likewise for futures. So the isometry
$(f,g)\mapsto(f\circ\psi^{-1},g\circ\psi^{-1})$ of the $L^1$ spaces carries the one support to the other. It preserves the
measure and the function $V(\xi,\zeta)=\lambda(Q_\xi\cap P_\zeta)$. We identify the two spaces.

Let $a(p)=\nu(\mathcal D\cap(p-\inter C))$ and $b(p)=\nu(\mathcal D\cap(p+\inter C))$ for $p\in\bar{\mathcal D}$. We
claim that $a(p)>0$ if and only if $p\in\inter C$. If $p\in\inter C\cap\bar{\mathcal D}$, the points $p_t=(1-t)p$,
$0<t<1$, satisfy $p_t\in\inter C$, $p-p_t=tp\in\inter C$ and $e-p_t=(e-p)+tp\in C+\inter C\subset\inter C$. So the open
set $\mathcal D\cap(p-\inter C)$ is not empty. If it contains a point $q$, then $p=q+(p-q)\in\inter C$. This proves the
claim. By the symmetry $p\mapsto e-p$, $b(p)>0$ if and only if $e-p\in\inter C$. Hence
$\bar\Phi^{-1}(\MMp)=\{a>0,\ b>0\}=\mathcal D$, and $\Phi(\mathcal D)=\MMp$.

$\Phi$ is injective on $\mathcal D$ by (iii). The map $\bar\Phi$ is closed, being a continuous map from a compact space to
a metric space, and so is its restriction to the full preimage $\mathcal D$ of $\MMp$, as a map to $\MMp$. So $\Phi$ is a
homeomorphism of $\mathcal D$ onto $\MMp$.

(v) By definition $V(\bar\Phi p,\bar\Phi q)=\nu(\mathcal D\cap(p+\inter C)\cap(q-\inter C))$. The set is open. If it
contains $r$, then $q-p=(q-r)+(r-p)\in\inter C$. Conversely, if $p<q$ then $(p+q)/2$ lies in it: it lies in $\mathcal D$
because $(p+q)/2=p+(q-p)/2\in C+\inter C$ and $e-(p+q)/2=(e-q)+(q-p)/2\in C+\inter C$. For $p<q$ in $\mathcal D$ the set
is the interval $(p,q)$, a translate of $\inter C\cap(q-p-\inter C)$, whose volume is $\phi(q-p)$; and
$\operatorname{vol}(\mathcal D)=\phi(e)$.
\end{proof}

From now on we identify $\MMp$ with $\mathcal D$ by means of $\Phi$ when $D$ is the law of a homogeneous cone.

\subsection{A homogeneous cone with \texorpdfstring{\hIso}{(Iso)} is a Lorentz cone}

\begin{lemma}\label{I:M0.1}
Let $C\subset\R^n$ be a homogeneous cone.
\begin{enumerate}[label=\textup{(\roman*)},leftmargin=2.6em]
\item The dimension of its law is $d=n$, and $t\mapsto te$ is a geodesic from $\hz$ to $\ho$ in the sense of
Lemma~\ref{E:lem3}(b); we take $c_0(t)=te$.
\item If the law satisfies \hIso, then
\[
K=\{g|_{\mathcal D}:g\in\GL(n,\R),\ gC=C,\ ge=e\}=:K_C,
\]
a compact group of linear maps. Without \hIso, $K_C$ is a compact subgroup of $K$.
\end{enumerate}
\end{lemma}

\begin{proof}
(i) By Lemma~\ref{I:conelaw}(v), $V(se,te)=(t-s)^n$ for $0\le s<t\le1$, where $0$ and $e$ stand for $\hz$ and $\ho$. By
Lemma~\ref{E:lem1}(b), $t^{n/d}+(1-t)^{n/d}\le1$ for $0<t<1$, so $n\ge d$. Conversely let $\kappa_s$ be the probability
that $s$ independent points form a chain in the order of their labels. The $s$ pieces $((i-1)e/s,ie/s)$, $1\le i\le s$,
have measure $s^{-n}$, and $s$ independent points that fall into them in order form such a chain, so
$\kappa_s\ge s^{-ns}$. By \cite[Theorem~3.2(6)]{P}, $\kappa_s\le(4/s)^{ds}$. So $s^{d-n}\le4^d$ for
all $s\ge1$, and $d\le n$. Hence $V(se,te)=(t-s)^d$, and $t\mapsto te$ is a geodesic from $\hz$ to $\ho$ as required.
Under \hIso\ there is no other one, by Theorem~\ref{I:I4.1}.

(ii) Let $\kappa\in K$, regarded as a homeomorphism of $\mathcal D$ that preserves $V$. For $p<q$ in $\mathcal D$ and
$0<t<1$ the point $z=p+t(q-p)$ satisfies
\[
V(p,z)=t^nV(p,q),\qquad V(z,q)=(1-t)^nV(p,q).
\]
By Theorem~\ref{I:I4.1}(c) it is the only point of $(p,q)$ with this property. Since $\kappa$ preserves $V$, it follows
that $\kappa(p+t(q-p))=\kappa p+t(\kappa q-\kappa p)$. So for $p\in\mathcal D$ and $u\in\inter C$ the map
$t\mapsto\kappa(p+tu)$ is affine on the interval where $p+tu\in\mathcal D$.

Let $\rho_\varepsilon$ be a smooth probability density supported in the $\varepsilon$-ball. On the convex set
$\mathcal D_\varepsilon=\{x:B(x,\varepsilon)\subset\mathcal D\}$ the map
$\kappa_\varepsilon=\kappa*\rho_\varepsilon$ is smooth, and it is still affine along every segment of direction
$u\in\inter C$. So $D^2\kappa_\varepsilon(x)[u,u]=0$ for all $u$ in the open set $\inter C$, hence
$D^2\kappa_\varepsilon=0$, and $\kappa_\varepsilon$ is affine on $\mathcal D_\varepsilon$. Letting $\varepsilon\to0$ we
see that $\kappa$ is affine on $\mathcal D$.

Let $g$ be the affine extension of $\kappa$ to $\R^n$ and $g_0$ its linear part. Then $g$ maps $\bar{\mathcal D}$ onto
$\bar{\mathcal D}$. Since $\kappa$ preserves the order, $g_0$ maps $\inter C\cap(\mathcal D-\mathcal D)$ into $\inter C$,
so it maps $C$ into $C$; the same holds for $\kappa^{-1}$, so $g_0C=C$. From
$\mathcal D=g(\mathcal D)\subset g(0)+\inter C$ we get $-g(0)\in C$, by letting a point of $\mathcal D$ tend to $0$; and
$g(0)\in\bar{\mathcal D}\subset C$. So $g(0)=0$. Likewise $\mathcal D\subset g(e)-\inter C$ gives $g(e)-e\in C$, and
$g(e)\in\bar{\mathcal D}\subset e-C$, so $g(e)=e$. Hence $g\in K_C$.

Conversely a linear map $g$ with $gC=C$ and $ge=e$ maps $\mathcal D$ onto $\mathcal D$ and preserves $<$ and Lebesgue
measure. So it induces an isometry of $\MM$ that preserves $\mu$ and $V$, which is an element of $K$ by
Proposition~\ref{T:prop10}(1).
This did not use \hIso. Finally $K_C$ is closed in $\GL(n,\R)$ and its elements preserve the bounded open set
$\mathcal D$, so it is compact.
\end{proof}

\begin{theorem}\label{I:M0}
Let $C\subset\R^n$ be a homogeneous cone whose law satisfies \hIso. Then $C$ is the image of the Lorentz cone
$\Lc_n=\{(t,x)\in\R\times\R^{n-1}:t\ge|x|\}$ under a linear bijection. Conversely the law of $\Lc_n$ satisfies \hIso\
for every $n\ge1$.
\end{theorem}

\begin{proof}
For $n=1$, $C$ is a half-line. For $n=2$, $C=\{\alpha u+\beta v:\alpha,\beta\ge0\}$ for two linearly independent vectors
$u,v$, which is a linear image of $\Lc_2$. Let $n\ge3$.

Step 1 (coordinates). Averaging over the compact group $K_C$ of Lemma~\ref{I:M0.1} gives a linear form $\ell$ with
$\ell>0$ on $C\setminus\{0\}$, $\ell(e)=1$ and $\ell\circ g=\ell$ for $g\in K_C$, and a $K_C$-invariant inner product on
$H=\ker\ell$. Let $S$ be its unit sphere, a connected manifold of dimension $n-2\ge1$. We have $g(te+h)=te+gh$ for
$g\in K_C$ and $h\in H$. Choose $\rho_0>\varepsilon>0$ so small that
$j(t,\rho,\theta)=te+\rho\theta$ maps $W'\times S$ into $\mathcal D$, where
\[
W'=(\tfrac12-\varepsilon,\tfrac12+\varepsilon)\times(\rho_0-\varepsilon,\rho_0+\varepsilon).
\]
The map $j$ is injective, and it is $K_C$-equivariant for the action of $K_C$ on $S$.

Step 2 ($K_C$ is transitive on $S$). By Lemma~\ref{I:M0.1}(ii), \hIso\ and Lemma~\ref{I:I0.1}(i), two points of
$\mathcal D$ have the same image under $\pi$ if and only if they lie in one $K_C$-orbit. So for each $\theta\in S$ the map
$h_\theta=\pi\circ j(\cdot,\cdot,\theta):W'\to\R^2$ is continuous and injective: if
$te+\rho\theta=g(t'e+\rho'\theta)$ with $g\in K_C$, then $t=t'$ and $\rho=|\rho'g\theta|=\rho'$. By invariance of domain
\cite[Theorem~2B.3]{Hatcher} (``If $U$ is an open set in $\mathbb R^n$ and $h:U\to\mathbb R^n$ is an embedding, or more
generally just a continuous injection, then the image $h(U)$ is an open set in $\mathbb R^n$'') the set
$\Delta_\theta=h_\theta(W')$ is open in $\R^2$. If $\theta'\notin K_C\theta$, then
$\Delta_\theta\cap\Delta_{\theta'}=\emptyset$. The plane contains only countably many pairwise disjoint non-empty open
sets, so $S/K_C$ is countable. On the other hand $S/K_C$, with the distance between orbits, is a connected metric space.
If it had two points $z_0\ne z_1$, the continuous function $\dist(\cdot,z_0)$ would take every value in
$[0,\dist(z_1,z_0)]$, and the space would be uncountable. So $S/K_C$ is one point.

Step 3 (the cone is round). The set $B=\{h\in H:e+h\in C\}$ is compact, convex and $K_C$-invariant, and it contains a
neighbourhood of $0$ in $H$. By Step 2 it is a union of spheres $rS$, so it is a ball $\{|h|\le R\}$ with $R>0$. Since
$\ell>0$ on $C\setminus\{0\}$, it follows that $C=\{te+h:t\ge0,\ h\in H,\ |h|\le Rt\}$, a linear image of $\Lc_n$.

Converse. The cone $\Lc_n$ is homogeneous: dilations, rotations of $x$ and Lorentz boosts act transitively on its
interior. Take $e=(1,0)$. For $y=(t,x)\in\mathcal D$ we have
\begin{equation}\label{I:eqlorentz}
a(y)=(t^2-|x|^2)^{n/2},\qquad b(y)=\bigl((1-t)^2-|x|^2\bigr)^{n/2},
\end{equation}
because the interval from $0$ to $y$ is the image of $\mathcal D$ under a linear map with determinant
$(t^2-|x|^2)^{n/2}$, and similarly for $b$. The difference of $a^{2/n}$ and $b^{2/n}$ is $2t-1$, which gives $t$, and then
$a$ gives $|x|$. The orthogonal group $O(n-1)$, acting on $x$, is contained in $K_C\subset K$ and is transitive on
$\{|x|=r\}$ for every $r$; for $n=1$ it is trivial and there is no variable $x$, and for $n=2$ it is $\{\pm1\}$. So
\hIso\ holds.
\end{proof}

\begin{remark}\label{I:M0rem2}
Homogeneity is used only to know that the law of the cone is the law of a self-similar space with Axiom~\AxP\ and that
$\MMp=\mathcal D$, which is Lemma~\ref{I:conelaw}.
\end{remark}

\begin{remark}\label{I:M0rem3}
Every proper face of $\Lc_n$ other than $\{0\}$ is a half-line. The orthant $\R^3_+$ has two-dimensional faces, and so has
the cone $C'$ of Example~\ref{ex:orthant}. So neither is a linear image of a Lorentz cone, and by Theorem~\ref{I:M0} the
hypothesis \hIso\ fails for both. In the orthant one sees this directly. There $K=K_C$ is the group $S_3$ of coordinate
permutations (that $K=K_C$ for a homogeneous cone without \hIso\ is shown in Example~\ref{ex:orthant}); it is finite,
while the fibres of
$\pi=(xyz,(1-x)(1-y)(1-z))$ off the diagonal are curves. The step
of the proof of Theorem~\ref{I:M0} that is not available is the disjointness of the sets $\Delta_\theta$ for $\theta$ in
different $K_C$-orbits, which is \hIso.
\end{remark}

\subsection{Examples: where each hypothesis is needed}\label{sec:examples}

We go through four kinds of examples. In the first every statement of the paper holds. In the second Axiom~\AxP\ holds
and \hIso\ fails, in the third \hIso\ holds and Axiom~\AxP\ fails, and in the fourth there are similarities at a discrete
set of scales.

\begin{example}[the Lorentz cones]\label{ex:lorentz}
Let $C=\Lc_n\subset\R^n$ and $e=(1,0)$. By Lemmas~\ref{I:conelaw} and~\ref{I:M0.1} and Theorem~\ref{I:M0} the law is
self-similar with Axiom~\AxP, \hIso\ holds and $d=n$. So every statement of the paper holds. We list the objects.

The point $y=(t,x)$ of the diamond $\mathcal D=\{|x|<\min(t,1-t)\}$ has the position $\pi(y)=(a(y),b(y))$ given by
\eqref{I:eqlorentz}. With $\mathsf u=a^{1/n}$ and $\mathsf w=b^{1/n}$ one finds
\[
t=\frac{1+\mathsf u^2-\mathsf w^2}{2},\qquad
|x|^2=t^2-\mathsf u^2=\frac{\bigl((1-\mathsf u)^2-\mathsf w^2\bigr)\bigl((1+\mathsf u)^2-\mathsf w^2\bigr)}{4},
\]
which is non-negative if and only if $\mathsf u+\mathsf w\le1$. So for $n\ge2$ we have $\Omega=T_n\cap(0,1)^2$, and $\GG$ is
the axis $\{x=0\}$.

For $n=1$ the law is the chain law: $\MMp=(0,1)$, $K$ is trivial, $\Omega=\dgeo=\{\alpha+\beta=1\}$, $\GG=\MMp$, and $\hX=\R$
is its own axis.

For $n=2$, in the null coordinates $(x_1,x_2)$ with $\mathcal D=(0,1)^2$ and the product order, $\pi=(x_1x_2,(1-x_1)(1-x_2))$
is symmetric and determines $\{x_1,x_2\}$; $K=\{\id,\mathrm{swap}\}$; a fibre off the diagonal has two points.
The unbounded space is $\hX=\R^2$ with the diagonal as its axis, and $\hG$ consists of the maps
$(x_1,x_2)\mapsto(\lambda x_1+c,\lambda x_2+c)$, $\lambda>0$, $c\in\R$, and their compositions with the swap. Its only orbit
off the axis is the union of the two open half-planes.

For every $n\ge2$, in particular for $n=3$ and $n=4$, $K=O(n-1)$ and the fibres of $\pi$ off the axis are spheres $S^{n-2}$.
We have $\hX=\R^n$, $\hc(s)=(s,0)$ and
\[
\hG=\{(t,x)\mapsto(\lambda t+c,\lambda kx):\lambda>0,\ c\in\R,\ k\in O(n-1)\},
\]
which is transitive on the complement of the axis, with stabiliser $O(n-2)$, trivial for $n=2$. A similarity of $\MMp$
onto an axis interval is a homothety followed by a translation along the axis and composed with an element of $K$; the
first two commute with $K$, so the automorphisms of Theorem~\ref{I:R}(R1) can be taken to be the identity. In the
coordinates $(t,|x|)$ of the base the map of Lemma~\ref{I:I3.1}, which sends $(s,t)$ to the position of the image of
$w=(t_w,x_w)$ in $J(s,t)$, is
\[
(s,t)\mapsto\bigl(s+(t-s)t_w,\ (t-s)|x_w|\bigr),
\]
and it is injective exactly when $x_w\ne0$. The inequality of Theorem~\ref{I:I4.2} is
$\theta+((t-\theta)^2-|x|^2)^{1/2}<(t^2-|x|^2)^{1/2}$ for $x\ne0$.

The null coordinates of Lemma~\ref{I:I6.3} are $u=t-|x|$ and $v=t+|x|$, and
\[
\Phi(u,v)=(t^2-|x|^2)^{n/2}=(uv)^{n/2},\qquad\varphi(r)=r^{n/2}\to\infty .
\]
\end{example}

\begin{example}[the orthant and the cone $C'$; \hIso\ fails]\label{ex:orthant}
Let $C$ be the orthant $\R^3_+$, with $e=(1,1,1)$ and $\mathcal D=(0,1)^3$, or the cone
\[
C'=\{y\in\R^5:\ y_1,y_2,y_3\ge0,\ y_1y_3\ge y_4^2,\ y_2y_3\ge y_5^2\},\qquad e=(1,1,1,0,0).
\]
The orthant is homogeneous under the diagonal maps. We verify that $C'$ is a homogeneous cone. The set
$\{(a,b,c):a,b\ge0,\ ab\ge c^2\}$ is the image of $\Lc_3$ under the linear bijection $a=T+X$, $b=T-X$, $c=Y$, and $C'$ is an
intersection of two preimages of it under linear maps; so $C'$ is a closed convex cone. If $y,-y\in C'$ then
$y_1=y_2=y_3=0$, hence $y_4=y_5=0$. Its interior is $\{y_3>0,\ y_1y_3>y_4^2,\ y_2y_3>y_5^2\}$: this set is open, contains $e$,
and lies in $C'$, and a point of $C'$ outside it is a limit of points outside $C'$ (decrease $y_3$, $y_1$ or $y_2$). For
$\alpha,\beta,\gamma>0$ and $t_1,t_2\in\R$ let
\begin{align*}
S_{\alpha\beta\gamma}(y)&=(\alpha^2y_1,\ \beta^2y_2,\ \gamma^2y_3,\ \alpha\gamma y_4,\ \beta\gamma y_5),\\
N_{t_1t_2}(y)&=(y_1+2t_1y_4+t_1^2y_3,\ y_2+2t_2y_5+t_2^2y_3,\ y_3,\ y_4+t_1y_3,\ y_5+t_2y_3).
\end{align*}
The map $S_{\alpha\beta\gamma}$ multiplies $y_1y_3-y_4^2$ by $\alpha^2\gamma^2$ and $y_2y_3-y_5^2$ by $\beta^2\gamma^2$, and
$N_{t_1t_2}$ leaves $y_3$ and these two expressions unchanged. So both map $\inter C'$ into itself; their inverses are
$S_{1/\alpha,1/\beta,1/\gamma}$ and $N_{-t_1,-t_2}$, so both belong to $\Aut(C')$. For $p\in\inter C'$ put $\gamma=\sqrt{p_3}$,
$t_1=p_4/p_3$, $t_2=p_5/p_3$, $\alpha=(p_1-p_4^2/p_3)^{1/2}$ and $\beta=(p_2-p_5^2/p_3)^{1/2}$. Then
$N_{t_1t_2}S_{\alpha\beta\gamma}(e)=N_{t_1t_2}(\alpha^2,\beta^2,\gamma^2,0,0)=p$. So $C'$ is homogeneous. Since $y_3\ge0$ on
$C'$, and $y_3=0$ forces $y_4=y_5=0$, the set $\{(y_1,y_2,0,0,0):y_1,y_2\ge0\}$ is a two-dimensional face of $C'$.

By Lemma~\ref{I:conelaw} both laws are self-similar with Axiom~\AxP, and by Remark~\ref{I:M0rem3} \hIso\ fails for both.

What fails. We describe it for the orthant, where $\pi=(x_1x_2x_3,(1-x_1)(1-x_2)(1-x_3))$, $K=S_3$, $\GG$ is the diagonal,
$\hX=\R^3$ and $\hG=\{x\mapsto\lambda x+c(1,1,1)\}\times S_3$. The map $\MMp/K\to\Omega$ of Proposition~\ref{I:I1.1} is not
injective. $K$ is not transitive on the fibres, as Theorem~\ref{I:I3}(ii) asserts. In Theorem~\ref{I:R}(R3) the rule
$\Psi_{s,t}$ on positions is not well defined, and the relation it describes is not injective either; the steps that
fail are ``$\pi(w')=\pi(w)$ implies $w'=\kappa w$'' and ``if $\pi(\sigma w')=\pi(\sigma w)$ then
$\sigma w'=\kappa'\sigma w$''.
Lemma~\ref{I:I3.5} and Lemma~\ref{I:I6.3}(a) and (c) fail, as they must, since $\hG$ has dimension $2$ and
$\hX\setminus\hc(\R)$ has dimension $3$; the steps that fail are ``$\pi(w_1)=\pi(\iota_1w'')$ implies
$w_1\in K\iota_1w''$'' and ``each trace is $\pi^{-1}$ of its image''. Each of these steps is \hIso\ itself.

What remains true, for other reasons. Let $C$ be any homogeneous cone. \hT\ holds, because a
translation maps a small interval around a point of $\mathcal D$ onto an interval around any other given point. The points $c_0(t)=te$ are
the only geodesic points, geodesics are straight segments, and they do not branch: $\phi^{1/n}$ is strictly concave on
non-proportional directions, by the equality case of the Brunn--Minkowski inequality. So the argument of
Lemma~\ref{I:M0.1}(ii) applies to every similarity and shows that similarities are affine; hence \hUC\ holds, and $K=K_C$
is a compact Lie group of linear maps that fix the axis. Geodesics and similarities extend, $\MMp=\mathcal D$ is a manifold,
and (R1), (R1$'$) for axis intervals and (R2) of Theorem~\ref{I:R} hold. In the orthant also
$\Omega=T_3\cap(0,1)^2$.

Our proofs of these facts do not run, and they stop where \hIso\ is used. In Theorem~\ref{I:I2} the loop and
Lemma~\ref{I:W} are available, but an orbit that meets a fibre need not contain it, so an open set in the plane gives no
open subset of an orbit (Step 4). In Theorem~\ref{I:I4.1} it is Step 1, and the homogeneity of $G_t$. In
Theorem~\ref{I:I4.2} it is the passage from the curve $\zeta_r$ to the full set \eqref{I:eqslice} in Step 2. In
Lemma~\ref{I:I6.1} it is Step 2, where \hIso\ is used twice.
\end{example}

\begin{example}[the minimal spaces of Bollob\'as and Brightwell; Axiom~\AxP\ fails]\label{ex:minimal}
Let $d>1$. The minimal space of dimension $d$ \cite[p.~63]{BB} is the set of pairs $(s,t)$ with $0<s<t<1$, ordered by
$(s,t)\prec(s',t')$ if and only if $t\le s'$, with density proportional to $(t-s)^\alpha$, $\alpha=d-2>-1$. It is a
self-similar space. The past of $(s,t)$ depends on $s$ alone, so there is a set of positive measure of incomparable pairs
with nested pasts, and Axiom~\AxP\ fails. Theorem~3.12 of \cite{P} is therefore not available, but the space has no twins,
and we let $\MM$ be given by the same formula as before, the closure of the image of $\Phi$ in $L^1\times L^1$.

Formulas. The region $\{\alpha'<s<t<\beta'\}$ has measure $(\beta'-\alpha')^d$. So
\[
a=s^d,\qquad b=(1-t)^d,\qquad V((s,t),(s',t'))=(s'-t)^d\ \text{ if }t<s',\ \text{ and }0\text{ otherwise}.
\]
The completion $\MM$ is the closed triangle $0\le s\le t\le1$, with $P_{(s,t)}=\{t'<s\}$ and $Q_{(s,t)}=\{s'>t\}$, and
$\MMp=\{0<s\le t<1\}$. It contains the degenerate pairs $(t,t)$, which are not points of the original space.

\hIso\ holds: $\pi=(s^d,(1-t)^d)$ is injective on $\MMp$, it is a homeomorphism of $\MMp$ onto $T_d\cap(0,1)^2$, and $K$ is
trivial. The axis is $c_0(t)=(t,t)$, and $\GG$ is the set of degenerate pairs. The similarities are the maps induced by
increasing affine maps of the line acting on both coordinates: the formulas for $a(\sigma p)$ and $b(\sigma p)$ in
Proposition~\ref{T:prop10}(2) determine $\sigma p$, because $\pi$ is injective.

What remains true. Theorem~\ref{I:I4.1} holds, with $G_t=\{(t,t)\}$, and its proof does not need Axiom~\AxP.
Lemma~\ref{I:W} and Propositions~\ref{I:I1.1}, \ref{I:I1.2} and~\ref{I:I1.3} are true. Theorem~\ref{I:R} is true, trivially
for (R1) and (R2), and $\Psi_{s,t}$ is the map $(s_1,t_1)\mapsto((s_1-s)/(t-s),(t_1-s)/(t-s))$ read through $\pi$. The
unbounded space is $\hX=\{(s,t)\in\R^2:s\le t\}$ with the axis $\{s=t\}$ as its edge, and $\hG=\Aff(\R)$, acting on both
coordinates, is transitive on $\{s<t\}$; so Lemmas~\ref{I:I3.1}, \ref{I:I3.3} and~\ref{I:I3.5} and parts (i) and (ii) of
Theorem~\ref{I:I3} hold. \hUC\ holds, since the similarities are affine.

What fails. The following five conclusions are false.
\begin{enumerate}[label=\textup{(\arabic*)},leftmargin=2.6em]
\item Transitivity, Theorem~\ref{I:I2}. Every similarity maps degenerate pairs to degenerate pairs, so $\Gamma$ has two
orbits on $\MMp$, the set $\GG$ and its complement. If $x\ll p\ll y$ and $p=(s,t)$, then
$\tau(x,p)+\tau(p,y)=\tau(x,y)-(t-s)$, so $\Lambda=\GG$, which is closed and nowhere dense. The proof stops in Step 2, where
a point of $\Lambda$ off the axis is needed. It comes from the density of orbits, Theorem~\ref{T:thm11}, which rests on
Proposition~\ref{T:prop8}, where Axiom~\AxP\ is used.
\item The manifold property, Theorem~\ref{I:I3}(iii). $\MMp$ is a surface with boundary, and the boundary is the axis. The
step that fails is the last one, which carries a neighbourhood of a point off the axis to the points of the axis by \hT.
\item Non-branching, Theorem~\ref{I:I4.2} and Corollary~\ref{I:I4.3}. For $w=(s,t)$ with $s<t$,
\[
\tau(\hz,w)=s=\theta+(s-\theta)=\theta+\tau((\theta,\theta),w)\qquad\text{for }0<\theta<s,
\]
so $\mathcal B=\MMp$. Steps 0, 2 and 3 are true here. What fails is \ref{I:g2}, and with it Step 1: the geodesic arc from
$\hz$ to $w$ is $\{(r,r):0<r<s\}$, which converges to $(s,s)$ and not to $w$, so the set $R_0$ of Step 1 is $(0,1)$, not
closed in $(0,1]$, and there is no arc off the axis to use in Step 4. In the same way
$r\mapsto(c+r,c+r)$, $0\le r<L$, followed by any end point $(c+L,y)$ with $c+L\le y<1$, is a geodesic on $[0,L]$, so two
geodesics can agree on $[0,L)$ and differ at $L$. The convergence of a geodesic to its end point is
Theorem~\ref{E:thm4}(a), which rests on Proposition~\ref{E:prop5} (a point is determined by its past), hence on \hT\ and on
Axiom~\AxP. Here the points $(s,t)$ and $(s,t')$ have the same past.
\item Extension of geodesics, Lemma~\ref{I:I6.1} and Proposition~\ref{I:I6.2}(i). For $x=(s,t)$ with $s<t$ every geodesic
arc consists of degenerate pairs and never contains $x$. The step that fails is the use of Proposition~\ref{E:prop5} in
Step 1 of the proof of Lemma~\ref{I:I6.1}: for $w''=(s,t'')$ the points $y_\rho$ converge to the degenerate pair $(s,s)$,
not to $w''$.
\item The growth of the volume in null coordinates. The null coordinates of $z=(s,t)\in\hX$ are $u=s$ and $v=t$, and
Lemma~\ref{I:I6.3}(a) to (d) holds, with $\hK$ trivial. But $\Phi(u,v)=u^d$, so
\[
\varphi\equiv1,
\]
and the set $S_C=\{(s,t):1<s\le C^{1/d},\ t\ge s\}$ does not have compact closure for $C>1$. So the statement
$\varphi(r)>1$ for $r>1$ of Remark~\ref{I:phi} is false here as well, and its proof fails again at
Proposition~\ref{E:prop5}.
\end{enumerate}
In each of the five cases the place where the proof stops is a place where Axiom~\AxP\ is used.
\end{example}

The last example replaces the line of space directions by the field $\mathbb Q_2$ of $2$-adic numbers, with its absolute
value $|\cdot|_2$.

\begin{lemma}\label{U:lemE}
Let $Y=\R\times\mathbb Q_2$ with $(t,x)\prec(s,y)$ if and only if $|x-y|_2<s-t$, and with the product of Lebesgue measure and
Haar measure. We write $|\cdot|$ for $|\cdot|_2$.
\begin{enumerate}[label=\textup{(\arabic*)},leftmargin=2.6em]
\item If $\phi$ is an isometry of $\mathbb Q_2$, then $F_\phi(t,x)=(t,\phi(x))$ is a measure-preserving order automorphism
of $Y$.
\item If $(t,x)\mapsto(t,\phi_t(x))$ is an order automorphism of $Y$, then $\phi_t$ does not depend on $t$.
\item Let $I=\{(t,x):|x|<\min(t,1-t)\}$ be the interval from $\hz=(0,0)$ to $\ho=(1,0)$, and let $\phi(x)=x+8$ if $|x|=1/4$
and $\phi(x)=x$ otherwise. Then $F_\phi$ maps $I$ onto $I$, preserves order and measure, is the identity on the past and on
the future in $I$ of $w=(1/2,0)$, and moves the point $(1/2,4)$ of $I$.
\end{enumerate}
\end{lemma}

\begin{proof}
(1) The order is preserved because $|\phi x-\phi y|=|x-y|$. An isometry of $\mathbb Q_2$ into itself is onto, because closed
balls are compact, so it maps balls onto balls of the same radius and preserves Haar measure.

(2) For $t<s$ and $x\in\mathbb Q_2$ we have $(t,x)\prec(s,x)$, so $|\phi_tx-\phi_sx|<s-t$. Dividing $[t,s]$ into $n$ equal
parts and using the strong triangle inequality we get $|\phi_tx-\phi_sx|<(s-t)/n$ for every $n$. So $\phi_tx=\phi_sx$.

(3) We have $|8|=1/8$. If $|x|=|y|=1/4$ then $|\phi x-\phi y|=|x-y|$. If $|x|=1/4\ne|y|$ then $|x-y|\ge1/4>|8|$, so
$|x+8-y|=|x-y|$. So $\phi$ is an isometry, with $|\phi x|=|x|$, and (1) applies; in particular $F_\phi(I)=I$. A point
$(t,x)\in I$ below $w$ has $|x|<\min(t,1/2-t)\le1/4$, so it is fixed; likewise for the points above $w$. Finally
$|4|=1/4<1/2$, so $(1/2,4)\in I$, and it is mapped to $(1/2,12)$.
\end{proof}

\begin{example}[the order $\R\times\mathbb Q_2$; the scales $2^{-k}$]\label{ex:padic}
Let $Y$ and $I$ be as in Lemma~\ref{U:lemE}, with Haar measure normalised so that the unit ball has measure $1$. The maps
$(t,x)\mapsto(2^{-k}t+c,2^kx)$, $k\in\mathbb Z$, multiply time differences and distances in $\mathbb Q_2$ by $2^{-k}$, so they
preserve the order and multiply the measure by $2^{-2k}$. These are the dilations at our disposal; there is no continuous
family of them.
The space $I$, with its normalised measure, is not self-similar. To see this, let $h(\rho)$ be the Haar measure of
$\{x:|x|<\rho\}$, so that $h(\rho)=2^{-k}$ for $2^{-k}<\rho\le2^{-k+1}$ and $h(2\rho)=2h(\rho)$, and put
$W(T)=2\int_0^{T/2}h(s)\,\dd s$. Two balls of $\mathbb Q_2$ are disjoint or nested, so the interval from $(r,x_0)$ to
$(r+T,y_0)$ has volume $\int_0^T\one\{|x_0-y_0|<\max(s,T-s)\}\,h(\min(s,T-s))\,\dd s$, which is at most $W(T)$ and equal to
$W(T)$ if $|x_0-y_0|<T/2$. One finds $W(1)=1/6$, $W(3/4)=5/48$, $W(1/4)=1/96$, and $W(T/2)=W(T)/4$ for all $T$. Suppose
that $I$ is self-similar, of dimension $d$. The pairs $(r,x_0)$, $(r+T,y_0)$ in $I$ with $|x_0-y_0|<T/16$ and $T$ close
to $1/2$ form a set of positive measure, so one of them is typical. In its interval a point at height $r+t$ has a past of
volume at most $W(t)$ and a future of volume at most $W(T-t)$, so $\min(a,b)\le W(T/2)/W(T)=1/4$ everywhere, and
$\min(a,b)$ is close to $1/4$ on the set of positive measure of points $(r+t,x)$ with $t$ close to $T/2$ and
$|x-x_0|<T/16$: for such a point $|x-y_0|<T/16$ as well, so its past has volume $W(t)$ and its future has volume $W(T-t)$. So $d=2$ by \cite[Theorem~3.2(3)]{P}. But the points $(r+t,x)$ with $|x-x_0|<T/16$ and $t$ close to $3T/4$
have $a=W(t)/W(T)$, close to $W(3T/4)/W(T)$, and $b=W(T-t)/W(T)$, close to $W(T/4)/W(T)$, and for $T=1/2$ these numbers are $5/8$ and $1/16$,
because $W(T/2)=W(T)/4$. Since $W$ is continuous and $\sqrt{5/8}+\sqrt{1/16}>1$, we get $a^{1/2}+b^{1/2}>1$ on a set of
positive measure when $T$ is close enough to $1/2$, against \cite[Theorem~3.2(4)]{P}. So the results of this paper do not
apply to $Y$, and the example shows what the continuum of scales contributes to the proofs.

Write $V$ for the volume of intervals of $Y$ and let $z=(t,y)\in I$. Then
\begin{equation}\label{U:eqpadic}
V(\hz,z)=\int_0^t\one\{|y|<\max(s,t-s)\}\,\operatorname{Haar}\{x:|x|<\min(s,t-s)\}\,\dd s,
\end{equation}
because two balls of $\mathbb Q_2$ are disjoint or nested. Since $\max(s,t-s)\ge t/2$, this does not depend on $y$ as long as
$|y|<t/2$. Likewise $V(z,\ho)$ does not depend on $y$ as long as $|y|<(1-t)/2$.

Unique geodesics fail (Theorem~\ref{I:I4.1}). By \eqref{U:eqpadic} all points $(1/2,y)$ with $|y|<1/4$ have the same volumes
of past and future in $I$ as the point $(1/2,0)$ of the axis, and by the dilation with $k=1$ these volumes are
$\frac14V(\hz,\ho)$. So for $\tau=V^{1/2}$ there is a $2$-adic ball of points $z$ with
$\tau(\hz,z)=\tau(z,\ho)=\frac12\tau(\hz,\ho)$.
The step of the proof of Theorem~\ref{I:I4.1} that is not available is Step 2, and with it the connectedness in Step 4: it
needs similarities onto $J_\rho$ for all $\rho\in(0,1]$.

Rigidity fails (Theorem~\ref{I:R}(R1)). By Lemma~\ref{U:lemE}(3) the automorphism $F_\phi$ of $I$ is not the identity, and it
is the identity on the sub-interval from $(0,0)$ to $(1/2,0)$. So two automorphisms of $I$ can agree on an interval along the
axis and be different; the statement \hUC\ and the uniqueness of extensions, Lemma~\ref{I:I3.3}(i), fail with it, and the
group $\hG$ cannot be formed. The step that fails is ``$P$ is connected'': the axis intervals that are known to be similar to
$I$ have lengths $2^{-k}$, which is a discrete set, and along it the character of a representation is free to jump. So (R1)
is a consequence of self-similarity at a continuum of scales.

The Lie property and the manifold property fail (Theorem~\ref{I:I3}). For $k\ge3$ the maps $F_\phi$ with $\phi(x)=x+m$ for
$|x|=1/4$, $\phi(x)=x$ otherwise, and $m\in2^k\mathbb Z_2$, form a non-trivial group of automorphisms of $I$, as in the proof
of Lemma~\ref{U:lemE}(3), and it lies in any given neighbourhood of the identity for large $k$. So the automorphism group of
$I$ has arbitrarily small non-trivial subgroups and is not a Lie group. The set of points of $I$ with the same volumes of past
and future as $(t,0)$ contains $\{t\}\times\{|y|<\frac12\min(t,1-t)\}$, so it is infinite. It is totally disconnected: a
connected subset of $\R\times\mathbb Q_2$ lies in some $\R\times\{y\}$, and along this line $V(\hz,\cdot)$ is strictly
increasing in $I$. So the exclusion of totally disconnected fibres, which Theorem~\ref{I:I3}(ii) contains, also rests on the
continuum of scales.
Lemma~\ref{I:W} is not available either: its proof shrinks an interval continuously to a point.
\end{example}
\section{Remarks and questions}\label{sec:open}

\subsection{What the theorem does not cover}

Theorem~\ref{thm:main} is about exact self-similarity: almost every interval has the same sample laws. A causal diamond in a curved spacetime has this property only in the limit of small diamonds, and nothing in
this paper applies to it. The theorem is also about the law $D$, that is, about the orders of finite random samples.
It identifies the open part of the canonical model of an interval with a causal diamond; a typical interval of a space
with law $D$ is mapped to the model by a measure-preserving map that preserves and reflects the order almost everywhere
\cite[Theorem~3.12]{P}, and no more is claimed about the space itself.

\subsection{The measure in null coordinates}

The following statement does not use Sections~\ref{sec:straight} and~\ref{sec:flat}. It says that the distribution of
the two null coordinates is the same in every self-similar space of dimension $d>1$ that satisfies Axiom~\AxP\ and
\hIso.

\begin{proposition}[the measure in null coordinates]\label{O:base}
Assume \hIso\ and $d>1$.
\begin{enumerate}[label=\textup{(\alph*)},leftmargin=2.6em]
\item The axis $\hc(\R)$ is a $\hmu$-null set.
\item The map $z\mapsto(u(z),v(z))$ from $\hX\setminus\hc(\R)$ to $\Delta$ is Borel, and the image of $\hmu$ under it is
the measure
\[
d(d-1)\,(v-u)^{d-2}\,\dd u\,\dd v\qquad\text{on }\Delta .
\]
\end{enumerate}
\end{proposition}

\begin{proof}
We use that the volume of an interval is the measure of the set of points in it: for $x\ll y$ in $\hX$,
\begin{equation}\label{O:eq-vol}
\hV(x,y)=\hmu\{z:x\ll z\ll y\}.
\end{equation}
This is Lemma~\ref{A:lemA} read in a copy $X_k$ of $\MMp$ that contains $x$ and $y$ (Lemma~\ref{I:hXprops}). We also use
that $\ll$ is transitive, which follows from the reverse triangle inequality for $\htau$.

(a) Let $s<t$ and $n\ge1$, and put $s_i=s+i(t-s)/n$. For $0\le i<n$ the arc $\hc([s_i,s_{i+1}])$ lies in the axis
interval $\hJ(s_{i-1},s_{i+2})$, because $\hV(\hc(r),\hc(r'))=(r'-r)^d>0$ for $r<r'$. By \eqref{O:eq-vol} this interval
has measure $(3(t-s)/n)^d$. So $\hmu(\hc([s,t]))\le n\,(3(t-s)/n)^d$, which tends to $0$ as $n\to\infty$ because $d>1$.

(b) By Lemma~\ref{I:I6.3}(b), $\{z:u(z)>t\}=\{z:\hc(t)\ll z\}$ and $\{z:v(z)<t\}=\{z:z\ll\hc(t)\}$, and these sets are
open because $\hV$ is continuous. So $u$ is lower semicontinuous, $v$ is upper semicontinuous, and $z\mapsto(u(z),v(z))$ is Borel. Let
$m$ be the image under this map of the restriction of $\hmu$ to $\hX\setminus\hc(\R)$. For $s<t$ the set of points
$z$ off the axis with $s<u(z)<v(z)<t$ is $\hJ(s,t)\setminus\hc(\R)$, so by \eqref{O:eq-vol} and (a)
\begin{equation}\label{O:eq-box}
m\{(u,v):s<u<v<t\}=(t-s)^d .
\end{equation}
Every compact subset of $\Delta$ lies in a set of this form, so $m$ is finite on compact sets.

Let $g\in\hG$. By Lemma~\ref{I:I6.3}(b), $(u(gz),v(gz))=(A_gu(z),A_gv(z))$. The map $g$ is a similarity of $\hX$, and its
constant is $\hV(g\hc(0),g\hc(1))=\hV(\hc(\beta_g),\hc(\alpha_g+\beta_g))=\alpha_g^d$; so
$\hmu(gE)=\alpha_g^d\,\hmu(E)$ for Borel sets $E$. The homomorphism $g\mapsto A_g$ maps $\hG$ onto the group $\Aff(\R)$
of maps $s\mapsto\alpha s+\beta$, $\alpha>0$ (Lemma~\ref{I:I3.3}(ii)). Let $\Aff(\R)$ act on $\Delta$ by
$A\cdot(u,v)=(Au,Av)$. Then
\begin{equation}\label{O:eq-scale}
m(A\cdot B)=\alpha^d\,m(B)\qquad\text{for every Borel set }B\subset\Delta\text{ and every }A=(s\mapsto\alpha s+\beta).
\end{equation}
The action of $\Aff(\R)$ on $\Delta$ is simply transitive, and $A\mapsto A\cdot(0,1)=(\beta,\alpha+\beta)$ is a
homeomorphism of $\Aff(\R)$ onto $\Delta$ that carries left multiplication to the action. Since $v-u$ is multiplied by
$\alpha$ under $A$, the measure $(v-u)^{-d}m$ is invariant under the action by \eqref{O:eq-scale}. It is finite on compact
sets. So under this homeomorphism it is a left Haar measure of $\Aff(\R)$. The measure $(v-u)^{-2}\,\dd u\,\dd v$ is
invariant as well, because $\dd u\,\dd v$ is multiplied by $\alpha^2$. By the uniqueness of Haar measure,
$m=c\,(v-u)^{d-2}\,\dd u\,\dd v$ for a constant $c\ge0$. By \eqref{O:eq-box} with $s=0$, $t=1$,
\[
1=c\int_0^1\!\!\int_u^1(v-u)^{d-2}\,\dd v\,\dd u=\frac{c}{d(d-1)} .
\]
\end{proof}

In the Lorentz cone $\Lc_d$ this is the image under $(t,x)\mapsto(t-|x|,t+|x|)$ of Lebesgue measure, normalised so that
the diamond between the axis points at times $0$ and $1$ has volume $1$. The same formula holds in the minimal spaces,
where the construction of $\hX$ and of the null coordinates can be carried out directly (Example~\ref{ex:minimal}). So
the measure in null coordinates does not distinguish the Lorentz cone from a minimal space; the volume function does,
since $\Phi(u,v)=(uv)^{d/2}$ in the first (Proposition~\ref{S:S9}) and $\Phi(u,v)=u^d$ in the second.

\subsection{Dimension four}

\begin{remark}\label{O:four}
By Theorem~\ref{thm:main} the laws of this paper are those of the causal diamonds of Minkowski spaces of dimension
$d=1,2,3,\dots$, and nothing in the hypotheses prefers one dimension. A condition that does is the additive rule for
the number of links studied in \cite{C}. A sample point is linked to a base point below it if no sample point lies
between the two, so links are defined by the order alone. The rule is stated in \cite[Section~7]{C} for the order given
by a closed, pointed, generating convex cone in $\R^n$, $n\ge2$, as three conditions, named (L0), (L1) and (L2) there,
on the cone and on the normalised mean number of points of a Poisson sample that are linked to the base point and lie
below a given step. The theorem proved there is that the three conditions hold only if $n=4$ and the cone is a linear
image of the Lorentz cone. Applied to the cone $\Lc_d$ of Theorem~\ref{thm:main} with $d\ge2$, it says that the rule
holds only if $d=4$.
\end{remark}

\subsection{Without isotropy}

The conjecture of \cite{P}, that every self-similar space whose events are points has the law of a homogeneous convex
cone, remains open without \hIso. Sections~\ref{sec:completion} to~\ref{sec:trans} apply to it. The first statement
about the pseudogroup $\Gamma$ that one would need is transitivity on $\MMp$; without \hIso\ we only know that every
orbit is dense (Theorem~\ref{T:thm11}).

\begin{question}[transitivity]\label{O:trans}
Let $D$ be the law of a self-similar space that satisfies Axiom~\AxP. Does $\Gamma$ act transitively on $\MMp$?
\end{question}

The proofs of Sections~\ref{sec:isobase} to~\ref{sec:flat} use \hIso\ in one way throughout: the quotient of the
interval by its automorphisms is a region of the plane, so that the volume between an axis point and an event is a
function of two numbers. In the orthant $\R^3_+$ the geodesics are straight segments, and along a geodesic from the
origin the two numbers $u=\min x_i$ and $v=\max x_i$ are proportional to the parameter, as in Theorem~\ref{S:thm}. But
the volume between the origin and $x$ is $x_1x_2x_3$, which is not a function of $u$ and $v$, so the radar formula of
Proposition~\ref{S:S9} has no counterpart there.

\begin{question}[the dimension]\label{O:dim}
Let $D$ be the law of a self-similar space that satisfies Axiom~\AxP. Is its dimension $d$ a whole number? Under \hIso\
it is, by Theorem~\ref{thm:main}; for the laws of homogeneous cones it is the dimension of the cone; and in the minimal
spaces, whose events are not points, every real $d>1$ occurs.
\end{question}

\subsection{Weaker forms of isotropy}

\begin{question}[the almost-everywhere form]\label{O:ae}
Suppose that in a typical interval, outside a null set, two points with the same $a$ and the same $b$ have the same
pointed sample laws. Does \hIso\ follow? By Proposition~\ref{I:I0.3} it does if the pointed sample laws are a
continuous function of $(a,b)$.
\end{question}

\begin{question}[isotropy over part of the base]\label{O:part}
Suppose that $K$ is transitive on the fibre $\pi^{-1}(\omega)$ for every $\omega$ in a non-empty open subset of
$\Omega=\pi(\MMp)$ only. Does \hIso\ follow?
\end{question}
\section{How the proofs were produced and checked}\label{sec:status}

AI systems found, wrote and refereed the proofs in this paper. No human expert has read them, and nothing here is
checked by a proof assistant.

The work was done on 2 and 3 January 2027, in several separate attempts on the conjecture of \cite{P}. None of them
proved that conjecture. What they proved is in this paper.

\emph{Sections~\ref{sec:completion} and~\ref{sec:similar}.} The compact completion, the similarities, the
density of orbits and the dichotomy were written by one AI system. A second AI system, given the bare text and told to
look for counterexamples first, re-derived every numbered statement and tested the statements on four example spaces.
It found no statement false in substance. It found one statement false as written, a slip about a null set in
Corollary~\ref{T:cor7}; it found that Corollary~\ref{T:cor7}(4), Proposition~\ref{T:prop10} and
Lemma~\ref{T:comp} were proved in outline only, and that one step named there as routine was false as stated; and it
found one sentence that claimed more than was proved. The proofs in this paper are the completed ones, with the false
step replaced. A remark of the first write-up about a product of similarities was found to be wrong by two later
attempts independently; it is not in this paper, and no numbered statement depended on it.

\emph{Section~\ref{sec:trans} and Lemmas~\ref{H:lem0} and~\ref{E:lem1} to~\ref{E:lem3}.} These come from three further
attempts by AI systems. Each write-up was given to a separate AI system that saw only the files and was told to find
the first false or unjustified step of each statement. For the first it reported no false statement, one gap and four
minor points, in statements that are not used here, and all were repaired. For the second it found one statement false
as first written (part of Lemma~\ref{H:lem5}, with a counterexample in a minimal space) and two unjustified steps in
statements that are not used here; the statement was corrected, and this paper contains the corrected one. For the
third it reported one minor gap in Proposition~\ref{U:propB}, which was repaired.

\emph{Sections~\ref{sec:isobase} to~\ref{sec:isogeod} and Section~\ref{sec:cones}.} These results under \hIso\ were found
and written by one AI system in one attempt, which tested each lemma on seven example spaces as it went: the Lorentz
cones of dimension one to four, the orthant, a minimal space and the order over the $2$-adic numbers of
Example~\ref{ex:padic}. A separate AI system, which saw only the files, then checked every statement that was counted as
proved. It reported no false or unjustified step and four minor points, which were corrected. A further AI system read
all of these sections and followed line by line the proofs of Proposition~\ref{I:I1.2}, Lemma~\ref{I:W},
Theorems~\ref{I:I2}, \ref{I:I4.1}, \ref{I:R}, \ref{I:I3}, \ref{I:I4.2} and~\ref{I:M0}, Lemmas~\ref{I:I3.1}, \ref{I:I3.5}
and~\ref{I:I6.1} and Proposition~\ref{I:I6.2}; it found no error. That system added Proposition~\ref{O:base} when the
paper was assembled.

\emph{Sections~\ref{sec:straight} and~\ref{sec:flat}.} The attempt just described stopped before the last step, and the
first version of this paper stated flatness as a conjecture. Two further AI systems then worked separately, one on the
statement that geodesics are straight in null coordinates (Theorem~\ref{S:thm}) and one on the statement that
straightness implies flatness (Theorem~\ref{F:mink}). Each was given the example spaces and told to test every
statement on them before proving it. Each write-up was then given once to a separate AI system that saw only the files
and was asked for the first false or unjustified step. For Section~\ref{sec:flat} that system reported no false or
unjustified step; it found loose citations, two wrong entries in a table of tests, and gaps in the test program, and
these were corrected. For Section~\ref{sec:straight} it reported no step that breaks a proof and no gap that needs a new
argument; it found eight slips of wording and six places where a step was stated too briefly, and it filled these in
itself. Its fillings are written out in the proofs given here; they were not sent back to it. Both of these systems
recomputed the examples with programs of their own.
The system that assembled the paper read both write-ups line by line before they were typeset, re-derived the two-point
identity \eqref{S:2P}, the increment formula \eqref{S:INC} and the three cases of Proposition~\ref{S:S8}, and found no
error.

\emph{Referees of the assembled paper.} The typeset paper was then given, in parts, to further AI systems that saw
only the paper and \cite{P}, and were told to look for counterexamples first and then to find the first false or
unjustified step of each proof. For Sections~\ref{sec:setting} to~\ref{sec:isogeod} and~\ref{sec:cones}, in the version
that ended with the conjecture, three such referees reported no error in any proof, one gap, and about twenty
sentences and citations that were inexact. The gap was in the proof of Lemma~\ref{I:I0.2}(ii), where the strong law of
large numbers was applied to a set that depends on the sample; the referee supplied the repair, and it is the proof
given here. The inexact sentences were corrected.

The two new sections and the new front matter were then given to three further referees of the same kind. For
Section~\ref{sec:straight} the referee re-derived all thirteen statements and reported no error; it named five places
where a one-line step or an exact wording was missing. For Section~\ref{sec:flat} the referee re-derived every
statement and reported no error; it named five points of wording and citation. For the front matter and
Section~\ref{sec:open} the referee found no numbered statement false, and twenty-one sentences or citations that were
inexact. Among them were a sentence of the abstract that claimed straightness for every maximising curve, where it is
proved for those through a point of the axis; a citation in Theorem~\ref{thm:main} to statements that did not contain
the map $\Xi$, which is now Corollary~\ref{F:Xi}; and a reference to a withdrawn preprint. All of these were corrected.
The corrections made after the referees' reports were checked by the system that assembled the paper and by no one
else.

\emph{The literature.} The proofs quote, and do not re-prove: Theorems~4.3.2, 4.3.4, 5.1.3, 5.1.6, 5.2.3 and~5.2.12 of
Le~Donne's notes \cite{LD}; Szpilrajn's theorem in the form of \cite{AKP}; Theorem~2B.3 and Corollary~2B.4 of
\cite{Hatcher}; and the Peter--Weyl theorem in the form of \cite{Lim}. Each was read in the source by the system that
wrote the proofs. The wording of Theorems~5.2.3 and~5.2.12 of \cite{LD}, on which the Lie group and the unique
geodesics rest, was compared with the arXiv text by a second system. The others were not compared by a second reader.
Theorem~5.2.3 of \cite{LD} is the statement that a locally compact group acting faithfully and transitively on a
locally connected space of finite dimension is a Lie group; the notes \cite{LD} give a proof and remark that the
corresponding statement in \cite{MZ} lacks a complete proof in the literature. Sections~\ref{sec:straight}
and~\ref{sec:flat} use no Lie theory; the one outside theorem they use is invariance of domain \cite{Hatcher}. The
results of \cite{P} that are used are listed in Section~\ref{sec:setting}; that paper was produced and refereed in the
same way.

\emph{Numerical tests.} Three programs in the ancillary files check statements in the example spaces. The first checks
eleven statements of Sections~\ref{sec:isobase} to~\ref{sec:isogeod}: the volume formula in the Lorentz cones of
dimension two to four, that $(a,b)$ determines the time and the distance from the axis there, the strict inequality in
the proof of Theorem~\ref{I:I4.2}, an explicit pair of points of the orthant with equal $(a,b)$ that no permutation
carries to each other, and $\varphi\equiv1$ in a minimal space. The second checks the statements of
Section~\ref{sec:straight} in the Lorentz cones, and the third the statements of Section~\ref{sec:flat} in the Lorentz
cones, together with the failure of the radar formula in the orthant, in a five-dimensional homogeneous cone and in a
minimal space. These are tests in examples and prove nothing about the general case.


\end{document}